\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,fit}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\makeatletter
\appto\th@plain{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\appto\th@definition{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.3\linespacing\@plus.7\linespacing}{.65\linespacing}{\normalfont\scshape\centering}}
\newif\ifisp@runin
\let\isp@trivlist\@trivlist
\def\@trivlist{\if@noskipsec\leavevmode\unskip\par\nobreak\@nobreaktrue\global\isp@runintrue
  \else\global\isp@runinfalse\fi\isp@trivlist}
\let\isp@nbitem\@nbitem
\def\@nbitem{\ifisp@runin\global\isp@runinfalse\addvspace\@topsep\addvspace{-\parskip}\else\isp@nbitem\fi}
\let\adjust@parskip@nobreak\@nbitem
\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Cx}{\mathbb{C}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\atanh}{\operatorname{atanh}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\sech}{\operatorname{sech}}

\newcommand{\Pf}{\operatorname{Pf}}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\by}[1]{\overset{\raisebox{1.6pt}{\text{\tiny #1}}}}

\hypersetup{pdftitle={The entanglement-assisted one-way classical capacity of the Ising interaction},pdfauthor={David Turturean}}

\begin{document}

\title[Entanglement-assisted one-way capacity of the Ising interaction]{The entanglement-assisted one-way classical capacity of the Ising interaction}
\author{David Turturean}
\email{davidturturean@gmail.com}

\begin{abstract}
Two parties who share entanglement and act freely on their own systems can send classical messages through an interaction
between the systems; the optimal rate in one direction is the entanglement-assisted one-way classical capacity of the
interaction. Childs, Leung and Vidal showed by reversible simulation that for every product Hamiltonian $A\otimes B$ this capacity is an explicit multiple
of its value for the Ising interaction $\sigma_z\otimes\sigma_z$, and they left that value open. We prove that it is
$2C/\ln2\approx2.0317$ bits per unit of interaction time, where $C=\pi/\sqrt{1+b^2}$ and $b$ is the positive solution of an
equation between two integrals. The proof rests on an inequality, with the optimal constant $C$, for the logarithms of the
marginals of two pure states of three systems. The same inequality bounds, again optimally, the change of the conditional mutual
information between the outcome of a qubit measurement and a second system, given a third, by $2C$ nats per radian of rotation
of the measurement basis.
\end{abstract}

\maketitle

\section*{AI disclosure}

{\setlength{\emergencystretch}{2.5em}
The theorems of this paper, their proofs and the computations of Sections~\ref{sec:rational} and~\ref{sec:computations} were
obtained using GPT-6.3-Astra.

Claude Fable~5.2 checked the proofs, wrote the text of the paper, including the comparisons with
earlier work, and the two programs that accompany it, drew Figure~\ref{fig:map}, and contributed the present form of several
arguments, among them Lemma~\ref{lem:doubling}, Lemma~\ref{lem:sech} and Lemma~\ref{lem:edge}(iii).
Remarks~\ref{rem:fidelity} and~\ref{rem:strict} are its additions.

Claude Opus~5.5 took part in the last checks of the proofs and in the last revision of the text and of the programs,
computed the closed form in Example~\ref{ex:small}, and rewrote the first versions of the paragraphs on the work of Shmalo in
Section~\ref{sec:intro} and on the work of Qiu, Han and Gu in Section~\ref{sec:prelim}.

David Turturean is responsible for the paper.\par
}

\linespread{1.08}\selectfont
\section{Introduction}\label{sec:intro}

Alice and Bob each hold a qubit, and the two qubits interact through the Ising Hamiltonian $\sigma_z\otimes\sigma_z$. When the
interaction is switched on for a time $t$, the unitary $e^{-it\,\sigma_z\otimes\sigma_z}$ acts on the pair; we put $\hbar=1$.

The
interaction is switched on and off according to a schedule that is fixed in advance. Between two periods of interaction each
party can apply any operation to the systems in their own laboratory, which may include ancillas of any finite dimension.

Alice and Bob share as much entanglement as they like, and they have no other channel. How many bits per unit of interaction
time can Alice send to Bob? The answer is $2C/\ln2\approx2.0317$ bits, where $C$ is the constant of \eqref{eq:C} below
(Theorem~\ref{thm:capacity}).

The optimal rate is the entanglement-assisted one-way classical capacity of the interaction; one-way means that the messages travel in
one direction, from Alice to Bob.

Bennett, Harrow, Leung and Smolin introduced the capacities of bipartite unitary gates and
Hamiltonians. They proved that the entanglement-assisted one-way capacity of a gate is the supremum, over ensembles of states of
Alice and Bob, of the increase of the Holevo quantity of Bob's states that one use of the gate
produces~\cite[Theorem~2]{BHLS03}.

For a Hamiltonian $H$ the same authors argue that each capacity is the limit, as $t\to0$, of the corresponding capacity of the
gate $e^{-itH}$ divided by $t$~\cite[Section~I-E; Section~1.5 of the arXiv version]{BHLS03}. Childs, Leung, Verstraete and Vidal
state the entanglement-assisted one-way capacity of $H$ accordingly, as the supremum over ensembles of the rate at which the
Holevo quantity increases~\cite[equation~(31) of the arXiv version]{CLVV03}. In both forms the ensembles may involve ancillas of
every finite dimension.

In a paper posted in 2003, Childs, Leung and Vidal proved that any two product Hamiltonians $A_0\otimes B_0$ whose factors are
not multiples of the identity simulate each other reversibly~\cite[Theorem~3]{CLV04}. Reversible simulation means that, with the help of local
unitaries and ancillas, each of the two produces the evolution of the other, at rates whose product is one. Here a rate $\gamma$ means that an
interaction time $t$ of the simulating Hamiltonian produces the evolution of the other for the time $\gamma t$, so that a
capacity of the simulating Hamiltonian is at least $\gamma$ times the same capacity of the other~\cite[equation~(1)]{CLV04}.

The rate at which
$A_0\otimes B_0$ simulates the Ising interaction is $\tfrac14\Delta A_0\,\Delta B_0$, where the \emph{spectral diameter}
$\Delta A_0$ of a Hermitian matrix $A_0$ is the difference of its largest and its smallest
eigenvalue~\cite[equation~(6)]{CLV04}.

Childs, Leung and Vidal concluded that every capacity of a product Hamiltonian is $\tfrac14\Delta A_0\,\Delta B_0$ times
the same capacity of the Ising interaction~\cite[equations~(3) and~(7)]{CLV04}. In this way they obtained the entanglement capacity of all product
Hamiltonians, the largest rate at which such a Hamiltonian creates entanglement~\cite[Theorem~6]{CLV04}. For classical
communication they wrote that the capacity of the Ising interaction ``is yet to be found'' and that its calculation ``would
provide a formula for the communication capacity of all product Hamiltonians''~\cite[pp.~6 and~9 of the arXiv version]{CLV04},
and Childs's thesis of 2004 calls the value ``currently unknown''~\cite[p.~118]{Chi04}.

We carry out this calculation for the entanglement-assisted one-way capacity, that is, for one direction at a time and with shared entanglement (Theorem~\ref{thm:capacity} below). The value involves one constant.

Let $b>0$ be the solution of
\begin{equation}\label{eq:root}
\int_0^{\pi/2}\frac{\ln\cot(\vartheta/2)}{\sqrt{1+b^2\sin^2\vartheta}}\,d\vartheta
=\pi\int_0^{\pi/2}\frac{d\vartheta}{\sqrt{b^2+\sin^2\vartheta}},
\end{equation}
which exists and is unique by Lemma~\ref{lem:root}, and put
\begin{equation}\label{eq:C}
a=\sqrt{1+b^2},\qquad C=\frac{\pi}{a}.
\end{equation}

By Lemma~\ref{lem:enclosure},
\begin{equation}\label{eq:enclosure}
\begin{aligned}
4.46166077951119&<a<4.46166077951121,\\
0.70413077301093&<C<0.70413077301094 .
\end{aligned}
\end{equation}
Thus $b=\sqrt{a^2-1}=4.34815\ldots$. We know no closed form for $b$ or for $C$.

For a Hermitian operator $H$ on a tensor product of two finite-dimensional spaces, one held by Alice and one by Bob, we write
$\mathcal C^{\mathrm E}_\to(H)$ for the capacity from Alice to Bob in the following model, made precise in
Definitions~\ref{def:protocol} and~\ref{def:capacity}. The symbol is that of~\cite{CLVV03}.

Alice and Bob start with a shared state of their choice,
which is the same for all messages. The protocol alternates periods of interaction, of prescribed durations, with quantum
channels that each party applies to all systems in their own laboratory.

Alice's channels depend on the message, the channels of a party may include measurements that control that party's later
operations, and nothing passes between the laboratories except through the interaction. The durations are prescribed because a
party that could choose them would hold a second channel, the timing of the interaction (Section~\ref{sec:protocols}). At the
end Bob measures.

The interaction time $T$ of the protocol is the sum of the durations, added over all pairs of systems if several pairs interact
at once (Section~\ref{sec:protocols}).

A rate $r$ is achievable if there is a sequence of protocols, with interaction times
$T\to\infty$ and numbers of messages $N$, whose largest error probability over the messages tends to zero and for which the
lower limit of $(\ln N)/T$ is at least $r$.

The capacity is the supremum of the achievable rates. Its unit is the nat per unit of interaction time, and division by $\ln2$
converts to bits.

\begin{theorem}\label{thm:capacity}
Let $A_0$ and $B_0$ be Hermitian matrices with spectral diameters $\Delta A_0$ and $\Delta B_0$, let
$\sigma_x,\sigma_y,\sigma_z$ be the Pauli matrices, and let $\omega_x$ and $\omega_y$ be real numbers. With the constant $C$ of
\eqref{eq:C},
\begin{equation}\label{eq:capacity}
\mathcal C^{\mathrm E}_\to(A_0\otimes B_0)=\tfrac12\,C\,\Delta A_0\,\Delta B_0,\qquad
\mathcal C^{\mathrm E}_\to(\omega_x\,\sigma_x\otimes\sigma_x+\omega_y\,\sigma_y\otimes\sigma_y)=2C\bigl(\abs{\omega_x}+\abs{\omega_y}\bigr),
\end{equation}
in nats per unit of interaction time. In particular
\[
\mathcal C^{\mathrm E}_\to(\sigma_z\otimes\sigma_z)=2C\ \text{nats}=2.0316919487\ldots\ \text{bits per unit of interaction time.}
\]
The capacity from Bob to Alice has the same values. The values also remain the same when the average error over the messages
replaces the maximal error, and when the shared state is restricted to maximally entangled pairs of qubits.
\end{theorem}

The first formula of \eqref{eq:capacity} is the proportionality that Childs, Leung and Vidal concluded from their simulations:
the capacity of $\sigma_z\otimes\sigma_z$ times $\tfrac14\Delta A_0\,\Delta B_0$. Their simulations use the Lie--Trotter product
formula, a limit of ever shorter periods of interaction~\cite[equation~(12); equation~(11) of the arXiv version]{CLV04}, whereas a protocol of
Definition~\ref{def:protocol} has finitely many periods. Our proof of \eqref{eq:capacity} is direct and uses no simulation.

The second formula of \eqref{eq:capacity} agrees with another result of Childs, Leung and Vidal. When the two parties hold entanglement that a
simulation uses and does not consume, the Hamiltonians $\omega_x\,\sigma_x\otimes\sigma_x+\omega_y\,\sigma_y\otimes\sigma_y$ and
$(\abs{\omega_x}+\abs{\omega_y})\,\sigma_z\otimes\sigma_z$ simulate each other reversibly at the rate
one~\cite[Corollary~9]{CLV04}.

The capacity that Bennett, Harrow, Leung and Smolin obtain as a limit of gate capacities has the same values as in Theorem~\ref{thm:capacity}. By their Theorem~2
the capacity of the gate $e^{-itH}$ is a supremum of increases of the Holevo quantity, and by Corollaries~\ref{cor:rate}
and~\ref{cor:holevo-rate} this supremum, divided by $t$, tends to the right side of \eqref{eq:capacity} as $t\to0$
(Remark~\ref{rem:limit}).

The Ising interaction can create entanglement at the rate $2\kappa$ nats per unit time and no faster, where
\[
\kappa=\max_{x\ge0}\frac{x}{\cosh x}=0.6627434\ldots.
\]
The rate $2\kappa$ nats is $2\kappa/\ln2\approx1.9123$ ebits per unit time; one ebit, the entanglement of a maximally entangled pair of qubits, is
$\ln2$ nats. D\"ur, Vidal, Cirac, Linden and Popescu found this rate for a pair of qubits~\cite{DVCLP01}, and Childs, Leung,
Verstraete and Vidal proved that it is also the asymptotic entanglement capacity, with ancillas allowed~\cite{CLVV03}.

In the paper of Childs, Leung, Verstraete and Vidal the rate is the maximum over $\lambda$ of
$2\sqrt{\lambda(1-\lambda)}\,\log_2\frac{\lambda}{1-\lambda}$~\cite[equation~(7)]{CLVV03}, and the substitution
$\lambda/(1-\lambda)=e^{2x}$ turns it into $2\kappa/\ln2$. The capacity of Theorem~\ref{thm:capacity}, in bits, is
$C/\kappa=1.0624\ldots$ times the entanglement capacity, in ebits.

By Bound~2 of~\cite{BHLS03}, the one-way capacity of a gate without shared entanglement is at most the entanglement
capacity of the gate. With the limit $t\to0$ recalled at the beginning of this section, the one-way capacity of the Ising
interaction without shared entanglement is at most the entanglement capacity $2\kappa$ nats per unit time, which is less than
$2C$. Shared entanglement therefore increases the rate of the Ising interaction.

For communication in both directions at once, Berry and Sanders proved that the sum of the two entanglement-assisted rates of a
two-qubit gate is at most twice its entanglement capacity~\cite[inequality~(35) of the arXiv version]{BS03a}. For the gates
$e^{-is\,\sigma_z\otimes\sigma_z}$ with small $s$ this bound is less than twice the one-way capacity, since $2\kappa<2C$, so the
two parties cannot both send at the one-way capacity of such a gate at the same time. Berry and Sanders had drawn this conclusion
from numerical values for the gates that they studied~\cite[Section~V of the arXiv version]{BS05}.

Childs, Leung and Lo gave inner and outer bounds for the region of pairs of rates of a general bipartite operation with
unlimited shared entanglement, in terms of increases of Holevo quantities~\cite[Theorems~2 and~5 of the arXiv
version]{CLL06}. For the Ising interaction the determination of this region is an open problem.

For the capacity of Theorem~\ref{thm:capacity} itself we know of three earlier bounds, one from below and two from above.

Berry and Sanders proved that the entanglement-assisted one-way capacity of a two-qubit gate is at least its entanglement capacity~\cite{BS03c,BS03a}. Childs,
Leung, Verstraete and Vidal made the ensemble of Berry and Sanders explicit for the interactions of their paper, which include the
Ising interaction, noting that the ensemble ``is not necessarily optimal'', and they gave a second ensemble with the same
rate~\cite[p.~4 of the arXiv version]{CLVV03}.

From above, by Bound~3 of Bennett, Harrow, Leung and Smolin, the capacity of a gate is at most the sum of the entanglement capacities
of the gate and of its inverse~\cite{BHLS03}. For the Ising interaction the two are equal, because conjugation by
$\sigma_x\otimes I$ exchanges $e^{-it\,\sigma_z\otimes\sigma_z}$ and its inverse, so the bound is twice the entanglement
capacity. Bound~3 also follows from a result of Berry and Sanders on the sum of the rates in the two directions~\cite[Section~IV~A of the arXiv version]{BS03a}.

The second bound from above dates from 2026. Shmalo proved that the entanglement-assisted one-way capacity of a bipartite
unitary gate $U$ is at most $2\ln h(U)$ nats per use~\cite[Corollary~2.2]{Shm26}. Here $h(U)$ is the Haagerup tensor norm of $U$, the
infimum of $\norm{\sum_jA_jA_j^*}^{1/2}\,\norm{\sum_jB_j^*B_j}^{1/2}$ over the decompositions $U=\sum_jA_j\otimes B_j$ with
finitely many terms~\cite[equation~(1.1)]{Shm26}. For an interaction that is a sum of products of Hermitian unitaries, the bound becomes a bound
per unit time~\cite[Corollary~2.3]{Shm26}, which for the Ising interaction is $2$ nats per unit time.

In bits per unit time,
rounded to four decimals, the lower bound is $1.9123$, the two upper bounds are $3.8245$ and $2.8854$, and the value of
Theorem~\ref{thm:capacity} is $2.0317$.

Shmalo also states that the bound in bits, $2\log_2h(U)$, is the one-way max-relative entropy of classical communication of the
gate~\cite[Theorem~3.3]{Shm26}. Zhu, Zhao and Wang defined this quantity for bipartite channels and proved that it is the
asymptotic cost, in bits per use, of simulating the channel without error by one-way classical communication assisted by
non-signalling correlations~\cite[Definition~6 and Theorem~12 of the arXiv version]{ZZW25}. As Shmalo notes, a simulation
cost bounds a capacity, so the bound for the capacity of a gate also follows from their work~\cite[Section~1]{Shm26}.

Shmalo asks whether the capacity of a gate equals $2\ln h(U)$~\cite[Section~7, problem~(3)]{Shm26}. For the gates
$e^{-is\,\sigma_z\otimes\sigma_z}$ with $0<s\le0.358$ the capacity is smaller. For $0\le s\le\pi/2$ the norm is
$h(U)=\cos s+\sin s$~\cite[Lemma~4.1]{Shm26}, so $2\ln h(U)=\ln(1+\sin2s)$, while the capacity of the gate is at most $2Cs$ nats
(Remark~\ref{rem:limit}). The difference $\ln(1+\sin2s)-2Cs$ vanishes at $s=0$, is positive at $s=0.358$, and is concave,
since its second derivative is $-4/(1+\sin2s)$; hence it is positive for $0<s\le0.358$.

Berry and Sanders also studied the gates $e^{-it\,\sigma_x\otimes\sigma_x}$ numerically, for angles $t$ that are multiples of
$\pi/40$; these gates differ from $e^{-it\,\sigma_z\otimes\sigma_z}$ by a local change of basis. They found increases of the
Holevo quantity slightly above the entanglement capacity of the gate. The increases were still growing with the dimension of
the ancillas up to the largest dimension tried, and Berry and Sanders took this as an indication that the capacity is not achieved for any particular dimension
of the ancillas~\cite[Section~IV of the arXiv version]{BS05}.

By Theorem~\ref{thm:log}(b) below, ensembles of states of finitely many qubits come as close to the rate $2C$ nats as we wish
(Corollary~\ref{cor:holevo-rate}). Whether ancillas of bounded dimension reach this rate is an open question.

The capacity comes from an inequality for pairs of pure states of three systems.

Let $u$ and $v$ be unit vectors of a tensor
product $\mathsf E\otimes\mathsf F\otimes\mathsf T$ of finite-dimensional spaces, and let $\rho^u_{\mathsf D}$ and
$\rho^v_{\mathsf D}$ be their marginals on $\mathsf D\in\{\mathsf E,\mathsf F\}$. With the logarithm of a marginal taken on its
support, and with inner products that are linear in the second argument, put
\begin{equation}\label{eq:Lambda-intro}
L_{\mathsf D}=\ln\rho^u_{\mathsf D}-\ln\rho^v_{\mathsf D},\qquad
\Lambda(u,v)=\tfrac12\ip{u}{(L_{\mathsf E}-L_{\mathsf F})\,v},\qquad c=\abs{\ip uv}.
\end{equation}
In $\Lambda(u,v)$ the operators $L_{\mathsf E}$ and $L_{\mathsf F}$ stand for their tensor products with the identities of
the other factors.

The number $c$ is the \emph{overlap} of $u$ and $v$.

\begin{theorem}\label{thm:log}
\textup{(a)} For all unit vectors $u$ and $v$ of $\mathsf E\otimes\mathsf F\otimes\mathsf T$, in all finite dimensions,
\begin{equation}\label{eq:log}
\abs{\Lambda(u,v)}\le C .
\end{equation}

\textup{(b)} The constant $C$ is optimal: the supremum of $\abs{\Lambda(u,v)}$ over orthogonal unit vectors $u$ and $v$ and over
all finite dimensions equals $C$. For every $C'<C$ there are an integer $n$ and orthogonal unit vectors $u$ and $v$, with
$\mathsf E$ and $\mathsf F$ consisting of $n$ qubits each and $\mathsf T$ of $2n+1$ qubits, for which $\Lambda(u,v)$ is real and
larger than $C'$.

\textup{(c)} For all unit vectors $u$ and $v$,
\begin{equation}\label{eq:log-overlap}
\abs{\Lambda(u,v)}\le C\sqrt{1-c^2}.
\end{equation}
\end{theorem}

When a state $\Psi$ of Alice, Bob and a reference system evolves under the tensor product $H$ of a Hermitian unitary of Alice
and a Hermitian unitary of Bob, the mutual information between the reference and Bob changes at the rate
$-2i\,\Lambda(\Psi,H\Psi)$, a real number (Proposition~\ref{prop:flow}). Here
Alice's systems are $\mathsf E$, Bob's are $\mathsf F$ and the reference is $\mathsf T$. By Part~(a), this rate is at most $2C$ in absolute value.

The rate is real linear in $H$ and vanishes for operators that act on one side only, and a Hermitian matrix with eigenvalues in
$[-1,1]$ is a convex combination of Hermitian unitaries. The bound therefore extends to the Hamiltonians of
Theorem~\ref{thm:capacity}, with the factor $\tfrac14\Delta A_0\,\Delta B_0$ or $\abs{\omega_x}+\abs{\omega_y}$, and to the
Holevo quantity of every ensemble (Corollary~\ref{cor:rate}). The converse half of Theorem~\ref{thm:capacity} follows by
integration over the protocol (Proposition~\ref{prop:converse}).

For the direct half, any pair $u,v$ gives an ensemble (Propositions~\ref{prop:flags} and~\ref{prop:ensemble}) whose Holevo
quantity grows at the rate $2\re\Lambda(u,v)$ under $\sigma_x\otimes\sigma_x$, which differs from $\sigma_z\otimes\sigma_z$ by a
local change of basis. By Part~(b) there are pairs with $\Lambda(u,v)$ close to $C$.

For a product $A_0\otimes B_0$ the two
extreme eigenvectors of each factor serve as the qubit (Corollary~\ref{cor:holevo-rate}). A coding theorem then converts the
rate of every ensemble into a rate of communication (Proposition~\ref{prop:coding}).

The protocol of the coding theorem follows the construction of Bennett, Harrow, Leung and Smolin~\cite[Section~IV-C; Section~4.3 of
the arXiv version]{BHLS03}. The input states are prepared remotely from shared entanglement and a classical message, the output
states are decoded, and each block carries the message that prepares the next.

We prove the coding theorem in full for the protocols of Definition~\ref{def:protocol}. These protocols have no other channel, so the
message that prepares the first block is itself sent through the interaction (Lemma~\ref{lem:bit}). The remote preparation is by
measurements on maximally entangled pairs, and the number of pairs that it consumes grows exponentially with the length of a
block.

For the entropy of one party and a general interaction $H$ with ancillas, Bravyi stated the conjecture that the rate of
change is at most a constant times $\norm H$ times the logarithm of the smaller dimension, and attributed it to
Kitaev~\cite{Bra07}. Van Acoleyen, Mari\"en and Verstraete proved a bound of this form~\cite{VMV13}. On the way they proved,
with the constant $9$, a bound that Bravyi had also conjectured~\cite[inequality~(15)]{VMV13}: if the state $\rho_1$ in a
mixture $p\rho_1+(1-p)\rho_2$ evolves under a Hamiltonian $H$ and $\rho_2$ stays fixed, the entropy of the mixture changes at
a rate of at most a constant times $\norm H$ times the binary entropy of $p$. Audenaert proved this bound with the constant $2$
by another method~\cite[Theorem~13]{Aud14}, and Stottmeister with the optimal constant $1$~\cite[Theorem~2]{Sto26}.

Inequality~(15) of~\cite{VMV13} is stated for $p\le e^{-2}$. It gives the bound with the constant $9$ also for
$p\ge1-e^{-2}$, once the two states exchange their roles and $H$ is replaced by $-H$.

For the values of $p$ in between,
the binary entropy of $p$ is at least $0.396\ldots$ nats, its value at $p=e^{-2}$ and at $p=1-e^{-2}$, because it is concave.
Nine times this value exceeds $2$, so there the bound with the constant $9$ follows from the rate bound $2\norm H$
of~\cite[Lemma~2]{Bra07}, which Bravyi states in bits and which therefore holds in nats as well.

In a paper posted in 2014, Mari\"en, Audenaert, Van Acoleyen and Verstraete asked whether the speed at which the mutual information changes under a
local Lindblad generator has a nontrivial upper bound~\cite[concluding section of the arXiv version]{MAVV16}. Vershynina proved
such a bound for the mutual information between the two parties under a Lindblad generator, when the initial state is pure;
the bound is proportional to the sum of
the logarithms of the dimensions of the two interacting systems and does not depend on the ancillas~\cite[Theorem~3]{Ver15}.

The bound of Corollary~\ref{cor:rate} is for Hamiltonian evolution only and limits the rate of the mutual information
between Bob and a reference system for the Hamiltonians of Theorem~\ref{thm:capacity}. The constant of this bound is optimal
by Corollary~\ref{cor:holevo-rate}.

The inequality of Theorem~\ref{thm:log} also applies to a second question.

Let $\mathsf Q$ be a qubit in a joint state with two
systems $\mathsf T$ and $\mathsf E$, and let $\mathsf X_\alpha$ be the outcome of the projective measurement of $\mathsf Q$ in
the basis
\begin{equation}\label{eq:basis-intro}
\cos\alpha\,\ket0+\sin\alpha\,\ket1,\qquad-\sin\alpha\,\ket0+\cos\alpha\,\ket1 .
\end{equation}
How fast can the conditional mutual information $I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)$ change with the angle?

\begin{theorem}\label{thm:speed}
For every state of $\mathsf Q\mathsf T\mathsf E$, in all finite dimensions of $\mathsf T$ and $\mathsf E$, and for every
orthonormal basis $\ket0,\ket1$ of the qubit $\mathsf Q$, the function $\alpha\mapsto I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)$ is
continuously differentiable, and
\begin{equation}\label{eq:speed}
\Bigl|\frac{d}{d\alpha}\,I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)\Bigr|\le4C\sqrt{\det\rho_{\mathsf Q}}\,,
\end{equation}
where $\rho_{\mathsf Q}$ is the state of the qubit. For every spectrum of $\rho_{\mathsf Q}$ the right side is the supremum of
the left side at $\alpha=0$ over the states with this spectrum and over the bases.
\end{theorem}

A purification connects Theorem~\ref{thm:speed} with Theorem~\ref{thm:log}. With a fourth system $\mathsf F$ the state becomes a unit vector
$\sqrt{p_0}\,\ket0\otimes u+\sqrt{p_1}\,\ket1\otimes v$, where $p_0$ and $p_1$ are the probabilities of the two outcomes at
$\alpha=0$ and $u$, $v$ are unit vectors of $\mathsf E\otimes\mathsf F\otimes\mathsf T$. The derivative in \eqref{eq:speed} at
$\alpha=0$ is then $-4\sqrt{p_0p_1}\,\re\Lambda(u,v)$, and $\det\rho_{\mathsf Q}=p_0p_1(1-c^2)$\
(Lemma~\ref{lem:rotation}). Theorem~\ref{thm:speed} is proved in Section~\ref{sec:sharp-vectors}.

The unit in \eqref{eq:speed} is the nat per radian. For a continuously differentiable family of projective measurements of the
qubit, the bound is multiplied by the operator norm of the derivative of the projection (Lemma~\ref{lem:path}).

Tan and Tan proved a continuity bound for conditional entropies in terms of the angular distance of the two states, the
arccosine of their fidelity~\cite[Theorem~1]{TT26}. A rotation of the basis by an angle $\delta$ moves the state after the
measurement by an angular distance of at most $\abs\delta$, so the continuity bound limits the left side of \eqref{eq:speed} to
$4\ln(1+\sqrt2)\approx3.53$ (Remark~\ref{rem:fidelity}). The right side of \eqref{eq:speed} is at most $2C\approx1.41$.

With one system in place of the two systems $\mathsf T$ and $\mathsf E$ the constant is smaller. For the unconditioned
information $I(\mathsf X_\alpha;\mathsf D)$ with a single system $\mathsf D$, the optimal bound is $4\kappa\sqrt{p_0p_1}$
(Proposition~\ref{prop:one-memory}), by the scalar maximization that gives the entanglement
capacity~\cite[equations~(26) to~(29) of the arXiv version]{CLVV03}. The right side of \eqref{eq:speed} is at most
$4C\sqrt{p_0p_1}$, because $\det\rho_{\mathsf Q}\le p_0p_1$, with equality when $\rho_{\mathsf Q}$ is diagonal in the basis. Conditioning on a second system raises the constant from
$\kappa$ to $C$, and the largest value of the bound from $2\kappa$ to $2C$.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[
  x=38.5mm, y=-20.5mm,
  box/.style={draw, rounded corners=2pt, align=flush center, inner sep=3.5pt, font=\footnotesize, text width=#1,
    minimum height=11.6mm},
  box/.default=31.5mm,
  arr/.style={-{Stealth[length=1.9mm]}, semithick}]
\node[box] (mat) at (0,0) {reduction to matrices and to one measure\\
  Propositions~\ref{prop:reduction}, \ref{prop:criterion}};
\node[box] (meas) at (1,0) {the measure for the constant $C$\\ Proposition~\ref{prop:law}$^{\dagger}$};
\node[draw, dashed, rounded corners=3pt, inner sep=3pt, fit=(mat)(meas)] (first) {};
\node[box] (a) at (0,1) {$\abs{\Lambda(u,v)}\le C$\\ Theorem~\ref{thm:log}(a)};
\node[box] (oper) at (1,1) {the bound for matrices is optimal\\ Theorem~\ref{thm:operator}};
\node[box] (vec) at (2.09,1) {vectors that realize the matrices\\ Proposition~\ref{prop:realization}};
\node[box] (rate) at (0,2) {bound for the rate of the Holevo quantity\\ Corollary~\ref{cor:rate}};
\node[box] (b) at (1,2) {the constant $C$ is optimal\\ Theorem~\ref{thm:log}(b)};
\node[box] (conv) at (0,3) {converse\\ Proposition~\ref{prop:converse}};
\node[box] (hol) at (1,3) {the bound for the rate is optimal\\ Corollary~\ref{cor:holevo-rate}};
\node[box=44mm] (code) at (2.22,3) {coding theorem and one-bit protocol\\
  Proposition~\ref{prop:coding}, Lemma~\ref{lem:bit}};
\node[box] (cap) at (1,4) {the capacity\\ Theorem~\ref{thm:capacity}$^{\dagger}$};
\draw[arr] (first.south -| a.north) to (a.north);
\draw[arr] (first.south -| oper.north) to (oper.north);
\draw[arr] (a.south) to (rate.north);
\draw[arr] ([xshift=9mm]a.south) to ([xshift=-9mm]b.north);
\draw[arr] (oper.south) to (b.north);
\draw[arr] ([xshift=-9mm]vec.south) to ([xshift=9mm]b.north);
\draw[arr] (rate.south) to (conv.north);
\draw[arr] ([xshift=9mm]rate.south) to ([xshift=-9mm]hol.north);
\draw[arr] (b.south) to (hol.north);
\draw[arr] ([xshift=9mm]conv.south) to ([xshift=-9mm]cap.north);
\draw[arr] (hol.south) to (cap.north);
\draw[arr] ([xshift=-14mm]code.south) to ([xshift=9mm]cap.north);
\node[box] (ov) at (2.09,0) {second bound in terms of the overlap\\ Proposition~\ref{prop:overlap}$^{\dagger}$};
\node[box] (strip) at (3.09,0) {interpolation bound\\ Proposition~\ref{prop:strip}};
\node[box] (c) at (3.09,1) {$\abs{\Lambda(u,v)}\le C\sqrt{1-c^2}$\\ Theorem~\ref{thm:log}(c)$^{\dagger}$};
\node[box] (speed) at (3.09,2) {the speed of the conditional mutual information\\ Theorem~\ref{thm:speed}};
\draw[arr] (first.east) to (ov.west);
\draw[arr] ([xshift=9mm]ov.south) to ([xshift=-9mm]c.north);
\draw[arr] (strip.south) to (c.north);
\draw[arr] (c.south) to (speed.north);
\draw[arr] (b.east) to (speed.west);
\end{tikzpicture}
\caption{How the main statements depend on each other. An arrow from one box to another means that the proof of the statement in
the second box uses the statements in the first, directly or through statements that are not shown, and an arrow that would
follow from two others is left out. The proofs also cite lemmas and other statements that are not shown. The statements in the dashed frame are used together: the proof of Theorem~\ref{thm:log}(a) uses all three,\ that of Theorem~\ref{thm:operator} uses
Propositions~\ref{prop:criterion} and~\ref{prop:law}, and that of Proposition~\ref{prop:overlap} uses Propositions~\ref{prop:reduction} and~\ref{prop:law}. A dagger marks a statement at which a computation enters: the bound
$b>4$ at Proposition~\ref{prop:law}, the enclosure \eqref{eq:enclosure} at Theorems~\ref{thm:capacity}
and~\ref{thm:log}(c), and the computations of Section~\ref{sec:computations}, which use \eqref{eq:enclosure}, at
Proposition~\ref{prop:overlap}.}\label{fig:map}
\end{figure}

The proof of Theorem~\ref{thm:log} passes through a problem for matrices.

For unit vectors with positive definite marginals, the
real part of $\Lambda(u,v)$ is the expectation $\ip\psi{\{\atanh Z,K\}\psi}$ of an anticommutator in a unit vector $\psi$, where
$Z$ and $K$ are Hermitian matrices with $-I\le Z\pm K\le I$ and $\norm Z<1$ (Proposition~\ref{prop:reduction}). Here $Z$ and $K$ act on
the pairs $(X,Y)$ of an operator $X$ on $\mathsf E$ and an operator $Y$ on $\mathsf F$, and
\[
\atanh Z\,(X,Y)=\tfrac12\bigl(X\ln\rho^u_{\mathsf E}-(\ln\rho^v_{\mathsf E})X,\ Y\ln\rho^v_{\mathsf F}-(\ln\rho^u_{\mathsf F})Y\bigr).
\]
The conditions $-I\le Z\pm K\le I$ come from two uses of the Cauchy--Schwarz inequality.

A change of the phase of $v$ makes $\Lambda(u,v)$ real, and a limit removes the condition on the marginals. Part~(a) therefore
follows from the bound $\norm{\{\atanh Z,K\}}\le C$ for all Hermitian $Z$ and $K$ with $-I\le Z\pm K\le I$ and $\norm Z<1$ (Corollary~\ref{cor:upper}). This bound is
optimal already for real symmetric matrices (Theorem~\ref{thm:operator}).

The bound for the matrices follows from an inequality for one probability measure on $[-1,1]$
(Proposition~\ref{prop:criterion}). In the eigenbasis of $Z$ the anticommutator multiplies the entries of $K$ by sums of two
eigenvalues of $\atanh Z$, and the measure supplies vectors that write this entrywise product as a difference of two
compressions.

Section~\ref{sec:law} obtains a measure for the constant $C$ from an explicit function on a strip of the complex plane, of
modulus one on the imaginary axis (Proposition~\ref{prop:law}). Equation~\eqref{eq:root} says that two auxiliary measures have
the same mass, and the equality of the two masses makes the function converge at the two ends of the strip.

The proof that $C$ is optimal has two steps (Section~\ref{sec:sharp}). A duality argument, the separation of a point from a closed convex
cone, gives a probability measure with an inequality of the form of the hypothesis of Proposition~\ref{prop:criterion} for every
constant above the supremum of the norms over
real symmetric matrices (Lemma~\ref{lem:dual} and Proposition~\ref{prop:law2}). By Cauchy's theorem, applied to the functions of
Section~\ref{sec:law}, no constant below $C$ has such a measure (Section~\ref{sec:contour}).

The vectors for Part~(b) are constructed in Section~\ref{sec:spin}. For real symmetric $Z$ and $K$ of size $n$ with
$-I\le Z\pm K\le I$ and $\norm Z<1$, every expectation $\ip\psi{\{\atanh Z,K\}\psi}$ in a real unit vector $\psi$ equals
$\Lambda(u,v)$ for two orthogonal unit vectors of $4n+1$ qubits (Proposition~\ref{prop:realization}). The vectors are
superpositions of two Gaussian states of fermionic modes, written in qubits by the Jordan--Wigner transformation~\cite{JW28}.

Two computations enter the proof of Theorem~\ref{thm:capacity}.

The bound $b>4$ (Lemmas~\ref{lem:root} and~\ref{lem:four}) is
used in the proof of Lemma~\ref{lem:left}, on which the construction of the measure rests, and hence in all parts of
Theorem~\ref{thm:log}. The enclosure \eqref{eq:enclosure}
(Lemma~\ref{lem:enclosure}) gives the decimals in Theorem~\ref{thm:capacity}. Both computations are carried out in exact integer and rational
arithmetic by a program that accompanies the paper (Section~\ref{sec:rational} and the section on data availability). Figure~\ref{fig:map} shows where the
computations enter and how the main statements depend on each other.

Part~(c) is needed for the determinant in \eqref{eq:speed} and plays no part in Theorem~\ref{thm:capacity}. For a product of
Hermitian unitaries a better bound for the rate of the mutual information also follows from Part~(c)
(Corollary~\ref{cor:rate-overlap}).

Part~(c)
follows from two bounds for $\abs{\Lambda(u,v)}$ in terms of the overlap: an interpolation bound, which is used for the larger
overlaps (Proposition~\ref{prop:strip}), and a second bound, which is used for the smaller ones
(Proposition~\ref{prop:overlap}).

The second bound uses finer properties of the measure of Section~\ref{sec:law} (Section~\ref{sec:fine}), the enclosure
\eqref{eq:enclosure} and three further computations (Section~\ref{sec:computations}). The same program carries them out, in
exact integer and rational arithmetic and in interval arithmetic with outward rounding. For $0<c<1$ the two bounds together
give slightly more than \eqref{eq:log-overlap} (Remark~\ref{rem:strict}), and the supremum of $\abs{\Lambda(u,v)}$ over the
pairs with a prescribed overlap $0<c<1$ is open.

\section{Protocols and entropies}\label{sec:prelim}

All Hilbert spaces are finite dimensional, unless a function space is named or the dimension is left open explicitly. Inner products are linear in the second argument, and
$\{X,Y\}=XY+YX$. The norm $\norm X$ of a matrix or of an operator is the operator norm.

A register is a quantum system with a Hilbert space of its own. Registers are written in sans-serif letters, and the letter of
a register also names its Hilbert space.

An operator on
a tensor factor also denotes the tensor product of the operator with the identity of the remaining factors.

Many letters have different meanings in different sections, among them $\gamma$, $\iota$, $\varsigma$, $D$, $E$, $h$, $J$, $k$, $m$, $M$, $N$, $P$, $R$, $s$, $Y$
and $z$, with or without subscripts; each is defined where it is used. The letter $I$ denotes an identity operator, and $I(\cdot\,;\cdot)$ and
$I(\cdot\,;\cdot\mid\cdot)$ denote the mutual information and the conditional mutual information.

Logarithms are natural, and $\eta(x)=-x\ln x$ for $x>0$ with $\eta(0)=0$. For a positive semidefinite matrix $\rho$ we write
$S(\rho)=\tr\eta(\rho)$; the matrix $\rho$ need not have trace one. The matrix $\ln\rho$ is the logarithm of $\rho$ on the support of
$\rho$ and is zero on the kernel of $\rho$.

Let $\mathsf A$, $\mathsf B$ and $\mathsf E$ be registers, or groups of
registers, of a system in a given state. The number $S(\mathsf A)$ is the entropy of the marginal on $\mathsf A$, and
\[
I(\mathsf A;\mathsf B)=S(\mathsf A)+S(\mathsf B)-S(\mathsf A\mathsf B),\qquad
I(\mathsf A;\mathsf B\mid\mathsf E)=I(\mathsf A;\mathsf B\mathsf E)-I(\mathsf A;\mathsf E).
\]

A classical register is a register whose state is diagonal in a fixed basis.

For states $\rho_j$ of one register with probabilities
$\pi_j$, the \emph{Holevo quantity} of the ensemble is
\[
\chi\bigl(\{\pi_j,\rho_j\}\bigr)=S\Bigl(\sum_j\pi_j\rho_j\Bigr)-\sum_j\pi_jS(\rho_j).
\]
It equals $I(\mathsf J;\mathsf B)$ for the state $\sum_j\pi_j\,\ket j\bra j\otimes\rho_j$ of a classical register $\mathsf J$ and the
register $\mathsf B$ of the $\rho_j$. The letter $\pi$ with an index always denotes a probability.

For a vector $y$ of a tensor product of Hilbert spaces and a factor $\mathsf D$ of it, or a product of several factors, we write
$\rho^y_{\mathsf D}$ for the marginal of $\ket y\bra y$ on $\mathsf D$. For two unit vectors $u$ and $v$ of the same tensor
product, $L_{\mathsf D}=\ln\rho^u_{\mathsf D}-\ln\rho^v_{\mathsf D}$.

For unit vectors of
$\mathsf E\otimes\mathsf F\otimes\mathsf T$, the number $\Lambda(u,v)$ and the overlap $c$ are those of \eqref{eq:Lambda-intro}.

\subsection{Protocols and capacity}\label{sec:protocols}

Let $H$ be a Hermitian operator on a tensor product $\mathsf A_1\otimes\mathsf B_1$ of two finite-dimensional Hilbert spaces. A
\emph{quantum channel} is a completely positive linear map that preserves the trace.

\begin{definition}\label{def:protocol}
A \emph{protocol} for $H$ consists of the following data.
\begin{enumerate}
\item[(a)] Registers $\mathsf A=\mathsf A_1\otimes\mathsf A_2$ of Alice and $\mathsf B=\mathsf B_1\otimes\mathsf B_2$ of Bob, of
finite dimensions, and a state $\rho_0$ of $\mathsf A\otimes\mathsf B$, the \emph{shared state}.
\item[(b)] A number $N\ge1$ of messages, a number $\ell\ge0$ of rounds, and durations $t_1,\dots,t_\ell\ge0$.
\item[(c)] For every message $m\in\{1,\dots,N\}$ and every $q\in\{0,\dots,\ell\}$ a quantum channel $\mathcal A_{m,q}$ on $\mathsf A$,
and for every $q\in\{0,\dots,\ell\}$ a quantum channel $\mathcal B_q$ on $\mathsf B$.
\item[(d)] A measurement on $\mathsf B$ with outcomes in $\{1,\dots,N\}$, that is, positive semidefinite operators
$E_1,\dots,E_N$ on $\mathsf B$ with sum $I$.
\end{enumerate}

On the message $m$ the protocol applies $\mathcal A_{m,0}\otimes\mathcal B_0$ to $\rho_0$, and then, for $q=1,\dots,\ell$ in turn, the
unitary $e^{-it_qH}$ on $\mathsf A_1\otimes\mathsf B_1$ followed by $\mathcal A_{m,q}\otimes\mathcal B_q$. Bob then measures, and
$\varepsilon_m$ denotes the probability that the outcome differs from $m$.

The \emph{interaction time} of the protocol is
$T=t_1+\dots+t_\ell$, its \emph{maximal error} is $\max_m\varepsilon_m$, and its \emph{average error} is $\frac1N\sum_m\varepsilon_m$.
\end{definition}

The channels of one party act on all of
that party's register. A register may contain classical records, so the channels include measurements whose outcomes control the
later local operations of the same party. The unitaries $e^{-it_qH}$ are the only coupling between the two parties, who exchange no
messages.

Only Alice's channels depend on the message. The shared state, the number of rounds, the durations, Bob's channels and his
measurement are the same for all messages, and the durations do not depend on the outcomes of local measurements. Bennett,
Harrow, Leung and Smolin describe protocols for a Hamiltonian in the same way, as periods of free evolution that are interspersed
with local operations~\cite[Section~I-E; Section~1.5 of the arXiv version]{BHLS03}.

A party that could choose a duration would hold a second channel, the timing of the interaction. For $H=I\otimes B_0$ with
$\Delta B_0>0$, for example, the unitaries $e^{-itH}$ act on Bob's register alone, so his state does not depend on the
message and the capacity is zero. If Alice could leave one period off or switch it
on for the time $\pi/\Delta B_0$, Bob would learn one bit. The unitary $e^{-itB_0}$ with $t=\pi/\Delta B_0$ maps the sum of two
unit eigenvectors of $B_0$, for its largest and for its smallest eigenvalue, to an orthogonal vector, so Bob can tell the two
cases apart without error.

The model of the introduction lets several pairs of systems interact at once, each pair under its own copy of $H$, and adds
the durations of all pairs in $T$. Because the unitaries of different pairs commute, the pairs can interact one after the other, and local
permutations of tensor factors bring each pair to $\mathsf A_1\otimes\mathsf B_1$ in its turn. Protocols in which several
pairs interact at once are therefore covered by Definition~\ref{def:protocol}.

In the last sentence of Theorem~\ref{thm:capacity} the shared state is restricted to maximally entangled pairs of qubits. A
\emph{maximally entangled pair of qubits} is a qubit of Alice and a qubit of Bob in the pure state $(\ket{00}+\ket{11})/\sqrt2$.

The shared state of a protocol \emph{consists of maximally entangled pairs of qubits} if $\rho_0$ is the tensor product of
finitely many such pairs and of a product state of the remaining tensor factors of $\mathsf A$ and $\mathsf B$.

\begin{definition}\label{def:capacity}
A number $r\ge0$ is an \emph{achievable rate} for $H$ if there is a sequence of protocols for $H$, indexed by $\nu=1,2,\dots$, with
numbers of messages $N_\nu$, interaction times $T_\nu\to\infty$ and maximal errors tending to zero as $\nu\to\infty$, such that
$\liminf_{\nu\to\infty}(\ln N_\nu)/T_\nu\ge r$.

The \emph{capacity} $\mathcal C^{\mathrm E}_\to(H)$ is the supremum of the achievable rates. Its
unit is the nat per unit of interaction time.
\end{definition}

The rate $0$ is achievable for every $H$, by protocols with one message, and every nonnegative number below an achievable rate
is achievable. For $\lambda>0$, a protocol for $H$ with the durations $t_q$ is a protocol for $\lambda H$ with the durations
$t_q/\lambda$, so $\mathcal C^{\mathrm E}_\to(\lambda H)=\lambda\,\mathcal C^{\mathrm E}_\to(H)$.

In the symbol $\mathcal C^{\mathrm E}_\to$ the letter $\mathrm E$ stands for the shared entanglement and the arrow for the
direction from Alice to Bob. The capacity from Bob to Alice is $\mathcal C^{\mathrm E}_\to$ of the operator obtained from $H$ by exchanging
the two tensor factors.

For the Hamiltonians of Theorem~\ref{thm:capacity}, $\mathcal C^{\mathrm E}_\to(H)$ equals the capacity of Bennett, Harrow, Leung and Smolin, which they obtain from the capacities of the gates $e^{-itH}$ (Remark~\ref{rem:limit}).

\subsection{The derivative of an entropy}

\begin{lemma}\label{lem:trace-path}
Let $f$ be a continuously differentiable real function on an open interval $\mathcal I$ of the real line, and let
$\alpha\mapsto X(\alpha)$ be a continuously differentiable map from an open interval to the Hermitian matrices of a fixed size,
whose eigenvalues lie in $\mathcal I$. Then $\alpha\mapsto\tr f(X(\alpha))$ is continuously differentiable, with derivative
$\tr[f'(X)X']$.
\end{lemma}

\begin{proof}
For $f(x)=x^k$ the product rule and the cyclicity of the trace give
\[
\frac{d}{d\alpha}\tr X^k=\sum_{j=0}^{k-1}\tr\bigl(X^jX'X^{k-1-j}\bigr)=k\tr\bigl(X^{k-1}X'\bigr),
\]
so the claim holds for polynomials.

In general, fix a compact subinterval $[\alpha_0,\alpha_1]$ of the parameter interval. The
largest and the smallest eigenvalue of $X(\alpha)$ are continuous in $\alpha$, because they differ from those of $X(\beta)$ by at
most $\norm{X(\alpha)-X(\beta)}$. So there is a compact interval $\mathcal I_0\subset\mathcal I$ that contains the spectra of all
$X(\alpha)$ with $\alpha_0\le\alpha\le\alpha_1$.

By the approximation theorem of Weierstrass there are polynomials $f_n$ whose
derivatives converge to $f'$ uniformly on $\mathcal I_0$ and which agree with $f$ at the left end of $\mathcal I_0$. Then
$f_n\to f$ uniformly on $\mathcal I_0$, and the claim for the polynomial $f_n$, integrated from $\alpha_0$ to $\alpha$, gives
\[
\tr f_n\bigl(X(\alpha)\bigr)-\tr f_n\bigl(X(\alpha_0)\bigr)=\int_{\alpha_0}^{\alpha}\tr\bigl[f_n'(X)X'\bigr]\,d\beta .
\]

The norm of a function of a Hermitian matrix is the largest absolute value of the function on the spectrum. As $n\to\infty$,
therefore, the matrices $f_n(X(\beta))$ and $f_n'(X(\beta))$ converge in norm to $f(X(\beta))$ and to $f'(X(\beta))$, uniformly in
$\beta\in[\alpha_0,\alpha_1]$, and the identity holds with $f$ in place of $f_n$.

The map $\beta\mapsto f'(X(\beta))$ is continuous on $[\alpha_0,\alpha_1]$, as a uniform limit of the continuous maps
$\beta\mapsto f_n'(X(\beta))$, so the integrand $\tr[f'(X)X']$ is continuous in $\beta$. By the fundamental theorem of calculus,
$\alpha\mapsto\tr f(X(\alpha))$ is continuously differentiable on $(\alpha_0,\alpha_1)$ with the derivative $\tr[f'(X)X']$. Every
point of the parameter interval lies in such an interval $(\alpha_0,\alpha_1)$.
\end{proof}

\begin{lemma}\label{lem:entropy-derivative}
Let $\alpha\mapsto M(\alpha)$ be a continuously differentiable map from an open interval to the complex matrices of a fixed size. Then
$\alpha\mapsto S(MM^*)$ is continuously differentiable, and
\begin{equation}\label{eq:entropy-derivative}
\frac{d}{d\alpha}\,S(MM^*)=-2\re\tr\Bigl[(M')^*\bigl(I+\ln(MM^*)\bigr)M\Bigr].
\end{equation}
\end{lemma}

The rank of $M(\alpha)$ may change with $\alpha$.

\begin{proof}
\emph{Step 1: a dilation.} The function $f(x)=\eta(x^2)$, which is $-x^2\ln x^2$ for $x\ne0$ and $0$ at $x=0$, is continuously
differentiable on $\R$ with
\[
f'(x)=-2x\bigl(1+\ln x^2\bigr)\quad(x\ne0),\qquad f'(0)=0 .
\]

Let $\widehat M$ be the Hermitian matrix with diagonal blocks $0$ and off-diagonal blocks $M$ and $M^*$. Then
$\widehat M^2=MM^*\oplus M^*M$, and $MM^*$ and $M^*M$ have the same nonzero eigenvalues, so
\[
\tr f(\widehat M)=\tr\eta(MM^*)+\tr\eta(M^*M)=2\,S(MM^*).
\]

\emph{Step 2: the derivative.} The matrix $\ln\widehat M^2$ is zero on the kernel of $\widehat M$, by the convention for the
logarithm at the beginning of this section, and $f'(0)=0$. Therefore $f'(\widehat M)=-2\widehat M\bigl(I+\ln\widehat M^2\bigr)$.
The off-diagonal blocks of this matrix are
\[
-2M(I+\ln M^*M)=-2(I+\ln MM^*)M\qquad\text{and}\qquad-2M^*(I+\ln MM^*),
\]
where the equality holds because $M\ln(M^*M)=\ln(MM^*)M$, by the singular value decomposition of $M$.

The path $\alpha\mapsto\widehat M(\alpha)$ is continuously differentiable, and the off-diagonal blocks of $\widehat M'$ are $M'$
and $(M')^*$. By Lemma~\ref{lem:trace-path} with $\mathcal I=\R$ and by Step~1, the function $\alpha\mapsto S(MM^*)$ is
continuously differentiable, and
\begin{align*}
2\,\frac{d}{d\alpha}S(MM^*)=\tr\bigl[f'(\widehat M)\widehat M'\bigr]
&=-2\tr\bigl[(I+\ln MM^*)M(M')^*\bigr]-2\tr\bigl[M^*(I+\ln MM^*)M'\bigr]\\
&=-4\re\tr\bigl[(M')^*(I+\ln MM^*)M\bigr].
\end{align*}
The last equality holds because the second trace on the right of the first line is the complex conjugate of the first, and the
first equals $\tr[(M')^*(I+\ln MM^*)M]$ by the cyclicity of the trace.
\end{proof}

Let $\alpha\mapsto y(\alpha)$ be a continuously differentiable path of
vectors of $\mathsf D\otimes\mathsf D'$, and let $M(\alpha)$ be the matrix of coefficients of $y(\alpha)$ with rows indexed by an
orthonormal basis of $\mathsf D$ and columns by an orthonormal basis of $\mathsf D'$. Then $MM^*$ is the matrix of
$\rho^y_{\mathsf D}$, and $\tr[(M')^*XM]=\ip{y'}{Xy}$ for every operator $X$ on $\mathsf D$.

By Lemma~\ref{lem:entropy-derivative}, applied to $M$, the
function $\alpha\mapsto S(\rho^y_{\mathsf D})$ is continuously differentiable, and \eqref{eq:entropy-derivative} reads
\begin{equation}\label{eq:entropy-vector}
\frac{d}{d\alpha}\,S\bigl(\rho^y_{\mathsf D}\bigr)=-2\re\Bigl\langle y',\bigl(I+\ln\rho^y_{\mathsf D}\bigr)y\Bigr\rangle .
\end{equation}

\subsection{Rotating a qubit measurement}\label{sec:rotating}

Let $\mathsf Q$ be a qubit with an orthonormal basis $\ket0,\ket1$, and let $\Phi=\ket0\otimes U+\ket1\otimes V$ be a unit vector
of $\mathsf Q\otimes\mathsf E\otimes\mathsf F\otimes\mathsf T$, with vectors $U$ and $V$ of
$\mathsf E\otimes\mathsf F\otimes\mathsf T$. Every state of $\mathsf Q\mathsf T\mathsf E$, as in Theorem~\ref{thm:speed}, is the
marginal of a unit vector $\Phi$ of $\mathsf Q\otimes\mathsf E\otimes\mathsf F\otimes\mathsf T$ for a suitable space
$\mathsf F$.

For a real angle $\alpha$ measure $\mathsf Q$ in the orthonormal basis
\begin{equation}\label{eq:basis}
\cos\alpha\,\ket0+\sin\alpha\,\ket1,\qquad-\sin\alpha\,\ket0+\cos\alpha\,\ket1 ,
\end{equation}
and let $\mathsf X_\alpha$ be the classical register that holds the outcome. The two unnormalized post-measurement vectors of
$\mathsf E\otimes\mathsf F\otimes\mathsf T$ are
\begin{equation}\label{eq:rotated-pair}
U_\alpha=\cos\alpha\,U+\sin\alpha\,V,\qquad V_\alpha=-\sin\alpha\,U+\cos\alpha\,V,
\end{equation}
so that $\frac{d}{d\alpha}U_\alpha=V_\alpha$ and $\frac{d}{d\alpha}V_\alpha=-U_\alpha$.

The state of
$\mathsf X_\alpha\otimes\mathsf E\otimes\mathsf F\otimes\mathsf T$ after the measurement is
\[
\ket0\bra0\otimes\ket{U_\alpha}\bra{U_\alpha}+\ket1\bra1\otimes\ket{V_\alpha}\bra{V_\alpha} .
\]
Its marginal on $\mathsf X_\alpha\mathsf T\mathsf E$, and with it $I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)$, depends only on the
marginal of $\Phi$ on $\mathsf Q\mathsf T\mathsf E$.

Let $\mathsf D\in\{\mathsf E,\mathsf F\}$. The measurement acts on $\mathsf Q$ alone, so the marginal on $\mathsf D$ of the state after the measurement
is the marginal of $\Phi$ on $\mathsf D$ for every $\alpha$, and $S(\mathsf D)$ does not depend on $\alpha$.

The state of $\mathsf X_\alpha\mathsf D$ is block diagonal with
blocks $\rho^{U_\alpha}_{\mathsf D}$ and $\rho^{V_\alpha}_{\mathsf D}$, and the state of $\mathsf X_\alpha$ is diagonal with entries
$\norm{U_\alpha}^2$ and $\norm{V_\alpha}^2$. Hence
\begin{equation}\label{eq:three-entropies}
S(\mathsf X_\alpha\mathsf D)=S\bigl(\rho^{U_\alpha}_{\mathsf D}\bigr)+S\bigl(\rho^{V_\alpha}_{\mathsf D}\bigr),\qquad
S(\mathsf X_\alpha)=\eta\bigl(\norm{U_\alpha}^2\bigr)+\eta\bigl(\norm{V_\alpha}^2\bigr).
\end{equation}

The state of $\mathsf X_\alpha\mathsf T\mathsf E$ is block diagonal with the blocks $\rho^{U_\alpha}_{\mathsf T\mathsf E}$ and
$\rho^{V_\alpha}_{\mathsf T\mathsf E}$, so the first formula of \eqref{eq:three-entropies} holds with the pair
$\mathsf T\mathsf E$ in place of $\mathsf D$. The vector $U_\alpha$ is a vector of $(\mathsf T\otimes\mathsf E)\otimes\mathsf F$,
so its marginals on $\mathsf T\mathsf E$ and on $\mathsf F$ have the same nonzero eigenvalues, and the same holds for $V_\alpha$.
Therefore $S(\mathsf X_\alpha\mathsf T\mathsf E)=S(\mathsf X_\alpha\mathsf F)$, and
\[
I(\mathsf X_\alpha;\mathsf T\mathsf E)=S(\mathsf X_\alpha)+S(\mathsf T\mathsf E)-S(\mathsf X_\alpha\mathsf F)
=I(\mathsf X_\alpha;\mathsf F)+S(\mathsf T\mathsf E)-S(\mathsf F).
\]

The entropies $S(\mathsf T\mathsf E)$ and $S(\mathsf F)$ are those of the marginals of $\Phi$ and do not depend on $\alpha$.
Subtracting $I(\mathsf X_\alpha;\mathsf E)$ gives
\begin{equation}\label{eq:cond-diff}
I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)=I(\mathsf X_\alpha;\mathsf F)-I(\mathsf X_\alpha;\mathsf E)+S(\mathsf T\mathsf E)-S(\mathsf F).
\end{equation}

\begin{lemma}\label{lem:rotation}
The functions $\alpha\mapsto I(\mathsf X_\alpha;\mathsf D)$, for $\mathsf D\in\{\mathsf E,\mathsf F\}$, and
$\alpha\mapsto I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)$ are continuously differentiable on the real line. Put $p_0=\norm U^2$
and $p_1=\norm V^2$, suppose that $p_0p_1>0$, and let $u=U/\sqrt{p_0}$ and $v=V/\sqrt{p_1}$. Then
$\det\rho_{\mathsf Q}=p_0p_1(1-c^2)$ for the marginal $\rho_{\mathsf Q}$ of $\Phi$, and at $\alpha=0$
\begin{align}
\frac{d}{d\alpha}\,I(\mathsf X_\alpha;\mathsf D)&=2\sqrt{p_0p_1}\,\re\ip{u}{L_{\mathsf D}v}\qquad(\mathsf D\in\{\mathsf E,\mathsf F\}),
\label{eq:rotation-one}\\
\frac{d}{d\alpha}\,I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)&=-4\sqrt{p_0p_1}\,\re\Lambda(u,v).\label{eq:rotation}
\end{align}
\end{lemma}

\begin{proof}
In the basis $\ket0,\ket1$ the matrix $\rho_{\mathsf Q}$ has diagonal entries $p_0$, $p_1$ and off-diagonal entries $\ip VU$,
$\ip UV$. Its determinant is $p_0p_1-\abs{\ip UV}^2=p_0p_1(1-c^2)$.

\emph{Step 1: differentiability.} This step proves the first sentence of the statement, for all values of $p_0$ and $p_1$.

By Lemma~\ref{lem:entropy-derivative} the
four terms on the right of
\eqref{eq:three-entropies} are continuously differentiable in $\alpha$. For the last two, the lemma is applied to the matrix $M$
with the single column $U_\alpha$ or $V_\alpha$, for which $S(MM^*)$ is $\eta(\norm{U_\alpha}^2)$ or $\eta(\norm{V_\alpha}^2)$.
Hence $I(\mathsf X_\alpha;\mathsf D)=S(\mathsf X_\alpha)+S(\mathsf D)-S(\mathsf X_\alpha\mathsf D)$ is continuously
differentiable, and so is $I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)$, by \eqref{eq:cond-diff}.

\emph{Step 2: derivatives at $\alpha=0$.} We have $\rho^U_{\mathsf D}=p_0\rho^u_{\mathsf D}$, hence
$\ln\rho^U_{\mathsf D}=\ln p_0+\ln\rho^u_{\mathsf D}$ on the support, and $U$ lies in the range of the support projection of
$\rho^U_{\mathsf D}$. By \eqref{eq:entropy-vector} with $y=U_\alpha$ and $y'=V$ at $\alpha=0$,
\[
\frac{d}{d\alpha}S\bigl(\rho^{U_\alpha}_{\mathsf D}\bigr)=-2\re\ip{V}{(1+\ln p_0+\ln\rho^u_{\mathsf D})U}
=-2\sqrt{p_0p_1}\,\Bigl[(1+\ln p_0)\re\ip uv+\re\ip{u}{(\ln\rho^u_{\mathsf D})v}\Bigr].
\]
In the same way, with $y=V_\alpha$ and $y'=-U$,
\[
\frac{d}{d\alpha}S\bigl(\rho^{V_\alpha}_{\mathsf D}\bigr)
=2\sqrt{p_0p_1}\,\Bigl[(1+\ln p_1)\re\ip uv+\re\ip{u}{(\ln\rho^v_{\mathsf D})v}\Bigr].
\]
Adding the two lines gives
\[
\frac{d}{d\alpha}S(\mathsf X_\alpha\mathsf D)=-2\sqrt{p_0p_1}\,\Bigl[\ln\frac{p_0}{p_1}\,\re\ip uv+\re\ip{u}{L_{\mathsf D}v}\Bigr].
\]

The derivatives of $\norm{U_\alpha}^2$ and $\norm{V_\alpha}^2$ at $\alpha=0$ are $\pm2\sqrt{p_0p_1}\re\ip uv$, and
$\eta'(x)=-(1+\ln x)$, so
\[
\frac{d}{d\alpha}S(\mathsf X_\alpha)=-2\sqrt{p_0p_1}\,\ln\frac{p_0}{p_1}\,\re\ip uv .
\]
Since $I(\mathsf X_\alpha;\mathsf D)=S(\mathsf X_\alpha)+S(\mathsf D)-S(\mathsf X_\alpha\mathsf D)$, subtraction gives
\eqref{eq:rotation-one}.

\emph{Step 3: the conditional information.} By \eqref{eq:cond-diff},
\[
\frac{d}{d\alpha}I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)
=\frac{d}{d\alpha}I(\mathsf X_\alpha;\mathsf F)-\frac{d}{d\alpha}I(\mathsf X_\alpha;\mathsf E)
\by{\eqref{eq:rotation-one}}{=}2\sqrt{p_0p_1}\,\re\ip{u}{(L_{\mathsf F}-L_{\mathsf E})v},
\]
which is \eqref{eq:rotation}, because $\Lambda(u,v)=\tfrac12\ip{u}{(L_{\mathsf E}-L_{\mathsf F})v}$ by \eqref{eq:Lambda-intro}.
\end{proof}

\begin{remark}\label{rem:product}
The formulas \eqref{eq:rotation-one} and \eqref{eq:rotation} assume that $p_0p_1>0$. If $p_0p_1=0$, say $V=0$, then
$\Phi=\ket0\otimes U$. The outcome is then independent of the other registers for every $\alpha$, so
$I(\mathsf X_\alpha;\mathsf E)$, $I(\mathsf X_\alpha;\mathsf F)$ and $I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)$ vanish for all
$\alpha$.
\end{remark}

A continuously differentiable family of projective measurements of the qubit reduces to the rotation \eqref{eq:basis} by
Lemma~\ref{lem:path}.

\begin{lemma}\label{lem:path}
Let $\alpha\mapsto P(\alpha)$ be a continuously differentiable path of rank one projections on $\mathsf Q$, and let
$\mathsf X_\alpha$ hold the outcome of the measurement with the projections $P(\alpha)$ and $I-P(\alpha)$ on a unit vector $\Phi$ of
$\mathsf Q\otimes\mathsf E\otimes\mathsf F\otimes\mathsf T$. Then the functions $\alpha\mapsto I(\mathsf X_\alpha;\mathsf D)$,
for $\mathsf D\in\{\mathsf E,\mathsf F\}$, and
$\alpha\mapsto I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)$ are continuously differentiable. For every $\alpha_0$ there is an
orthonormal basis $\ket0,\ket1$ of $\mathsf Q$ with $P(\alpha_0)=\ket0\bra0$ such that the derivatives of these functions at
$\alpha_0$ are $\norm{P'(\alpha_0)}$ times the derivatives at the angle $0$ of the same functions for the rotation
\eqref{eq:basis} of this basis. The latter are given by \eqref{eq:rotation-one} and \eqref{eq:rotation} if both outcomes have
positive probability, and they vanish otherwise, because $\Phi$ is then a product vector as in Remark~\ref{rem:product}.
\end{lemma}

\begin{proof}
\emph{Step 1: the derivative of the projection.} Differentiating $P^2=P$ gives $P'=P'P+PP'$. Multiplying by $P$ from both sides
gives $PP'P=0$, and multiplying by $I-P$ from both sides gives $(I-P)P'(I-P)=0$.

Let $e_0$ be a unit vector in the range of
$P(\alpha_0)$ and $e_1$ a unit vector orthogonal to it. Then
\[
P'(\alpha_0)=z\,\ket{e_1}\bra{e_0}+\bar z\,\ket{e_0}\bra{e_1}
\]
for a complex number $z$ with $\abs z=\norm{P'(\alpha_0)}$.

Multiplying $e_1$ by a phase we arrange $z\ge0$. Let
$\ket0=e_0$ and $\ket1=e_1$.

\emph{Step 2: differentiable unit vectors.} For $\alpha$ near $\alpha_0$ the vectors
\[
e(\alpha)=\frac{P(\alpha)e_0}{\norm{P(\alpha)e_0}},\qquad e^\perp(\alpha)=\frac{(I-P(\alpha))e_1}{\norm{(I-P(\alpha))e_1}}
\]
are continuously differentiable unit vectors that span the ranges of $P(\alpha)$ and of $I-P(\alpha)$. The squared norm
$\ip{e_0}{P(\alpha)e_0}$ has derivative $\ip{e_0}{P'e_0}=0$ at $\alpha_0$, and likewise for the second vector. Hence, at $\alpha_0$,
\[
e'=P'e_0=z\,e_1,\qquad(e^\perp)'=-P'e_1=-z\,e_0 .
\]

\emph{Step 3: the entropies.} Let $U(\alpha)=(\bra{e(\alpha)}\otimes I)\Phi$ and $V(\alpha)=(\bra{e^\perp(\alpha)}\otimes I)\Phi$.
These are the unnormalized post-measurement vectors, up to phases, which do not affect their marginals.

The reasoning that gave
\eqref{eq:three-entropies} and \eqref{eq:cond-diff} applies to $U(\alpha)$ and $V(\alpha)$ without change. So $S(\mathsf D)$, $S(\mathsf T\mathsf E)$
and $S(\mathsf F)$ are constant, \eqref{eq:cond-diff} holds, and
\[
S(\mathsf X_\alpha\mathsf D)=S\bigl(\rho^{U(\alpha)}_{\mathsf D}\bigr)+S\bigl(\rho^{V(\alpha)}_{\mathsf D}\bigr),\qquad
S(\mathsf X_\alpha)=\eta\bigl(\norm{U(\alpha)}^2\bigr)+\eta\bigl(\norm{V(\alpha)}^2\bigr).
\]
By Lemma~\ref{lem:entropy-derivative} all terms are continuously differentiable near $\alpha_0$.

By Step~2 and because $z$ is real, $U'(\alpha_0)=z\,V(\alpha_0)$ and $V'(\alpha_0)=-z\,U(\alpha_0)$. For the rotation
\eqref{eq:basis} of the basis $\ket0,\ket1$ the corresponding derivatives at angle $0$ are $V$ and $-U$, with the same vectors
$U=U(\alpha_0)$ and $V=V(\alpha_0)$.

By \eqref{eq:entropy-vector} the derivative of each entropy at $\alpha_0$ is linear in the
derivative of the vector and is therefore $z$ times the derivative for the rotation.
The informations are the same combinations
of these entropies and of constants for the path and for the rotation. So the derivatives of the informations at $\alpha_0$ are $z$ times the
derivatives at the angle $0$ for the rotation. If both outcomes have positive probability, the latter are given by
Lemma~\ref{lem:rotation}; if one outcome has probability zero, the latter vanish by Remark~\ref{rem:product}.
\end{proof}

\subsection{One register}\label{sec:one-memory}

Let
\begin{equation}\label{eq:kappa}
\kappa=\max_{x\ge0}\frac{x}{\cosh x}=0.6627434\ldots,
\end{equation}
attained at the solution $x_0=1.19967\ldots$ of $x_0\tanh x_0=1$.

\begin{proposition}\label{prop:one-memory}
Let $u$ and $v$ be unit vectors of a tensor product $\mathsf D\otimes\mathsf D'$ of two Hilbert spaces, let
$L_{\mathsf D}=\ln\rho^u_{\mathsf D}-\ln\rho^v_{\mathsf D}$, and let $s$ be real. Then
\begin{equation}\label{eq:one-memory}
\bigl|\ip{u}{(L_{\mathsf D}+2sI)\,v}\bigr|\le2\kappa\cosh s .
\end{equation}
For $s=0$ equality holds for the orthogonal unit vectors of two qubits
\begin{equation}\label{eq:one-memory-example}
u=\sqrt\lambda\,\ket{00}+\sqrt{1-\lambda}\,\ket{11},\qquad v=\sqrt{1-\lambda}\,\ket{00}-\sqrt\lambda\,\ket{11},\qquad\frac\lambda{1-\lambda}=e^{2x_0}.
\end{equation}
\end{proposition}

\begin{proof}
Take Schmidt decompositions $u=\sum_j\sqrt{\lambda_j}\,e_j\otimes g_j$ and $v=\sum_l\sqrt{\lambda'_l}\,e'_l\otimes g'_l$ with
positive $\lambda_j$ and $\lambda'_l$, orthonormal families $(e_j)$ and $(e'_l)$ in $\mathsf D$, and orthonormal families $(g_j)$
and $(g'_l)$ in $\mathsf D'$. Then $\ln\rho^u_{\mathsf D}$ multiplies $e_j$ by $\ln\lambda_j$ and $\ln\rho^v_{\mathsf D}$ multiplies
$e'_l$ by $\ln\lambda'_l$, so
\[
\ip{u}{(L_{\mathsf D}+2sI)\,v}=\sum_{j,l}\sqrt{\lambda_j\lambda'_l}\,\Bigl(\ln\frac{\lambda_j}{\lambda'_l}+2s\Bigr)\ip{e_j}{e'_l}\ip{g_j}{g'_l}.
\]

Write $\lambda_j/\lambda'_l=e^{2x}$. Then $e^s\lambda_j+e^{-s}\lambda'_l=2\sqrt{\lambda_j\lambda'_l}\cosh(x+s)$, and by \eqref{eq:kappa}
\[
\sqrt{\lambda_j\lambda'_l}\,\Bigl|\ln\frac{\lambda_j}{\lambda'_l}+2s\Bigr|=2\sqrt{\lambda_j\lambda'_l}\,\abs{x+s}
\le\kappa\,\bigl(e^s\lambda_j+e^{-s}\lambda'_l\bigr).
\]

The numbers $w_{jl}=\abs{\ip{e_j}{e'_l}}\,\abs{\ip{g_j}{g'_l}}$ satisfy $\sum_lw_{jl}\le1$ for every $j$ and $\sum_jw_{jl}\le1$ for
every $l$, by the Cauchy--Schwarz inequality and Bessel's inequality. Therefore
\[
\bigl|\ip{u}{(L_{\mathsf D}+2sI)\,v}\bigr|\le\kappa\sum_{j,l}\bigl(e^s\lambda_j+e^{-s}\lambda'_l\bigr)w_{jl}\le\kappa\,\bigl(e^s+e^{-s}\bigr).
\]

For the vectors \eqref{eq:one-memory-example}, with $\mathsf D$ the first qubit, $L_{\mathsf D}=\ln\tfrac\lambda{1-\lambda}\,\sigma_z$ and
$\ip u{\sigma_zv}=2\sqrt{\lambda(1-\lambda)}$, while $\ip uv=0$. Since $\sqrt{\lambda(1-\lambda)}=1/(2\cosh x_0)$, we get
$\ip u{L_{\mathsf D}v}=2x_0/\cosh x_0=2\kappa$.
\end{proof}

The parameter $s$ in Proposition~\ref{prop:one-memory} is used only for the comparison with an inequality of Eriksson;
elsewhere the paper takes $s=0$.

Eriksson states a trace-norm inequality for pairs of positive semidefinite matrices that also
gives \eqref{eq:one-memory}~\cite[Theorem~3.3, inequality~(30)]{Eri26}. For the pair $e^{s}\rho^u_{\mathsf D}$,
$e^{-s}\rho^v_{\mathsf D}$ the inequality of Eriksson reads $\norm{X_s}_1\le2\kappa\cosh s$, where $\norm{X}_1=\tr\sqrt{X^*X}$ and
\[
X_s=\bigl(\ln\rho^u_{\mathsf D}+s\bigr)\sqrt{\rho^u_{\mathsf D}}\sqrt{\rho^v_{\mathsf D}}
-\sqrt{\rho^u_{\mathsf D}}\sqrt{\rho^v_{\mathsf D}}\,\bigl(\ln\rho^v_{\mathsf D}-s\bigr).
\]

Let $M_u$ and $M_v$ be the matrices of coefficients of $u$ and $v$, with rows indexed by an orthonormal basis of $\mathsf D$ and
columns by one of $\mathsf D'$, as before \eqref{eq:entropy-vector}. Their polar decompositions are
$M_u=\sqrt{\rho^u_{\mathsf D}}\,O_u$ and $M_v=\sqrt{\rho^v_{\mathsf D}}\,O_v$ with partial isometries $O_u$ and $O_v$. Then
\[
\ip{u}{(L_{\mathsf D}+2sI)\,v}=\tr\bigl[M_u^*(L_{\mathsf D}+2sI)M_v\bigr]=\tr\bigl[X_s\,O_vO_u^*\bigr],
\]
because $\sqrt{\rho^u_{\mathsf D}}$ commutes with $\ln\rho^u_{\mathsf D}$ and $\sqrt{\rho^v_{\mathsf D}}$ with
$\ln\rho^v_{\mathsf D}$. The matrix $O_vO_u^*$ is a contraction, so the absolute value of the trace is at most $\norm{X_s}_1$,
and the inequality of Eriksson gives \eqref{eq:one-memory} as well.

By \eqref{eq:rotation-one} and Proposition~\ref{prop:one-memory}, the speed of the unconditioned information for one
register satisfies $\abs{\tfrac{d}{d\alpha}I(\mathsf X_\alpha;\mathsf D)}\le4\kappa\sqrt{p_0p_1}$. The vectors \eqref{eq:one-memory-example} show that
the constant $4\kappa$ is optimal for all $p_0,p_1$. The largest value of the bound, at $p_0=p_1=\tfrac12$, is $2\kappa$ nats per
radian.

The constant $2\kappa$ also enters the proof of a continuity bound of Qiu, Han and Gu for a bit and classical data. They bound the difference of the conditional entropies of the
bit given the data, under two joint distributions, by $\tfrac25\sqrt{11}$ nats times the arccosine of the fidelity of the two
distributions~\cite[Supplemental Material, equations~(S125) to~(S128)]{QHG26}. Their proof bounds the norm of the gradient of the conditional entropy, as a
function on the unit sphere of the square roots of the joint probabilities, by $2\sqrt{x_0^2-1}$, which equals $2\kappa$
because $x_0\tanh x_0=1$, and then, since $x_0<\tfrac65$, by $\tfrac25\sqrt{11}$.

For two registers, \eqref{eq:Lambda-intro} and \eqref{eq:one-memory} give $\abs{\Lambda(u,v)}\le2\kappa$, and the vectors
\eqref{eq:one-memory-example} with a trivial register $\mathsf F$ give $\Lambda(u,v)=\kappa$. By Theorem~\ref{thm:log} the optimal constant is $C=0.7041\ldots$, and
$\kappa<C<2\kappa$. Heuristically, $\Lambda(u,v)$ stays below the bound $2\kappa$ that the two one-register bounds give, because the marginals on $\mathsf E$ and on $\mathsf F$ come
from the same pair of vectors.

\begin{example}\label{ex:small}
The value $\kappa$ is exceeded already for qubits. Let $\mathsf E$, $\mathsf F$, $\mathsf T$ be qubits and
\[
u=\sum_{j,l}(M_u)_{jl}\,\ket{j}\ket{l}\ket{j},\qquad v=\sum_{j,l}(M_v)_{jl}\,\ket{j}\ket{l}\ket{j},
\]
the three kets referring to $\mathsf E$, $\mathsf F$, $\mathsf T$ in this order, with the coefficient matrices
\[
M_u=\frac1{\sqrt{134}}\begin{pmatrix}1&4\\6&9\end{pmatrix},\qquad M_v=\frac1{\sqrt{134}}\begin{pmatrix}-9&-6\\4&1\end{pmatrix}.
\]

The vectors $u$ and $v$ are orthogonal unit vectors. The marginals on $\mathsf E$ are diagonal with the squared row norms of $M_u$ and of $M_v$ as
entries, which are $17/134$ and $117/134$ for $u$ and the same numbers in the opposite order for $v$. The marginals on
$\mathsf F$ are $M_u^{\top}M_u$ and $M_v^{\top}M_v$, which have the same eigenvalues $(67\pm2\sqrt{1066})/134$. Diagonalizing
them gives
\[
\Lambda(u,v)=\frac{33}{134}\ln\frac{117}{17}+\frac{225}{134\sqrt{1066}}\ln\frac{67+2\sqrt{1066}}{67-2\sqrt{1066}}=0.698961\ldots>\kappa,
\]
where the first term is $\tfrac12\ip u{L_{\mathsf E}v}$ and the second is $-\tfrac12\ip u{L_{\mathsf F}v}$.

Pairs with
$\Lambda(u,v)$ close to $C$ are constructed in Section~\ref{sec:spin}.
\end{example}

\subsection{Reduction to positive definite marginals}

The hypothesis of Proposition~\ref{prop:reduction} is that the marginals on $\mathsf E$ and on $\mathsf F$ are positive definite. The
consequences of the proposition extend to all unit vectors by Lemma~\ref{lem:faithful}, which is used in the proof of
Corollary~\ref{cor:upper}\ and in the proofs of Propositions~\ref{prop:strip} and~\ref{prop:overlap}.

\begin{lemma}\label{lem:faithful}
Let $u$ and $v$ be unit vectors of $\mathsf E\otimes\mathsf F\otimes\mathsf T$. There are a space $\mathsf T'$ and, for every
$\delta\in(0,1)$, unit vectors $u_\delta$, $v_\delta$ of $\mathsf E\otimes\mathsf F\otimes\mathsf T'$ whose marginals on
$\mathsf E$ and on $\mathsf F$ are positive definite, such that
\[
\ip{u_\delta}{v_\delta}=(1-\delta)\ip uv\qquad\text{and}\qquad
\lim_{\delta\to0}\Lambda(u_\delta,v_\delta)=\Lambda(u,v).
\]
\end{lemma}

\begin{proof}
\emph{Step 1: the two vectors.} Let $\mathsf E'$ and $\mathsf F'$ be copies of $\mathsf E$ and $\mathsf F$, and let $y_0$ be a unit vector of
$(\mathsf E\otimes\mathsf F)\otimes(\mathsf E'\otimes\mathsf F')$ whose marginal on $\mathsf E\otimes\mathsf F$ is the maximally
mixed state. Put $\mathsf T'=\mathsf T\oplus(\mathsf E'\otimes\mathsf F')\oplus(\mathsf E'\otimes\mathsf F')$, and let
$\iota_0,\iota_1,\iota_2$ be the isometric embeddings of the three summands in $\mathsf T'$, tensored with the identity of
$\mathsf E\otimes\mathsf F$.

Define
\[
u_\delta=\sqrt{1-\delta}\,\iota_0u+\sqrt\delta\,\iota_1y_0,\qquad
v_\delta=\sqrt{1-\delta}\,\iota_0v+\sqrt\delta\,\iota_2y_0 .
\]
The ranges of $\iota_0,\iota_1,\iota_2$ are mutually orthogonal, so $u_\delta$ and $v_\delta$ are unit vectors with
$\ip{u_\delta}{v_\delta}=(1-\delta)\ip uv$.

For $\mathsf D\in\{\mathsf E,\mathsf F\}$ the partial trace over
$\mathsf T'$ has no cross terms between different summands, and therefore
\[
\rho^{u_\delta}_{\mathsf D}=(1-\delta)\rho^u_{\mathsf D}+\frac{\delta}{\dim\mathsf D}\,I,\qquad
\rho^{v_\delta}_{\mathsf D}=(1-\delta)\rho^v_{\mathsf D}+\frac{\delta}{\dim\mathsf D}\,I .
\]
Both are positive definite. An operator $X$ on $\mathsf D$ maps the range of each of the three embeddings into itself, so
$\ip{u_\delta}{Xv_\delta}=(1-\delta)\ip{u}{Xv}$.

\emph{Step 2: the limit.} Let $P_u$ be the support projection of $\rho^u_{\mathsf D}$. Then $P_uu=u$, and $P_u$ commutes with
$\rho^{u_\delta}_{\mathsf D}$, so
\[
\ip{u}{\bigl(\ln\rho^{u_\delta}_{\mathsf D}\bigr)v}=\ip{u}{P_u\bigl(\ln\rho^{u_\delta}_{\mathsf D}\bigr)v}
\longrightarrow\ip{u}{\bigl(\ln\rho^u_{\mathsf D}\bigr)v}\qquad(\delta\to0),
\]
because the eigenvalues of $\rho^{u_\delta}_{\mathsf D}$ on the range of $P_u$ converge to the positive eigenvalues of
$\rho^u_{\mathsf D}$. The same argument with the support projection of $\rho^v_{\mathsf D}$, which fixes $v$, gives
the convergence of $\ip{u}{(\ln\rho^{v_\delta}_{\mathsf D})v}$ to $\ip{u}{(\ln\rho^v_{\mathsf D})v}$. Now take
$X=\ln\rho^{u_\delta}_{\mathsf D}-\ln\rho^{v_\delta}_{\mathsf D}$ in the identity
$\ip{u_\delta}{Xv_\delta}=(1-\delta)\ip{u}{Xv}$, for $\mathsf D=\mathsf E$ and for $\mathsf D=\mathsf F$. The two
limits give $\Lambda(u_\delta,v_\delta)\to\Lambda(u,v)$.
\end{proof}

\section{Information flow under the interaction}\label{sec:flow}

In this section $\mathsf A$ is a register of Alice, $\mathsf B$ a register of Bob and $\mathsf R$ a third register, the reference.
A Hermitian operator $H$ on $\mathsf A\otimes\mathsf B$ generates the evolution $\Psi_t=e^{-itH}\Psi$ of a vector $\Psi$ of
$\mathsf A\otimes\mathsf B\otimes\mathsf R$, and entropies with the index $t$ refer to $\Psi_t$.

The operator $H$ acts on $\mathsf A\otimes\mathsf B$, so the marginal of $\Psi_t$ on $\mathsf R$ is constant. For a unit vector
$\Psi$ the vector $\Psi_t$ is a pure state of $\mathsf A\otimes(\mathsf B\otimes\mathsf R)$, so
$S(\mathsf R\mathsf B)_t=S(\mathsf A)_t$. Therefore
\begin{equation}\label{eq:info-pure}
I(\mathsf R;\mathsf B)_t=S(\mathsf R)_0+S(\mathsf B)_t-S(\mathsf A)_t .
\end{equation}

\begin{proposition}\label{prop:flow}
Let $\Psi$ be a unit vector of $\mathsf A\otimes\mathsf B\otimes\mathsf R$, let $H$ be a Hermitian operator on
$\mathsf A\otimes\mathsf B$, and let $\rho_{\mathsf D}(t)$ be the marginal of $\Psi_t$ on $\mathsf D\in\{\mathsf A,\mathsf B\}$.
Then $t\mapsto S(\mathsf D)_t$ and $t\mapsto I(\mathsf R;\mathsf B)_t$ are continuously differentiable, with
\begin{align}
\frac{d}{dt}S(\mathsf D)_t&=i\,\bigl\langle\Psi_t,\bigl[\ln\rho_{\mathsf D}(t),H\bigr]\Psi_t\bigr\rangle,\label{eq:entropy-rate}\\
\frac{d}{dt}I(\mathsf R;\mathsf B)_t&=i\,\bigl\langle\Psi_t,\bigl[\ln\rho_{\mathsf B}(t)-\ln\rho_{\mathsf A}(t),H\bigr]\Psi_t\bigr\rangle.
\label{eq:flow-general}
\end{align}
If $H=P_0\otimes Q_0$ with Hermitian unitary operators $P_0$ on $\mathsf A$ and $Q_0$ on $\mathsf B$, then
\begin{equation}\label{eq:flow}
\frac{d}{dt}I(\mathsf R;\mathsf B)_t\Big|_{t=0}=-2i\,\Lambda(\Psi,H\Psi),
\end{equation}
where $\Lambda$ is formed with $\mathsf E=\mathsf A$, $\mathsf F=\mathsf B$ and $\mathsf T=\mathsf R$.
\end{proposition}

\begin{proof}
\emph{Step 1: the entropy of one side.} The path $t\mapsto\Psi_t$ is continuously differentiable with derivative $-iH\Psi_t$.
By \eqref{eq:entropy-vector}, $S(\mathsf D)_t$ is continuously differentiable and
\[
\frac{d}{dt}S(\mathsf D)_t=-2\re\bigl\langle-iH\Psi_t,(I+\ln\rho_{\mathsf D}(t))\Psi_t\bigr\rangle
=2\im\bigl\langle\Psi_t,H\ln\rho_{\mathsf D}(t)\,\Psi_t\bigr\rangle,
\]
where we used that $\ip{\Psi_t}{H\Psi_t}$ is real. For Hermitian $X$ and $H$ the number $i\ip{\Psi}{[X,H]\Psi}$ equals
$i\bigl(\overline{\ip{\Psi}{HX\Psi}}-\ip{\Psi}{HX\Psi}\bigr)=2\im\ip{\Psi}{HX\Psi}$, which gives \eqref{eq:entropy-rate}.

\emph{Step 2: the mutual information.} By \eqref{eq:info-pure} the function $t\mapsto I(\mathsf R;\mathsf B)_t$ is continuously
differentiable, and its derivative is the difference of the derivatives \eqref{eq:entropy-rate} for $\mathsf D=\mathsf B$ and
for $\mathsf D=\mathsf A$. This is \eqref{eq:flow-general}.

\emph{Step 3: products of Hermitian unitaries.} Let $H=P_0\otimes Q_0$ as in the statement, and put $u=\Psi$ and $v=H\Psi$, a unit
vector. The marginals are related by $\rho^v_{\mathsf A}=P_0\rho^u_{\mathsf A}P_0$ and $\rho^v_{\mathsf B}=Q_0\rho^u_{\mathsf B}Q_0$,
because the unitary on the other register disappears in the partial trace. Hence
$\ln\rho^v_{\mathsf A}=P_0(\ln\rho^u_{\mathsf A})P_0$, and with $P_0^2=I$,
\[
\ip{u}{L_{\mathsf A}v}=\bigl\langle\Psi,\bigl(\ln\rho^u_{\mathsf A}-P_0(\ln\rho^u_{\mathsf A})P_0\bigr)(P_0\otimes Q_0)\Psi\bigr\rangle
=\bigl\langle\Psi,\bigl[\ln\rho^u_{\mathsf A},H\bigr]\Psi\bigr\rangle .
\]
The same computation gives $\ip{u}{L_{\mathsf B}v}=\ip{\Psi}{[\ln\rho^u_{\mathsf B},H]\Psi}$.

By \eqref{eq:flow-general} at $t=0$,
\[
\frac{d}{dt}I(\mathsf R;\mathsf B)_t\Big|_{t=0}=i\ip{u}{L_{\mathsf B}v}-i\ip{u}{L_{\mathsf A}v}=-2i\,\Lambda(u,v).\qedhere
\]
\end{proof}

For the operators of Theorem~\ref{thm:capacity} we put
\begin{equation}\label{eq:rH}
\omega=
\begin{cases}\tfrac14\,\Delta A_0\,\Delta B_0&\text{for }H=A_0\otimes B_0,\\
\abs{\omega_x}+\abs{\omega_y}&\text{for }H=\omega_x\,\sigma_x\otimes\sigma_x+\omega_y\,\sigma_y\otimes\sigma_y .\end{cases}
\end{equation}
The number $\omega$ is the \emph{strength} of $H$. The two cases agree for $H=\omega_x\,\sigma_x\otimes\sigma_x$, the product of
$\omega_x\sigma_x$ and $\sigma_x$, whose spectral diameters are $2\abs{\omega_x}$ and $2$. In this notation
Theorem~\ref{thm:capacity} states that $\mathcal C^{\mathrm E}_\to(H)=2C\omega$.

A Hermitian matrix $A_0$ with $\Delta A_0>0$ can be written as
\begin{equation}\label{eq:centred}
A_0=\nu_{\mathsf A}I+\tfrac12\Delta A_0\,A_0',
\end{equation}
where $\nu_{\mathsf A}$ is the midpoint of the extreme eigenvalues of $A_0$ and $A_0'$ is a Hermitian matrix with the extreme eigenvalues
$1$ and $-1$. For a second matrix $B_0$ with $\Delta B_0>0$ we write $B_0=\nu_{\mathsf B}I+\tfrac12\Delta B_0\,B_0'$ in the same
way. The product $A_0\otimes B_0$ is then $\omega\,A_0'\otimes B_0'$ plus terms that act on one side only. By Lemma~\ref{lem:functional},
such terms do not contribute to the derivative of $I(\mathsf R;\mathsf B)$, and the products in
Corollaries~\ref{cor:rate} and~\ref{cor:holevo-rate} reduce to the normalized product $A_0'\otimes B_0'$.

\begin{lemma}\label{lem:functional}
Let $\Psi$ be a unit vector of $\mathsf A\otimes\mathsf B\otimes\mathsf R$ with marginals $\rho_{\mathsf A}$ and
$\rho_{\mathsf B}$, and for an arbitrary Hermitian operator $H'$ on $\mathsf A\otimes\mathsf B$ let
\begin{equation}\label{eq:functional}
\mathcal D_\Psi(H')=i\,\bigl\langle\Psi,\bigl[\ln\rho_{\mathsf B}-\ln\rho_{\mathsf A},H'\bigr]\Psi\bigr\rangle .
\end{equation}
\begin{enumerate}
\item[\textup{(i)}] The number $\mathcal D_\Psi(H')$ is the derivative at $t=0$ of $I(\mathsf R;\mathsf B)$ along
$e^{-itH'}\Psi$, and the map $H'\mapsto\mathcal D_\Psi(H')$ is real linear.
\item[\textup{(ii)}] For all Hermitian operators $X$ on $\mathsf A$ and $Y$ on $\mathsf B$,
$\mathcal D_\Psi(X\otimes I)=0$ and $\mathcal D_\Psi(I\otimes Y)=0$.
\item[\textup{(iii)}] Let $A_0$ and $B_0$ be Hermitian matrices that act on a tensor factor of $\mathsf A$ and on a tensor factor
of $\mathsf B$, and let $\omega=\tfrac14\Delta A_0\,\Delta B_0$. If $\omega=0$, then $\mathcal D_\Psi(A_0\otimes B_0)=0$. If
$\omega>0$, then $\mathcal D_\Psi(A_0\otimes B_0)=\omega\,\mathcal D_\Psi(A_0'\otimes B_0')$ in the notation \eqref{eq:centred}.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: part \textup{(i)}.} The derivative is given by \eqref{eq:flow-general} at $t=0$ for the operator $H'$, and it is
the right side of \eqref{eq:functional}. In particular $\mathcal D_\Psi(H')$ is real. The commutator in \eqref{eq:functional} is
linear in $H'$.

\emph{Step 2: part \textup{(ii)}.} Let $H'=X\otimes I$ with a Hermitian operator $X$ on $\mathsf A$. Then $H'$ commutes with
$\ln\rho_{\mathsf B}$, and
\[
\ip{\Psi}{[\ln\rho_{\mathsf A},X]\Psi}=\tr\bigl(\rho_{\mathsf A}[\ln\rho_{\mathsf A},X]\bigr)=0
\]
by the cyclicity of the trace, because $\rho_{\mathsf A}$ commutes with $\ln\rho_{\mathsf A}$. Hence
$\mathcal D_\Psi(X\otimes I)=0$. The same argument with the two registers exchanged gives $\mathcal D_\Psi(I\otimes Y)=0$.

\emph{Step 3: part \textup{(iii)}.} If $\omega=0$, one of the two matrices is a multiple of the identity. Then $A_0\otimes B_0$
has the form $X\otimes I$ or $I\otimes Y$, and part~(ii) applies.

Let $\omega>0$. By \eqref{eq:centred},
\[
A_0\otimes B_0=\nu_{\mathsf A}\nu_{\mathsf B}\,I+\tfrac12\nu_{\mathsf A}\Delta B_0\,I\otimes B_0'
+\tfrac12\nu_{\mathsf B}\Delta A_0\,A_0'\otimes I+\omega\,A_0'\otimes B_0' .
\]
By parts (i) and (ii) the first three terms contribute nothing to $\mathcal D_\Psi(A_0\otimes B_0)$.
\end{proof}

\begin{corollary}\label{cor:rate}
Let $H$ be an operator of one of the two forms in \eqref{eq:rH}, with strength $\omega$, acting on a tensor factor of $\mathsf A$ and a tensor
factor of $\mathsf B$,
and let $\rho$ be a state of $\mathsf A\otimes\mathsf B\otimes\mathsf R$. Along the evolution $e^{-itH}\rho\,e^{itH}$ the function
$t\mapsto I(\mathsf R;\mathsf B)_t$ is continuously differentiable and
\[
\Bigl|\frac{d}{dt}I(\mathsf R;\mathsf B)_t\Bigr|\le2C\omega\qquad\text{for every }t .
\]
\end{corollary}

\begin{proof}
The proof uses Theorem~\ref{thm:log}(a), which is proved in Section~\ref{sec:law}.

\emph{Step 1: pure states suffice.} Let $\mathsf A'$ be a register and $\Psi$ a unit vector of
$(\mathsf A\otimes\mathsf A')\otimes\mathsf B\otimes\mathsf R$ whose marginal on $\mathsf A\otimes\mathsf B\otimes\mathsf R$ is
$\rho$. The evolution acts on $\mathsf A\otimes\mathsf B$, so the marginal of $e^{-itH}\Psi$ on $\mathsf B\otimes\mathsf R$ is the
marginal of $e^{-itH}\rho\,e^{itH}$, and $I(\mathsf R;\mathsf B)_t$ is the same for both. We may therefore assume that $\rho$ is the
pure state $\Psi$, with $\mathsf A\otimes\mathsf A'$ in the role of $\mathsf A$. By Proposition~\ref{prop:flow} the function
$t\mapsto I(\mathsf R;\mathsf B)_t$ is then continuously differentiable. Since $e^{-itH}\Psi$ is again a unit vector of $(\mathsf A\otimes\mathsf A')\otimes\mathsf B\otimes\mathsf R$, it
suffices to bound the derivative at $t=0$, which is the number $\mathcal D_\Psi(H)$ of Lemma~\ref{lem:functional}.

\emph{Step 2: Hermitian unitaries.} Let $H'=P_0\otimes Q_0$ with Hermitian unitaries $P_0$ on $\mathsf A$ and $Q_0$ on
$\mathsf B$. The vector $H'\Psi$ is a unit vector, so by Theorem~\ref{thm:log}(a)
\[
\abs{\mathcal D_\Psi(H')}\by{\eqref{eq:flow}}{=}2\,\abs{\Lambda(\Psi,H'\Psi)}\le2C .
\]

\emph{Step 3: products.} Let $H=A_0\otimes B_0$. If $\omega=0$, then $\mathcal D_\Psi(H)=0$ by Lemma~\ref{lem:functional}(iii).
Otherwise $\mathcal D_\Psi(H)=\omega\,\mathcal D_\Psi(A_0'\otimes B_0')$ by the same lemma.

In an eigenbasis of $A_0'$ with
eigenvalues $\lambda_j\in[-1,1]$, choose independent random signs $\varsigma_j$ with means $\lambda_j$. The diagonal matrices
with entries $\varsigma_j$ are Hermitian unitaries, and their mean is $A_0'$. Thus $A_0'$ is a convex combination
$\sum_r\theta_rP_r$ of Hermitian unitaries, and in the same way $B_0'=\sum_s\theta_s'Q_s$.

Tensored with identities, the
matrices $P_r$ and $Q_s$ are Hermitian unitaries on $\mathsf A$ and on $\mathsf B$. Step~2 therefore applies to every product
$P_r\otimes Q_s$, and the linearity of $\mathcal D_\Psi$ gives
\[
\abs{\mathcal D_\Psi(H)}=\omega\,\Bigl|\sum_{r,s}\theta_r\theta_s'\,\mathcal D_\Psi(P_r\otimes Q_s)\Bigr|
\le\omega\sum_{r,s}\theta_r\theta_s'\cdot2C=2C\omega .
\]

\emph{Step 4: two terms.} The matrices $\sigma_x\otimes\sigma_x$ and $\sigma_y\otimes\sigma_y$ are products of Hermitian
unitaries. By Step~2 and the linearity of $\mathcal D_\Psi$,
\[
\abs{\mathcal D_\Psi(\omega_x\,\sigma_x\otimes\sigma_x+\omega_y\,\sigma_y\otimes\sigma_y)}
\le\abs{\omega_x}\,\abs{\mathcal D_\Psi(\sigma_x\otimes\sigma_x)}+\abs{\omega_y}\,\abs{\mathcal D_\Psi(\sigma_y\otimes\sigma_y)}
\le2C(\abs{\omega_x}+\abs{\omega_y}).\qedhere
\]
\end{proof}

The bound of Corollary~\ref{cor:rate} holds in particular when $\mathsf R$ is a classical register. In that case
$I(\mathsf R;\mathsf B)$ is the Holevo quantity of the ensemble of Bob's states, for an arbitrary ensemble of joint states of Alice and
Bob, also when Bob's states at the start already depend on the index of the ensemble.

The rate $2\omega\,\re\Lambda(u,v)$ is obtained from an arbitrary pair of unit vectors in Proposition~\ref{prop:flags}. The construction uses one additional
qubit on each side.

\begin{proposition}\label{prop:flags}
Let $u$ and $v$ be unit vectors of $\mathsf E\otimes\mathsf F\otimes\mathsf T$, let $\omega_x,\omega_y\ge0$ and $\omega=\omega_x+\omega_y$. Let
$\mathsf A$ consist of a qubit and $\mathsf E$, let $\mathsf B$ consist of a qubit and $\mathsf F$, and let $\mathsf R=\mathsf T$.
For the unit vector
\[
\Psi=\frac1{\sqrt2}\bigl(\ket{01}\otimes u+i\,\ket{10}\otimes v\bigr),
\]
where the first qubit belongs to Alice and the second to Bob, and for
$H=\omega_x\,\sigma_x\otimes\sigma_x+\omega_y\,\sigma_y\otimes\sigma_y$ acting on the two qubits,
\begin{equation}\label{eq:flags}
\frac{d}{dt}I(\mathsf R;\mathsf B)_t\Big|_{t=0}=2\omega\,\re\Lambda(u,v).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: the evolved vector.} Both $\sigma_x\otimes\sigma_x$ and $\sigma_y\otimes\sigma_y$ exchange $\ket{01}$ and $\ket{10}$.
In the basis $\ket{01},\ket{10}$ of their span $H$ therefore has the matrix $\omega\,\sigma_x$, and
\[
e^{-itH}=\cos(\omega t)\,I-i\sin(\omega t)\,\sigma_x\qquad\text{on this span.}
\]
Consequently
\[
\Psi_t=\frac1{\sqrt2}\bigl(\ket{01}\otimes u_t+i\,\ket{10}\otimes v_t\bigr),\qquad
u_t=\cos(\omega t)\,u+\sin(\omega t)\,v,\qquad v_t=\cos(\omega t)\,v-\sin(\omega t)\,u .
\]

\emph{Step 2: the two entropies.} Alice's qubit is $\ket0$ in the first term and $\ket1$ in the second, and Bob's qubit takes
the opposite values. The marginals of $\Psi_t$ on $\mathsf A$ and on $\mathsf B$ are therefore block diagonal, with blocks
$\tfrac12\rho^{u_t}_{\mathsf E}$, $\tfrac12\rho^{v_t}_{\mathsf E}$ on $\mathsf A$ and $\tfrac12\rho^{u_t}_{\mathsf F}$,
$\tfrac12\rho^{v_t}_{\mathsf F}$ on $\mathsf B$:
\[
S(\mathsf A)_t=S\bigl(\tfrac12\rho^{u_t}_{\mathsf E}\bigr)+S\bigl(\tfrac12\rho^{v_t}_{\mathsf E}\bigr),\qquad
S(\mathsf B)_t=S\bigl(\tfrac12\rho^{u_t}_{\mathsf F}\bigr)+S\bigl(\tfrac12\rho^{v_t}_{\mathsf F}\bigr).
\]

\emph{Step 3: derivatives at $t=0$.} The vectors $u_t/\sqrt2$ and $v_t/\sqrt2$ have the derivatives $\omega\,v/\sqrt2$ and
$-\omega\,u/\sqrt2$ at $t=0$. Let $\mathsf D\in\{\mathsf E,\mathsf F\}$. The vector $u$ lies in the tensor product of the support
of $\rho^u_{\mathsf D}$ with the other two registers, and on this support
$\ln\bigl(\tfrac12\rho^u_{\mathsf D}\bigr)=\ln\rho^u_{\mathsf D}-\ln2$; the same holds for $v$.

By \eqref{eq:entropy-vector},
\begin{align*}
\frac{d}{dt}S\bigl(\tfrac12\rho^{u_t}_{\mathsf D}\bigr)\Big|_{t=0}
&=-\omega\,\re\bigl\langle v,\bigl(1-\ln2+\ln\rho^u_{\mathsf D}\bigr)u\bigr\rangle,\\
\frac{d}{dt}S\bigl(\tfrac12\rho^{v_t}_{\mathsf D}\bigr)\Big|_{t=0}
&=\phantom{-}\omega\,\re\bigl\langle u,\bigl(1-\ln2+\ln\rho^v_{\mathsf D}\bigr)v\bigr\rangle .
\end{align*}
The terms with $1-\ln2$ cancel in the sum, and the sum is $-\omega\,\re\ip{u}{L_{\mathsf D}v}$. Hence
\[
\frac{d}{dt}S(\mathsf A)_t\Big|_{t=0}=-\omega\,\re\ip{u}{L_{\mathsf E}v},\qquad
\frac{d}{dt}S(\mathsf B)_t\Big|_{t=0}=-\omega\,\re\ip{u}{L_{\mathsf F}v}.
\]

\emph{Step 4: conclusion.} By \eqref{eq:info-pure} and Step~3, the derivative of $I(\mathsf R;\mathsf B)_t$ at $t=0$ is
$\omega\,\re\ip{u}{(L_{\mathsf E}-L_{\mathsf F})v}=2\omega\,\re\Lambda(u,v)$.
\end{proof}

The mutual information with a reference becomes a Holevo quantity of an ensemble of pure states when the reference is handed to
Bob and a unitary operator, chosen at random from the following family, is applied to the reference.

For a register $\mathsf R$
of dimension $d_{\mathsf R}$ with basis $\ket0,\dots,\ket{d_{\mathsf R}-1}$ let
\begin{equation}\label{eq:weyl}
W_{kl}\ket j=e^{2\pi i\,lj/d_{\mathsf R}}\,\ket{j+k\bmod d_{\mathsf R}}\qquad(k,l\in\{0,\dots,d_{\mathsf R}-1\}).
\end{equation}
Each of these $d_{\mathsf R}^2$ operators is unitary, as the product of a cyclic shift of the basis and of a diagonal matrix of
phases.

\begin{proposition}\label{prop:ensemble}
Let $\Psi$ be a unit vector of $\mathsf A\otimes\mathsf B\otimes\mathsf R$ and let $H$ be a Hermitian operator on
$\mathsf A\otimes\mathsf B$. Consider the $d_{\mathsf R}^2$ unit vectors $W_{kl}\Psi$ with equal probabilities, where Alice holds
$\mathsf A$ and Bob holds $\mathsf B\otimes\mathsf R$. After the evolution $e^{-itH}$ the Holevo quantity of Bob's ensemble is
\begin{equation}\label{eq:ensemble}
\chi(t)=I(\mathsf R;\mathsf B)_t+\ln d_{\mathsf R}-S(\mathsf R)_0 ,
\end{equation}
where the right side refers to $\Psi_t=e^{-itH}\Psi$.
\end{proposition}

\begin{proof}
The operators $W_{kl}$ act on $\mathsf R$ and commute with $e^{-itH}$. Bob's state for the pair $(k,l)$ at time $t$ is therefore
$W_{kl}\,\rho_{\mathsf B\mathsf R}(t)\,W_{kl}^*$, where $\rho_{\mathsf B\mathsf R}(t)$ is the marginal of $\Psi_t$. Each of these states
has entropy $S(\mathsf R\mathsf B)_t$.

For the mean, expand $\rho_{\mathsf B\mathsf R}(t)=\sum_{j,j'}X_{jj'}\otimes\ket j\bra{j'}$ with operators $X_{jj'}$ on $\mathsf B$. By
\eqref{eq:weyl},
\[
W_{kl}\ket j\bra{j'}W_{kl}^*=e^{2\pi i\,l(j-j')/d_{\mathsf R}}\,\ket{j+k}\bra{j'+k}.
\]
The average over $l$ vanishes unless $j=j'$, and the average of $\ket{j+k}\bra{j+k}$ over $k$ is $I/d_{\mathsf R}$. The mean of
Bob's ensemble is therefore $\sum_jX_{jj}\otimes I/d_{\mathsf R}=\rho_{\mathsf B}(t)\otimes I/d_{\mathsf R}$, and
\[
\chi(t)=S(\mathsf B)_t+\ln d_{\mathsf R}-S(\mathsf R\mathsf B)_t=I(\mathsf R;\mathsf B)_t+\ln d_{\mathsf R}-S(\mathsf R)_t .
\]

The marginal of $\Psi_t$ on $\mathsf R$ is constant in $t$, because $H$ acts on $\mathsf A\otimes\mathsf B$, so
$S(\mathsf R)_t=S(\mathsf R)_0$. This is \eqref{eq:ensemble}.
\end{proof}

\begin{corollary}\label{cor:holevo-rate}
Let $H$ be an operator of one of the two forms in \eqref{eq:rH}, with strength $\omega$, acting on a tensor factor of $\mathsf A$ and a tensor
factor of $\mathsf B$. For finitely many unit vectors $\Psi_j$ of $\mathsf A\otimes\mathsf B$ with probabilities $\pi_j$, let
$\chi(t)$ be the Holevo quantity of the marginals on $\mathsf B$ of the vectors $e^{-itH}\Psi_j$. The supremum of
$\frac{d}{dt}\chi(t)\big|_{t=0}$ over all such ensembles, with the other tensor factors of $\mathsf A$ and $\mathsf B$ of arbitrary
finite dimensions, equals $2C\omega$.
\end{corollary}

\begin{proof}
\emph{Step 1: the upper bound.} The state $\sum_j\pi_j\,\ket j\bra j\otimes\ket{\Psi_j}\bra{\Psi_j}$ of a classical register
$\mathsf R$ and of $\mathsf A\otimes\mathsf B$ has $I(\mathsf R;\mathsf B)_t=\chi(t)$ along the evolution. By
Corollary~\ref{cor:rate} the function $\chi$ is continuously differentiable, and the absolute value of its derivative is at most
$2C\omega$. For $\omega=0$ this proves the corollary.

\emph{Step 2: the lower bound for two terms.} Let $\omega>0$ and $C'<C$. By Theorem~\ref{thm:log}(b), which is proved in Section~\ref{sec:spin}, there are orthogonal unit vectors $u$ and $v$ of a space $\mathsf E\otimes\mathsf F\otimes\mathsf T$ for
which $\Lambda(u,v)$ is real and larger than $C'$.

Let
$H=\omega_x\,\sigma_x\otimes\sigma_x+\omega_y\,\sigma_y\otimes\sigma_y$ act on a qubit of Alice and a qubit of Bob. Conjugation by
$\sigma_z$ on Alice's qubit changes the signs of both $\sigma_x\otimes\sigma_x$ and $\sigma_y\otimes\sigma_y$, and conjugation by
$\sigma_x$ on Alice's qubit changes the sign of $\sigma_y\otimes\sigma_y$ only. Hence there is a unitary $U$ on Alice's qubit for
which $UHU^*$ has the coefficients $\abs{\omega_x}$ and $\abs{\omega_y}$.

For every ensemble of vectors $\Psi_j$, the vectors $U^*\Psi_j$ evolve under $H$ into
\[
e^{-itH}\,U^*\Psi_j=U^*e^{-itUHU^*}\Psi_j,
\]
and $U^*$ does not change the marginals on $\mathsf B$. The two operators $H$ and $UHU^*$ therefore have the same supremum, and
we may assume $\omega_x,\omega_y\ge0$. For such coefficients the vector $\Psi$ of Proposition~\ref{prop:flags}, formed with $u$
and $v$, satisfies \eqref{eq:flags}. The ensemble of Proposition~\ref{prop:ensemble} formed from $\Psi$, in which Bob holds his
qubit, $\mathsf F$ and $\mathsf T$, has the same derivative by \eqref{eq:ensemble}, namely
$2\omega\,\re\Lambda(u,v)=2\omega\,\Lambda(u,v)>2C'\omega$.

\emph{Step 3: the lower bound for products.} Let $H=A_0\otimes B_0$ with $\omega>0$, acting on registers $\mathsf A_1$ and
$\mathsf B_1$, and let $C'$, $u$ and $v$ be as in Step~2. Let $x_+$, $x_-$ be
unit eigenvectors of $A_0$ for its largest and smallest eigenvalue, and $y_+$, $y_-$ those of $B_0$.
In the notation
\eqref{eq:centred} the matrix $A_0'$ maps $x_\pm$ to $\pm x_\pm$. It therefore maps the span of $x_+$ and $x_-$ into itself, and in
the basis $\ket0=(x_++x_-)/\sqrt2$, $\ket1=(x_+-x_-)/\sqrt2$ of this span it acts as $\sigma_x$. In the same way $B_0'$ acts as
$\sigma_x$ on the span of $y_+$ and $y_-$.

We regard the two spans as qubits and form the vector $\Psi$ of Proposition~\ref{prop:flags} with them, a unit vector of
$(\mathsf A_1\otimes\mathsf E)\otimes(\mathsf B_1\otimes\mathsf F)\otimes\mathsf T$. The vectors $e^{-itA_0'\otimes B_0'}\Psi$ stay
in the tensor product of the two qubits with $\mathsf E\otimes\mathsf F\otimes\mathsf T$, where they are the evolution of $\Psi$
under $\sigma_x\otimes\sigma_x$. Their marginals on Alice's side and on Bob's side are supported in the tensor products of the
qubits with $\mathsf E$ and with $\mathsf F$. An entropy does not depend on whether a marginal is regarded as an operator on
a subspace that contains its support or on the whole register.

Therefore, by Lemma~\ref{lem:functional}(i) and \eqref{eq:flags} for the coefficients $1$ and $0$,
\[
\mathcal D_\Psi(A_0'\otimes B_0')=2\,\re\Lambda(u,v)=2\Lambda(u,v),
\]
where the last equality holds because $\Lambda(u,v)$ is real.

By Lemma~\ref{lem:functional}(i)
and~(iii), the derivative at $t=0$ of $I(\mathsf R;\mathsf B)$ along $e^{-itH}\Psi$, with $\mathsf R=\mathsf T$, is
\[
\mathcal D_\Psi(H)=\omega\,\mathcal D_\Psi(A_0'\otimes B_0')=2\omega\,\Lambda(u,v)>2C'\omega .
\]
The ensemble of Proposition~\ref{prop:ensemble} formed from $\Psi$ has the same derivative by \eqref{eq:ensemble}.

In Steps~2 and~3 the supremum exceeds $2C'\omega$ for every $C'<C$, so it is at least $2C\omega$.
\end{proof}

For a product of two Hermitian unitaries that are not multiples of the identity, the bound of Corollary~\ref{cor:rate} improves when the expectation of $H$ is known.

\begin{corollary}\label{cor:rate-overlap}
Let $H=P_0\otimes Q_0$ with Hermitian unitary operators $P_0$ on $\mathsf A$ and $Q_0$ on $\mathsf B$, and let $\rho$ be a state
of $\mathsf A\otimes\mathsf B\otimes\mathsf R$. Along the evolution $e^{-itH}\rho\,e^{itH}$,
\begin{equation}\label{eq:rate-overlap}
\Bigl|\frac{d}{dt}I(\mathsf R;\mathsf B)_t\Bigr|\le2C\sqrt{1-(\tr\rho H)^2}\qquad\text{for every }t .
\end{equation}
\end{corollary}

\begin{proof}
The proof uses Theorem~\ref{thm:log}(c), which is proved in Section~\ref{sec:overlap}.

\emph{Step 1: a pure state at time zero suffices.} Let $\mathsf A'$ be a register and $\Psi$ a unit vector of
$(\mathsf A\otimes\mathsf A')\otimes\mathsf B\otimes\mathsf R$ whose marginal on $\mathsf A\otimes\mathsf B\otimes\mathsf R$ is
$\rho$. The operator $H$ acts on $\mathsf A\otimes\mathsf B$. The marginal of $e^{-itH}\Psi$ on $\mathsf B\otimes\mathsf R$ is
therefore the marginal of $e^{-itH}\rho\,e^{itH}$, so $I(\mathsf R;\mathsf B)_t$ is the same for both, and
$\ip{\Psi}{H\Psi}=\tr\rho H$.

With $\mathsf A\otimes\mathsf A'$ in the role of $\mathsf A$ and $P_0\otimes I$ in the role of
$P_0$, the operator $H$ is again a product of two Hermitian unitaries, and by Proposition~\ref{prop:flow} the function
$t\mapsto I(\mathsf R;\mathsf B)_t$ is continuously differentiable.

Fix a time $t_0$. The vector $\Psi_{t_0}=e^{-it_0H}\Psi$ is a unit vector, its evolution is $t\mapsto\Psi_{t_0+t}$, and
\[
\ip{\Psi_{t_0}}{H\Psi_{t_0}}=\ip{\Psi}{e^{it_0H}He^{-it_0H}\Psi}=\ip{\Psi}{H\Psi},
\]
because $H$ commutes with $e^{-it_0H}$. It therefore suffices to prove \eqref{eq:rate-overlap} at $t=0$ for every unit vector
$\Psi$.

\emph{Step 2: the bound at time zero.} Put $u=\Psi$ and $v=H\Psi$. The operator $H$ is unitary, so $v$ is a unit vector, and
$\abs{\ip uv}=\abs{\ip{\Psi}{H\Psi}}=\abs{\tr\rho H}$.

By \eqref{eq:flow} and Theorem~\ref{thm:log}(c),
\[
\Bigl|\frac{d}{dt}I(\mathsf R;\mathsf B)_t\Big|_{t=0}\Bigr|\by{\eqref{eq:flow}}{=}2\abs{\Lambda(u,v)}
\le2C\sqrt{1-\abs{\ip uv}^2}=2C\sqrt{1-(\tr\rho H)^2}.\qedhere
\]
\end{proof}

\section{Two contractions and a scalar criterion}\label{sec:contractions}

Throughout this section $u$ and $v$ are unit vectors of $\mathsf E\otimes\mathsf F\otimes\mathsf T$ whose four marginals
$\rho^u_{\mathsf E}$, $\rho^v_{\mathsf E}$, $\rho^u_{\mathsf F}$, $\rho^v_{\mathsf F}$ are positive definite. An operator on
$\mathsf E$ or on $\mathsf F$ also denotes its tensor product with the identity of the other two factors, so that operators on
$\mathsf E$ commute with operators on $\mathsf F$.

\begin{proposition}\label{prop:reduction}
There are Hermitian operators $Z$ and $K$ on a finite-dimensional Hilbert space $\mathcal V$ and a unit vector $\psi$ of
$\mathcal V$ such that
\begin{equation}\label{eq:reduction}
\begin{gathered}
-I\le Z\pm K\le I,\qquad \norm Z<1,\qquad \ip{\psi}{Z\psi}=0,\\
\ip{\psi}{K\psi}=\re\ip uv,\qquad\ip{\psi}{\{\atanh Z,K\}\psi}=\re\Lambda(u,v).
\end{gathered}
\end{equation}
The space is an orthogonal direct sum $\mathcal V=\mathcal V_{\mathsf E}\oplus\mathcal V_{\mathsf F}$ of two subspaces. The
operator $Z$ maps each of them into itself, the operator $K$ maps each of them into the other, and the two components of
$\psi=\psi_{\mathsf E}\oplus\psi_{\mathsf F}$ satisfy
\begin{equation}\label{eq:reduction-blocks}
2\,\ip{\psi_{\mathsf E}}{K\psi_{\mathsf F}}=\ip uv .
\end{equation}
\end{proposition}

\begin{proof}
For $\mathsf D\in\{\mathsf E,\mathsf F\}$ let $\mathfrak S_{\mathsf D}$ be the space of all operators on $\mathsf D$ with the
Hilbert--Schmidt inner product $\ip XY=\tr X^*Y$ and norm $\norm X_2$.

\emph{Step 1: the operators $\Theta$ and $Z$.} Define linear maps $s_{\mathsf E}$ on $\mathfrak S_{\mathsf E}$ and $s_{\mathsf F}$ on
$\mathfrak S_{\mathsf F}$ by
\[
s_{\mathsf E}X=\tfrac12\bigl(X\ln\rho^u_{\mathsf E}-(\ln\rho^v_{\mathsf E})X\bigr),\qquad
s_{\mathsf F}Y=\tfrac12\bigl(Y\ln\rho^v_{\mathsf F}-(\ln\rho^u_{\mathsf F})Y\bigr).
\]
Left multiplication and right multiplication by Hermitian matrices are commuting self-adjoint maps of a Hilbert--Schmidt space, so
$s_{\mathsf E}$ and $s_{\mathsf F}$ are self-adjoint, and for real $\theta$
\begin{equation}\label{eq:exp-s}
e^{\theta s_{\mathsf E}}X=(\rho^v_{\mathsf E})^{-\theta/2}\,X\,(\rho^u_{\mathsf E})^{\theta/2},\qquad
e^{\theta s_{\mathsf F}}Y=(\rho^u_{\mathsf F})^{-\theta/2}\,Y\,(\rho^v_{\mathsf F})^{\theta/2}.
\end{equation}

Put $\mathcal V=\mathfrak S_{\mathsf E}\oplus\mathfrak S_{\mathsf F}$, let $\Theta=s_{\mathsf E}\oplus s_{\mathsf F}$ on
$\mathcal V$, and put $Z=\tanh\Theta$. The space $\mathcal V$ is finite dimensional and $\Theta$ is self-adjoint, so $\norm Z<1$
and $\atanh Z=\Theta$.

\emph{Step 2: a sesquilinear form.} For $X\in\mathfrak S_{\mathsf E}$ and $Y\in\mathfrak S_{\mathsf F}$ put
\[
\beta(X,Y)=\Bigl\langle u,\ (\rho^u_{\mathsf E})^{-1/4}X^*(\rho^v_{\mathsf E})^{-1/4}\;
(\rho^u_{\mathsf F})^{-1/4}Y(\rho^v_{\mathsf F})^{-1/4}\,v\Bigr\rangle .
\]
The form $\beta$ is conjugate linear in $X$ and linear in $Y$. Let $\Xi\colon\mathfrak S_{\mathsf F}\to\mathfrak S_{\mathsf E}$ be the
linear map with $\ip{X}{\Xi Y}=\beta(X,Y)$ for all $X$ and $Y$.

\emph{Step 3: $\norm{e^{s_{\mathsf E}/2}\,\Xi\,e^{s_{\mathsf F}/2}}\le1$ and
$\norm{e^{-s_{\mathsf E}/2}\,\Xi\,e^{-s_{\mathsf F}/2}}\le1$.} By \eqref{eq:exp-s} with $\theta=\tfrac12$,
\[
(\rho^u_{\mathsf E})^{-1/4}\bigl(e^{s_{\mathsf E}/2}X\bigr)^*(\rho^v_{\mathsf E})^{-1/4}=X^*(\rho^v_{\mathsf E})^{-1/2},\qquad
(\rho^u_{\mathsf F})^{-1/4}\bigl(e^{s_{\mathsf F}/2}Y\bigr)(\rho^v_{\mathsf F})^{-1/4}=(\rho^u_{\mathsf F})^{-1/2}Y .
\]
The map $e^{s_{\mathsf E}/2}$ is self-adjoint, and operators on $\mathsf E$ commute with operators on $\mathsf F$. With the
Cauchy--Schwarz inequality this gives
\begin{align*}
\bigl|\ip{X}{e^{s_{\mathsf E}/2}\,\Xi\,e^{s_{\mathsf F}/2}Y}\bigr|
&=\bigl|\beta\bigl(e^{s_{\mathsf E}/2}X,\,e^{s_{\mathsf F}/2}Y\bigr)\bigr|
=\Bigl|\Bigl\langle Y^*(\rho^u_{\mathsf F})^{-1/2}u,\ X^*(\rho^v_{\mathsf E})^{-1/2}v\Bigr\rangle\Bigr|\\
&\le\bigl\lVert Y^*(\rho^u_{\mathsf F})^{-1/2}u\bigr\rVert\,\bigl\lVert X^*(\rho^v_{\mathsf E})^{-1/2}v\bigr\rVert .
\end{align*}

For an operator $X'$ on $\mathsf D$ one has
\[
\norm{X'v}^2=\tr X'\rho^v_{\mathsf D}X'^*,\qquad\norm{X'u}^2=\tr X'\rho^u_{\mathsf D}X'^* .
\]
With $X'=X^*(\rho^v_{\mathsf E})^{-1/2}$ and with $X'=Y^*(\rho^u_{\mathsf F})^{-1/2}$ this shows that the two norms in the last
line are the Hilbert--Schmidt norms of $X$ and of $Y$:
\[
\bigl\lVert X^*(\rho^v_{\mathsf E})^{-1/2}v\bigr\rVert^2=\tr X^*X=\norm X_2^2,\qquad
\bigl\lVert Y^*(\rho^u_{\mathsf F})^{-1/2}u\bigr\rVert^2=\tr Y^*Y=\norm Y_2^2 .
\]
This proves the first bound.

For the second, \eqref{eq:exp-s} with $\theta=-\tfrac12$ gives
\[
(\rho^u_{\mathsf E})^{-1/4}\bigl(e^{-s_{\mathsf E}/2}X\bigr)^*(\rho^v_{\mathsf E})^{-1/4}=(\rho^u_{\mathsf E})^{-1/2}X^*,\qquad
(\rho^u_{\mathsf F})^{-1/4}\bigl(e^{-s_{\mathsf F}/2}Y\bigr)(\rho^v_{\mathsf F})^{-1/4}=Y(\rho^v_{\mathsf F})^{-1/2},
\]
and the same argument applies:
\[
\bigl|\ip{X}{e^{-s_{\mathsf E}/2}\,\Xi\,e^{-s_{\mathsf F}/2}Y}\bigr|
=\Bigl|\Bigl\langle X(\rho^u_{\mathsf E})^{-1/2}u,\ Y(\rho^v_{\mathsf F})^{-1/2}v\Bigr\rangle\Bigr|
\le\norm X_2\,\norm Y_2 .
\]

\emph{Step 4: the operator $K$.} On $\mathcal V$ put
\[
\widehat\Xi=\begin{pmatrix}0&\Xi\\ \Xi^*&0\end{pmatrix},\qquad K=(\cosh\Theta)^{-1/2}\,\widehat\Xi\,(\cosh\Theta)^{-1/2}.
\]
A Hermitian block matrix with zero diagonal blocks and off-diagonal blocks $X'$ and $X'^*$ has norm $\norm{X'}$. By Step~3 the Hermitian operators
$e^{\Theta/2}\,\widehat\Xi\,e^{\Theta/2}$ and $e^{-\Theta/2}\,\widehat\Xi\,e^{-\Theta/2}$ therefore have norm at most one, which says
\[
-e^{-\Theta}\le\widehat\Xi\le e^{-\Theta},\qquad -e^{\Theta}\le\widehat\Xi\le e^{\Theta}.
\]
Conjugation by $(\cosh\Theta)^{-1/2}$, together with $e^{\mp\Theta}/\cosh\Theta=I\mp\tanh\Theta=I\mp Z$, turns these four inequalities into
\[
-(I-Z)\le K\le I-Z,\qquad -(I+Z)\le K\le I+Z,
\]
which is $-I\le Z\pm K\le I$.

\emph{Step 5: the vector $\psi$.} Put
\[
\zeta_{\mathsf E}=(\rho^v_{\mathsf E})^{1/4}(\rho^u_{\mathsf E})^{1/4}\in\mathfrak S_{\mathsf E},\qquad
\zeta_{\mathsf F}=(\rho^u_{\mathsf F})^{1/4}(\rho^v_{\mathsf F})^{1/4}\in\mathfrak S_{\mathsf F},\qquad
\psi=\tfrac1{\sqrt2}(\cosh\Theta)^{1/2}\bigl(\zeta_{\mathsf E}\oplus\zeta_{\mathsf F}\bigr).
\]
By \eqref{eq:exp-s} with $\theta=\pm1$,
\[
\ip{\zeta_{\mathsf E}}{e^{\pm s_{\mathsf E}}\zeta_{\mathsf E}}
=\tr\Bigl[(\rho^u_{\mathsf E})^{1/4}(\rho^v_{\mathsf E})^{1/4}\,(\rho^v_{\mathsf E})^{\mp1/2}(\rho^v_{\mathsf E})^{1/4}
(\rho^u_{\mathsf E})^{1/4}(\rho^u_{\mathsf E})^{\pm1/2}\Bigr],
\]
which is $\tr\rho^u_{\mathsf E}=1$ for the upper sign and $\tr\rho^v_{\mathsf E}=1$ for the lower sign. The same computation on
$\mathsf F$ gives $\ip{\zeta_{\mathsf F}}{e^{\pm s_{\mathsf F}}\zeta_{\mathsf F}}=1$. Hence, for $\mathsf D\in\{\mathsf E,\mathsf F\}$,
\begin{equation}\label{eq:b-forms}
\ip{\zeta_{\mathsf D}}{\cosh(s_{\mathsf D})\,\zeta_{\mathsf D}}=1,\qquad \ip{\zeta_{\mathsf D}}{\sinh(s_{\mathsf D})\,\zeta_{\mathsf D}}=0 .
\end{equation}
Since $\Theta$ commutes with $\cosh\Theta$, the first identity gives $\norm\psi^2=\tfrac12(1+1)=1$, and the second gives
\[
\ip{\psi}{Z\psi}=\tfrac12\ip{\zeta_{\mathsf E}\oplus\zeta_{\mathsf F}}{\sinh(\Theta)\,(\zeta_{\mathsf E}\oplus\zeta_{\mathsf F})}=0 .
\]

\emph{Step 6: the two expectations of $K$.} The definitions of $\zeta_{\mathsf E}$ and $\zeta_{\mathsf F}$ give
\[
(\rho^u_{\mathsf E})^{-1/4}\,\zeta_{\mathsf E}^*\,(\rho^v_{\mathsf E})^{-1/4}=I,\qquad
(\rho^u_{\mathsf F})^{-1/4}\,\zeta_{\mathsf F}\,(\rho^v_{\mathsf F})^{-1/4}=I,
\]
so $\beta(\zeta_{\mathsf E},\zeta_{\mathsf F})=\ip uv$ and
\[
\ip{\psi}{K\psi}=\tfrac12\ip{\zeta_{\mathsf E}\oplus\zeta_{\mathsf F}}{\widehat\Xi\,(\zeta_{\mathsf E}\oplus\zeta_{\mathsf F})}
=\re\ip{\zeta_{\mathsf E}}{\Xi \zeta_{\mathsf F}}=\re\beta(\zeta_{\mathsf E},\zeta_{\mathsf F})=\re\ip uv .
\]
Next,
\[
s_{\mathsf E}\zeta_{\mathsf E}=\tfrac12(\rho^v_{\mathsf E})^{1/4}\bigl(\ln\rho^u_{\mathsf E}-\ln\rho^v_{\mathsf E}\bigr)(\rho^u_{\mathsf E})^{1/4}
=\tfrac12(\rho^v_{\mathsf E})^{1/4}L_{\mathsf E}(\rho^u_{\mathsf E})^{1/4},\qquad
s_{\mathsf F}\zeta_{\mathsf F}=-\tfrac12(\rho^u_{\mathsf F})^{1/4}L_{\mathsf F}(\rho^v_{\mathsf F})^{1/4},
\]
and therefore
\begin{equation}\label{eq:beta-L}
\beta(s_{\mathsf E}\zeta_{\mathsf E},\zeta_{\mathsf F})=\tfrac12\ip{u}{L_{\mathsf E}v},\qquad
\beta(\zeta_{\mathsf E},s_{\mathsf F}\zeta_{\mathsf F})=-\tfrac12\ip{u}{L_{\mathsf F}v}.
\end{equation}

Write $y=\zeta_{\mathsf E}\oplus\zeta_{\mathsf F}$. Since $\Theta$ commutes with $\cosh\Theta$ and $\widehat\Xi$ is Hermitian,
\begin{align*}
\ip{\psi}{\{\atanh Z,K\}\psi}
&=\tfrac12\bigl(\ip{\Theta y}{\widehat\Xi y}+\ip{y}{\widehat\Xi\,\Theta y}\bigr)=\re\ip{\Theta y}{\widehat\Xi y}\\
&=\re\bigl(\ip{s_{\mathsf E}\zeta_{\mathsf E}}{\Xi \zeta_{\mathsf F}}+\ip{s_{\mathsf F}\zeta_{\mathsf F}}{\Xi^*\zeta_{\mathsf E}}\bigr)
=\re\bigl(\beta(s_{\mathsf E}\zeta_{\mathsf E},\zeta_{\mathsf F})+\beta(\zeta_{\mathsf E},s_{\mathsf F}\zeta_{\mathsf F})\bigr)\\
&\by{\eqref{eq:beta-L}}{=}\tfrac12\re\ip{u}{(L_{\mathsf E}-L_{\mathsf F})v}=\re\Lambda(u,v).
\end{align*}
In the second line we used $\ip{s_{\mathsf F}\zeta_{\mathsf F}}{\Xi^*\zeta_{\mathsf E}}=\overline{\beta(\zeta_{\mathsf E},s_{\mathsf F}\zeta_{\mathsf F})}$.

\emph{Step 7: the two summands.} Put $\mathcal V_{\mathsf E}=\mathfrak S_{\mathsf E}$ and
$\mathcal V_{\mathsf F}=\mathfrak S_{\mathsf F}$. The operators $\Theta$, $Z=\tanh\Theta$ and $\cosh\Theta$ map each of the two
summands of $\mathcal V$ into itself. The operator $\widehat\Xi$ maps each summand into the other, and so does $K$.

The
components of $\psi$ are $\psi_{\mathsf D}=2^{-1/2}(\cosh s_{\mathsf D})^{1/2}\zeta_{\mathsf D}$, and with Step~6,
\[
\ip{\psi_{\mathsf E}}{K\psi_{\mathsf F}}=\tfrac12\,\ip{\zeta_{\mathsf E}}{\Xi\zeta_{\mathsf F}}
=\tfrac12\,\beta(\zeta_{\mathsf E},\zeta_{\mathsf F})=\tfrac12\,\ip uv .\qedhere
\]
\end{proof}

A bound for the anticommutator in \eqref{eq:reduction} follows from an inequality for one probability measure (Proposition~\ref{prop:criterion} below).

For a probability measure $\mu$ on $[-1,1]$ and real $r$ write
\begin{equation}\label{eq:W}
W(r)=\int\frac{d\mu(x)}{1+irx},\qquad\re W(r)=\int\frac{d\mu(x)}{1+r^2x^2},\qquad\im W(r)=-\int\frac{rx\,d\mu(x)}{1+r^2x^2}.
\end{equation}

The computation behind the proposition is isolated in Lemma~\ref{lem:cost}, because Section~\ref{sec:sharp} uses it a second
time, in the opposite direction. In the lemma, two vectors $f_\pm$ and a number $\mathrm m(s,g)$ are formed from a real number $s$ and a
vector $g$. In the proof of Proposition~\ref{prop:criterion} the numbers $s$ are the eigenvalues of $\atanh Z$: the identity
\eqref{eq:kernel} then produces the anticommutator, and the smallest value \eqref{eq:mincost2} of $\mathrm m(s,g)$ produces the
bound.

\begin{lemma}\label{lem:cost}
Let $\mathcal K$ be a real Hilbert space, of finite or infinite dimension. Let $A$ and $B$ be bounded self-adjoint operators on
$\mathcal K$ with $A^2+B^2=I$ and
$AB+BA=0$, let $e\in\mathcal K$ be a unit vector, and let $Q$ be an orthogonal operator on $\mathcal K$ with
\begin{equation}\label{eq:tau}
Q^2=I,\qquad Qe=e,\qquad QA=-AQ,\qquad QB=BQ.
\end{equation}

Let $\mu$ be the spectral measure of $-B$ at $e$, that is, the probability measure on $[-1,1]$ with
$\ip{e}{\varphi(-B)e}=\int\varphi\,d\mu$ for every continuous function $\varphi$. Put $J_\pm=A\pm B$. For real $s$, a number $d>0$
and a vector $g\in\mathcal K$ with $\ip ge=d$ define
\begin{equation}\label{eq:f-pm}
f_\pm=\frac1{\sqrt2}\Bigl(g\pm\frac sd\,e\Bigr),\qquad
\mathrm m(s,g)=\ip{f_+}{(I+\tanh s\,J_+)f_+}+\ip{f_-}{(I+\tanh s\,J_-)f_-}.
\end{equation}
We call $\mathrm m(s,g)$ the \emph{cost} of $g$ at $s$.

\textup{(i)} The operators $J_\pm$ are self-adjoint with $J_\pm^2=I$. If $f_\pm'$ are formed in the same way from a real number $s'$
and a vector $g'$ with $\ip{g'}e=d$, then
\begin{equation}\label{eq:kernel}
\ip{f_+}{f_+'}-\ip{f_-}{f_-'}=s+s' .
\end{equation}
Moreover, with $z=\tanh s$,
\begin{equation}\label{eq:cost}
\mathrm m(s,g)=\ip{g}{(I+zA)g}+\frac{2sz}{d}\ip{g}{Be}+\frac{s^2}{d^2}.
\end{equation}

\textup{(ii)} For fixed $s$ and $d$ the function $g\mapsto\mathrm m(s,g)$ attains its minimum on the hyperplane $\ip ge=d$, and with
$W$ of \eqref{eq:W} formed from $\mu$,
\begin{equation}\label{eq:mincost2}
\min_g\mathrm m(s,g)=\frac{d^2}{\re W(\sinh s)}\,\Bigl|\frac{s}{d^2}\,W(\sinh s)+i\sech s\Bigr|^2 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the first two assertions of \textup{(i)}.} The operators $J_\pm$ are sums of self-adjoint operators, and
$J_\pm^2=A^2+B^2\pm(AB+BA)=I$. The left side of \eqref{eq:kernel} is
\[
\frac12\Bigl(\frac{s'}d\ip ge+\frac sd\ip e{g'}\Bigr)-\frac12\Bigl(-\frac{s'}d\ip ge-\frac sd\ip e{g'}\Bigr)=s+s' .
\]

\emph{Step 2: the support of $\mu$ and the formula \eqref{eq:cost}.} From $A^2\le I$ and $B^2\le I$ we get $\norm A\le1$ and
$\norm B\le1$. The spectral theorem for bounded self-adjoint operators provides the continuous functions of $-B$ and the measure
$\mu$, in finite and in infinite dimension, and $\mu$ is carried by $[-1,1]$.

If an operator $X$ satisfies $QXQ=-X$, then by \eqref{eq:tau}
\begin{equation}\label{eq:odd}
\ip e{Xe}=\ip{Qe}{XQe}=\ip e{QXQe}=-\ip e{Xe},\qquad\text{hence}\qquad\ip e{Xe}=0 .
\end{equation}
In particular $\ip e{Ae}=0$.

Since $e$ is a unit vector and $A$, $B$ are self-adjoint, the vectors $f_\pm$ of
\eqref{eq:f-pm} satisfy
\begin{align*}
\norm{f_+}^2+\norm{f_-}^2&=\norm g^2+\frac{s^2}{d^2},\\
\ip{f_+}{Af_+}+\ip{f_-}{Af_-}&=\ip g{Ag}+\frac{s^2}{d^2}\ip e{Ae}=\ip g{Ag},\\
\ip{f_+}{Bf_+}-\ip{f_-}{Bf_-}&=\frac{2s}{d}\ip g{Be}.
\end{align*}
Since $J_\pm=A\pm B$, the number $\mathrm m(s,g)$ is the first line plus $z=\tanh s$ times the sum of the second and the third.
This is \eqref{eq:cost}.

\emph{Step 3: the smallest cost.} Since $\norm{zA}\le\abs z<1$, we have $I+zA\ge(1-\abs z)I$, so the operator $I+zA$ is positive
definite and has a bounded inverse. Let $R_s$ be its inverse and put
$\gamma=(sz/d)\,Be$.
By \eqref{eq:cost},
\[
\mathrm m(s,g)=\ip{g}{R_s^{-1}g}+2\ip g\gamma+\frac{s^2}{d^2}.
\]

Since $R_s$ is positive definite, $\ip e{R_se}>0$, so there is exactly one real number $\ell$ for which
$g_*=R_s(\ell\,e-\gamma)$ satisfies $\ip{g_*}e=d$.

If $\ip ge=d$ and $h=g-g_*$, then $\ip he=0$ and
$R_s^{-1}g_*+\gamma=\ell\,e$, so
\[
\mathrm m(s,g)=\mathrm m(s,g_*)+2\ip h{R_s^{-1}g_*+\gamma}+\ip h{R_s^{-1}h}=\mathrm m(s,g_*)+\ip h{(I+zA)h}.
\]
The last term is positive unless $h=0$. Hence $g_*$ is the unique minimizer on the hyperplane $\ip ge=d$.

With $g=g_*$, the
constraint and the value at the minimizer are
\[
\ell\,\ip e{R_se}=d+\ip e{R_s\gamma},\qquad
\ip{g}{R_s^{-1}g}+2\ip g\gamma=\ell^2\ip e{R_se}-\ip{\gamma}{R_s\gamma}.
\]
Therefore
\begin{equation}\label{eq:mincost}
\min_g\mathrm m(s,g)=\frac{\bigl(d+\frac{sz}{d}\ip e{R_sBe}\bigr)^2}{\ip e{R_se}}
+\frac{s^2}{d^2}\Bigl(1-z^2\ip{Be}{R_sBe}\Bigr).
\end{equation}

\emph{Step 4: the three averages.} We have $R_s=(I-zA)(I-z^2A^2)^{-1}$, and $A^2=I-B^2$ gives
\[
(I-z^2A^2)^{-1}=\bigl(\sech^2s\,(I+\sinh^2s\,B^2)\bigr)^{-1}=\cosh^2s\,(I+\sinh^2s\,B^2)^{-1}=:G_s .
\]

The operator $G_s$ is a function of $B^2$ and commutes with $Q$. The operators $AG_s$, $AG_sB$ and $BAG_sB$ change sign
under conjugation by $Q$. By \eqref{eq:odd} their expectations at $e$ vanish, and so
\[
\ip e{R_se}=\ip e{G_se},\qquad\ip e{R_sBe}=\ip e{G_sBe},\qquad\ip{Be}{R_sBe}=\ip e{BG_sBe}.
\]
These are integrals against the spectral measure $\mu$ of $-B$. With the notation \eqref{eq:W} at $r=\sinh s$,
\begin{align*}
\ip e{R_se}&=\cosh^2s\int\frac{d\mu(x)}{1+x^2\sinh^2s}=\cosh^2s\;\re W(\sinh s),\\
z\,\ip e{R_sBe}&=-\cosh s\int\frac{x\sinh s\,d\mu(x)}{1+x^2\sinh^2s}=\cosh s\;\im W(\sinh s),\\
1-z^2\ip{Be}{R_sBe}&=\int\Bigl(1-\frac{x^2\sinh^2s}{1+x^2\sinh^2s}\Bigr)d\mu(x)=\re W(\sinh s).
\end{align*}

Write $W=W(\sinh s)$. Inserting the three averages in \eqref{eq:mincost}, we get
\[
\min_g\mathrm m(s,g)=\frac{\bigl(d\,\sech s+\frac{s}{d}\,\im W\bigr)^2}{\re W}+\frac{s^2}{d^2}\,\re W .
\]
This is \eqref{eq:mincost2}, because the real and imaginary parts of $\frac{s}{d^2}W+i\sech s$ are
\[
\frac{s}{d^2}\,\re W\qquad\text{and}\qquad\sech s+\frac{s}{d^2}\,\im W .\qedhere
\]
\end{proof}

Every probability measure on $[-1,1]$ occurs in Lemma~\ref{lem:cost}.

\begin{lemma}\label{lem:model}
Let $\mu$ be a probability measure on $[-1,1]$. Let $\mathcal K$ be the real Hilbert space of square-integrable real functions of
$(x,\epsilon)\in[-1,1]\times\{1,-1\}$, where $x$ has law $\mu$ and $\epsilon$ is an independent fair sign. Let $e=\mathbf 1$ be the
constant function $1$, and define
\[
(Af)(x,\epsilon)=\epsilon\sqrt{1-x^2}\,f(x,\epsilon),\qquad (Bf)(x,\epsilon)=-x\,f(x,-\epsilon),\qquad(Qf)(x,\epsilon)=f(x,-\epsilon).
\]
Then $\mathcal K$, $A$, $B$, $e$ and $Q$ satisfy the hypotheses of Lemma~\ref{lem:cost}, and the spectral measure of $-B$ at $e$
is $\mu$.
\end{lemma}

\begin{proof}
The function $e$ is a unit vector, because $\mu$ is a probability measure. The operators $A$ and $B$ are bounded and
self-adjoint, $A^2$ is multiplication by $1-x^2$, and $B^2$ is multiplication by $x^2$. Also
\[
(ABf)(x,\epsilon)=-\epsilon x\sqrt{1-x^2}\,f(x,-\epsilon)=-(BAf)(x,\epsilon).
\]
Hence $A^2+B^2=I$ and $AB+BA=0$.

The operator $Q$ is orthogonal and satisfies \eqref{eq:tau}. On functions of $x$ alone $-B$
acts as multiplication by $x$, so $\ip{\mathbf 1}{(-B)^k\mathbf 1}=\int x^k\,d\mu$ for every $k\ge0$, and the spectral measure of
$-B$ at $\mathbf 1$ is $\mu$.
\end{proof}

The order relations $-I\le Z\pm K\le I$ of \eqref{eq:reduction} are used in the form of four positive operators.

\begin{lemma}\label{lem:four-positive}
Let $Z$ and $K$ be Hermitian operators on a finite-dimensional Hilbert space $\mathcal V$ with $-I\le Z\pm K\le I$. Let $J$ be a
bounded self-adjoint operator on a complex Hilbert space, of finite or infinite dimension, with $J^2=I$. Then, for each of the two
signs,
\begin{equation}\label{eq:four}
I\otimes I+Z\otimes J\pm K\otimes I\ge0 .
\end{equation}
\end{lemma}

\begin{proof}
The operators $\tfrac12(I+J)$ and $\tfrac12(I-J)$ are orthogonal projections with sum $I$, and $J$ acts as $1$ on the range of
the first and as $-1$ on the range of the second. On the tensor product of $\mathcal V$ with the first range the operator in
\eqref{eq:four} acts as $(I+Z\pm K)\otimes I$, and on the tensor product with the second as $(I-Z\pm K)\otimes I$. Both are positive semidefinite, because $-I\le Z\pm K\le I$.
\end{proof}

Let $Z$ and $K$ be Hermitian operators with $\norm Z<1$, and let $\atanh Z=\sum_ks_kP_k$ be the spectral decomposition, with
eigenvalues $s_k$ and spectral projections $P_k$. Then $\{\atanh Z,K\}=\sum_{k,l}(s_k+s_l)P_kKP_l$, so the anticommutator
multiplies each block $P_kKP_l$ of $K$ by the number $s_k+s_l$.

A map of this kind, the entrywise product with a fixed matrix, is
called a Schur multiplier.

A Schur multiplier has norm at most one on all matrices exactly when the entries of its matrix are inner products
$\ip{\xi_k}{\xi'_l}$ of vectors of the unit ball of a Hilbert space. Pisier traces this criterion to Grothendieck and to later
rediscoveries, among them those by Gilbert and by Haagerup; Grothendieck's form has extra factors $2$ in the constants, and these
factors were removed later~\cite[Proposition~3.3 of the arXiv version, and the remark after it]{Pis12}. Davidson and Donsig
state the criterion together with the equivalent form of the multiplier as a compression
$X\mapsto V_2^*(X\otimes I)V_1$ with contractions $V_1$ and $V_2$~\cite[Theorem~1.1 of the
arXiv version]{DD07}.

Here the matrix $(s_k+s_l)$ is a difference of two matrices of inner products by \eqref{eq:kernel}, and the hypothesis on $K$ is
the pair of order relations $-I\le Z\pm K\le I$ in place of a bound for the norm of $K$. In place of the criterion we therefore
compress the inequalities \eqref{eq:four} of Lemma~\ref{lem:four-positive} with the maps
$y\mapsto\sum_kP_ky\otimes f_\pm(s_k)$, where the $f_\pm(s_k)$ are the vectors \eqref{eq:f-pm} at the eigenvalues $s_k$. Maps of
this form are the device by which a Schur multiplier is written as a compression.

\begin{proposition}\label{prop:criterion}
Let $\mu$ be a probability measure on $[-1,1]$ and let $C_0>0$. Suppose that
\begin{equation}\label{eq:scalar}
\Bigl|\frac{s}{C_0}\,W(\sinh s)+i\sech s\Bigr|^2\le\re W(\sinh s)\qquad\text{for every real }s .
\end{equation}
Then $\norm{\{\atanh Z,K\}}\le C_0$ for all Hermitian operators $Z$ and $K$ on a finite-dimensional Hilbert space with
$-I\le Z\pm K\le I$ and $\norm Z<1$.
\end{proposition}

\begin{proof}
\emph{Step 1: vectors of cost at most $C_0$.} Let $\mathcal K$, $A$, $B$, $e$ and $Q$ be the model of Lemma~\ref{lem:model} for
the measure $\mu$. Apply Lemma~\ref{lem:cost}(ii) with $d=\sqrt{C_0}$. By \eqref{eq:mincost2}
and \eqref{eq:scalar}, the smallest cost at every real $s$ is at most $C_0$. For every real $s$ we fix the minimizer
$g_s$ and the two vectors $f_\pm(s)$ formed from $s$ and $g_s$ as in \eqref{eq:f-pm}, so that
\begin{equation}\label{eq:cost-bound}
\ip{f_+(s)}{(I+\tanh s\,J_+)f_+(s)}+\ip{f_-(s)}{(I+\tanh s\,J_-)f_-(s)}=\mathrm m(s,g_s)\le C_0 .
\end{equation}

\emph{Step 2: compression.} Let $Z$ and $K$ be as in the statement, acting on a space $\mathcal V$, and let $\mathcal K_{\Cx}$ be
the complexification of $\mathcal K$. By Lemma~\ref{lem:cost}(i) the operators $J_\pm$ are self-adjoint on $\mathcal K_{\Cx}$
with $J_\pm^2=I$, so Lemma~\ref{lem:four-positive} applies to $J=J_+$ and to $J=J_-$, with both signs.

Let
$\atanh Z=\sum_k s_kP_k$ be the spectral decomposition, with distinct real $s_k$ and orthogonal
projections $P_k$ of sum $I$. Define $V_\pm\colon\mathcal V\to\mathcal V\otimes\mathcal K_{\Cx}$ by
\[
V_\pm y=\sum_kP_ky\otimes f_\pm(s_k).
\]
Since $Z=\sum_k\tanh(s_k)P_k$ and $P_kP_l=0$ for $k\ne l$,
\begin{align*}
V_\pm^*\bigl(I\otimes I+Z\otimes J_\pm\bigr)V_\pm&=\sum_k\ip{f_\pm(s_k)}{(I+\tanh s_k\,J_\pm)f_\pm(s_k)}\,P_k,\\
V_\pm^*(K\otimes I)V_\pm&=\sum_{k,l}\ip{f_\pm(s_k)}{f_\pm(s_l)}\,P_kKP_l .
\end{align*}

The vectors $f_\pm(s_k)$ are real, so all the inner products are real. By \eqref{eq:kernel},
\[
V_+^*(K\otimes I)V_+-V_-^*(K\otimes I)V_-=\sum_{k,l}(s_k+s_l)P_kKP_l=\{\atanh Z,K\}.
\]

Compress the inequality \eqref{eq:four} for $J=J_+$ and the sign $-$ with $V_+$, compress the one for $J=J_-$ and the sign $+$
with $V_-$,
and add:
\[
0\le\sum_k\mathrm m(s_k,g_{s_k})\,P_k-\{\atanh Z,K\}\by{\eqref{eq:cost-bound}}{\le}C_0\,I-\{\atanh Z,K\}.
\]
With the sign $+$ for $J=J_+$ and the sign $-$ for $J=J_-$ the same computation gives
\[
0\le C_0\,I+\{\atanh Z,K\}.
\]
Hence $-C_0\,I\le\{\atanh Z,K\}\le C_0\,I$.
\end{proof}

\section{The extremal law}\label{sec:law}

The criterion of Proposition~\ref{prop:criterion} holds with $C_0=C$, and it holds with equality
(Proposition~\ref{prop:law}). With Proposition~\ref{prop:reduction} this gives Theorem~\ref{thm:log}(a), which is the first
assertion of Corollary~\ref{cor:upper}.

We call the probability measure $\mu$ of Lemma~\ref{lem:herglotz}, which satisfies
\eqref{eq:law}, the \emph{extremal law}, because for no $C_0<C$ does a probability measure satisfy \eqref{eq:scalar}
(Section~\ref{sec:sharp}).

\begin{proposition}\label{prop:law}
There is a probability measure $\mu$ on $[-1,1]$ whose transform $W$, defined in \eqref{eq:W}, satisfies
\begin{equation}\label{eq:law}
\Bigl|\frac{s}{C}\,W(\sinh s)+i\sech s\Bigr|^2=\re W(\sinh s)\qquad\text{for every real }s .
\end{equation}
\end{proposition}

\begin{corollary}\label{cor:upper}
Every pair of unit vectors $u,v$ of $\mathsf E\otimes\mathsf F\otimes\mathsf T$ satisfies $\abs{\Lambda(u,v)}\le C$. In the setting of
Lemma~\ref{lem:rotation},
\[
\Bigl|\frac{d}{d\alpha}I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)\Big|_{\alpha=0}\Bigr|\le4C\sqrt{p_0p_1}.
\]
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:law} the hypothesis \eqref{eq:scalar} of Proposition~\ref{prop:criterion} holds with $C_0=C$. Hence
$\norm{\{\atanh Z,K\}}\le C$ for all Hermitian $Z$, $K$ with $-I\le Z\pm K\le I$ and $\norm Z<1$.

Let $u,v$ have positive definite marginals on $\mathsf E$ and $\mathsf F$. Choose a real number $\tau_0$ such that
$e^{i\tau_0}\Lambda(u,v)$ is nonnegative, and put $v'=e^{i\tau_0}v$. The vector $v'$ has the marginals of $v$, so
\[
\Lambda(u,v')=e^{i\tau_0}\Lambda(u,v)=\abs{\Lambda(u,v)} .
\]

By Proposition~\ref{prop:reduction}, applied to $u$ and $v'$, there are $Z$, $K$ and a unit vector $\psi$ with
\[
\abs{\Lambda(u,v)}=\ip{\psi}{\{\atanh Z,K\}\psi}\le C .
\]

For general unit vectors $u$ and $v$, let $u_\delta$ and $v_\delta$ be the unit vectors of Lemma~\ref{lem:faithful},
which have positive definite marginals and satisfy $\Lambda(u_\delta,v_\delta)\to\Lambda(u,v)$ as $\delta\to0$. Hence $\abs{\Lambda(u,v)}\le C$ in general.
The second assertion follows from \eqref{eq:rotation}.
\end{proof}

The measure $\mu$ of Proposition~\ref{prop:law} is obtained from an explicit function $G$, defined in \eqref{eq:G} and \eqref{eq:G-ext}, on the strip $\abs{\re w}<\pi/2$, and
the identity \eqref{eq:law} expresses that $G$ has modulus one on the imaginary axis.

On the left edge of the strip the real
part of $\cos w\,G(w)$ is the constant $a$. The function $\mathcal L(w)=\cos w\,(1+G(w))+2w/C$ of \eqref{eq:L} therefore has
real part $a-\pi/C$ on that edge, which vanishes exactly for $C=\pi/a$ (Lemma~\ref{lem:L}). Equation~\eqref{eq:root} makes $G$
converge at the two ends of the strip (Lemma~\ref{lem:asymp}).

\subsection{The root}\label{sec:root}

For $b>0$ multiply the two sides of \eqref{eq:root} by $\sqrt{1+b^2}$ and call the results
\begin{equation}\label{eq:ell12}
\ell_1(b)=\int_0^{\pi/2}\ln\cot\frac\vartheta2\,\Bigl(\frac{1+b^2}{1+b^2\sin^2\vartheta}\Bigr)^{1/2}d\vartheta,\qquad
\ell_2(b)=\pi\int_0^{\pi/2}\Bigl(\frac{1+b^2}{b^2+\sin^2\vartheta}\Bigr)^{1/2}d\vartheta .
\end{equation}

\begin{lemma}\label{lem:root}
The function $\ell_1$ is strictly increasing and the function $\ell_2$ is strictly decreasing on $(0,\infty)$. Equation~\eqref{eq:root}, which reads $\ell_1(b)=\ell_2(b)$, has exactly one positive solution $b$, and $b>4$.
\end{lemma}

\begin{proof}
\emph{Step 1: monotonicity.} For $0<\vartheta<\pi/2$,
\[
\frac{1+b^2}{1+b^2\sin^2\vartheta}=1+\frac{\cos^2\vartheta}{b^{-2}+\sin^2\vartheta},\qquad
\frac{1+b^2}{b^2+\sin^2\vartheta}=1+\frac{\cos^2\vartheta}{b^2+\sin^2\vartheta}.
\]
The first expression increases strictly with $b$ and the second decreases strictly. Since $\ln\cot(\vartheta/2)>0$ on this interval,
$\ell_1$ is strictly increasing and $\ell_2$ is strictly decreasing. Both are finite and continuous, by dominated convergence on compact
sets of $b$.

\emph{Step 2: limits.} As $b\to\infty$ the first expression increases to $1/\sin^2\vartheta$. By monotone convergence $\ell_1(b)$
tends to $\int_0^{\pi/2}\ln\cot(\vartheta/2)\,d\vartheta/\sin\vartheta=\infty$, while $\ell_2(b)\to\pi^2/2$. As $b\to0$ the second
expression increases to $1/\sin^2\vartheta$, so $\ell_2(b)\to\infty$, while $\ell_1(b)$ stays bounded. Hence $\ell_1-\ell_2$ is
continuous and strictly increasing from $-\infty$ to $+\infty$, and it has exactly one zero.

\emph{Step 3: the root exceeds $4$.} By Lemma~\ref{lem:four} in Section~\ref{sec:rational}, $\ell_1(4)<\pi^2/2$. Since
$\ell_2(4)>\pi^2/2$ by Step~1 and Step~2, we get $\ell_1(4)<\ell_2(4)$, and the zero of $\ell_1-\ell_2$ lies above $4$.
\end{proof}

From here on $b$ is the root of Lemma~\ref{lem:root}, $a=\sqrt{1+b^2}$ and $C=\pi/a$. The one exception is
Lemma~\ref{lem:series}, which is stated for every positive number $b$.

\subsection{Two measures of equal mass}\label{sec:measures}

For $0<\vartheta<\pi/2$ put
\begin{equation}\label{eq:lambda-nu}
\lambda(\vartheta)=\frac{\sqrt{1+b^2\sin^2\vartheta}}{\cos\vartheta},\qquad \nu(\vartheta)=\sqrt{b^2+\sin^2\vartheta},
\end{equation}
and define two positive measures on $(0,\pi/2)$ by
\begin{equation}\label{eq:Pi}
d\Pi_1=\frac2\pi\,\frac{\ln\cot(\vartheta/2)}{\sqrt{1+b^2\sin^2\vartheta}}\,d\vartheta,\qquad d\Pi_2=\frac{2\,d\vartheta}{\nu(\vartheta)} .
\end{equation}

The function $\lambda$ increases from $1$ to $\infty$, and $b\le\nu\le a$. The total masses of $\Pi_1$ and $\Pi_2$ are $2/\pi$ times
the left side and $2/\pi$ times the right side of \eqref{eq:root}. Equation~\eqref{eq:root} therefore says that the two measures have
the same total mass $\norm{\Pi_1}=\norm{\Pi_2}$.

From $b\le\nu\le a$ and $\norm{\Pi_1}=\norm{\Pi_2}=\int_0^{\pi/2}2\,d\vartheta/\nu$,
\begin{equation}\label{eq:mass}
\frac\pi a\le\norm{\Pi_1}\le\frac\pi b .
\end{equation}

In integrals against $\Pi_1$ and $\Pi_2$ we write $\lambda$ and $\nu$ for $\lambda(\vartheta)$ and $\nu(\vartheta)$.

The function $\phi$ of \eqref{eq:phi} below, from which $G$ is formed in \eqref{eq:G}, is the sum of an integral against $\Pi_1$
and an integral against $\Pi_2$. On the boundary of the left half of the strip, $\phi$ reduces to integrals whose values are given in Lemma~\ref{lem:measures}. Parts \textup{(ii)} and \textup{(iii)} serve on the imaginary axis (Lemma~\ref{lem:axis}), and the first moments of
part~\textup{(i)} serve at the two ends of the strip and on its left edge (Lemmas~\ref{lem:asymp} and~\ref{lem:left}).

\begin{lemma}\label{lem:measures}
\textup{(i)} The first moments are
\begin{equation}\label{eq:moments}
\int\nu\,d\Pi_2=\pi,\qquad\int\lambda\,d\Pi_1=\frac\pi2 .
\end{equation}
\textup{(ii)} Let $r>0$, $\varrho=\sqrt{1+r^2}$ and $h=\sqrt{\abs{b^2-r^2}}$. Then
\begin{equation}\label{eq:int-nu}
\int\frac{\nu}{\nu^2-b^2+r^2}\,d\Pi_2=\frac{\pi}{r\varrho},
\end{equation}
and
\begin{equation}\label{eq:int-lambda}
\int\frac{\lambda}{\lambda^2+r^2}\,d\Pi_1=
\begin{cases}
\dfrac{\arsinh(h/\varrho)}{\varrho h}&\text{if }r<b,\\[2.5mm]
\dfrac1{a^2}&\text{if }r=b,\\[2.5mm]
\dfrac{\arccos(a/\varrho)}{\varrho h}&\text{if }r>b.
\end{cases}
\end{equation}
Formula \eqref{eq:int-lambda} holds for $r=0$ as well, where it reads $\int\lambda^{-1}\,d\Pi_1=\arsinh(b)/b$.

\textup{(iii)} For every $r>0$,
\begin{equation}\label{eq:compare}
\int\frac{d\Pi_1}{\lambda^2+r^2}<\frac{\norm{\Pi_1}}{1+r^2}<\int\frac{d\Pi_2}{\nu^2-b^2+r^2}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the integrals against $\Pi_2$.} The first equation of \eqref{eq:moments} is $\int_0^{\pi/2}2\,d\vartheta=\pi$. Since
$\nu^2-b^2=\sin^2\vartheta$, the left side of \eqref{eq:int-nu} is
\[
\int_0^{\pi/2}\frac{2\,d\vartheta}{r^2+\sin^2\vartheta}=\frac{\pi}{r\sqrt{1+r^2}} ,
\]
by the substitution $\tau=\tan\vartheta$, which turns the integral into
$\int_0^\infty2\,d\tau/\bigl(r^2+(1+r^2)\tau^2\bigr)$.

\emph{Step 2: reduction of \eqref{eq:int-lambda} to one variable.} In this step and in Step~3 the number $r$ may be $0$.

From \eqref{eq:lambda-nu},
\[
\lambda^2+r^2=\frac{1+b^2\sin^2\vartheta+r^2\cos^2\vartheta}{\cos^2\vartheta}=\frac{\varrho^2+(b^2-r^2)\sin^2\vartheta}{\cos^2\vartheta},
\]
so that
\[
\frac{\lambda}{\lambda^2+r^2}\,d\Pi_1=\frac2\pi\,\frac{\ln\cot(\vartheta/2)\,\cos\vartheta\,d\vartheta}{\varrho^2+(b^2-r^2)\sin^2\vartheta}.
\]

Put $x=\sin\vartheta$. Then $\cot(\vartheta/2)=(1+\sqrt{1-x^2})/x$, and
\[
\ln\cot\frac\vartheta2=\arcosh\frac1x=\int_x^1\frac{dy}{y\sqrt{1-y^2}} .
\]

The denominator $\varrho^2+(b^2-r^2)x^2$ is positive for $0\le x\le1$, because it is at least
$\min\{\varrho^2,\varrho^2+b^2-r^2\}=\min\{\varrho^2,a^2\}$. By Fubini's theorem for a positive integrand,
\begin{equation}\label{eq:fubini}
\int\frac{\lambda}{\lambda^2+r^2}\,d\Pi_1=\frac2\pi\int_0^1\frac{\arcosh(1/x)}{\varrho^2+(b^2-r^2)x^2}\,dx
=\frac2\pi\int_0^1\frac{dy}{y\sqrt{1-y^2}}\int_0^y\frac{dx}{\varrho^2+(b^2-r^2)x^2}.
\end{equation}

\emph{Step 3: the three cases.} For real $k\ge0$,
\begin{equation}\label{eq:two-integrals}
\int_0^1\frac{\arctan(ky)}{y\sqrt{1-y^2}}\,dy=\frac\pi2\arsinh k,\qquad
\int_0^1\frac{\atanh(ky)}{y\sqrt{1-y^2}}\,dy=\frac\pi2\arcsin k\quad(k<1).
\end{equation}
Both sides of each identity vanish at $k=0$. Their derivatives in $k$ agree, because the substitution $y=\sin\tau$ gives
$\int_0^{\pi/2}d\tau/(1\pm k^2\sin^2\tau)=\pi/(2\sqrt{1\pm k^2})$.

If $r<b$, then $b^2-r^2=h^2$ and the inner integral of \eqref{eq:fubini} is $\arctan(hy/\varrho)/(\varrho h)$. The first identity of
\eqref{eq:two-integrals} with $k=h/\varrho$ gives the value $\arsinh(h/\varrho)/(\varrho h)$.

If $r=b$, then $\varrho=a$, the inner integral is
$y/a^2$, and $\int_0^1dy/\sqrt{1-y^2}=\pi/2$ gives $1/a^2$.

If $r>b$, then $b^2-r^2=-h^2$ with $h<\varrho$, and the inner integral is
$\atanh(hy/\varrho)/(\varrho h)$. The second identity with $k=h/\varrho$ gives $\arcsin(h/\varrho)/(\varrho h)$, and
$\arcsin(h/\varrho)=\arccos(a/\varrho)$ because $h^2+a^2=\varrho^2$.

\emph{Step 4: the first moment of $\lambda$.} As $r\to\infty$ the functions $r^2\lambda/(\lambda^2+r^2)$ increase to $\lambda$.
By \eqref{eq:int-lambda} and monotone convergence,
\[
\int\lambda\,d\Pi_1=\lim_{r\to\infty}\frac{r^2\arccos(a/\varrho)}{\varrho h}=\frac\pi2 .
\]

\emph{Step 5: the comparison.} For $0<\vartheta<\pi/2$ we have $\lambda>1$ and $\nu^2-b^2=\sin^2\vartheta<1$. Hence
$1/(\lambda^2+r^2)<1/(1+r^2)<1/(\nu^2-b^2+r^2)$ on the whole interval. Integration against $\Pi_1$ on the left and against $\Pi_2$ on
the right gives \eqref{eq:compare}, because both measures have mass $\norm{\Pi_1}$.
\end{proof}

\subsection{A function on a half strip}\label{sec:G}

We work in the strip $\Sigma$, its left half $\Sigma_-$, and the upper part $\Sigma_-^+$ of the left half:
\[
\Sigma=\{w:\abs{\re w}<\pi/2\},\qquad\Sigma_-=\{w:-\pi/2<\re w<0\},\qquad\Sigma_-^+=\{w\in\Sigma_-:\im w>0\}.
\]

For $w\in\Sigma_-$ put
\begin{equation}\label{eq:zMD}
z=\sin w,\qquad M=\cos w,\qquad D=\sqrt{b^2+z^2}=\sqrt{a^2-M^2},
\end{equation}
with the square root of positive real part. This root exists: $\re z=\sin(\re w)\cosh(\im w)<0$, so $z^2$ avoids
$(-\infty,0]$ and $b^2+z^2$ avoids $(-\infty,b^2]$.

Define
\begin{align}
\phi(w)&=-M\Bigl(\int\frac{D}{\lambda-z}\,d\Pi_1+\int\frac{z}{D+\nu}\,d\Pi_2\Bigr),\label{eq:phi}\\
G(w)&=\frac{a+D\tanh(\phi(w)/2)}{M}.\label{eq:G}
\end{align}

\begin{lemma}\label{lem:phi}
The functions $D$ and $\phi$ are holomorphic in $\Sigma_-$ and extend continuously to the closure $\overline{\Sigma_-}$. They are real
on the real segment, and $D(\bar w)=\overline{D(w)}$, $\phi(\bar w)=\overline{\phi(w)}$. On the closure, $\re D\ge0$, and $D$
vanishes exactly at the two points $\pm i\arsinh b$. On the part $\re w=0$, $\im w=y>0$ of the boundary,
\begin{equation}\label{eq:D-axis}
D=\sqrt{b^2-\sinh^2y}\ \text{ if }\sinh y\le b,\qquad D=-i\sqrt{\sinh^2y-b^2}\ \text{ if }\sinh y>b .
\end{equation}
The functions $D$ and $\phi$ extend holomorphically to a neighbourhood of the point $-\pi/2$, where $D=a$ and $\phi=0$.
\end{lemma}

\begin{proof}
\emph{Step 1: the root $D$.} For $w=x+iy$ with $-\pi/2\le x\le0$ and $y\ge0$,
\[
\im(z^2)=2\sin x\cos x\,\sinh y\cosh y\le0 .
\]
On this closed quarter strip $b^2+z^2$ therefore lies in the closed lower half plane, and it vanishes only for $z=ib$, that is, at
$w=i\arsinh b$.

The square root with argument in $[-\pi/2,0]$ is continuous on the closed lower half plane and has nonnegative real
part. It is the principal root at interior points, and at a negative real number it is $-i$ times the positive root of the modulus. This gives the
continuous extension of $D$ to $y\ge0$ and the formulas \eqref{eq:D-axis}, since $z=i\sinh y$ on the imaginary axis. The part $y\le0$
follows by conjugation.

\emph{Step 2: the function $\phi$.} On $\overline{\Sigma_-}$ we have $\re z\le0$, $\lambda\ge1$ and $\nu\ge b$. Hence
$\re(\lambda-z)\ge1$ and $\re(D+\nu)\ge b$, and the two integrands in \eqref{eq:phi} are bounded by $\abs D$ and $\abs z/b$. They are
holomorphic in $w\in\Sigma_-$ and continuous on the closure. Since $\Pi_1$ and $\Pi_2$ are finite measures, $\phi$ is holomorphic in
$\Sigma_-$ and continuous on $\overline{\Sigma_-}$.

All quantities are real for real $w$, and conjugation of $w$ conjugates $z$, $M$,
$D$ and $\phi$.

\emph{Step 3: the point $-\pi/2$.} For $w$ near $-\pi/2$ the number $z$ is near $-1$ and $b^2+z^2$ is near $a^2$. The square root
$D$ of positive real part is therefore holomorphic in a neighbourhood of $-\pi/2$, with $D(-\pi/2)=a$. The functions
$1/(\lambda-z)$ and $z/(D+\nu)$ are holomorphic in $w$ there as well, and bounded uniformly in $\lambda\ge1$ and
$b\le\nu\le a$. Formula \eqref{eq:phi} therefore defines a holomorphic function near $-\pi/2$, which vanishes at $-\pi/2$
together with $M$.
\end{proof}

By Lemma~\ref{lem:phi} the formula \eqref{eq:G} defines $G$ also at the points of the boundary of $\Sigma_-$ where $M\ne0$ and
$\cosh(\phi/2)\ne0$. The exceptions turn out to be the point $-\pi/2$, where $G$ has a pole, and the two points
$\pm i\arsinh b$, where $\phi=\mp i\pi$ and therefore $\cosh(\phi/2)=0$; to these two points $G$ extends continuously (Lemmas~\ref{lem:axis}, \ref{lem:left} and~\ref{lem:G}).

\begin{lemma}\label{lem:asymp}
As $\im w\to+\infty$, uniformly in $-\pi/2\le\re w\le0$,
\begin{equation}\label{eq:asymp}
\frac{M}{-iz}\to1,\qquad\frac{D}{-z}\to1,\qquad\phi(w)\to-\frac{i\pi}2,\qquad G(w)\to-1 .
\end{equation}
Moreover, at every point of the closure of $\Sigma_-^+$ with $\abs z>b$,
\begin{equation}\label{eq:D-large}
D=-z\sqrt{1+b^2/z^2},
\end{equation}
with the principal square root.
\end{lemma}

\begin{proof}
\emph{Step 1: $M$ and $D$.} We have $M/(-iz)=(1+e^{2iw})/(1-e^{2iw})$ and $\abs{e^{2iw}}=e^{-2\im w}$, which gives the first limit.
Next, $\abs z^2=\sin^2(\re w)+\sinh^2(\im w)$, so $\abs z\to\infty$.

At a point $w=x+iy$ of $\Sigma_-^+$ we have $\re z=\sin x\cosh y<0$ and $\im z=\cos x\sinh y>0$, so $-z$ has argument in
$(-\pi/2,0)$ and $\im(z^2)<0$. For $\abs z>b$ the number $1+b^2/z^2$ has real part at least $1-b^2/\abs z^2>0$ and imaginary
part $-b^2\,\im(z^2)/\abs z^4>0$, so its principal root has argument in $(0,\pi/4)$. Then $-z\sqrt{1+b^2/z^2}$ has argument in
$(-\pi/2,\pi/4)$, and it is a square root of $b^2+z^2$ with positive real part. This proves \eqref{eq:D-large} in $\Sigma_-^+$.

On the closure of $\Sigma_-^+$ the number $1+b^2/z^2$ still has positive real part for $\abs z>b$, so the right side of
\eqref{eq:D-large} is continuous there. The left side is continuous by Lemma~\ref{lem:phi}, and the formula extends. The
principal root is $1+O(\abs z^{-2})$, which gives the second limit.

\emph{Step 2: two expansions.} Write $\phi=-MD\,\Xi_0$ with
\[
\Xi_0(w)=\int\frac{d\Pi_1}{\lambda-z}+\int\frac{z}{D(D+\nu)}\,d\Pi_2 .
\]
For the first integral we use the identity
\[
\frac1{\lambda-z}=-\frac1z-\frac{\lambda}{z^2}+\frac{\lambda^2}{z^2(\lambda-z)}.
\]
Since $\re z\le0$, we have $\abs{\lambda-z}^2\ge\lambda^2+\abs z^2$, and the last term is at most
$\abs z^{-2}\lambda\min\{1,\lambda/\abs z\}$ in modulus. The function $\lambda$ is $\Pi_1$-integrable by \eqref{eq:moments}, so by
dominated convergence
\[
\int\frac{d\Pi_1}{\lambda-z}=-\frac{\norm{\Pi_1}}{z}-\frac{\pi}{2z^2}+o(\abs z^{-2}).
\]

For the second integral, \eqref{eq:D-large} gives
\[
\frac{z}{D(D+\nu)}=\frac{1}{z\,(1+b^2/z^2)}\Bigl(1-\frac{\nu}{z\sqrt{1+b^2/z^2}}\Bigr)^{-1}=\frac1z+\frac{\nu}{z^2}+O(\abs z^{-3}),
\]
uniformly in $b\le\nu\le a$. By \eqref{eq:moments},
\[
\int\frac{z}{D(D+\nu)}\,d\Pi_2=\frac{\norm{\Pi_2}}{z}+\frac{\pi}{z^2}+O(\abs z^{-3}).
\]

\emph{Step 3: the limits of $\phi$ and $G$.} The two measures have the same mass by \eqref{eq:root}, so the terms $-\norm{\Pi_1}/z$ and $\norm{\Pi_2}/z$ of the two expansions cancel. Thus
$\Xi_0=\pi/(2z^2)+o(\abs z^{-2})$. By Step~1, $MD=iz^2(1+o(1))$, and so $\phi=-MD\,\Xi_0\to-i\pi/2$.

Finally
$\tanh(\phi/2)\to\tanh(-i\pi/4)=-i$, $a/M\to0$ and $D/M\to-i$ by Step~1. Therefore
\[
G=\frac aM+\frac DM\,\tanh\frac\phi2\longrightarrow(-i)(-i)=-1 .\qedhere
\]
\end{proof}

\subsection{Values on the imaginary axis}\label{sec:axis}

\begin{lemma}\label{lem:axis}
Let $w=iy$ with $y>0$, and put $r=\sinh y$, $\varrho=\cosh y$.

\textup{(i)} If $r<b$, then $\re\phi(w)=-\arcosh(a/\varrho)$ and $-\pi<\im\phi(w)<0$.

\textup{(ii)} If $r>b$, then $\re\phi(w)>0$ and $\im\phi(w)=-\pi+\arccos(a/\varrho)$.

\textup{(iii)} If $r=b$, then $\phi(w)=-i\pi$. The function $D\tanh(\phi/2)$ extends continuously to this point from
$\overline{\Sigma_-}$, and so does $G$.

\textup{(iv)} In all three cases $\abs{G(w)}=1$ and $\im G(w)<0$. Moreover $G(0)=1$.

\textup{(v)} If $r>b$, then $\re G(w)<a/\varrho$.

\textup{(vi)} If $r<b$, then $G(w)=\xi/\bar\xi$ with $\xi=\cosh\bigl(\tfrac12\arcosh(a/\varrho)+\tfrac i2\im\phi(w)\bigr)$. If
$r>b$, then $G(w)=-\xi/\bar\xi$ with $\xi=\cosh\bigl(\tfrac12\re\phi(w)+\tfrac i2(\pi-\arccos(a/\varrho))\bigr)$.
\end{lemma}

\begin{proof}
On the imaginary axis $z=ir$ and $M=\varrho$.

\emph{Step 1: the case $r<b$.} By \eqref{eq:D-axis}, $D=h=\sqrt{b^2-r^2}>0$. In \eqref{eq:phi} we write
$1/(\lambda-ir)$ as $(\lambda+ir)/(\lambda^2+r^2)$ and obtain
\begin{align*}
\re\phi&=-\varrho h\int\frac{\lambda}{\lambda^2+r^2}\,d\Pi_1\by{\eqref{eq:int-lambda}}{=}-\arsinh\frac h\varrho,\\
-\im\phi&=\varrho r\Bigl(h\int\frac{d\Pi_1}{\lambda^2+r^2}+\int\frac{d\Pi_2}{h+\nu}\Bigr)>0 .
\end{align*}
Since $a^2-h^2=\varrho^2$, we have $\arsinh(h/\varrho)=\arcosh(a/\varrho)$.

For the upper bound on $-\im\phi$ write
\[
1/(h+\nu)=(\nu-h)/(\nu^2-h^2),\qquad\text{where }\nu^2-h^2=\nu^2-b^2+r^2 .
\]
By \eqref{eq:int-nu},
\[
-\im\phi=\pi-\varrho rh\Bigl(\int\frac{d\Pi_2}{\nu^2-b^2+r^2}-\int\frac{d\Pi_1}{\lambda^2+r^2}\Bigr)\by{\eqref{eq:compare}}{<}\pi .
\]

\emph{Step 2: the case $r>b$.} By \eqref{eq:D-axis}, $D=-ih$ and $h=\sqrt{r^2-b^2}$. Then
\[
\frac{-ih}{\lambda-ir}=\frac{hr-ih\lambda}{\lambda^2+r^2},\qquad\frac{ir}{\nu-ih}=\frac{-rh+ir\nu}{\nu^2+h^2},
\]
and $\nu^2+h^2=\nu^2-b^2+r^2$.

Formula \eqref{eq:phi} gives
\begin{align*}
\re\phi&=\varrho rh\Bigl(\int\frac{d\Pi_2}{\nu^2-b^2+r^2}-\int\frac{d\Pi_1}{\lambda^2+r^2}\Bigr)\by{\eqref{eq:compare}}{>}0,\\
\im\phi&=\varrho h\int\frac{\lambda}{\lambda^2+r^2}\,d\Pi_1-\varrho r\int\frac{\nu}{\nu^2-b^2+r^2}\,d\Pi_2=\arccos\frac a\varrho-\pi ,
\end{align*}
by \eqref{eq:int-lambda} and \eqref{eq:int-nu}.

\emph{Step 3: the case $r=b$.} Here $D=0$, $\varrho=a$ and $z=ib$, so
\[
\phi=-iab\int\frac{d\Pi_2}{\nu}=-2iab\int_0^{\pi/2}\frac{d\vartheta}{b^2+\sin^2\vartheta}=-i\pi .
\]
The last equality is \eqref{eq:int-nu} at $r=b$, which reads $\int\nu^{-1}\,d\Pi_2=\pi/(ab)$.

Put $w_0=i\arsinh b$. For $w\in\overline{\Sigma_-}$ near $w_0$ we have $z=i\sqrt{b^2-D^2}$ and $M=\sqrt{a^2-D^2}$ with principal
roots, because $z^2=D^2-b^2$, $M^2=a^2-D^2$, and $z$, $M$ are close to $ib$, $a$. Therefore $\phi(w)=\Phi(D(w))$, where
\[
\Phi(D)=-\sqrt{a^2-D^2}\,\Bigl(\int\frac{D\,d\Pi_1}{\lambda-i\sqrt{b^2-D^2}}+\int\frac{i\sqrt{b^2-D^2}}{D+\nu}\,d\Pi_2\Bigr)
\]
is holomorphic in a disc about $D=0$.

We have $\Phi(0)=-i\pi$, and since both square roots have vanishing derivative at $D=0$,
\[
\gamma_0:=\Phi'(0)=-a\int\frac{d\Pi_1}{\lambda-ib}+iab\int\frac{d\Pi_2}{\nu^2}.
\]
By \eqref{eq:int-lambda} and \eqref{eq:compare} at $r=b$,
\begin{equation}\label{eq:gamma0}
\re\gamma_0=-a\int\frac{\lambda}{\lambda^2+b^2}\,d\Pi_1=-\frac1a,\qquad
\im\gamma_0=ab\Bigl(\int\frac{d\Pi_2}{\nu^2}-\int\frac{d\Pi_1}{\lambda^2+b^2}\Bigr)>0 .
\end{equation}

A shift of the argument by $-i\pi/2$ turns the hyperbolic tangent into the hyperbolic cotangent, so
$D\tanh(\phi/2)=D\coth\bigl((\Phi(D)+i\pi)/2\bigr)$ for $D\ne0$. The function
$\Phi(D)+i\pi$ has a simple zero at $D=0$ with derivative $\gamma_0\ne0$. Hence $D\coth((\Phi(D)+i\pi)/2)$ is holomorphic near
$D=0$ with value $2/\gamma_0$ there. As $D(w)$ is continuous, $D\tanh(\phi/2)$ and $G$ extend continuously to $w_0$, and
\begin{equation}\label{eq:G-w0}
G(w_0)=1+\frac{2}{a\gamma_0}.
\end{equation}

\emph{Step 4: modulus and sign for $r<b$.} Put $\Upsilon=\arcosh(a/\varrho)>0$, so that $a/\varrho=\cosh\Upsilon$ and $h/\varrho=\sinh\Upsilon$. Then
\[
G=\cosh\Upsilon+\sinh\Upsilon\,\tanh\frac\phi2=\frac{\cosh(\Upsilon+\phi/2)}{\cosh(\phi/2)} .
\]
By Step~1, $\phi=-\Upsilon+i\im\phi$. With $\xi=\cosh\bigl(\tfrac12(\Upsilon+i\im\phi)\bigr)$ this reads $G=\xi/\bar\xi$, the first formula of
\textup{(vi)}.

Since
$-\pi/2<\tfrac12\im\phi<0$,
\[
\re\xi=\cosh\frac\Upsilon2\cos\frac{\im\phi}2>0,\qquad\im\xi=\sinh\frac\Upsilon2\sin\frac{\im\phi}2<0 .
\]
Hence $\abs G=1$, and the argument of $G=\xi^2/\abs\xi^2$ lies in $(-\pi,0)$, so $\im G<0$.

\emph{Step 5: modulus and sign for $r>b$.} Put $\delta=\arccos(a/\varrho)\in(0,\pi/2)$, so that $a/\varrho=\cos\delta$ and $h/\varrho=\sin\delta$. Then
\[
G=\cos\delta-i\sin\delta\,\tanh\frac\phi2=\frac{\cosh(\phi/2-i\delta)}{\cosh(\phi/2)} .
\]
By Step~2, $\phi/2=\tfrac12\re\phi-i\delta'$ with $\delta'=(\pi-\delta)/2\in(\pi/4,\pi/2)$, and
$\phi/2-i\delta=\tfrac12\re\phi+i\delta'-i\pi$. With $\xi=\cosh(\tfrac12\re\phi+i\delta')$ this reads $G=-\xi/\bar\xi$, the second formula of
\textup{(vi)}.

Since
$\re\phi>0$,
\[
\re\xi=\cosh\frac{\re\phi}2\cos\delta'>0,\qquad\im\xi=\sinh\frac{\re\phi}2\sin\delta'>0 .
\]
Hence
$\abs G=1$, and the argument of $G=-\xi^2/\abs\xi^2$ lies in $(\pi,2\pi)$, so $\im G<0$. For \textup{(v)}, the quotient of the two displayed numbers is
$\tan(\arg\xi)=\tanh(\tfrac12\re\phi)\tan\delta'<\tan\delta'$, so $0<\arg\xi<\delta'$. Therefore
\[
\re G=-\cos(2\arg\xi)<-\cos(2\delta')=\cos\delta=\frac a\varrho .
\]

\emph{Step 6: the point $r=b$ and the origin.} By Steps~4 and~5 we have $\abs{G(iy)}=1$ for $\sinh y\ne b$, and $G$ is
continuous at $w_0$ by Step~3. Hence $\abs{G(w_0)}=1$. By \eqref{eq:G-w0} and \eqref{eq:gamma0},
$\im G(w_0)=-2\im\gamma_0/(a\abs{\gamma_0}^2)<0$.

At $w=0$ we have $z=0$, $M=1$ and $D=b$, so \eqref{eq:phi} and \eqref{eq:int-lambda} with $r=0$ give
$\phi(0)=-b\int\lambda^{-1}\,d\Pi_1=-\arsinh b$. Since $\tanh(\tfrac12\arsinh b)=(a-1)/b$, we get $G(0)=a-(a-1)=1$.
\end{proof}

\subsection{Values on the left edge}\label{sec:left}

\begin{lemma}\label{lem:left}
Let $w=-\pi/2+iy$ with $y>0$, and put $\varsigma=\sinh y$, $\varrho=\cosh y$. Then $D=\sqrt{a^2+\varsigma^2}$ and $\phi(w)=-i\theta$,
where
\begin{align}
\theta&=\varsigma\Bigl(\int\frac{D}{\varrho+\lambda}\,d\Pi_1-\int\frac{\varrho}{D+\nu}\,d\Pi_2\Bigr)\label{eq:theta}\\
&=\frac{\varsigma}{\varrho}\Bigl(\pi-\int\frac{\nu^2-b^2}{D+\nu}\,d\Pi_2-D\int\frac{\lambda}{\varrho+\lambda}\,d\Pi_1\Bigr).\label{eq:theta2}
\end{align}
Moreover $0<\theta<\pi$,
\begin{equation}\label{eq:G-left}
G(w)=-\frac D\varsigma\tan\frac\theta2-\frac{ia}{\varsigma},
\end{equation}
and $\abs{G(w)}>1$.
\end{lemma}

\begin{proof}
\emph{Step 1: the two formulas for $\theta$.} On the left edge $z=-\varrho$ and $M=i\varsigma$. Hence $D^2=b^2+\varrho^2=a^2+\varsigma^2$,
and \eqref{eq:phi} gives $\phi=-i\theta$ with \eqref{eq:theta}.

For the second formula use
\[
\frac{D}{\varrho+\lambda}=\frac D\varrho\Bigl(1-\frac{\lambda}{\varrho+\lambda}\Bigr),\qquad
\frac{\varrho^2}{D+\nu}=\frac{D^2-b^2}{D+\nu}=D-\nu+\frac{\nu^2-b^2}{D+\nu}.
\]
After integration the two terms $(D/\varrho)\norm{\Pi_1}$ cancel, since both measures have mass $\norm{\Pi_1}$, and $\int\nu\,d\Pi_2=\pi$ by
\eqref{eq:moments}. This gives \eqref{eq:theta2}.

\emph{Step 2: $\theta<\pi$.} Both integrals subtracted in \eqref{eq:theta2} are positive, and $0<\varsigma/\varrho<1$.

\emph{Step 3: $\theta>0$.} The function $\lambda\mapsto D/(\varrho+\lambda)$ is convex on $\lambda>0$, and $\Pi_1/\norm{\Pi_1}$ is a probability
measure with mean $\bar\lambda=\pi/(2\norm{\Pi_1})$ by \eqref{eq:moments}. Jensen's inequality and $\nu\ge b$ give
\[
\frac{\theta}{\varsigma\norm{\Pi_1}}\ge\frac{D}{\varrho+\bar\lambda}-\frac{\varrho}{D+b}
=\frac{b^2+Db-\varrho\bar\lambda}{(\varrho+\bar\lambda)(D+b)},
\]
where we used $D^2-\varrho^2=b^2$.

By \eqref{eq:mass}, $\bar\lambda\le a/2$. Since $b>4$ by Lemma~\ref{lem:root}, we have
$a^2=1+b^2<4b^2$, that is, $a/2<b$. Since $D>\varrho$, we get $Db>\varrho\bar\lambda$, and $\theta>0$.

\emph{Step 4: the formula for $G$.} We have $\tanh(\phi/2)=-i\tan(\theta/2)$, which is finite by Steps~2 and~3. Then \eqref{eq:G}
with $M=i\varsigma$ is \eqref{eq:G-left}. In particular
\begin{equation}\label{eq:G-left-mod}
\abs G^2=\frac{a^2+D^2\tan^2(\theta/2)}{\varsigma^2},\qquad\im G=-\frac a\varsigma .
\end{equation}

\emph{Step 5: $\abs G>1$ for $\varsigma\le a$.} By \eqref{eq:G-left-mod}, $\abs G^2>a^2/\varsigma^2\ge1$.

\emph{Step 6: a criterion for $\varsigma>a$.} With $D^2=a^2+\varsigma^2$ and $\tan^2(\theta/2)=(1-\cos\theta)/(1+\cos\theta)$,
\[
\abs G^2-1=\frac{2\,(a^2-\varsigma^2\cos\theta)}{\varsigma^2(1+\cos\theta)}.
\]
Hence $\abs G>1$ if and only if $\cos\theta<a^2/\varsigma^2$.

\emph{Step 7: a lower bound for $\theta$ when $\varsigma>a$.} We bound the three terms of \eqref{eq:theta2}. First,
$\nu^2-b^2\le1$ and $D+\nu>\varrho$, so $\int(\nu^2-b^2)/(D+\nu)\,d\Pi_2\le\norm{\Pi_1}/\varrho\le\pi/(b\varrho)$ by \eqref{eq:mass}. Second,
$\lambda\ge1$ gives $\int\lambda/(\varrho+\lambda)\,d\Pi_1\le\pi/(2(\varrho+1))$ by \eqref{eq:moments}. Third,
$D=\varrho\sqrt{1+b^2/\varrho^2}\le\varrho+b^2/(2\varrho)$. Therefore
\begin{align*}
\theta&\ge\frac{\pi\varsigma}{2\varrho}\Bigl(2-\frac{2}{b\varrho}-\frac{\varrho+b^2/(2\varrho)}{\varrho+1}\Bigr)
=\frac{\pi\varsigma}{2\varrho}\Bigl(1+\frac{1}{\varrho+1}-\frac{2}{b\varrho}-\frac{b^2}{2\varrho(\varrho+1)}\Bigr)\\
&\ge\frac{\pi\varsigma}{2\varrho}\Bigl(1-\frac{b^2}{2\varrho^2}\Bigr).
\end{align*}
The last step uses $1/(\varrho+1)\ge2/(b\varrho)$, which holds because $\varrho(b-2)\ge2$ for $b>4$ and $\varrho\ge1$.

Since
$\varsigma>a$, we have $\varrho^2>b^2$, and the bracket $1-b^2/(2\varrho^2)$ lies in $(0,1)$. With
\[
\varsigma/\varrho=\sqrt{1-\varrho^{-2}}\ge1-\varrho^{-2}
\]
we obtain
\[
\theta\ge\frac\pi2\Bigl(1-\frac1{\varrho^2}\Bigr)\Bigl(1-\frac{b^2}{2\varrho^2}\Bigr)\ge\frac\pi2\Bigl(1-\frac{1+b^2/2}{\varrho^2}\Bigr)
>\frac\pi2-\frac{a^2}{\varsigma^2}.
\]
The last inequality holds because $\varsigma<\varrho$ and $\tfrac\pi2(1+b^2/2)<1+b^2=a^2$, the latter being equivalent to
$b^2>(\pi/2-1)/(1-\pi/4)=2.659\ldots$, which holds because $b>4$ by Lemma~\ref{lem:root}.

\emph{Step 8: $\abs G>1$ for $\varsigma>a$.} If $\theta\ge\pi/2$, then $\cos\theta\le0<a^2/\varsigma^2$. If $\theta<\pi/2$, then
by Step~7, $\cos\theta=\sin(\pi/2-\theta)<\pi/2-\theta<a^2/\varsigma^2$. In both cases Step~6 gives $\abs G>1$.
\end{proof}

\subsection{Poles, zeros and the sign of \texorpdfstring{$\im G$}{Im G}}\label{sec:zeros}

\begin{lemma}\label{lem:G}
\textup{(i)} In $\Sigma_-^+$ we have $-\pi<\im\phi<0$.

\textup{(ii)} The function $G$ is holomorphic in $\Sigma_-$ and continuous on $\overline{\Sigma_-}\setminus\{-\pi/2\}$. Near $-\pi/2$,
\begin{equation}\label{eq:pole}
G(w)=\frac{a}{w+\pi/2}+G_0(w)
\end{equation}
with a function $G_0$ that is holomorphic near $-\pi/2$ and real on the real axis.

\textup{(iii)} In $\Sigma_-^+$ we have $\im G<0$. On the real segment $(-\pi/2,0]$ the function $G$ is real and $G\ge1$.

\textup{(iv)} The function $G$ has no zero in $\overline{\Sigma_-}\setminus\{-\pi/2\}$, and $G(\bar w)=\overline{G(w)}$.
\end{lemma}

\begin{proof}
We use the maximum principle in the following form. Let $\Omega$ be an open subset of $\Sigma_-^+$ whose complement in $\Sigma_-^+$ is
bounded, and let $f$ be a real function that is harmonic in $\Omega$, continuous and bounded on $\overline\Omega$, at most $0$ on
$\partial\Omega$, and with $\limsup f\le0$ as $\im w\to\infty$, uniformly in $\re w$. Then $f\le0$ in $\Omega$.

For the proof
let $\varepsilon>0$ and choose $Y$ with $f\le\varepsilon$ for $\im w\ge Y$. The maximum principle on the bounded set
$\Omega\cap\{\im w<Y\}$ gives $f\le\varepsilon$ there, hence in $\Omega$.

\emph{Step 1: proof of \textup{(i)}.} The function $\im\phi$ is harmonic in $\Sigma_-^+$ and continuous on its closure
(Lemma~\ref{lem:phi}), and it tends to $-\pi/2$ at infinity (Lemma~\ref{lem:asymp}). Its boundary values are $0$ on the real segment,
where $\phi$ is real, lie in $[-\pi,0)$ on the imaginary axis by Lemma~\ref{lem:axis}, and lie in $(-\pi,0)$ on the left edge by
Lemma~\ref{lem:left}.

The maximum principle, applied to $\im\phi$ and to $-\pi-\im\phi$, gives $-\pi\le\im\phi\le0$ in $\Sigma_-^+$. The
function $\im\phi$ is not constant, so both inequalities are strict in the open set.

\emph{Step 2: proof of \textup{(ii)}.} The poles of $\tanh(\phi/2)$ are the points where $\phi$ is an odd multiple of $i\pi$. By
\textup{(i)} there is none in $\Sigma_-^+$, by conjugation none in the lower half of $\Sigma_-$, and none on the real segment, where
$\phi$ is real. Since $M=\cos w$ has no zero in $\Sigma_-$, the function $G$ is holomorphic there.

On the imaginary axis $M\ne0$, and
$\phi$ is an odd multiple of $i\pi$ only at $\pm i\arsinh b$, where $G$ is continuous by Lemma~\ref{lem:axis}(iii). On the left
edge off the real axis, $M=i\sinh(\im w)\ne0$ and $\tanh(\phi/2)$ is finite by Lemma~\ref{lem:left}. This proves the continuity.

By Lemma~\ref{lem:phi} the function $a+D\tanh(\phi/2)$ is holomorphic near $-\pi/2$ and equals $a$ there, since $\phi(-\pi/2)=0$.
The function $M=\sin(w+\pi/2)$ has a simple zero at $-\pi/2$ with derivative $1$. Hence \eqref{eq:pole} holds with a holomorphic
$G_0$. The functions $G$ and $a/(w+\pi/2)$ are real on the real axis, and so is $G_0$.

\emph{Step 3: $\im G\le0$ on small arcs.} On a closed disc about $-\pi/2$ the derivative of the function $G_0$ of
\eqref{eq:pole} is bounded, and $G_0$ is real on the real axis, so
\[
\abs{\im G_0(w)}\le\abs{G_0(w)-G_0(\re w)}\le\abs{\im w}\,\sup\abs{G_0'} .
\]
Hence there is an integer $n_0\ge1$ with $\abs{\im G_0(w)}\le an_0^2\abs{\im w}$ for $\abs{w+\pi/2}\le1/n_0$.

On the arc
$w=-\pi/2+n^{-1}e^{i\tau}$, $0\le\tau\le\pi/2$, with $n\ge n_0$, formula \eqref{eq:pole} gives
\[
\im G(w)\le-an\sin\tau+\frac{an_0^2}{n}\sin\tau\le0 .
\]

\emph{Step 4: proof of $\im G<0$.} Fix an integer $n\ge n_0$ and let $\Omega_n$ be $\Sigma_-^+$ with the closed disc of radius $1/n$ about
$-\pi/2$ removed. The function $\im G$ is harmonic in $\Omega_n$, continuous on the closure and bounded, because $G\to-1$ at
infinity. On the boundary it is $0$ on the real segment, negative on the imaginary axis for $\im w>0$ (Lemma~\ref{lem:axis}),
negative on the left edge by \eqref{eq:G-left}, whose imaginary part is $-a/\sinh(\im w)$, and at most $0$ on the arc by
Step~3. At infinity it tends to $0$.

The maximum
principle gives $\im G\le0$ in $\Omega_n$. Every point of $\Sigma_-^+$ lies in $\Omega_n$ for large $n$, so $\im G\le0$ in
$\Sigma_-^+$, and $\im G<0$ there because $\im G$ is not constant.

\emph{Step 5: the real segment.} Let $-\pi/2<x<0$. The number $G(x)$ is real, and $\im G(x+iy)<0$ for small $y>0$. Hence
$\partial_y\im G\le0$ at the point $x$.

By the Cauchy--Riemann equations,
\[
G'(x)=\partial_x\re G(x)=\partial_y\im G(x)\le0 .
\]
So $G$ is non-increasing on $(-\pi/2,0]$, and $G(x)\ge G(0)=1$ by Lemma~\ref{lem:axis}(iv).

\emph{Step 6: proof of \textup{(iv)}.} The symmetry follows from Lemma~\ref{lem:phi}. By \textup{(iii)} and the symmetry, $\im G\ne0$
in $\Sigma_-$ off the real segment, and $G\ge1$ on the segment. On the imaginary axis $\abs G=1$, and on the left edge off the real
axis $\abs G>1$, by Lemmas~\ref{lem:axis} and~\ref{lem:left} and the symmetry.
\end{proof}

\subsection{Extension to the strip and a function of positive real part}\label{sec:L}

Extend $G$ to the right half of $\Sigma$ by
\begin{equation}\label{eq:G-ext}
G(w)=\frac1{G(-w)}\qquad(0<\re w<\pi/2),
\end{equation}
and define, with $C=\pi/a$,
\begin{equation}\label{eq:L}
\mathcal L(w)=\cos w\,\bigl(1+G(w)\bigr)+\frac{2w}{C}.
\end{equation}

The measure $\mu$ of Proposition~\ref{prop:law} is the measure that represents $2/\mathcal L$ (Lemma~\ref{lem:herglotz}). The
representation requires that $\mathcal L$ has positive real part in $\Sigma$ (Lemma~\ref{lem:L}).

\begin{lemma}\label{lem:L}
The extended function $G$ is holomorphic in $\Sigma$. The function $\mathcal L$ is holomorphic in $\Sigma$ and extends continuously to
$\overline\Sigma$, with $\mathcal L(0)=2$, $\mathcal L(\bar w)=\overline{\mathcal L(w)}$ and $\re\mathcal L>0$ in $\Sigma$.
On the boundary, $\re\mathcal L=0$ on the line $\re w=-\pi/2$, $\re\mathcal L>0$ on the line $\re w=\pi/2$, and
$\mathcal L(\pi/2)=a$. Moreover
\begin{equation}\label{eq:L-growth}
\sup_{w\in\overline\Sigma}\,\abs{\mathcal L(w)}\,e^{-\abs{\im w}}<\infty .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: gluing.} By Lemma~\ref{lem:G}(iv), $1/G(-w)$ is holomorphic for $0<\re w<\pi/2$ and continuous on the closed right half
strip, with the value $0$ at $\pi/2$. On the imaginary axis, $\abs G=1$ by Lemma~\ref{lem:axis}(iv) and the symmetry, so
$1/G(-iy)=1/\overline{G(iy)}=G(iy)$. The two definitions therefore agree on the axis.

The extended function is continuous in
$\Sigma$ and holomorphic off the axis, hence holomorphic in $\Sigma$ by Morera's theorem. The symmetry
$G(\bar w)=\overline{G(w)}$ persists, and with it the symmetry of $\mathcal L$.

\emph{Step 2: continuity and growth of $\mathcal L$.} The product $\cos w\,G(w)=a+D\tanh(\phi/2)$ is continuous on
$\overline{\Sigma_-}\setminus\{-\pi/2\}$ by Lemma~\ref{lem:G}(ii), and near $-\pi/2$ it is holomorphic with the value $a$ at
$-\pi/2$ by Lemma~\ref{lem:phi}. With Step~1 this shows that $\mathcal L$ is continuous on
$\overline\Sigma$.

By Lemma~\ref{lem:asymp}, the symmetry and \eqref{eq:G-ext}, $G\to-1$ as $\abs{\im w}\to\infty$ in
$\overline\Sigma$. Hence $G$ is bounded outside a compact subset of $\overline\Sigma$, and the continuous function
$\mathcal L$ is bounded on this subset. Since $\abs{\cos w}\le e^{\abs{\im w}}$ and $\abs w\le\pi/2+\abs{\im w}$ on
$\overline\Sigma$, this gives \eqref{eq:L-growth}. Also $\mathcal L(0)=1+G(0)=2$ by Lemma~\ref{lem:axis}(iv).

\emph{Step 3: the left edge.} Let $w=-\pi/2+iy$. Then $\re\cos w=0$ and $\re(2w/C)=-\pi/C=-a$.

By \eqref{eq:G-left}
for $y>0$, by its conjugate for $y<0$, and by Step~2 for $y=0$,
\[
\re\bigl(\cos w\,G(w)\bigr)=\re\bigl(a+D\tanh(\phi/2)\bigr)=a .
\]
Hence
\[
\re\mathcal L(-\pi/2+iy)=a-a=0\qquad\text{for every real }y .
\]
This is the place where the value $C=\pi/a$ is used.

\emph{Step 4: the right edge.} Let $w=\pi/2+iy$ with $y\ne0$, and put $\varsigma=\sinh y$. Then $\cos w=-i\varsigma$ and, by
\eqref{eq:G-ext} and the symmetry, $G(w)=1/\overline{G(-\pi/2+iy)}$.

By \eqref{eq:G-left} and its conjugate,
$\im G(-\pi/2+iy)=-a/\varsigma$. Hence
\[
\re\bigl(\cos w\,G(w)\bigr)=\frac{\varsigma\,\im G(-\pi/2+iy)}{\abs{G(-\pi/2+iy)}^2}=-\frac{a}{\abs{G(-\pi/2+iy)}^2},
\]
and with $\re(2w/C)=a$,
\[
\re\mathcal L(\pi/2+iy)=a\Bigl(1-\frac1{\abs{G(-\pi/2+iy)}^2}\Bigr)>0
\]
by Lemma~\ref{lem:left}. At $y=0$ we have $\mathcal L(\pi/2)=a$.

\emph{Step 5: the imaginary axis.} For real $y$, $\re\mathcal L(iy)=\cosh y\,(1+\re G(iy))\ge0$, because $\abs{G(iy)}=1$ by
Lemma~\ref{lem:axis}(iv) and the symmetry.

\emph{Step 6: the minimum principle in each half.} The half strip $\Sigma_-$ is unbounded, so the minimum principle is applied
to $\re\mathcal L$ plus a positive harmonic function whose growth $e^{3\abs y/2}$ exceeds the growth \eqref{eq:L-growth} of
$\mathcal L$. For $\varepsilon>0$ let
\[
f_\varepsilon(w)=\re\Bigl(\mathcal L(w)+\varepsilon\cos\frac{3(w+\pi/4)}{2}\Bigr).
\]

For $w=x+iy\in\overline{\Sigma_-}$ we have $\abs{3(x+\pi/4)/2}\le3\pi/8$, so
\[
\re\cos\frac{3(w+\pi/4)}2=\cos\frac{3(x+\pi/4)}2\,\cosh\frac{3y}2\ge\cos\frac{3\pi}8\,\cosh\frac{3y}2>0 .
\]
By \eqref{eq:L-growth} there is $Y$ with $f_\varepsilon>0$ for $\abs y\ge Y$.

On the two vertical sides of the rectangle
$\overline{\Sigma_-}\cap\{\abs y\le Y\}$ we have $f_\varepsilon>0$ by Steps~3 and~5, and on the two horizontal sides by the choice of
$Y$. The function $f_\varepsilon$ is harmonic inside and continuous on the closed rectangle, so $f_\varepsilon\ge0$ in the rectangle, hence
in $\Sigma_-$. Letting $\varepsilon\to0$ gives $\re\mathcal L\ge0$ in $\Sigma_-$.
The same argument in the right half, with $w-\pi/4$ in place of $w+\pi/4$ and with Steps~4 and~5, gives $\re\mathcal L\ge0$
there.

\emph{Step 7: strict positivity.} The function $\re\mathcal L$ is harmonic and nonnegative in $\Sigma$, and $\mathcal L(0)=2$. By the
minimum principle it has no zero in $\Sigma$.
\end{proof}

\subsection{The measure}\label{sec:herglotz}

The map $\zeta=\tan(w/2)$ sends $\Sigma$ conformally onto the unit disc, because it is the composition
\[
w\longmapsto e^{iw}\longmapsto-i\,\frac{e^{iw}-1}{e^{iw}+1}=\tan\frac w2
\]
of a one-to-one map of $\Sigma$ onto the right half-plane and a one-to-one map of the right half-plane onto the unit disc.
Moreover
\begin{equation}\label{eq:disc}
\sin w=\frac{2\zeta}{1+\zeta^2},\qquad\cos w=\frac{1-\zeta^2}{1+\zeta^2}.
\end{equation}

For $w\in\Sigma$ and $\zeta=\tan(w/2)$ put $F_0(\zeta)=2/\mathcal L(w)$. By Lemma~\ref{lem:L}, $F_0$ is holomorphic in the unit
disc with $\re F_0>0$, $F_0(0)=1$ and $F_0(\bar\zeta)=\overline{F_0(\zeta)}$.

For an integer $j\ge2$ let $\varpi_j$ be the
measure on the unit circle with
\begin{equation}\label{eq:varpi}
d\varpi_j=\re F_0\bigl((1-1/j)\,e^{i\tau}\bigr)\,\frac{d\tau}{2\pi}\qquad(-\pi<\tau\le\pi).
\end{equation}

\begin{lemma}\label{lem:herglotz}
\textup{(i)} The measures $\varpi_j$ are probability measures. A subsequence of them converges weakly to a probability measure
$\varpi_\infty$ on the unit circle, and $\varpi_\infty$ is invariant under $\tau\mapsto-\tau$.

\textup{(ii)} The image $\mu$ of $\varpi_\infty$ under $\tau\mapsto-\cos\tau$ is a probability measure on $[-1,1]$ with
\begin{equation}\label{eq:herglotz}
\frac{2}{\mathcal L(w)}=\cos w\int\frac{d\mu(x)}{1+x\sin w}\qquad(w\in\Sigma),
\end{equation}
and it is the only probability measure on $[-1,1]$ with this property.

\textup{(iii)} For every real $s$ the transform $W=W(\sinh s)$ of $\mu$, defined in \eqref{eq:W}, satisfies
\begin{equation}\label{eq:G-W}
1+G(is)=\frac{2\sech s}{W}\Bigl(\sech s-\frac{is}{C}\,W\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: an integral formula on smaller discs.} Let $f(\zeta)=\sum_{n\ge0}f_n\zeta^n$ be holomorphic in a neighbourhood of the
closed unit disc with $f_0$ real. For $\abs\zeta<1$,
\begin{equation}\label{eq:schwarz}
f(\zeta)=\frac1{2\pi}\int_{-\pi}^{\pi}\frac{e^{i\tau}+\zeta}{e^{i\tau}-\zeta}\,\re f(e^{i\tau})\,d\tau .
\end{equation}
This follows by integrating term by term the product of the two absolutely convergent series
\[
\frac{e^{i\tau}+\zeta}{e^{i\tau}-\zeta}=1+2\sum_{n\ge1}\zeta^ne^{-in\tau},\qquad
\re f(e^{i\tau})=f_0+\frac12\sum_{n\ge1}\bigl(f_ne^{in\tau}+\overline{f_n}e^{-in\tau}\bigr).
\]

\emph{Step 2: proof of \textup{(i)}.} For an integer $j\ge2$ apply \eqref{eq:schwarz} to $f(\zeta)=F_0((1-1/j)\zeta)$. The
function $F_0$ satisfies $\re F_0>0$, $F_0(0)=1$ and $F_0(\bar\zeta)=\overline{F_0(\zeta)}$ in the unit disc, by
Lemma~\ref{lem:L}. So the measure $\varpi_j$ is positive, has total mass $\re F_0(0)=1$ by \eqref{eq:schwarz} at $\zeta=0$,
and is invariant under $\tau\mapsto-\tau$. The unit circle is compact, so a subsequence converges weakly to a probability
measure $\varpi_\infty$ on the circle, again invariant under $\tau\mapsto-\tau$.

\emph{Step 3: proof of \textup{(ii)}.} For fixed $\abs\zeta<1$ the kernel in \eqref{eq:schwarz} is continuous in $\tau$, and
$F_0((1-1/j)\zeta)\to F_0(\zeta)$. Hence
\[
F_0(\zeta)=\int\frac{e^{i\tau}+\zeta}{e^{i\tau}-\zeta}\,d\varpi_\infty(\tau)
=\int\frac{1-\zeta^2}{1-2\zeta\cos\tau+\zeta^2}\,d\varpi_\infty(\tau),
\]
where the second form is the average of the kernel over $\tau$ and $-\tau$. By \eqref{eq:disc},
\[
\frac{1-\zeta^2}{1+2\zeta x+\zeta^2}=\frac{\cos w}{1+x\sin w},
\]
so the second form is \eqref{eq:herglotz} for the image $\mu$ of $\varpi_\infty$ under $\tau\mapsto-\cos\tau$.

Up to this
point Steps~1 to~3 are the proof of the representation of Herglotz and Riesz for a holomorphic function with positive real
part in the disc, written out for $F_0$.

For
real $w$ close to $0$ the right side of \eqref{eq:herglotz} equals $\cos w\sum_{n\ge0}(-\sin w)^n\int x^n\,d\mu$. The
identity \eqref{eq:herglotz} therefore determines the moments of $\mu$, and a probability measure on $[-1,1]$ is determined
by its moments.

\emph{Step 4: proof of \textup{(iii)}.} Let $s$ be real and $w=is$, so that $\sin w=i\sinh s$ and $\cos w=\cosh s$. Then
\eqref{eq:herglotz} reads $2/\mathcal L(is)=W\cosh s$, and \eqref{eq:L} gives
\[
1+G(is)=\frac{\mathcal L(is)-2is/C}{\cosh s}=\frac{2\sech s}{W}\Bigl(\sech s-\frac{is}{C}\,W\Bigr).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:law}]
Let $\mu$ be the measure of Lemma~\ref{lem:herglotz}, let $s$ be real, and write $W$ for $W(\sinh s)$. The real part of the
right side of \eqref{eq:G-W} is $2\sech^2s\,\re(1/W)$, which equals $2\sech^2s\,\re W/\abs W^2$.

Since
$\abs G^2-1=\abs{1+G}^2-2\re(1+G)$, we obtain
\begin{equation}\label{eq:G-scalar}
\abs{G(is)}^2-1=\frac{4\sech^2s}{\abs W^2}\Bigl(\Bigl|\frac sC\,W+i\sech s\Bigr|^2-\re W\Bigr).
\end{equation}
The left side vanishes for every real $s$ by Lemma~\ref{lem:axis}(iv) and the symmetry of $G$. This is \eqref{eq:law}.
\end{proof}

\subsection{Series, the bound \texorpdfstring{$b>4$}{b > 4} and the numerical value}\label{sec:rational}

Let $\beta_n=\binom{2n}{n}4^{-n}$, so that $(1-x)^{-1/2}=\sum_{n\ge0}\beta_nx^n$ for $\abs x<1$ and
$\int_0^{\pi/2}\cos^{2n}\vartheta\,d\vartheta=\pi\beta_n/2$. Put
\[
J_n=\int_0^{\pi/2}\cos^{2n}\vartheta\,\ln\cot\frac\vartheta2\,d\vartheta,\qquad
E_n=\int_0^{\pi/2}\cos^{2n-1}\vartheta\,d\vartheta\quad(n\ge1).
\]

\begin{lemma}\label{lem:series}
Let $b$ be any positive number and $q=1/(1+b^2)$. The functions \eqref{eq:ell12} are
\begin{equation}\label{eq:series}
\ell_1(b)=\sum_{n\ge0}\beta_n(1-q)^nJ_n,\qquad\ell_2(b)=\frac{\pi^2}{2}\sum_{n\ge0}\beta_n^2q^n .
\end{equation}
The numbers $J_n$ and $\beta_n$ are positive and decrease in $n$, and
\begin{equation}\label{eq:recurrence}
2nJ_n=(2n-1)J_{n-1}+E_n,\qquad E_1=1,\qquad E_{n+1}=\frac{2n}{2n+1}\,E_n\qquad(n\ge1).
\end{equation}
Moreover
\begin{equation}\label{eq:J0-integral}
J_0=2\int_0^1\frac{-\ln x}{1+x^2}\,dx=2\sum_{j\ge0}\frac{(-1)^j}{(2j+1)^2}<\frac{37}{20}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the series.} We have $1+b^2\sin^2\vartheta=(1+b^2)\bigl(1-(1-q)\cos^2\vartheta\bigr)$ and
$b^2+\sin^2\vartheta=(1+b^2)(1-q\cos^2\vartheta)$. Expanding the inverse square roots by the binomial series and integrating term by
term, which is justified by positivity, gives \eqref{eq:series}.

\emph{Step 2: the recurrence.} For $n\ge1$,
\[
\frac{d}{d\vartheta}\bigl(\sin\vartheta\cos^{2n-1}\vartheta\bigr)=2n\cos^{2n}\vartheta-(2n-1)\cos^{2n-2}\vartheta,\qquad
\frac{d}{d\vartheta}\ln\cot\frac\vartheta2=-\frac1{\sin\vartheta}.
\]
Multiply the first identity by $\ln\cot(\vartheta/2)$ and integrate by parts. The boundary terms vanish, and the result is
$2nJ_n-(2n-1)J_{n-1}=E_n$. The recurrence for $E_n$ is the classical one for powers of the cosine.

\emph{Step 3: monotonicity and $J_0$.} The integrands of $J_n$ decrease in $n$, and the ratio $\beta_{n+1}/\beta_n$ equals
$(2n+1)/(2n+2)$.

With the variable $x=\tan(\vartheta/2)$,
\[
J_0=2\int_0^1\frac{-\ln x}{1+x^2}\,dx=2\sum_{j\ge0}(-1)^j\int_0^1(-\ln x)\,x^{2j}\,dx=2\sum_{j\ge0}\frac{(-1)^j}{(2j+1)^2}.
\]
The exchange of sum and integral is justified by dominated convergence: for $0\le x\le1$ the partial sums of
$\sum_{j\ge0}(-1)^jx^{2j}$ lie between $0$ and $1$, and $-\ln x$ is integrable on $(0,1)$. Thus $J_0$ is twice Catalan's constant.
The terms of the last series alternate and decrease in modulus, so a partial sum ending with a positive term is an upper bound:
\[
J_0<2\Bigl(1-\frac19+\frac1{25}-\frac1{49}+\frac1{81}\Bigr)=1.84165\ldots<\frac{37}{20}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:four}
The function $\ell_1$ of \eqref{eq:ell12} satisfies $\ell_1(4)<4.887<\pi^2/2$.
\end{lemma}

\begin{proof}
In Lemma~\ref{lem:series} with $b=4$ we have $1-q=16/17$. Let $J_n'$ be the rational numbers defined by the recurrence \eqref{eq:recurrence} with the initial
value $J_0'=37/20$. Since the recurrence is increasing in the initial value, $J_n'\ge J_n$ for every $n$.

Evaluation in exact
rational arithmetic gives
\[
\sum_{n=0}^{23}\beta_n\Bigl(\frac{16}{17}\Bigr)^nJ_n'<4.618,\qquad17\,\beta_{24}\Bigl(\frac{16}{17}\Bigr)^{24}J_{24}'<0.269 .
\]
The second quantity bounds the tail of the series \eqref{eq:series}: for $n\ge24$ we have $\beta_nJ_n\le\beta_{24}J_{24}'$ by
Lemma~\ref{lem:series}, and $\sum_{n\ge24}(16/17)^n=17\,(16/17)^{24}$. Hence $\ell_1(4)<4.618+0.269=4.887$. Finally
$\pi^2/2>3.14^2/2>4.929$.

The two displayed inequalities also follow from a computation in decimal arithmetic with six decimals.

For a positive number $x$ let
$\lceil x\rceil_6$ be the smallest multiple of $10^{-6}$ that is at least $x$.

Put $\hat\beta_0=\hat r_0=\hat E_1=1$ and
$\hat J_0=1.85$, and for $n\ge0$
\begin{align*}
\hat\beta_{n+1}&=\Bigl\lceil\frac{(2n+1)\,\hat\beta_n}{2n+2}\Bigr\rceil_6,&
\hat r_{n+1}&=\Bigl\lceil\frac{16\,\hat r_n}{17}\Bigr\rceil_6,\\
\hat E_{n+2}&=\Bigl\lceil\frac{(2n+2)\,\hat E_{n+1}}{2n+3}\Bigr\rceil_6,&
\hat J_{n+1}&=\Bigl\lceil\frac{(2n+1)\,\hat J_n+\hat E_{n+1}}{2n+2}\Bigr\rceil_6 .
\end{align*}
Each numerator has six decimals, and the rounding is applied to the exact quotient.

By induction on $n$, with \eqref{eq:recurrence} and $\beta_{n+1}=\beta_n(2n+1)/(2n+2)$, we get $\hat\beta_n\ge\beta_n$,
$\hat r_n\ge(16/17)^n$, $\hat E_n\ge E_n$ and $\hat J_n\ge J_n'$. Hence
\[
\beta_n\Bigl(\frac{16}{17}\Bigr)^nJ_n'\le\bigl\lceil\lceil\hat\beta_n\hat r_n\rceil_6\,\hat J_n\bigr\rceil_6\qquad(n\ge0).
\]
The sum of the right sides over $0\le n\le23$ is $4.617281<4.618$, and $17$ times the right side for $n=24$ is
$0.268430<0.269$. This
evaluation consists of about $290$ arithmetic operations on numbers with at most twelve decimals, so it can be carried out
by hand.
\end{proof}

The enclosure of $a$ in Lemma~\ref{lem:enclosure} uses the numbers $\pi$ and $J_0$. Series for both numbers,
with explicit bounds for their remainders, are given in Lemma~\ref{lem:pi-J0}.

\begin{lemma}\label{lem:pi-J0}
\textup{(i)} We have $\pi=16\arctan\frac15-4\arctan\frac1{239}$. For $x=5$ and for $x=239$ the number $\arctan(1/x)$ lies between
any two consecutive partial sums of the series
\[
\sum_{j\ge0}(-1)^j(2j+1)^{-1}x^{-2j-1} .
\]

\textup{(ii)} We have
\[
J_0=\sum_{n\ge0}2^{-n}\sum_{j=0}^{n}(-1)^j\binom nj\frac{1}{(2j+1)^2},
\]
and for every $n$ the inner sum is a number in the interval $(0,1]$.
\end{lemma}

\begin{proof}
\emph{Step 1: proof of \textup{(i)}.} Since $(5+i)^4(239-i)=114244\,(1+i)$, the number $4\arctan\frac15-\arctan\frac1{239}$
differs from $\pi/4$ by a multiple of $2\pi$. It lies between $0$ and $1$, so it equals $\pi/4$.

The series in \textup{(i)} is the Taylor series
of the arctangent about $0$, evaluated at $1/x$. Its terms alternate in sign and decrease in modulus, so its sum lies between
any two consecutive partial sums.

\emph{Step 2: proof of \textup{(ii)}.} For $0<x\le1$,
\[
\frac{1}{1+x^2}=\frac12\cdot\frac{1}{1-\frac12(1-x^2)}=\sum_{n\ge0}2^{-n-1}(1-x^2)^n .
\]
By \eqref{eq:J0-integral} and an integration by parts,
\[
J_0=2\int_0^1\frac{-\ln x}{1+x^2}\,dx,\qquad\int_0^1(-\ln x)\,x^{2j}\,dx=\frac{1}{(2j+1)^2}.
\]

We integrate term by term, which is justified by positivity, and expand $(1-x^2)^n$ by the binomial theorem. The inner sum
equals $\int_0^1(-\ln x)(1-x^2)^n\,dx$. This number is positive and at most $\int_0^1(-\ln x)\,dx=1$.
\end{proof}

\begin{lemma}\label{lem:enclosure}
The numbers $a$ and $C$ satisfy \eqref{eq:enclosure}, and
\begin{equation}\label{eq:bits}
2.03169194872<\frac{2C}{\ln2}<2.03169194873 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: two signs suffice.} Let $b_-$ and $b_+$ be the positive numbers with
\[
\sqrt{1+b_-^2}=4.46166077951119,\qquad\sqrt{1+b_+^2}=4.46166077951121 .
\]
By Lemma~\ref{lem:root} the function $\ell_1-\ell_2$ is strictly increasing, and its zero
is $b$. It therefore suffices to show $\ell_1(b_-)<\ell_2(b_-)$ and $\ell_1(b_+)>\ell_2(b_+)$. Then $b_-<b<b_+$, which is the
enclosure of $a=\sqrt{1+b^2}$.

\emph{Step 2: the two series.} We use the two series \eqref{eq:series} at $b_-$ and at $b_+$, each truncated after $940$
terms. The number $q$ is
$4.46166077951119^{-2}$ at $b_-$ and $4.46166077951121^{-2}$ at $b_+$.

By Lemma~\ref{lem:series}, $\beta_n\le1$ and $J_n\le J_0<2$, so the two tails satisfy
\[
0\le\sum_{n\ge940}\beta_n(1-q)^nJ_n\le\frac{2(1-q)^{940}}{q},\qquad0\le\sum_{n\ge940}\beta_n^2q^n\le\frac{q^{940}}{1-q}.
\]
With $940$ terms both tail bounds are less than $10^{-19}$, far below the differences in Step~3.

The partial sums are evaluated in rational arithmetic from the recurrence \eqref{eq:recurrence}. The numbers $J_n$ and $E_n$
of the recurrence, the factors $\beta_n(1-q)^n$ and $\beta_n^2q^n$, the terms of the first partial sum and the two tail
bounds are rounded to multiples of $10^{-44}$, each in the direction that weakens the inequality to be proved.

The number
$\pi$ is enclosed by the
partial sums with $70$ and with $71$ terms of the two series of Lemma~\ref{lem:pi-J0}(i). The number $J_0$ is enclosed by the first
$80$ terms of the series of Lemma~\ref{lem:pi-J0}(ii) and the bound $2^{-79}$ for the sum of the remaining terms.

\emph{Step 3: the results for $a$ and $C$.} The results are
\begin{align*}
\ell_1(b_-)-\ell_2(b_-)&<-6.5\cdot10^{-15},\\
\ell_1(b_+)-\ell_2(b_+)&>6.8\cdot10^{-15} .
\end{align*}
The enclosure of $C=\pi/a$ follows from that of $a$ and of $\pi$: the quotients of the bounds are
$\pi/4.46166077951121>0.704130773010933$ and $\pi/4.46166077951119<0.704130773010937$.

\emph{Step 4: the value in bits.} The series
\[
\ln2=\ln\frac{1+\frac13}{1-\frac13}=2\sum_{j\ge0}\frac{1}{(2j+1)\,3^{2j+1}}
\]
has positive terms, and each term is less than one ninth of the preceding one. The terms after the first thirteen therefore
sum to at most $\frac98$ of the fourteenth term, that is, to at most $\frac{9}{4\cdot27\cdot3^{27}}<1.1\cdot10^{-14}$. The
first thirteen terms sum to a number between $0.69314718055993$ and $0.69314718055994$. Hence
$0.693147180559<\ln2<0.693147180560$, and with \eqref{eq:enclosure}
\begin{align*}
\frac{2C}{\ln2}&>\frac{2\cdot0.70413077301093}{0.693147180560}>2.03169194872,\\
\frac{2C}{\ln2}&<\frac{2\cdot0.70413077301094}{0.693147180559}<2.03169194873 .\qedhere
\end{align*}
\end{proof}

The computations in the proofs of Lemmas~\ref{lem:four} and~\ref{lem:enclosure} are carried out by a program of the
archive that accompanies this paper (see the section on data availability at the end). The program uses only the integer and rational arithmetic of the Python standard library, checks the inequalities that
the two proofs obtain by computation, and prints the computed bounds.

\section{Sharpness of the operator bound}\label{sec:sharp}

Let
\begin{equation}\label{eq:Cstar}
C_*=\sup\,\norm{\{\atanh Z,K\}},
\end{equation}
where the supremum is over real symmetric matrices $Z$ and $K$ of all finite sizes with $-I\le Z\pm K\le I$ and $\norm Z<1$.

\begin{theorem}\label{thm:operator}
The supremum $C_*$ equals $C$.
\end{theorem}

The inequality $C_*\le C$ follows from Propositions~\ref{prop:law} and~\ref{prop:criterion}. For the reverse
inequality, every number $C'>C_*$ admits a probability measure satisfying an inequality of the form \eqref{eq:scalar}
(Proposition~\ref{prop:law2}), and for $C'<C$ such a measure contradicts Cauchy's theorem applied to the functions of
Section~\ref{sec:law} (Section~\ref{sec:contour}).

\subsection{Duality on a finite set of nodes}\label{sec:dual}

In the proof of Proposition~\ref{prop:criterion} the bound $C_0$ came from vectors $f_\pm(s)$ as in Lemma~\ref{lem:cost}: their
inner products have the difference $s+s'$ by \eqref{eq:kernel}, and their cost is at most $C_0$. Conversely, on
a finite set of numbers $s_1,\dots,s_n$, for every $C'>C_*$ there are four positive semidefinite matrices with the same two
properties (Lemma~\ref{lem:dual}). In Lemma~\ref{lem:normal} they become Gram matrices of vectors, where the sign $\epsilon'$ distinguishes the families
$f_+$ and $f_-$ and the sign $\epsilon$ the two eigenvalues of $J_\pm$.

\begin{lemma}\label{lem:dual}
Let $s_1,\dots,s_n$ be distinct real numbers and let $C'>C_*$. There are real positive semidefinite
$n\times n$ matrices $X_{\epsilon\epsilon'}$, indexed by signs $\epsilon,\epsilon'\in\{1,-1\}$, such that
\begin{equation}\label{eq:dual}
\sum_{\epsilon,\epsilon'}\epsilon'\,(X_{\epsilon\epsilon'})_{jl}=s_j+s_l\quad\text{for all }j,l,\qquad
\sum_{\epsilon,\epsilon'}(1+\epsilon\tanh s_j)\,(X_{\epsilon\epsilon'})_{jj}\le C'\quad\text{for all }j .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: a closed convex cone.} Let $\mathcal Q$ be the set of pairs
\[
\Bigl(\sum_{\epsilon,\epsilon'}\epsilon' X_{\epsilon\epsilon'},\ \Bigl(\sum_{\epsilon,\epsilon'}(1+\epsilon\tanh s_j)(X_{\epsilon\epsilon'})_{jj}+h_j\Bigr)_{j=1}^n\Bigr)
\]
in the space of real symmetric $n\times n$ matrices times $\R^n$, where the four matrices $X_{\epsilon\epsilon'}$ are positive
semidefinite and $h_j\ge0$. The assertion of the lemma is that $\mathcal Q$ contains the pair formed by the matrix $(s_j+s_l)$
and the constant vector with entries $C'$; the numbers $h_j$ turn the inequalities of \eqref{eq:dual} into equalities. The set
$\mathcal Q$ is a convex cone.

The cone $\mathcal Q$ is closed. If the second coordinate of a point of $\mathcal Q$ is at most $\beta$ in every entry, then,
with $\beta_0=\min_j(1-\abs{\tanh s_j})>0$,
\[
\beta_0\sum_{\epsilon,\epsilon'}(X_{\epsilon\epsilon'})_{jj}+h_j\le\beta\qquad\text{for every }j .
\]
The diagonal entries of the four matrices are then at most $\beta/\beta_0$, their other entries are bounded by the same number
because the matrices are positive semidefinite, and $0\le h_j\le\beta$. The points of a convergent sequence in $\mathcal Q$ are
therefore produced by bounded sequences of matrices $X_{\epsilon\epsilon'}$ and of numbers $h_j$, and a limit point of these
sequences produces the limit.

\emph{Step 2: separation.} Suppose that $\mathcal Q$ does not contain the pair formed by the matrix $(s_j+s_l)$ and the constant
vector with entries $C'$. A point outside a closed convex cone is separated from the cone by a linear functional. Hence there
are a real symmetric matrix $Y$ and a vector $y\in\R^n$ such that the functional $(X,x)\mapsto-\tr(YX)+\sum_jy_jx_j$ is
nonnegative on $\mathcal Q$ and negative at that pair:
\begin{equation}\label{eq:separation}
\sum_{j,l}(s_j+s_l)Y_{jl}>C'\sum_jy_j .
\end{equation}

Nonnegativity on the points with all $X_{\epsilon\epsilon'}=0$ gives $y_j\ge0$. Nonnegativity on the points with all $h_j=0$ and a
single nonzero matrix $X_{\epsilon\epsilon'}$ gives $\tr\bigl(X\,[\diag((1+\epsilon\tanh s_j)y_j)-\epsilon' Y]\bigr)\ge0$ for all positive
semidefinite $X$, that is,
\begin{equation}\label{eq:primal}
\diag\bigl((1+\epsilon\tanh s_j)y_j\bigr)-\epsilon' Y\ge0\qquad\text{for all four pairs of signs }(\epsilon,\epsilon').
\end{equation}

\emph{Step 3: matrices $Z$ and $K$ with $\norm{\{\atanh Z,K\}}>C_*$.} If $y=0$, then \eqref{eq:primal} gives $\pm Y\ge0$, so $Y=0$, which contradicts
\eqref{eq:separation}. After division of $y$ and $Y$ by $\sum_jy_j$ we may assume $\sum_jy_j=1$.

If $y_j=0$, the $j$th
diagonal entry of \eqref{eq:primal} gives $Y_{jj}=0$, and then the $j$th row and column of $Y$ vanish, because
the matrix of \eqref{eq:primal} with $\epsilon=\epsilon'=1$ is positive semidefinite and its $j$th diagonal entry vanishes.

Put
\[
\psi_j=\sqrt{y_j},\qquad K_{jl}=\frac{Y_{jl}}{\psi_j\psi_l}\ \text{ if }y_jy_l>0,\qquad K_{jl}=0\ \text{ otherwise},
\]
and $Z=\diag(\tanh s_j)$. Then $\psi$ is a real unit vector and $K$ is real symmetric.

On the coordinates with $y_j>0$ the matrix
$I+\epsilon Z-\epsilon' K$ is the matrix \eqref{eq:primal} multiplied on both sides by $\diag(\psi_j^{-1})$, and on the other
coordinates it is diagonal with entries $1+\epsilon\tanh s_j>0$. Hence $-I\le Z\pm K\le I$, and $\norm Z<1$.

Since
$\atanh Z=\diag(s_j)$,
\[
\ip{\psi}{\{\atanh Z,K\}\psi}=\sum_{j,l}(s_j+s_l)\psi_jK_{jl}\psi_l=\sum_{j,l}(s_j+s_l)Y_{jl}\by{\eqref{eq:separation}}{>}C'>C_* .
\]
This contradicts the definition \eqref{eq:Cstar} of $C_*$.
\end{proof}

\subsection{A normal form}\label{sec:normal}

A \emph{node set} is a finite set $\Gamma$ of real numbers with $-\Gamma=\Gamma$ and $0,1\in\Gamma$.

\begin{lemma}\label{lem:normal}
Let $\Gamma$ be a node set and let $C'>C_*$. There are a finite-dimensional real Hilbert space $\mathcal K$, operators $A$, $B$,
$Q$ and a unit vector $e$ satisfying the hypotheses of Lemma~\ref{lem:cost}, a number $d>0$, and vectors $g_s\in\mathcal K$
with $\ip{g_s}e=d$ for $s\in\Gamma$, such that, in the notation \eqref{eq:f-pm},
\begin{equation}\label{eq:normal}
\mathrm m(s,g_s)\le C'\qquad\text{for every }s\in\Gamma .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: Gram vectors.} Apply Lemma~\ref{lem:dual} to the $n$ elements of $\Gamma$, and index matrix entries by pairs of nodes.
Choose vectors $x_{\epsilon\epsilon'}(s)\in\R^n$, $s\in\Gamma$, whose Gram matrix is $X_{\epsilon\epsilon'}$.

For
$\epsilon'\in\{1,-1\}$, written as an index $\pm$, put
\[
V_{\epsilon'}=\R^n\oplus\R^n,\qquad f_{\epsilon'}(s)=x_{1,\epsilon'}(s)\oplus x_{-1,\epsilon'}(s),\qquad J_{\epsilon'}=I\oplus(-I).
\]
Then \eqref{eq:dual} reads, for all $s,s'\in\Gamma$,
\begin{align}
\ip{f_+(s)}{f_+(s')}-\ip{f_-(s)}{f_-(s')}&=s+s',\label{eq:G1}\\
\ip{f_+(s)}{(I+\tanh s\,J_+)f_+(s)}+\ip{f_-(s)}{(I+\tanh s\,J_-)f_-(s)}&\le C' .\label{eq:G2}
\end{align}
The operators $J_\pm$ are symmetric with $J_\pm^2=I$, and the spaces $V_+$ and $V_-$ have the same dimension.

\emph{Step 2: a symmetry between the two families.} Since $-\Gamma=\Gamma$, the vectors $f_\mp(-s)$ are defined for
$s\in\Gamma$. Replace the data of Step~1 by
\[
\widetilde V_\pm=V_\pm\oplus V_\mp,\qquad\widetilde f_\pm(s)=\frac{f_\pm(s)\oplus f_\mp(-s)}{\sqrt2},\qquad
\widetilde J_\pm=J_\pm\oplus(-J_\mp).
\]

The left side of \eqref{eq:G1} for the new data is $\tfrac12\bigl((s+s')-(-s-s')\bigr)=s+s'$. The left side of \eqref{eq:G2} for the
new data is the mean of the old left sides at $s$ and at $-s$, because $\tanh(-s)=-\tanh s$; it is at most $C'$.

The operators
$\widetilde J_\pm$ are again symmetric with $\widetilde J_\pm^2=I$, and the spaces $\widetilde V_+$ and $\widetilde V_-$ have the
same dimension. The exchange
of the two summands is an orthogonal map $R\colon\widetilde V_+\to\widetilde V_-$ with
$R\widetilde f_+(s)=\widetilde f_-(-s)$.

We drop the tildes. Thus \eqref{eq:G1} and \eqref{eq:G2} hold, and in addition
\begin{equation}\label{eq:sigma}
Rf_+(s)=f_-(-s)\qquad(s\in\Gamma)
\end{equation}
for an orthogonal map $R\colon V_+\to V_-$.

\emph{Step 3: the parts of $f_\pm$ that are affine in $s$.} In the notation \eqref{eq:f-pm} the inner product $\ip{f_+}e$
equals $(d+s/d)/\sqrt2$, an affine function of $s$; Steps~3 to~5 construct a vector $e$ with this property.

The following vectors
measure how far $f_\pm(s)$ is from the affine function of $s$ with the same values at the nodes $0$ and $1$. For $s\in\Gamma$ put
\[
\xi_\pm(s)=f_\pm(s)-f_\pm(0)-s\bigl(f_\pm(1)-f_\pm(0)\bigr),
\]
and let $\mathcal N_\pm\subset V_\pm$ be the span of these vectors.

By \eqref{eq:G1}, for $s,s'\in\Gamma$,
\begin{equation}\label{eq:radical}
\ip{\xi_+(s)}{f_+(s')}-\ip{\xi_-(s)}{f_-(s')}=(s+s')-s'-s\bigl((1+s')-s'\bigr)=0 .
\end{equation}
Taking linear combinations in $s'$, we get $\ip{\xi_+(s)}{\xi_+(s')}=\ip{\xi_-(s)}{\xi_-(s')}$. Hence there is a linear isometry $\iota$ of
$\mathcal N_+$ onto $\mathcal N_-$ with $\iota \xi_+(s)=\xi_-(s)$, and \eqref{eq:radical} says
\begin{equation}\label{eq:iota}
\ip{\xi}{f_+(s')}=\ip{\iota\xi}{f_-(s')}\qquad(\xi\in\mathcal N_+,\ s'\in\Gamma).
\end{equation}

Let $P_\pm$ be the orthogonal projection of $V_\pm$ onto the orthogonal complement of $\mathcal N_\pm$. For $\xi\in\mathcal N_+$,
\[
\ip{\iota\xi}{\iota(I-P_+)f_+(s')}=\ip{\xi}{(I-P_+)f_+(s')}=\ip{\xi}{f_+(s')}\by{\eqref{eq:iota}}{=}\ip{\iota\xi}{f_-(s')} .
\]
The first equality holds because $\iota$ is an isometry, the second because $\xi\in\mathcal N_+$. The vector
$\iota(I-P_+)f_+(s')$ of $\mathcal N_-$ therefore has the same inner products with $\mathcal N_-$ as $f_-(s')$, so it equals
$(I-P_-)f_-(s')$.

Since $\iota$ is an isometry,
\[
\ip{(I-P_+)f_+(s)}{(I-P_+)f_+(s')}=\ip{(I-P_-)f_-(s)}{(I-P_-)f_-(s')} .
\]
Subtracting this from \eqref{eq:G1} gives
\begin{equation}\label{eq:G1P}
\ip{P_+f_+(s)}{P_+f_+(s')}-\ip{P_-f_-(s)}{P_-f_-(s')}=s+s'\qquad(s,s'\in\Gamma).
\end{equation}

Since $P_\pm \xi_\pm(s)=0$, we have
\begin{equation}\label{eq:affine}
P_\pm f_\pm(s)=F_0^\pm+sF_1^\pm,\qquad F_0^\pm=P_\pm f_\pm(0),\qquad F_1^\pm=P_\pm\bigl(f_\pm(1)-f_\pm(0)\bigr).
\end{equation}
Inserting \eqref{eq:affine} in \eqref{eq:G1P} at $(s,s')=(0,1)$ and subtracting the case $(0,0)$ gives
\begin{equation}\label{eq:F-diff}
\ip{F_0^+}{F_1^+}-\ip{F_0^-}{F_1^-}=1 .
\end{equation}

\emph{Step 4: use of the symmetry.} By \eqref{eq:sigma},
\[
R\xi_+(s)=f_-(-s)-f_-(0)-s\bigl(f_-(-1)-f_-(0)\bigr)=\xi_-(-s)-s\,\xi_-(-1),
\]
which lies in $\mathcal N_-$. The spaces $\mathcal N_+$ and $\mathcal N_-$ have the same dimension by the isometry $\iota$ of
Step~3, and $R$ is one-to-one, so $R\mathcal N_+=\mathcal N_-$. The orthogonal map $R$ of $V_+$ onto $V_-$ then sends the
orthogonal complement of $\mathcal N_+$ onto that of $\mathcal N_-$, and $RP_+=P_-R$.

With \eqref{eq:sigma} and \eqref{eq:affine}
at the nodes $0$ and $-1$,
\[
RF_0^+=P_-f_-(0)=F_0^-,\qquad RF_1^+=P_-\bigl(f_-(-1)-f_-(0)\bigr)=-F_1^- .
\]
As $R$ is orthogonal, $\ip{F_0^+}{F_1^+}=-\ip{F_0^-}{F_1^-}$, and \eqref{eq:F-diff} becomes
\begin{equation}\label{eq:F-half}
\ip{F_0^+}{F_1^+}=\frac12 .
\end{equation}

\emph{Step 5: the vector $e$ and the number $d$.} By \eqref{eq:F-half}, $F_0^+\ne0$. Put
\[
e=\frac{F_0^+}{\norm{F_0^+}},\qquad d=\sqrt2\,\norm{F_0^+} .
\]
The vector $e$ is orthogonal to $\mathcal N_+$, so $\ip{f_+(s)}e=\ip{P_+f_+(s)}e$. By \eqref{eq:affine} and \eqref{eq:F-half},
\begin{equation}\label{eq:f-e}
\ip{f_+(s)}e=\ip{F_0^++sF_1^+}{e}=\norm{F_0^+}+\frac{s}{2\norm{F_0^+}}=\frac1{\sqrt2}\Bigl(d+\frac sd\Bigr)\qquad(s\in\Gamma).
\end{equation}

\emph{Step 6: one space.} For $s,s'\in\Gamma$, by \eqref{eq:f-e} and \eqref{eq:G1},
\[
\Bigl\langle f_+(s)-\frac{\sqrt2\,s}{d}\,e,\ f_+(s')-\frac{\sqrt2\,s'}{d}\,e\Bigr\rangle
=\ip{f_+(s)}{f_+(s')}-s-s'=\ip{f_-(s)}{f_-(s')} .
\]
The families $f_-(s)$ in $V_-$ and $f_+(s)-\sqrt2(s/d)e$ in $V_+$ have the same Gram matrix, and the two spaces have the same
dimension. Hence there is an orthogonal map $U\colon V_-\to V_+$ with $Uf_-(s)=f_+(s)-\sqrt2(s/d)e$ for all $s\in\Gamma$.

Put
\[
g_s=\frac{f_+(s)+Uf_-(s)}{\sqrt2},\qquad J_-'=UJ_-U^{-1},\qquad A=\frac{J_++J_-'}2,\qquad B=\frac{J_+-J_-'}2 .
\]
Then $A$ and $B$ are symmetric operators on $V_+$ with $A^2+B^2=\tfrac12(J_+^2+J_-'^2)=I$ and
$AB+BA=\tfrac12(J_+^2-J_-'^2)=0$. Moreover $\ip{g_s}e=d$ by \eqref{eq:f-e}, and
\[
f_+(s)=\frac1{\sqrt2}\Bigl(g_s+\frac sd\,e\Bigr),\qquad Uf_-(s)=\frac1{\sqrt2}\Bigl(g_s-\frac sd\,e\Bigr).
\]

With $J_+=A+B$ and $J_-'=A-B$, the left side of \eqref{eq:G2} is the cost $\mathrm m(s,g_s)$ of \eqref{eq:f-pm}, formed with the
present $A$, $B$, $e$, $d$ and with the vectors $f_+=f_+(s)$ and $f_-=Uf_-(s)$; the definition \eqref{eq:f-pm} does not involve
the symmetry $Q$.

Since $e$ is a unit vector and $A$, $B$ are symmetric,
\begin{align*}
\norm{f_+}^2+\norm{f_-}^2&=\norm{g_s}^2+\frac{s^2}{d^2},\\
\ip{f_+}{Af_+}+\ip{f_-}{Af_-}&=\ip{g_s}{Ag_s}+\frac{s^2}{d^2}\ip e{Ae},\\
\ip{f_+}{Bf_+}-\ip{f_-}{Bf_-}&=\frac{2s}{d}\ip{g_s}{Be}.
\end{align*}
Write $z=\tanh s$. The number $\mathrm m(s,g_s)$ is the first line plus $z$ times the sum of the second and the third, and
\eqref{eq:G2} bounds it by $C'$. For $s\in\Gamma$ we get
\begin{equation}\label{eq:cost-general}
\mathrm m(s,g_s)=\ip{g_s}{(I+zA)g_s}+\frac{2sz}{d}\ip{g_s}{Be}+\frac{s^2}{d^2}\bigl(1+z\ip e{Ae}\bigr)\le C' .
\end{equation}
This differs from \eqref{eq:cost} by the term $(s^2/d^2)\,z\ip e{Ae}$, which vanishes there by the symmetry $Q$.

\emph{Step 7: the symmetry $Q$.} Let $\mathcal K=V_+\oplus V_+$ and
\[
e'=\frac{e\oplus e}{\sqrt2},\qquad g_s'=\frac{g_s\oplus g_{-s}}{\sqrt2},\qquad A'=A\oplus(-A),\qquad B'=B\oplus B,\qquad
Q(x\oplus x')=x'\oplus x .
\]
Then $e'$ is a unit vector, $\ip{g_s'}{e'}=d$, $A'^2+B'^2=I$, $A'B'+B'A'=0$, and $Q$ is an orthogonal involution with
$Qe'=e'$, $QA'=-A'Q$ and $QB'=B'Q$. These are the hypotheses of Lemma~\ref{lem:cost}.

By \eqref{eq:cost} of Lemma~\ref{lem:cost}(i)
for the new data and \eqref{eq:cost-general} for the old data at $s$ and at $-s$,
\[
\mathrm m(s,g_s')=\frac12\Bigl(\ip{g_s}{(I+zA)g_s}+\ip{g_{-s}}{(I-zA)g_{-s}}\Bigr)+\frac{sz}{d}\bigl(\ip{g_s}{Be}+\ip{g_{-s}}{Be}\bigr)
+\frac{s^2}{d^2},
\]
which is the mean of the two left sides of \eqref{eq:cost-general} at $s$ and at $-s$. Hence $\mathrm m(s,g_s')\le C'$, and
the data $(\mathcal K,A',B',Q,e',d,g_s')$ have the required properties.
\end{proof}

\subsection{A scalar inequality for every \texorpdfstring{$C'>C_*$}{C' > C*}}\label{sec:law2}

\begin{proposition}\label{prop:law2}
Let $C'>C_*$. There are a probability measure $\mu'$ on $[-1,1]$ and a number $d>0$ such that, with
$W'(r)=\int d\mu'(x)/(1+irx)$,
\begin{equation}\label{eq:law2}
\bigl|s\,W'(\sinh s)+i\,d^2\sech s\bigr|^2\le C'd^2\,\re W'(\sinh s)\qquad\text{for every real }s .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: one node set.} Let $\Gamma$ be a node set, take the data of Lemma~\ref{lem:normal}, and write $d_\Gamma$ for the
number $d$ of that lemma. Let $\mu_\Gamma$ be the
spectral measure of $-B$ at $e$, and $W_\Gamma$ the function \eqref{eq:W} formed from it.
By
Lemma~\ref{lem:cost}(ii) and \eqref{eq:normal}, for every $s\in\Gamma$,
\[
\frac{d_\Gamma^2}{\re W_\Gamma(\sinh s)}\Bigl|\frac{s}{d_\Gamma^2}W_\Gamma(\sinh s)+i\sech s\Bigr|^2=\min_g\mathrm m(s,g)\le\mathrm m(s,g_s)\le C' .
\]
Multiplication by $d_\Gamma^2\,\re W_\Gamma(\sinh s)$ gives \eqref{eq:law2} for $\mu_\Gamma$, $d_\Gamma$ and all $s\in\Gamma$.

\emph{Step 2: bounds for $d_\Gamma$.} At $s=0$ the cost \eqref{eq:cost} is $\norm{g_0}^2\ge\ip{g_0}e^2=d_\Gamma^2$, and it is at most $C'$ by \eqref{eq:normal}, so
$d_\Gamma^2\le C'$. At $s=1$ the left side of \eqref{eq:law2} is at least $(\re W_\Gamma(\sinh1))^2$, so
$\re W_\Gamma(\sinh1)\le C'd_\Gamma^2$. Since $\mu_\Gamma$ is carried by $[-1,1]$, we have
$\re W_\Gamma(\sinh1)\ge1/(1+\sinh^21)=\sech^21$. Therefore
\begin{equation}\label{eq:d-bounds}
\frac{\sech^21}{C'}\le d_\Gamma^2\le C' .
\end{equation}

\emph{Step 3: the limit.} Let $\Gamma_k$ be the set of multiples of $2^{-k}$ in $[-k,k]$, for $k\ge1$. The sets $\Gamma_k$ are node sets,
they increase, and their union is dense in $\R$.

By weak compactness of the probability measures on $[-1,1]$ and by
\eqref{eq:d-bounds}, a subsequence of $(\mu_{\Gamma_k},d_{\Gamma_k})$ converges to a pair $(\mu',d)$ with $d>0$. For a fixed
real $r$ the function $x\mapsto1/(1+irx)$ is continuous on $[-1,1]$, so $W_{\Gamma_k}(r)\to W'(r)$ along the subsequence.

Each
$s$ in the union belongs to $\Gamma_k$ for all large $k$, and \eqref{eq:law2} passes to the limit at such $s$. Both sides of
\eqref{eq:law2} are continuous in $s$, so the inequality holds for every real $s$.
\end{proof}

For $C'=C$, $d^2=C$ and $\mu'=\mu$, inequality \eqref{eq:law2} is the identity \eqref{eq:law} of Proposition~\ref{prop:law}.

\subsection{The contour argument}\label{sec:contour}

The functions $\phi$, $G$ and $\mathcal L$ are those of Section~\ref{sec:law}, with the notation \eqref{eq:zMD}.

At every
point of $\overline{\Sigma_-}$ other than $-\pi/2$ and $\pm i\arsinh b$ we have $MG-a=D\tanh(\phi/2)$ by \eqref{eq:G}, and with
$D^2=a^2-M^2$,
\[
M\bigl(2aG-M(1+G^2)\bigr)=a^2-M^2-(MG-a)^2=D^2\bigl(1-\tanh^2(\phi/2)\bigr)=\frac{a^2-M^2}{\cosh^2(\phi/2)}.
\]

On the closed half strip $\overline{\Sigma_-}$ define
\begin{equation}\label{eq:P}
\mathcal P(w)=\frac{1}{M\bigl(2aG-M(1+G^2)\bigr)}=\frac{\cosh^2(\phi/2)}{a^2-M^2},
\end{equation}
where the second expression defines $\mathcal P$ at the point $-\pi/2$, at which $M=0$, and the first expression defines
$\mathcal P$ at the two points $\pm i\arsinh b$, at which $a^2-M^2=0$, with the values of $G$ given by Lemma~\ref{lem:axis}(iii).

The function $\mathcal P$ is the weight in the contour integral of the proof of Theorem~\ref{thm:operator}, and the properties of $\mathcal P$
that the proof uses are those of Lemma~\ref{lem:P}.

\begin{lemma}\label{lem:P}
\textup{(i)} The function $\mathcal P$ is holomorphic in $\Sigma_-$ and continuous on $\overline{\Sigma_-}$, and the function
$e^{2\abs{\im w}}\,\mathcal P(w)$ is bounded on $\overline{\Sigma_-}$.

\textup{(ii)} On the left edge $\re w=-\pi/2$ the function $\mathcal P$ is real and positive.

\textup{(iii)} For real $s$ we have $a-\cosh s\,\re G(is)>0$ and
\begin{equation}\label{eq:P-axis}
\cosh s\;\mathcal P(is)=\frac{\overline{G(is)}}{2\,\bigl(a-\cosh s\,\re G(is)\bigr)} .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: regularity.} In $\Sigma_-$ the function $a^2-M^2=D^2$ has no zero, and $\phi$ is holomorphic, so the second
expression in \eqref{eq:P} is holomorphic. By Lemma~\ref{lem:phi} it is continuous on $\overline{\Sigma_-}$ away from the two
points $\pm w_0$, $w_0=i\arsinh b$, where $D$ vanishes.

Near $w_0$ we use the first expression.
At $w_0$ we have $M=a$, the
function $G$ is continuous there by Lemma~\ref{lem:axis}(iii), and the denominator tends to
\[
a\bigl(2aG(w_0)-a(1+G(w_0)^2)\bigr)=-a^2(1-G(w_0))^2 .
\]
This is nonzero because $\im G(w_0)<0$ by Lemma~\ref{lem:axis}(iv). Hence
$\mathcal P$ is continuous at $w_0$.

The symmetries of $D$ and $\phi$ in Lemma~\ref{lem:phi} and of $G$ in Lemma~\ref{lem:G}(iv)
give $\mathcal P(\bar w)=\overline{\mathcal P(w)}$, so $\mathcal P$ is continuous at $-w_0$ as well.

\emph{Step 2: decay.} The function $\phi$ is continuous on $\overline{\Sigma_-}$ and has limits at both ends by
Lemma~\ref{lem:asymp}, so $\cosh^2(\phi/2)$ is bounded. Also $\abs{a^2-M^2}=\abs{b^2+\sin^2w}\ge\sinh^2(\im w)-b^2$. Together
with Step~1 this gives the bound in \textup{(i)}.

\emph{Step 3: the left edge.} For $w=-\pi/2+iy$ with $y>0$, we have $\phi=-i\theta$ with $0<\theta<\pi$ by
Lemma~\ref{lem:left}, and $a^2-M^2=a^2+\sinh^2y$. Hence
\[
\mathcal P(-\pi/2+iy)=\frac{\cos^2(\theta/2)}{a^2+\sinh^2y}>0 .
\]
The same holds for $y<0$ by symmetry, and $\mathcal P(-\pi/2)=1/a^2$ because $\phi(-\pi/2)=0$ by Lemma~\ref{lem:phi}.

\emph{Step 4: the imaginary axis.} Let $w=is$ and $\varrho=\cosh s$. By Lemma~\ref{lem:axis} and the symmetry of $G$ we have
$\abs{G(is)}=1$, so $1+G^2=2G\,\re G$ and the first expression in \eqref{eq:P} becomes $1/(2\varrho G(a-\varrho\re G))$. This is
\eqref{eq:P-axis}, once $a-\varrho\re G>0$ is known.

If $\varrho<a$, then $\varrho\re G\le\varrho<a$. If $\varrho=a$, then $\im G\ne0$ by
Lemma~\ref{lem:axis}(iv), so $\re G<1$ and $\varrho\re G<a$. If $\varrho>a$, then $\re G<a/\varrho$ by Lemma~\ref{lem:axis}(v).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:operator}}]
By Proposition~\ref{prop:law} the hypothesis \eqref{eq:scalar} of Proposition~\ref{prop:criterion} holds with $C_0=C$, and,
by the conclusion of Proposition~\ref{prop:criterion}, $C_*\le C$. For the reverse inequality suppose $C_*<C$, fix $C'$ with $C_*<C'<C$, and
let $\mu'$, $d$ and $W'$ be as in Proposition~\ref{prop:law2}.

\emph{Step 1: a function of positive real part.} By Lemma~\ref{lem:herglotz} the function $\mathcal L$ satisfies
$2/\mathcal L(w)=\cos w\int d\mu(x)/(1+x\sin w)$. The function $\mathcal L_1$ of \eqref{eq:L1} below satisfies the same identity
with $\mu'$ in place of $\mu$.

For $\abs\zeta<1$ and $x=-\cos\tau\in[-1,1]$,
\[
\frac{1-\zeta^2}{1+2x\zeta+\zeta^2}=\frac12\Bigl(\frac{e^{i\tau}+\zeta}{e^{i\tau}-\zeta}+\frac{e^{-i\tau}+\zeta}{e^{-i\tau}-\zeta}\Bigr),
\qquad\re\frac{e^{i\tau}+\zeta}{e^{i\tau}-\zeta}=\frac{1-\abs\zeta^2}{\abs{e^{i\tau}-\zeta}^2}>0 .
\]
Hence the function $\widehat{\mathcal L}_1$ on the unit disc defined by
\[
\frac{2}{\widehat{\mathcal L}_1(\zeta)}=\int\frac{1-\zeta^2}{1+2x\zeta+\zeta^2}\,d\mu'(x)
\]
is holomorphic with $\re \widehat{\mathcal L}_1>0$ and $\widehat{\mathcal L}_1(0)=2$.

Put $\mathcal L_1(w)=\widehat{\mathcal L}_1(\tan(w/2))$ for $w\in\Sigma$. By \eqref{eq:disc},
\begin{equation}\label{eq:L1}
\frac{2}{\mathcal L_1(w)}=\cos w\int\frac{d\mu'(x)}{1+x\sin w},\qquad\text{in particular}\qquad
\mathcal L_1(is)=\frac{2}{\cosh s\;W'(\sinh s)} .
\end{equation}

The function $(\widehat{\mathcal L}_1-2)/(\widehat{\mathcal L}_1+2)$ maps the unit disc into itself and vanishes at $0$. By the Schwarz lemma its modulus is at most
$\abs\zeta$, and therefore
\begin{equation}\label{eq:l1-bound}
\abs{\widehat{\mathcal L}_1(\zeta)}\le\frac{2(1+\abs\zeta)}{1-\abs\zeta}\qquad(\abs\zeta<1).
\end{equation}

\emph{Step 2: the inequality \eqref{eq:law2} says $\abs{G_1}\le1$ on the imaginary axis.} By \eqref{eq:L} the function $G$
satisfies $G(is)=\bigl(\mathcal L(is)-2is/C\bigr)/\cosh s-1$. The function $G_1$ is formed in the same way from
$(d^2/C')\,\mathcal L_1$ and $C'$: for real $s$ let
\[
G_1(is)=\frac{1}{\cosh s}\Bigl(\frac{d^2}{C'}\,\mathcal L_1(is)-\frac{2is}{C'}\Bigr)-1 .
\]

By \eqref{eq:L1}, $1+G_1(is)=\dfrac{2\sech s}{C'W'}\bigl(d^2\sech s-isW'\bigr)$ with $W'=W'(\sinh s)$. The modulus
of the bracket is $\abs{sW'+i\,d^2\sech s}$. The real part of $1+G_1(is)$ is $2d^2\sech^2s\,\re W'/(C'\abs{W'}^2)$, because
$\re(1/W')=\re W'/\abs{W'}^2$. Since $\abs{G_1}^2-1=\abs{1+G_1}^2-2\re(1+G_1)$, we get
\[
\abs{G_1(is)}^2-1=\frac{4\sech^2s}{C'^2\abs{W'}^2}\Bigl(\bigl|sW'+i\,d^2\sech s\bigr|^2-C'd^2\,\re W'\Bigr),
\]
so that \eqref{eq:law2} says
\begin{equation}\label{eq:G1-bound}
\abs{G_1(is)}\le1\qquad\text{for every real }s .
\end{equation}

\emph{Step 3: a sign on the imaginary axis.} By the definitions of $G_1$ and of $\mathcal L$ in \eqref{eq:L},
\begin{equation}\label{eq:difference}
\cosh s\,\bigl(G_1(is)-G(is)\bigr)=\frac{d^2}{C'}\,\mathcal L_1(is)-\mathcal L(is)+2is\Bigl(\frac1C-\frac1{C'}\Bigr).
\end{equation}
By \eqref{eq:P-axis}, \eqref{eq:G1-bound} and $\abs{G(is)}=1$,
\begin{equation}\label{eq:axis-sign}
\re\Bigl(\mathcal P(is)\cosh s\,\bigl(G_1(is)-G(is)\bigr)\Bigr)=\frac{\re\bigl(\overline{G(is)}\,G_1(is)\bigr)-1}{2\,(a-\cosh s\,\re G(is))}\le0 .
\end{equation}

\emph{Step 4: a family of functions on the half strip.} For an integer $j\ge2$ and $w\in\overline{\Sigma_-}$ put
\[
F_j(w)=\mathcal P(w)\Bigl(\frac{d^2}{C'}\,\widehat{\mathcal L}_1\bigl((1-1/j)\tan(w/2)\bigr)-\mathcal L(w)+2w\Bigl(\frac1C-\frac1{C'}\Bigr)\Bigr).
\]
Since $\abs{\tan(w/2)}\le1$ on $\overline\Sigma$, the argument $(1-1/j)\tan(w/2)$ stays in the closed disc of radius $1-1/j$,
on which $\widehat{\mathcal L}_1$ is holomorphic and, by \eqref{eq:l1-bound}, at most $4j$ in modulus. The first term in the
bracket is therefore bounded, holomorphic in $\Sigma_-$ and continuous on $\overline{\Sigma_-}$, with positive real part.

By Lemmas~\ref{lem:L} and~\ref{lem:P}, $F_j$ is holomorphic in $\Sigma_-$ and
continuous on $\overline{\Sigma_-}$. By \eqref{eq:L-growth} and Lemma~\ref{lem:P}(i) the function
\[
\frac{e^{2\abs{\im w}}\,F_j(w)}{e^{\abs{\im w}}+\abs w+1}
\]
is bounded on $\overline{\Sigma_-}$.

\emph{Step 5: Cauchy's theorem.} Integrate $F_j$ over the boundary of the rectangle given by $-\pi/2\le\re w\le0$ and
$\abs{\im w}\le Y$. The integral vanishes. On the two horizontal sides $\abs w\le\pi/2+Y$, so by Step~4 they contribute at most a
constant times $e^{-2Y}(e^Y+Y+3)$, and this factor is at most $4e^{-Y}$ because $Y+3\le3e^Y$ for $Y\ge0$. Letting $Y\to\infty$, we get
\begin{equation}\label{eq:contour}
\int_{-\infty}^{\infty}F_j(is)\,ds=\int_{-\infty}^{\infty}F_j(-\pi/2+iy)\,dy ,
\end{equation}
with absolutely convergent integrals.

\emph{Step 6: the left edge.} On $\re w=-\pi/2$ we have $\re\mathcal L=0$ by Lemma~\ref{lem:L},
$\mathcal P>0$ by Lemma~\ref{lem:P}(ii), and $\re\bigl(2w(1/C-1/C')\bigr)=\pi(1/C'-1/C)$, and the first term of the bracket of
$F_j$ has positive real part by Step~4. Hence
\[
\re F_j(-\pi/2+iy)\ge\pi\Bigl(\frac1{C'}-\frac1C\Bigr)\mathcal P(-\pi/2+iy),
\]
and by \eqref{eq:contour}
\begin{equation}\label{eq:positive}
\re\int_{-\infty}^{\infty}F_j(is)\,ds\ge\pi\Bigl(\frac1{C'}-\frac1C\Bigr)\int_{-\infty}^{\infty}\mathcal P(-\pi/2+iy)\,dy>0
\end{equation}
for every $j$. The lower bound is positive because $C'<C$, and it does not depend on $j$.

\emph{Step 7: the limit $j\to\infty$.} For real $s$ we have $\tan(is/2)=i\tanh(s/2)$. By \eqref{eq:l1-bound},
\[
\bigl|\widehat{\mathcal L}_1\bigl((1-1/j)\,i\tanh(s/2)\bigr)\bigr|\le\frac{2\,(1+\tanh(\abs s/2))}{1-\tanh(\abs s/2)}=2e^{\abs s}
\]
for every $j$.

With Lemma~\ref{lem:P}(i) and \eqref{eq:L-growth}, the functions $F_j(is)$ are dominated by a constant times
$e^{-2\abs s}(e^{\abs s}+\abs s)$, and they converge pointwise to
\[
\mathcal P(is)\Bigl(\frac{d^2}{C'}\,\mathcal L_1(is)-\mathcal L(is)+2is\Bigl(\frac1C-\frac1{C'}\Bigr)\Bigr)
\by{\eqref{eq:difference}}{=}\mathcal P(is)\cosh s\,\bigl(G_1(is)-G(is)\bigr).
\]
By dominated convergence, the integral over $s$ of the real part of the right side is at least the lower bound in
\eqref{eq:positive}, which is positive.
By \eqref{eq:axis-sign} this real part is at most $0$ for every $s$. This contradiction shows $C_*\ge C$.
\end{proof}

\section{Realization by Gaussian states of spins}\label{sec:spin}

\begin{proposition}\label{prop:realization}
Let $Z$ and $K$ be real symmetric $n\times n$ matrices with $-I\le Z\pm K\le I$ and $\norm Z<1$, and let $\psi$ be a real unit
vector of $\R^n$. Let $\mathsf E$ and $\mathsf F$ consist of $n$ qubits each and $\mathsf T$ of $2n+1$ qubits. There are orthogonal
unit vectors $u$ and $v$ of $\mathsf E\otimes\mathsf F\otimes\mathsf T$, with positive definite marginals on $\mathsf E$ and on
$\mathsf F$, such that
\begin{equation}\label{eq:realization}
\Lambda(u,v)=\ip{\psi}{\{\atanh Z,K\}\psi}.
\end{equation}
\end{proposition}

By Theorem~\ref{thm:operator} the supremum of the right side of \eqref{eq:realization} over $Z$, $K$ and $\psi$ of all sizes
is $C$, because replacing $K$ by $-K$ preserves the hypotheses on $Z$ and $K$ and changes the sign of the right side.
With the proposition this gives part~\textup{(b)} of Theorem~\ref{thm:log} (Section~\ref{sec:sharp-vectors}).

The vector $u$ is the sum, divided by $\sqrt2$, of a Gaussian state of $4n+1$ fermionic modes and of a state with one
excitation above it, both written for spins in the representation of Jordan and Wigner~\cite{JW28}; the vector $v$ is $i$
times the difference of the two, divided by $\sqrt2$. The facts about such
states that the proof uses are proved in Sections~\ref{sec:majorana} to~\ref{sec:excitation}.

\subsection{Majorana systems}\label{sec:majorana}

Let $\mathcal Y$ be a real inner product space of dimension $2m$, and let $\Pi=\sigma_z^{\otimes m}$, the parity of $m$ qubits.

\begin{definition}\label{def:majorana}
A \emph{Majorana system} on $m$ qubits is a real linear map $\gamma$ from $\mathcal Y$ to the Hermitian matrices on
$(\Cx^2)^{\otimes m}$ with
\begin{equation}\label{eq:majorana}
\gamma(x)^2=\norm x^2I\qquad\text{and}\qquad\Pi\,\gamma(x)=-\gamma(x)\,\Pi\qquad\text{for all }x\in\mathcal Y .
\end{equation}
\end{definition}

Applying the first relation to $x+y$ gives
\begin{equation}\label{eq:car}
\gamma(x)\gamma(y)+\gamma(y)\gamma(x)=2\ip xy\,I .
\end{equation}
So $\gamma(x)$ is a Hermitian unitary when $\norm x=1$, and $\gamma(x)$ and $\gamma(y)$ anticommute when $x$ and $y$ are orthogonal.

The \emph{Jordan--Wigner system} has $\mathcal Y=\R^{2m}$ and $\gamma(x)=\sum_jx_j\gamma_j$ with
\begin{equation}\label{eq:jw}
\gamma_{2j-1}=\sigma_z^{\otimes(j-1)}\otimes\sigma_x\otimes I^{\otimes(m-j)},\qquad
\gamma_{2j}=\sigma_z^{\otimes(j-1)}\otimes\sigma_y\otimes I^{\otimes(m-j)}\qquad(1\le j\le m).
\end{equation}
These $2m$ matrices are Hermitian, square to $I$, and anticommute pairwise and with $\Pi$, which gives \eqref{eq:majorana}.

We use three ways to pass from one Majorana system $\gamma$ to another. Twisting serves for the marginals on the last qubits
of the Jordan--Wigner system \eqref{eq:last-block}, doubling for the vector with one excitation
(Lemma~\ref{lem:doubling}), and restriction to a block for all marginals (Lemma~\ref{lem:gaussian}\textup{(iv)}).

\emph{Twisting.} For a sign $\epsilon_\Pi\in\{1,-1\}$ put $\tilde\gamma(x)=-i\epsilon_\Pi\,\Pi\,\gamma(x)$. Since $\Pi$ anticommutes
with $\gamma(x)$, the matrix $\tilde\gamma(x)$ is Hermitian and anticommutes with $\Pi$, and
\begin{equation}\label{eq:twist}
\tilde\gamma(x)\tilde\gamma(y)=-\Pi\gamma(x)\Pi\gamma(y)=\gamma(x)\gamma(y)\qquad\text{for all }x,y\in\mathcal Y .
\end{equation}
So $\tilde\gamma$ is a Majorana system on the same qubits, for either sign. In Section~\ref{sec:realization-proof} the sign is
the one of Lemma~\ref{lem:gaussian}\textup{(v)}.

\emph{Doubling.} Add one qubit in front. The map
\begin{equation}\label{eq:doubled}
\hat\gamma(s_1,s_2,x)=s_1\,\sigma_x\otimes I+s_2\,\sigma_y\otimes I+\sigma_z\otimes\gamma(x)\qquad(s_1,s_2\in\R,\ x\in\mathcal Y)
\end{equation}
is a Majorana system on $m+1$ qubits over $\R^2\oplus\mathcal Y$. The three terms are Hermitian with the squares $s_1^2I$,
$s_2^2I$ and $\norm x^2I$ and anticommute with one another, which gives the first relation in \eqref{eq:majorana}. Each of them
anticommutes with the parity $\sigma_z\otimes\Pi$ of $m+1$ qubits, which gives the second.

\emph{Restriction to a block.} Let $m_0$ of the $m$ qubits form a block and let $\mathcal W$ be a subspace of $\mathcal Y$ of
dimension $2m_0$. We say that the block \emph{carries} $\mathcal W$ if for every $x\in\mathcal W$ the matrix $\gamma(x)$ is the
tensor product of a matrix $\gamma_{\mathcal W}(x)$ on the block with the identity on the other $m-m_0$ qubits. Then
$\gamma_{\mathcal W}$ is a Majorana system on the $m_0$ qubits of the block. It is real linear with Hermitian values and
$\gamma_{\mathcal W}(x)^2=\norm x^2I$, because $\gamma$ has these properties.

The parity $\Pi$ is the tensor product of the parity
$\sigma_z^{\otimes m_0}$ of the block and the parity of the other qubits, which is invertible. Since $\gamma(x)$ anticommutes
with $\Pi$, the matrix $\gamma_{\mathcal W}(x)$ anticommutes with $\sigma_z^{\otimes m_0}$.
In the same situation the added qubit and the block carry $\R^2\oplus\mathcal W$ for the doubled system, and the restriction of
$\hat\gamma$ is the doubled system of $\gamma_{\mathcal W}$, by \eqref{eq:doubled}.

For the Jordan--Wigner system the first $m_0$ qubits carry the span of the first $2m_0$ coordinates, by \eqref{eq:jw}. The last
$m_0$ qubits carry the span $\mathcal W$ of the last $2m_0$ coordinates for the twisted system: for $x\in\mathcal W$,
\begin{equation}\label{eq:last-block}
\gamma(x)=\sigma_z^{\otimes(m-m_0)}\otimes\gamma'(x),\qquad
\tilde\gamma(x)=I^{\otimes(m-m_0)}\otimes\bigl(-i\epsilon_\Pi\,\sigma_z^{\otimes m_0}\gamma'(x)\bigr),
\end{equation}
where $\gamma'$ is the Jordan--Wigner system of $m_0$ qubits in these coordinates.

The proofs of Lemmas~\ref{lem:gaussian} and~\ref{lem:doubling} use the facts of Lemma~\ref{lem:majorana} about products of the matrices
$\gamma(x)$.

\begin{lemma}\label{lem:majorana}
Let $\gamma$ be a Majorana system on $m$ qubits, let $x_1,\dots,x_{2m}$ be an orthonormal basis of $\mathcal Y$ and
$g_j=\gamma(x_j)$. For a set $\mathcal I=\{j_1<\dots<j_k\}$ of indices put $g_{\mathcal I}=g_{j_1}\cdots g_{j_k}$, with
$g_\emptyset=I$. Then $g_{\mathcal I}\,g_{\mathcal I'}=\pm g_{\mathcal I''}$ for two sets with symmetric difference
$\mathcal I''$, $\tr g_{\mathcal I}=0$ for $\mathcal I\ne\emptyset$, and the $4^m$ matrices $g_{\mathcal I}$ form a basis of the
space of all matrices on $(\Cx^2)^{\otimes m}$.
\end{lemma}

\begin{proof}
The $g_j$ are Hermitian unitaries that anticommute pairwise, by \eqref{eq:car}. Moving factors past one another and using
$g_j^2=I$ gives the product rule $g_{\mathcal I}\,g_{\mathcal I'}=\pm g_{\mathcal I''}$. The adjoint $g_{\mathcal I}^*$ is the
product of the same factors in the reverse order, so $g_{\mathcal I}^*=\pm g_{\mathcal I}$ and $g_{\mathcal I}^*g_{\mathcal I}=I$.

Let $\mathcal I$ have $k\ge1$ elements. If $k$ is even choose $j\in\mathcal I$, and if $k$ is odd choose $j\notin\mathcal I$, which
is possible because $k$ is odd and $2m$ is even. In both cases $g_j$ anticommutes with an odd number of the factors of $g_{\mathcal I}$ and commutes
with the others, so
\[
\tr g_{\mathcal I}=\tr\bigl(g_j\,g_{\mathcal I}\,g_j\bigr)=-\tr g_{\mathcal I},
\]
and $\tr g_{\mathcal I}=0$.

For $\mathcal I\ne\mathcal I'$ the product rule gives $g_{\mathcal I}^*g_{\mathcal I'}=\pm g_{\mathcal I''}$ with
$\mathcal I''\ne\emptyset$, which has trace zero, and $g_{\mathcal I}^*g_{\mathcal I}=I$ has trace $2^m$. The $4^m$ matrices are
therefore orthogonal for the trace inner product. Their number is the dimension of the space, so they form a basis.
\end{proof}

In Lemma~\ref{lem:doubling} the projection on a vector of $m$ qubits is expressed through a Gaussian state of the doubled system
\eqref{eq:doubled}, which lives on $m+1$ qubits. The two are compared by a linear map from matrices on $m$ qubits to matrices
on $m+1$ qubits.

Let
$q_\pm=\tfrac12(I\pm\sigma_x)$ be the two spectral projections of $\sigma_x$, and for a matrix $X$ on $(\Cx^2)^{\otimes m}$ put
\begin{equation}\label{eq:sharp}
X^\sharp=q_+\otimes X+q_-\otimes\Pi X\Pi .
\end{equation}

The map $X\mapsto X^\sharp$ is linear. Since $q_+$ and $q_-$ are orthogonal projections of trace one with sum $I$, and $\Pi$ is
a Hermitian unitary, it satisfies
\begin{equation}\label{eq:sharp-rules}
(XY)^\sharp=X^\sharp Y^\sharp,\qquad(X^*)^\sharp=(X^\sharp)^*,\qquad I^\sharp=I,\qquad\tr X^\sharp=2\tr X .
\end{equation}
The eigenvalues of $X^\sharp$ are those of $X$, each with twice its multiplicity, because $\Pi X\Pi$ is unitarily equivalent to
$X$.

For a Majorana system $\gamma$ we have $\Pi\gamma(x)\Pi=-\gamma(x)$ and $q_+-q_-=\sigma_x$, and $\sigma_y\sigma_z=i\sigma_x$,
so
\begin{equation}\label{eq:sharp-gamma}
\gamma(x)^\sharp=\sigma_x\otimes\gamma(x)=-i\,\hat\gamma(0,1,0)\,\hat\gamma(0,0,x).
\end{equation}

\begin{lemma}\label{lem:sharp}
A matrix on $(\Cx^2)^{\otimes(m+1)}$ has the form $X^\sharp$ if and only if it commutes with $\sigma_x\otimes I$ and with
$\sigma_z\otimes\Pi$.
\end{lemma}

\begin{proof}
A matrix commutes with $\sigma_x\otimes I=(q_+-q_-)\otimes I$ exactly when it has the form $q_+\otimes X_++q_-\otimes X_-$. Since
$\sigma_zq_\pm\sigma_z=q_\mp$,
\[
(\sigma_z\otimes\Pi)\bigl(q_+\otimes X_++q_-\otimes X_-\bigr)(\sigma_z\otimes\Pi)=q_-\otimes\Pi X_+\Pi+q_+\otimes\Pi X_-\Pi .
\]
This equals $q_+\otimes X_++q_-\otimes X_-$ exactly when $X_-=\Pi X_+\Pi$, that is, when the matrix is $(X_+)^\sharp$.
\end{proof}

\subsection{Gaussian states}\label{sec:gaussian}

Let $J$ be a linear map of $\mathcal Y$ with $\ip x{Jy}=-\ip{Jx}y$ for all $x,y$; we call such a map skew. By the spectral theorem
for real skew-symmetric matrices there are an orthonormal basis $x_1,\dots,x_{2m}$ of $\mathcal Y$ and real numbers
$r_1,\dots,r_m$ with
\begin{equation}\label{eq:normal-form}
Jx_{2j}=r_j\,x_{2j-1},\qquad Jx_{2j-1}=-r_j\,x_{2j}\qquad(1\le j\le m).
\end{equation}
We call such a basis \emph{adapted} to $J$. The Hermitian map $iJ$ of the complexification of $\mathcal Y$ has the eigenvalues
$\pm r_j$, and $\norm J=\max_j\abs{r_j}$.

If a subspace of even dimension is invariant under $J$, so is its orthogonal complement, because $J$ is skew, and adapted bases
of the two restrictions form an adapted basis of $\mathcal Y$.

The proof of Lemma~\ref{lem:doubling} uses two cases. An
orthonormal pair in the kernel of $J$ spans an invariant subspace, so it can be taken as $x_1,x_2$, with $r_1=0$.

If $J^2=-I$, the map $J$ is orthogonal as well as skew. For a unit vector $\xi$ the vectors $J\xi$ and $\xi$ are then
orthonormal and span an invariant subspace, and the basis can be chosen with $x_{2m-1}=J\xi$, $x_{2m}=\xi$ and $r_m=1$.

The marginals of the states of Lemma~\ref{lem:gaussian} are described by compressions. For a subspace $\mathcal W$ of a real
inner product space with orthogonal projection $P_{\mathcal W}$, the \emph{compression} to
$\mathcal W$ of a linear map $J$ of the space is the map $x\mapsto P_{\mathcal W}Jx$ of $\mathcal W$. The compression of a skew
map is skew, and its norm is at most $\norm J$.

The moments of the states of Lemma~\ref{lem:gaussian} are Pfaffians. The Pfaffian of a skew-symmetric $2l\times2l$ matrix $A$ is
\[
\Pf(A)=\frac1{2^l\,l!}\sum_\varpi\operatorname{sgn}(\varpi)\prod_{\nu=1}^lA_{\varpi(2\nu-1),\varpi(2\nu)},
\]
the sum being over the permutations $\varpi$ of $\{1,\dots,2l\}$; the Pfaffian of the empty matrix is $1$.

Three properties follow
from the definition.
\begin{itemize}
\item[(P1)] For vectors $y_1,\dots,y_{2l}$ of $\mathcal Y$ the number $\Pf\bigl(\ip{y_j}{Jy_{j'}}\bigr)_{j,j'}$ is linear in each
$y_j$ and changes sign when two of the vectors are exchanged. Each product in the sum contains every index once, and the exchange
of two vectors composes $\varpi$ with a transposition.
\item[(P2)] If $A$ is the direct sum of the blocks $\bigl(\begin{smallmatrix}0&r_j\\-r_j&0\end{smallmatrix}\bigr)$,
$1\le j\le l$, then $\Pf(A)=r_1\cdots r_l$. The nonzero products are those in which every pair $\{\varpi(2\nu-1),\varpi(2\nu)\}$ is one of
the pairs $\{2j-1,2j\}$. There are $2^l\,l!$ of them, and each contributes $r_1\cdots r_l$, since reversing a pair changes the
sign of $\varpi$ and of the entry, and permuting the pairs is an even permutation.
\item[(P3)] If a row of $A$ vanishes then $\Pf(A)=0$. The index of that row occurs in every product, as a row index or as a
column index, and the column with this index vanishes with the row because $A$ is skew-symmetric.
\end{itemize}

The entropy of a state of Lemma~\ref{lem:gaussian} is a sum of binary entropies. For $0\le p\le1$ let $h(p)=\eta(p)+\eta(1-p)$ be the binary entropy,
with the function $\eta$ of Section~\ref{sec:prelim}. For
a Hermitian matrix $X$ with spectrum in $[0,1]$ the matrix $h(X)$ is defined by the functional calculus, and likewise for a
Hermitian map of a complex inner product space.

\begin{lemma}\label{lem:gaussian}
Let $\gamma$ be a Majorana system on $m$ qubits and $J$ a skew map of $\mathcal Y$ with $\norm J\le1$. Let $x_1,\dots,x_{2m}$ be
a basis adapted to $J$, with the numbers $r_j$ of \eqref{eq:normal-form}, and put
\begin{equation}\label{eq:gauss}
\rho^\gamma_J=\prod_{j=1}^m\tfrac12\bigl(I-i\,r_j\,\gamma(x_{2j-1})\gamma(x_{2j})\bigr).
\end{equation}
\begin{itemize}
\item[\textup{(i)}] The matrix $\rho^\gamma_J$ is positive semidefinite with trace one. Its eigenvalues, with multiplicity, are
the $2^m$ numbers $\prod_j\tfrac12(1+\epsilon_jr_j)$, $\epsilon\in\{1,-1\}^m$. The matrix $\rho^\gamma_J$ is positive definite if and only if $\norm J<1$,
and
\begin{equation}\label{eq:gauss-entropy}
S\bigl(\rho^\gamma_J\bigr)=\sum_{j=1}^mh\Bigl(\frac{1+r_j}2\Bigr)=\frac12\tr h\Bigl(\frac{I+iJ}2\Bigr).
\end{equation}
The last trace is that of a Hermitian map of the complexification of $\mathcal Y$.
\item[\textup{(ii)}] For mutually orthogonal vectors $y_1,\dots,y_k$ of $\mathcal Y$,
\begin{equation}\label{eq:wick}
\tr\rho^\gamma_J\,\gamma(y_1)\cdots\gamma(y_k)=
\begin{cases}i^{k/2}\,\Pf\bigl(\ip{y_j}{Jy_{j'}}\bigr)_{j,j'=1}^k&\text{for even }k,\\[2pt]0&\text{for odd }k,\end{cases}
\end{equation}
and for all $x,y\in\mathcal Y$
\begin{equation}\label{eq:two-point}
\tr\rho^\gamma_J\,\gamma(x)\gamma(y)=\ip xy+i\ip x{Jy}.
\end{equation}
\item[\textup{(iii)}] If a matrix $\rho$ satisfies \eqref{eq:wick} for all lists of distinct vectors of one orthonormal basis of
$\mathcal Y$, including the empty list, for which \eqref{eq:wick} reads $\tr\rho=1$, then $\rho=\rho^\gamma_J$. In particular
$\rho^\gamma_J$ is the same for all adapted bases.
\item[\textup{(iv)}] If a block of $m_0$ qubits carries $\mathcal W$, then the marginal of $\rho^\gamma_J$ on the block is
$\rho^{\gamma_{\mathcal W}}_{J_{\mathcal W}}$, where $J_{\mathcal W}$ is the compression of $J$ to $\mathcal W$.
\item[\textup{(v)}] If $J^2=-I$, then $\rho^\gamma_J$ is the projection on a unit vector $\Omega$, there is a sign
$\epsilon_\Pi\in\{1,-1\}$ with $\Pi\Omega=\epsilon_\Pi\Omega$, and
\begin{equation}\label{eq:annihilate}
\gamma(Jx)\,\Omega=-i\,\gamma(x)\,\Omega\qquad\text{for all }x\in\mathcal Y .
\end{equation}
\end{itemize}
\end{lemma}

The matrices $\rho^\gamma_J$ are the Gaussian states of $m$ fermionic modes, and \eqref{eq:wick} is Wick's theorem for
them in the form with a Pfaffian~\cite[equation~(17)]{Bra05}. The entropy formula \eqref{eq:gauss-entropy} is the one that Vidal,
Latorre, Rico and Kitaev use for a block of a spin chain~\cite[equation~(11); equation~(13) of the arXiv version]{VLRK03}.

\begin{proof}[Proof of Lemma~\textup{\ref{lem:gaussian}}]
Write $g_j=\gamma(x_j)$ and $\tau_j=-i\,g_{2j-1}g_{2j}$.

\emph{Step 1: a family of rank one projections.} By \eqref{eq:car} the $g_j$ are Hermitian unitaries that anticommute pairwise.
Hence each $\tau_j$ is Hermitian with $\tau_j^2=I$, and the $\tau_j$ commute with one another.

For a list of signs
$\epsilon\in\{1,-1\}^m$ the matrix $P_\epsilon=\prod_j\tfrac12(I+\epsilon_j\tau_j)$ is a projection, different lists give
orthogonal projections, and $\sum_\epsilon P_\epsilon=I$. Expanding the product,
\[
P_\epsilon=2^{-m}\Bigl(I+\sum_{\emptyset\ne\mathcal S\subseteq\{1,\dots,m\}}\ \prod_{j\in\mathcal S}\epsilon_j\tau_j\Bigr),
\]
and each product over $\mathcal S\ne\emptyset$ is a multiple of $g_{\mathcal I}$ for the nonempty set
$\mathcal I=\bigcup_{j\in\mathcal S}\{2j-1,2j\}$. By Lemma~\ref{lem:majorana} these terms have trace zero, so $\tr P_\epsilon=1$
and every $P_\epsilon$ has rank one.

\emph{Step 2: proof of \textup{(i)}.} Since $\tau_jP_\epsilon=\epsilon_jP_\epsilon$,
\[
\rho^\gamma_J=\prod_j\tfrac12(I+r_j\tau_j)=\sum_\epsilon\ \prod_j\frac{1+\epsilon_jr_j}2\ P_\epsilon .
\]
The coefficients are nonnegative because $\abs{r_j}\le1$, and they are the probabilities of a product distribution on
$\{1,-1\}^m$. This gives the eigenvalues, the trace, and the first expression in \eqref{eq:gauss-entropy}. All coefficients are
positive exactly when $\abs{r_j}<1$ for all $j$, that is, when $\norm J<1$. The Hermitian map $iJ$ has the eigenvalues $r_j$ and
$-r_j$, and $h(\tfrac{1+r}2)=h(\tfrac{1-r}2)$, which gives the second expression.

\emph{Step 3: the moments for the adapted basis.} Let $j_1,\dots,j_k$ be distinct indices. Expanding \eqref{eq:gauss},
\[
\rho^\gamma_J=2^{-m}\sum_{\mathcal S\subseteq\{1,\dots,m\}}\ \prod_{j\in\mathcal S}(-i\,r_j)\ g_{\mathcal I(\mathcal S)},\qquad
\mathcal I(\mathcal S)=\bigcup_{j\in\mathcal S}\{2j-1,2j\}.
\]
By Lemma~\ref{lem:majorana} the matrix $g_{\mathcal I(\mathcal S)}\,g_{j_1}\cdots g_{j_k}$ is $\pm g_{\mathcal I''}$ for the
symmetric difference $\mathcal I''$ of $\mathcal I(\mathcal S)$ and $\{j_1,\dots,j_k\}$, and its trace vanishes unless
$\{j_1,\dots,j_k\}=\mathcal I(\mathcal S)$. So the left side of \eqref{eq:wick}, for $y_\nu=x_{j_\nu}$, vanishes unless the indices form a
union of pairs $\{2j-1,2j\}$, and in particular for odd $k$.

Let the list be $\mathcal I(\mathcal S)$ in increasing order, where $\mathcal S$ has $l$ elements. The matrices $g_{2j-1}g_{2j}$
commute with one another and have square $-I$, so $g_{\mathcal I(\mathcal S)}^2=(-1)^lI$ and
\[
\tr\rho^\gamma_J\,g_{\mathcal I(\mathcal S)}=(-1)^l\prod_{j\in\mathcal S}(-i\,r_j)=i^l\prod_{j\in\mathcal S}r_j .
\]
By \eqref{eq:normal-form} the matrix $\bigl(\ip{x_{j_\nu}}{Jx_{j_{\nu'}}}\bigr)_{\nu,\nu'}$ is the direct sum of the blocks
$\bigl(\begin{smallmatrix}0&r_j\\-r_j&0\end{smallmatrix}\bigr)$, $j\in\mathcal S$, and (P2) gives \eqref{eq:wick} for this list.

Let $k$ be even and let the indices form no union of pairs. Then some listed index has its partner outside the list. The
corresponding row of $\bigl(\ip{x_{j_\nu}}{Jx_{j_{\nu'}}}\bigr)_{\nu,\nu'}$ vanishes by \eqref{eq:normal-form}, and both sides of
\eqref{eq:wick} are zero, by (P3).

Both sides of \eqref{eq:wick} change sign when two entries of the list are exchanged, the left side by anticommutation and the
right side by (P1). Therefore \eqref{eq:wick} holds for every list of distinct vectors of the adapted basis.

\emph{Step 4: proof of \textup{(ii)}.} Fix $k$ and consider, for arbitrary vectors $y_1,\dots,y_k$ of $\mathcal Y$,
\[
F_k(y_1,\dots,y_k)=\frac1{k!}\sum_\varpi\operatorname{sgn}(\varpi)\,\tr\rho^\gamma_J\,\gamma(y_{\varpi(1)})\cdots\gamma(y_{\varpi(k)}).
\]
This function is linear in each vector and changes sign when two vectors are exchanged. The right side of \eqref{eq:wick} has the
same two properties, by (P1). A function with these properties is determined by its values on lists of distinct vectors of one
basis.

For mutually orthogonal vectors the matrices $\gamma(y_j)$ anticommute, all $k!$ terms of $F_k$ are equal, and $F_k$
is the left side of \eqref{eq:wick}. By Step~3 the function $F_k$ and the right side of \eqref{eq:wick} agree on lists of distinct vectors of the adapted basis. Hence
they agree for all vectors, and \eqref{eq:wick} holds for all mutually orthogonal vectors.

For arbitrary $x$ and $y$, relation \eqref{eq:car} gives
$\gamma(x)\gamma(y)=\ip xy\,I+\tfrac12\bigl(\gamma(x)\gamma(y)-\gamma(y)\gamma(x)\bigr)$, and the trace of $\rho^\gamma_J$ against
the second term is $F_2(x,y)=i\ip x{Jy}$. This is \eqref{eq:two-point}.

\emph{Step 5: proof of \textup{(iii)}.} For an orthonormal basis $y_1,\dots,y_{2m}$ the products of distinct matrices
$\gamma(y_j)$, the empty product $I$ included, form a basis of the space of all matrices, by Lemma~\ref{lem:majorana}. A matrix
$\rho$ is determined by the numbers $\tr\rho X$ for $X$ in a basis, and \eqref{eq:wick} gives these numbers in terms of $J$. By
\textup{(ii)} the matrix $\rho^\gamma_J$ built from any adapted basis has these numbers. Hence every matrix $\rho$ with these
numbers equals $\rho^\gamma_J$, and the matrices \eqref{eq:gauss} built from two adapted bases are equal.

\emph{Step 6: proof of \textup{(iv)}.} The compression $J_{\mathcal W}$ is a skew map of $\mathcal W$ of norm at most one, so the
state $\rho^{\gamma_{\mathcal W}}_{J_{\mathcal W}}$ is defined.

Let $y_1,\dots,y_{2m_0}$ be an orthonormal basis of $\mathcal W$
and let $\rho_{\mathcal W}$ be the marginal of $\rho^\gamma_J$ on the block. The block carries $\mathcal W$, so for
$y\in\mathcal W$ the matrix $\gamma(y)$ is the tensor product of $\gamma_{\mathcal W}(y)$ with the identity. By the definition of
the marginal, for distinct indices $j_1,\dots,j_k$,
\[
\tr\rho_{\mathcal W}\,\gamma_{\mathcal W}(y_{j_1})\cdots\gamma_{\mathcal W}(y_{j_k})=\tr\rho^\gamma_J\,\gamma(y_{j_1})\cdots\gamma(y_{j_k}),
\]
and the right side is given by \eqref{eq:wick}.

For the empty list both sides are $1$. For vectors of $\mathcal W$ we have
$\ip{y}{Jy'}=\ip{y}{J_{\mathcal W}y'}$. So $\rho_{\mathcal W}$ satisfies \eqref{eq:wick} for the system $\gamma_{\mathcal W}$, the
skew map $J_{\mathcal W}$ and this basis, and \textup{(iii)} gives
$\rho_{\mathcal W}=\rho^{\gamma_{\mathcal W}}_{J_{\mathcal W}}$.

\emph{Step 7: proof of \textup{(v)}.} If $J^2=-I$ then $r_j^2=1$ for all $j$ by \eqref{eq:normal-form}, and
$\rho^\gamma_J=P_\epsilon$ for $\epsilon=(r_1,\dots,r_m)$. By Step~1 this is the projection on a unit vector $\Omega$.

Every
$\tau_j$ commutes with $\Pi$, so $\rho^\gamma_J$ commutes with $\Pi$ and $\Pi\Omega$ is a multiple of $\Omega$. The multiple is
$1$ or $-1$ because $\Pi$ is a Hermitian unitary.

For \eqref{eq:annihilate} we use that $J$ is orthogonal and skew, so $\norm{Jx}=\norm x$ and $\ip{Jx}x=0$. By \eqref{eq:two-point},
\begin{align*}
\norm{\bigl(\gamma(Jx)+i\gamma(x)\bigr)\Omega}^2
&=\norm{Jx}^2+\norm x^2+i\,\tr\rho^\gamma_J\bigl(\gamma(Jx)\gamma(x)-\gamma(x)\gamma(Jx)\bigr)\\
&=2\norm x^2+i\bigl(i\ip{Jx}{Jx}-i\ip x{J^2x}\bigr)=0 .\qedhere
\end{align*}
\end{proof}

\subsection{A Gaussian state with one excitation}\label{sec:excitation}

Throughout this subsection $\gamma$ is a Majorana system on $m$ qubits, $J$ is a skew map of $\mathcal Y$ with $J^2=-I$, and
$\Omega$ is the unit vector of Lemma~\ref{lem:gaussian}\textup{(v)}.

For vectors $\xi,\zeta$ of $\mathcal Y$ we write
$\zeta\xi^{\top}$ for the map $x\mapsto\ip\xi x\,\zeta$.

Let $\xi$ be a unit vector of $\mathcal Y$, and put
\begin{equation}\label{eq:J0}
\zeta=J\xi,\qquad J_0=J-\zeta\xi^{\top}+\xi\zeta^{\top},\qquad \Omega_\xi=\frac{\Omega+\gamma(\xi)\,\Omega}{\sqrt2}.
\end{equation}
We call $\gamma(\xi)\,\Omega$ an excitation of $\Omega$; the vector $\Omega_\xi$ is the superposition of $\Omega$ with this
excitation.

The map $J$ is orthogonal as well as skew, so $\xi$ and $\zeta$ are orthonormal, and $J\zeta=J^2\xi=-\xi$. Hence
\begin{equation}\label{eq:J0-rules}
J_0\xi=0,\qquad J_0\zeta=0,\qquad J_0x=Jx\quad\text{for }x\perp\xi,\zeta .
\end{equation}

The map $J$ preserves the orthogonal complement of $\xi$ and $\zeta$, since $\ip{Jx}\xi=-\ip x\zeta$ and $\ip{Jx}\zeta=\ip x\xi$.
So $J_0$ is the map $J$ of this complement, extended by zero to the span of $\xi$ and $\zeta$.

The vector $\Omega_\xi$ and its marginals are described by a skew map on a space with one more dimension
(Lemmas~\ref{lem:doubling} and~\ref{lem:row-entropy}). For a subspace $\mathcal W$ of $\mathcal Y$ with orthogonal projection
$P_{\mathcal W}$, let $M_{\mathcal W}(\xi)$ be the linear map of $\R\oplus\mathcal W$ given by
\begin{equation}\label{eq:M-W}
M_{\mathcal W}(\xi)\,(s,x)=\bigl(\ip\xi x,\ -s\,P_{\mathcal W}\xi+P_{\mathcal W}J_0x\bigr),
\end{equation}
and write $M(\xi)$ for $\mathcal W=\mathcal Y$.

For two vectors $(s,x)$ and $(s',x')$ of $\R\oplus\mathcal W$,
\[
\ip{(s',x')}{M_{\mathcal W}(\xi)\,(s,x)}=s'\ip\xi x-s\ip\xi{x'}+\ip{x'}{J_0x},
\]
which changes sign when the two vectors are exchanged, because $J_0$ is the sum of the skew maps $J$ and
$\xi\zeta^{\top}-\zeta\xi^{\top}$. So $M_{\mathcal W}(\xi)$ is skew, and by
\eqref{eq:M-W} it is the compression of $M(\xi)$ to $\R\oplus\mathcal W$.

\begin{lemma}\label{lem:doubling}
The vector $\Omega_\xi$ is a unit vector, $\norm{M(\xi)}\le1$, and for the doubled system \eqref{eq:doubled}
\begin{equation}\label{eq:doubling}
\rho^{\hat\gamma}_{0\oplus M(\xi)}=\tfrac12\bigl(\ket{\Omega_\xi}\bra{\Omega_\xi}\bigr)^\sharp .
\end{equation}
Here $0\oplus M(\xi)$ is the skew map $(s_1,s_2,x)\mapsto(0,M(\xi)(s_2,x))$ of $\R^2\oplus\mathcal Y$.
\end{lemma}

\begin{proof}
For $x\perp\xi,\zeta$ write $\mathfrak a_x=\gamma(Jx)+i\gamma(x)$.

\emph{Step 1: three properties of $\Omega_\xi$.} By \eqref{eq:wick} with $k=1$ we have $\ip\Omega{\gamma(\xi)\Omega}=0$, and
$\gamma(\xi)$ is unitary, so $\norm{\Omega_\xi}=1$.

Since $\gamma(\xi)^2=I$,
\begin{equation}\label{eq:u-fixed}
\gamma(\xi)\,\Omega_\xi=\Omega_\xi .
\end{equation}

For $x\perp\xi,\zeta$ both $x$ and $Jx$ are orthogonal to $\xi$, so $\mathfrak a_x$ anticommutes with $\gamma(\xi)$, and by
\eqref{eq:annihilate}
\begin{equation}\label{eq:u-killed}
\mathfrak a_x\,\Omega_\xi=\frac{\mathfrak a_x\Omega-\gamma(\xi)\,\mathfrak a_x\Omega}{\sqrt2}=0 .
\end{equation}

\emph{Step 2: the solutions of \eqref{eq:u-fixed} and \eqref{eq:u-killed} form a line.} Since $J^2=-I$, there is a basis
adapted to $J$ with $x_{2m-1}=\zeta$, $x_{2m}=\xi$ and $r_m=1$ (Section~\ref{sec:gaussian}); put $g_j=\gamma(x_j)$ and
$\tau_j=-i\,g_{2j-1}g_{2j}$. By \eqref{eq:car} the
$g_j$ are Hermitian unitaries that anticommute pairwise. So the $\tau_j$ are Hermitian, satisfy $\tau_j^2=I$ and commute with one
another, and $g_{2m}$ commutes with $\tau_j$ for $j<m$.

For $j<m$ and $x=x_{2j}$ we have $Jx=r_jx_{2j-1}$ with $r_j^2=1$, hence
$\mathfrak a_x=r_jg_{2j-1}+i\,g_{2j}$ and
\[
\mathfrak a_x^*\mathfrak a_x=2I+i\,r_j\bigl(g_{2j-1}g_{2j}-g_{2j}g_{2j-1}\bigr)=2\,(I-r_j\tau_j).
\]

Let $\varphi$ be a vector with $\gamma(\xi)\varphi=\varphi$ and $\mathfrak a_x\varphi=0$ for all $x\perp\xi,\zeta$. Then
$g_{2m}\varphi=\varphi$, and $r_j\tau_j\varphi=\varphi$ for $j<m$ by the display, that is, $\tau_j\varphi=r_j\varphi$. So
$\varphi$ is fixed by the product of commuting projections
\[
\tfrac12(I+g_{2m})\prod_{j<m}\tfrac12(I+r_j\tau_j).
\]
Expanded, this product is $2^{-m}$ times the sum of $I$ and of multiples of matrices $g_{\mathcal I}$ with
$\mathcal I\ne\emptyset$, in the notation of Lemma~\ref{lem:majorana}. By that lemma the product has trace one. So the solutions
form a space of dimension at most one, and by Step~1 it is the line spanned by $\Omega_\xi$.

\emph{Step 3: $M(\xi)$ is a contraction.} Decompose $x=\ip\xi x\,\xi+\ip\zeta x\,\zeta+x'$ with $x'\perp\xi,\zeta$. By
\eqref{eq:J0-rules}, $J_0x=Jx'$ is orthogonal to $\xi$ and has norm $\norm{x'}$. Hence
\[
\norm{M(\xi)(s,x)}^2=\ip\xi x^2+s^2+\norm{x'}^2=s^2+\norm x^2-\ip\zeta x^2\le s^2+\norm x^2 .
\]

\emph{Step 4: the Gaussian state has the form $\tfrac12(\rho')^\sharp$.} The map $0\oplus M(\xi)$ is skew, and its norm is at
most one by Step~3, so the state $\hat\rho=\rho^{\hat\gamma}_{0\oplus M(\xi)}$ of Lemma~\ref{lem:gaussian} is defined.

The
vectors $(1,0,0)$ and $(0,0,\zeta)$ are orthonormal and lie in the kernel of $0\oplus M(\xi)$, by \eqref{eq:J0-rules}. Choose an
adapted basis that begins with these two vectors, as in Section~\ref{sec:gaussian}.

In \eqref{eq:gauss} the first factor is $\tfrac12I$, and the other factors are
polynomials in products $\hat\gamma(y)\hat\gamma(y')$ with $y,y'$ orthogonal to $(1,0,0)$. The matrix
$\hat\gamma(1,0,0)=\sigma_x\otimes I$ anticommutes with $\hat\gamma(y)$ for such $y$, so it commutes with $\hat\rho$. The parity
$\sigma_z\otimes\Pi$ anticommutes with every $\hat\gamma(y)$, so it commutes with $\hat\rho$ as well.

By Lemma~\ref{lem:sharp} there is a matrix $\rho'$ on $(\Cx^2)^{\otimes m}$ with $\hat\rho=\tfrac12(\rho')^\sharp$. By
\eqref{eq:sharp} the matrix $\rho'$ is Hermitian because $\hat\rho$ is, and its eigenvalues are twice those of $\hat\rho$. So
$\rho'$ is positive semidefinite, and $\tr\rho'=\tr\hat\rho=1$ by \eqref{eq:sharp-rules}.

For every matrix $X$ on $(\Cx^2)^{\otimes m}$,
\begin{equation}\label{eq:rho-prime}
\tr\hat\rho\,X^\sharp\by{\eqref{eq:sharp-rules}}{=}\tfrac12\tr(\rho'X)^\sharp=\tr\rho'X .
\end{equation}

\emph{Step 5: $\gamma(\xi)\rho'=\rho'$.} By \eqref{eq:J0-rules} and \eqref{eq:M-W}, the map $0\oplus M(\xi)$ sends $(0,0,\xi)$ to
$(0,1,0)$. Therefore
\[
\tr\rho'\gamma(\xi)\by{\eqref{eq:rho-prime},\eqref{eq:sharp-gamma}}{=}-i\,\tr\hat\rho\,\hat\gamma(0,1,0)\,\hat\gamma(0,0,\xi)
\by{\eqref{eq:two-point}}{=}-i\cdot i\,\ip{(0,1,0)}{(0,1,0)}=1 .
\]
So $\tr\rho'(I-\gamma(\xi))=0$. Since $I-\gamma(\xi)=\tfrac12(I-\gamma(\xi))^2$ and $\rho'$ are positive semidefinite, this gives
$(I-\gamma(\xi))\rho'=0$.

\emph{Step 6: $\mathfrak a_x\rho'=0$ for $x\perp\xi,\zeta$.} By \eqref{eq:sharp-rules} and \eqref{eq:sharp-gamma},
\[
\mathfrak a_x^\sharp=-i\,\hat\gamma(0,1,0)\bigl(\hat\gamma(0,0,Jx)+i\hat\gamma(0,0,x)\bigr),
\]
and $\hat\gamma(0,1,0)^2=I$. Hence
\[
(\mathfrak a_x^*\mathfrak a_x)^\sharp=2\norm x^2I+i\bigl(\hat\gamma(0,0,Jx)\hat\gamma(0,0,x)-\hat\gamma(0,0,x)\hat\gamma(0,0,Jx)\bigr).
\]

By \eqref{eq:J0-rules} the map $0\oplus M(\xi)$ sends $(0,0,x)$ to $(0,0,Jx)$ and $(0,0,Jx)$ to $(0,0,-x)$. With
\eqref{eq:two-point} and \eqref{eq:rho-prime},
\[
\tr\rho'\mathfrak a_x^*\mathfrak a_x=2\norm x^2+i\bigl(i\norm{Jx}^2+i\norm x^2\bigr)=0,
\]
and therefore $\mathfrak a_x\rho'=0$.

\emph{Step 7: conclusion.} By Steps~5 and~6 every vector in the range of $\rho'$ solves \eqref{eq:u-fixed} and
\eqref{eq:u-killed}. By Step~2 the range is spanned by $\Omega_\xi$, and $\rho'=\ket{\Omega_\xi}\bra{\Omega_\xi}$ because $\tr\rho'=1$.
\end{proof}

The entropies of the marginals of $\Omega_\xi$ follow from Lemma~\ref{lem:doubling} and parts~\textup{(i)}
and~\textup{(iv)} of Lemma~\ref{lem:gaussian}.

\begin{lemma}\label{lem:row-entropy}
Let a block of $m_0$ qubits carry the subspace $\mathcal W$, and let $\rho$ be the marginal of $\Omega_\xi$ on the block. Then
\begin{equation}\label{eq:row-entropy}
S(\rho)=\frac12\tr h\Bigl(\frac{I+iM_{\mathcal W}(\xi)}2\Bigr)-\frac12\ln2 ,
\end{equation}
and $\rho$ is positive definite if $\norm{M_{\mathcal W}(\xi)}<1$. The marginal of $\Omega_{-\xi}$ on the block has the same entropy.
\end{lemma}

\begin{proof}
\emph{Step 1: a Gaussian marginal.} The added qubit and the block carry $\R^2\oplus\mathcal W$ for $\hat\gamma$, and the compression of $0\oplus M(\xi)$ to this
subspace is $0\oplus M_{\mathcal W}(\xi)$. By Lemma~\ref{lem:gaussian}\textup{(iv)} the marginal of
$\rho^{\hat\gamma}_{0\oplus M(\xi)}$ on these $m_0+1$ qubits is a Gaussian state $\rho_1$ with the skew map
$0\oplus M_{\mathcal W}(\xi)$.

\emph{Step 2: the marginal in terms of $\rho$.} By \eqref{eq:doubling} of Lemma~\ref{lem:doubling} and by \eqref{eq:sharp} the same marginal is the partial trace over the other $m-m_0$ qubits of
\[
\tfrac12\bigl(q_+\otimes\ket{\Omega_\xi}\bra{\Omega_\xi}+q_-\otimes\Pi\ket{\Omega_\xi}\bra{\Omega_\xi}\Pi\bigr).
\]
The parity $\Pi$ is the tensor product of the parity $\sigma_z^{\otimes m_0}$ of the block and the parity of the other qubits,
so
\[
\rho_1=\tfrac12\bigl(q_+\otimes\rho+q_-\otimes\sigma_z^{\otimes m_0}\rho\,\sigma_z^{\otimes m_0}\bigr).
\]

The eigenvalues of $\rho_1$ are those of $\tfrac12\rho$, each with twice its multiplicity. Hence
\[
S(\rho_1)=S(\rho)+\ln2,
\]
and $\rho$ is positive definite when $\rho_1$ is.

\emph{Step 3: the entropy.} The map $0\oplus M_{\mathcal W}(\xi)$ of $\R^2\oplus\mathcal W=\R\oplus(\R\oplus\mathcal W)$ vanishes on the first summand,
which contributes $h(\tfrac12)=\ln2$ to the trace in \eqref{eq:gauss-entropy}. Hence
\[
S(\rho_1)=\frac12\tr h\Bigl(\frac{I+i\,(0\oplus M_{\mathcal W}(\xi))}2\Bigr)=\frac12\ln2+\frac12\tr h\Bigl(\frac{I+iM_{\mathcal W}(\xi)}2\Bigr),
\]
which gives \eqref{eq:row-entropy}. By Lemma~\ref{lem:gaussian}\textup{(i)}, $\rho_1$ is positive definite when
$\norm{M_{\mathcal W}(\xi)}<1$.

\emph{Step 4: the vector $\Omega_{-\xi}$.} Replacing $\xi$ by $-\xi$ replaces $\zeta$ by $-\zeta$ and leaves $J_0$ unchanged. The map $M_{\mathcal W}(-\xi)$ is the conjugate
of $M_{\mathcal W}(\xi)$ by the orthogonal map $(s,x)\mapsto(-s,x)$, so the right side of \eqref{eq:row-entropy} is the same for
$-\xi$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:realization}}\label{sec:realization-proof}

Vectors of $\R^d$ are columns and ${}^{\top}$ is the transpose, so that $\xi^{\top}x=\ip\xi x$.

For a real symmetric
$n\times n$ matrix $R$ let $\widehat R$ be the real skew-symmetric matrix of size $2n+1$ given, in the decomposition
$\R^{2n+1}=\R^n\oplus\R^n\oplus\R$, by
\begin{equation}\label{eq:hat}
\widehat R=\begin{pmatrix}0&R&0\\-R&0&0\\0&0&0\end{pmatrix}.
\end{equation}
Then $\widehat R^{\top}\widehat R$ is the block diagonal matrix with blocks $R^2$, $R^2$, $0$, so $\norm{\widehat R}=\norm R$.

Let $\psi_0=(\psi,0,0)$, a unit vector of $\R^{2n+1}$. For every real symmetric $n\times n$ matrix $R$ the vector $\widehat R\psi_0=(0,-R\psi,0)$ is
orthogonal to $\psi_0$.

The last coordinate, on which $\widehat R$ vanishes, makes the orthogonal complement of $\psi_0$ in $\R^{2n+1}$
of even dimension $2n$. In Step~3 below one copy of this complement corresponds to the $n$ qubits of $\mathsf E$, two
dimensions to each qubit, and a second copy to the $n$ qubits of $\mathsf F$.

\emph{Step 1: a skew contraction and its dilation.} On $\R^{2n+1}\oplus\R^{2n+1}$ let
\[
J_*=\begin{pmatrix}\widehat Z&\widehat K\\\widehat K&\widehat Z\end{pmatrix}.
\]
The first summand contains the space that the qubits of $\mathsf E$ carry in Step~3, and the second that of $\mathsf F$.

The
matrix $J_*$ is real and skew-symmetric. The orthogonal matrix
$2^{-1/2}\bigl(\begin{smallmatrix}I&I\\I&-I\end{smallmatrix}\bigr)$ conjugates it to the direct sum of
$\widehat Z+\widehat K=\widehat{Z+K}$ and $\widehat Z-\widehat K=\widehat{Z-K}$, so $\norm{J_*}\le1$ by the hypothesis on
$Z\pm K$.

Lemma~\ref{lem:gaussian}\textup{(v)} applies to a skew map with square $-I$. Such a map is obtained from the skew contraction
$J_*$ by a dilation.

Let $Q_*$ be the positive semidefinite square root of $I+J_*^2=I-J_*^{\top}J_*$. It is real symmetric and
commutes with $J_*$.

On $\R^{4n+2}\oplus\R^{4n+2}$ let
\[
\mathcal J=\begin{pmatrix}J_*&Q_*\\-Q_*&-J_*\end{pmatrix}.
\]
Then $\mathcal J$ is real and skew-symmetric, and $\mathcal J^2=-I$ because $J_*^2-Q_*^2=-I$ and $J_*Q_*=Q_*J_*$. In particular
$\mathcal J$ is orthogonal.

\emph{Step 2: two unit vectors.} Write the vectors of $\R^{8n+4}$ as triples $(x,x',y)$ with $x,x'\in\R^{2n+1}$ and
$y\in\R^{4n+2}$. Let
\[
\theta_1=(\psi_0,0,0),\qquad\theta_2=(0,\psi_0,0),\qquad\xi=\mathcal J\theta_1,\qquad\zeta=\mathcal J\theta_2 .
\]
The definition of $\mathcal J$ gives
\begin{equation}\label{eq:xi-zeta}
\xi=\bigl(\widehat Z\psi_0,\ \widehat K\psi_0,\ y_\xi\bigr),\qquad\zeta=\bigl(\widehat K\psi_0,\ \widehat Z\psi_0,\ y_\zeta\bigr)
\end{equation}
for two vectors $y_\xi,y_\zeta$ of $\R^{4n+2}$.

Since $\widehat Z\psi_0$ and $\widehat K\psi_0$ are orthogonal to $\psi_0$, the vectors $\xi$
and $\zeta$ are orthogonal to $\theta_1$ and $\theta_2$. The vectors $\xi$ and $\zeta$ are orthonormal because $\mathcal J$ is orthogonal.

Section~\ref{sec:excitation} is applied with the orthogonal complement $\mathcal H$ of $\theta_1$ and $\theta_2$ in
$\R^{8n+4}$ as the space $\mathcal Y$.

The two maps of Section~\ref{sec:excitation} are defined here in the opposite order, $J_0$ first, as a compression of
$\mathcal J$, and $J$ from it:
\[
P_{\mathcal H}=I-\theta_1\theta_1^{\top}-\theta_2\theta_2^{\top},\qquad J_0=P_{\mathcal H}\,\mathcal J\,P_{\mathcal H},\qquad
J=J_0+\zeta\xi^{\top}-\xi\zeta^{\top},
\]
the last two regarded as skew maps of $\mathcal H$. Then
$J_0\xi=P_{\mathcal H}\mathcal J^2\theta_1=-P_{\mathcal H}\theta_1=0$, because $\xi=\mathcal J\theta_1$ lies in $\mathcal H$,
and $J_0\zeta=0$ in the same way.

Since
$\theta_1^{\top}\mathcal J=-\xi^{\top}$ and $\theta_2^{\top}\mathcal J=-\zeta^{\top}$, we get on $\mathcal H$
\[
J_0^2=P_{\mathcal H}\,\mathcal J\bigl(I-\theta_1\theta_1^{\top}-\theta_2\theta_2^{\top}\bigr)\mathcal J\,P_{\mathcal H}
=-I+\xi\xi^{\top}+\zeta\zeta^{\top}.
\]
The square of $\zeta\xi^{\top}-\xi\zeta^{\top}$ is $-\xi\xi^{\top}-\zeta\zeta^{\top}$, and its products with $J_0$
vanish. Hence
\[
J^2=-I,\qquad J\xi=\zeta .
\]
So $J$, $\xi$, $\zeta$ and $J_0$ are related as in \eqref{eq:J0}, with $\mathcal Y=\mathcal H$.

\emph{Step 3: the spin vectors.} The space $\mathcal H$ is the orthogonal sum of
\[
\mathcal E=\{(x,0,0):x\perp \psi_0\},\qquad\mathcal T=\{(0,0,y)\},\qquad\mathcal F=\{(0,x,0):x\perp \psi_0\},
\]
of dimensions $2n$, $4n+2$ and $2n$. Put $m=4n+1$, and identify $\mathcal H$ with $\R^{2m}$ by an orthonormal basis whose first
$2n$ vectors lie in $\mathcal E$, the next $4n+2$ in $\mathcal T$ and the last $2n$ in $\mathcal F$.

Let $\gamma$ be the
Jordan--Wigner system of $m$ qubits. The register $\mathsf E$ consists of the first $n$ qubits, $\mathsf T$ of the next $2n+1$,
and $\mathsf F$ of the last $n$.

The proposition lists the registers in the order $\mathsf E$, $\mathsf F$, $\mathsf T$; the order of the tensor factors plays no
role in the definition of $\Lambda$.

Let $\Omega$ and $\epsilon_\Pi$ be the unit vector and the sign of Lemma~\ref{lem:gaussian}\textup{(v)} for $\gamma$ and $J$, and
let
\begin{equation}\label{eq:uv}
u=\frac{\Omega+\gamma(\xi)\Omega}{\sqrt2},\qquad v=i\,\frac{\Omega-\gamma(\xi)\Omega}{\sqrt2}.
\end{equation}
In the notation \eqref{eq:J0} these are $\Omega_\xi$ and $i\,\Omega_{-\xi}$, unit vectors by Lemma~\ref{lem:doubling}. By
\eqref{eq:wick} with $k=1$ the unit vector $\gamma(\xi)\Omega$ is orthogonal to $\Omega$, so $\ip uv=0$.

\emph{Step 4: the rotated pair.} Let $u_\alpha=\cos\alpha\,u+\sin\alpha\,v$ and $v_\alpha=-\sin\alpha\,u+\cos\alpha\,v$. By
Lemma~\ref{lem:rotation}, for each of the registers $\mathsf D=\mathsf E,\mathsf F$ the number $\re\ip u{L_{\mathsf D}v}$ is the
derivative at $\alpha=0$ of
$-\tfrac12S\bigl(\rho^{u_\alpha}_{\mathsf D}\bigr)-\tfrac12S\bigl(\rho^{v_\alpha}_{\mathsf D}\bigr)$, as Step~8 shows.

Up to
phases, $u_\alpha$ and $v_\alpha$ are again vectors of the form \eqref{eq:J0}, and this gives their entropies through
Lemma~\ref{lem:row-entropy}.

Let
\[
\xi_\alpha=\cos2\alpha\,\xi+\sin2\alpha\,\zeta,\qquad\zeta_\alpha=J\xi_\alpha=\cos2\alpha\,\zeta-\sin2\alpha\,\xi .
\]
By \eqref{eq:annihilate}, $\gamma(\zeta)\Omega=-i\gamma(\xi)\Omega$, hence $\gamma(\xi_\alpha)\Omega=e^{-2i\alpha}\gamma(\xi)\Omega$.
By \eqref{eq:uv},
\[
u_\alpha=\frac{e^{i\alpha}\,\Omega+e^{-i\alpha}\,\gamma(\xi)\Omega}{\sqrt2},\qquad
v_\alpha=i\,\frac{e^{i\alpha}\,\Omega-e^{-i\alpha}\,\gamma(\xi)\Omega}{\sqrt2},
\]
and therefore
\begin{equation}\label{eq:rotated-uv}
u_\alpha=e^{i\alpha}\,\frac{\Omega+\gamma(\xi_\alpha)\Omega}{\sqrt2},\qquad
v_\alpha=i\,e^{i\alpha}\,\frac{\Omega+\gamma(-\xi_\alpha)\Omega}{\sqrt2}.
\end{equation}

The matrix $\zeta_\alpha\xi_\alpha^{\top}$ is the sum of $\cos^22\alpha\,\zeta\xi^{\top}-\sin^22\alpha\,\xi\zeta^{\top}$ and of
the symmetric matrix $\cos2\alpha\,\sin2\alpha\,(\zeta\zeta^{\top}-\xi\xi^{\top})$. Subtracting the transpose removes the symmetric
part, so
\[
\zeta_\alpha\xi_\alpha^{\top}-\xi_\alpha\zeta_\alpha^{\top}
=(\cos^22\alpha+\sin^22\alpha)\,(\zeta\xi^{\top}-\xi\zeta^{\top})=\zeta\xi^{\top}-\xi\zeta^{\top}.
\]
So the unit vectors $\pm\xi_\alpha$ lead in \eqref{eq:J0} to the same map $J_0$ for every $\alpha$, and up to phases
$u_\alpha$ and $v_\alpha$ are the vectors $\Omega_{\xi_\alpha}$ and $\Omega_{-\xi_\alpha}$.

\emph{Step 5: the entropies on $\mathsf E$.} The first $n$ qubits carry $\mathcal E$, by \eqref{eq:jw} and the choice of the
basis in Step~3. By Lemma~\ref{lem:row-entropy} the marginals
of $u_\alpha$ and of $v_\alpha$ on $\mathsf E$ have the entropy \eqref{eq:row-entropy} with the skew map
$M_{\mathcal E}(\xi_\alpha)$ of $\R\oplus\mathcal E$.

By \eqref{eq:xi-zeta},
\[
P_{\mathcal E}\,\xi_\alpha=(w_\alpha,0,0),\qquad w_\alpha=\cos2\alpha\,\widehat Z\psi_0+\sin2\alpha\,\widehat K\psi_0 .
\]

For $x\perp\psi_0$ the vector $(x,0,0)$ lies in $\mathcal H$, and $\mathcal J(x,0,0)=(\widehat Zx,\widehat Kx,y)$ for a vector
$y$ of $\R^{4n+2}$, by the definitions of $\mathcal J$ and $J_*$. Hence $P_{\mathcal E}J_0(x,0,0)=(P_\perp\widehat Zx,0,0)$, where
$P_\perp=I-\psi_0\psi_0^{\top}$.

The map $(s,(x,0,0))\mapsto x-s\,\psi_0$ is an isometry of $\R\oplus\mathcal E$ onto $\R^{2n+1}$. By
\eqref{eq:M-W} it carries $M_{\mathcal E}(\xi_\alpha)$ to the map $x-s\,\psi_0\mapsto P_\perp\widehat Zx-s\,w_\alpha-\ip{w_\alpha}x\,\psi_0$,
which is the real skew-symmetric matrix
\begin{equation}\label{eq:M-alpha}
M_\alpha=P_\perp\widehat ZP_\perp+w_\alpha \psi_0^{\top}-\psi_0w_\alpha^{\top}.
\end{equation}
Consequently
\begin{equation}\label{eq:s-alpha}
S\bigl(\rho^{u_\alpha}_{\mathsf E}\bigr)=S\bigl(\rho^{v_\alpha}_{\mathsf E}\bigr)=\mathfrak s(\alpha),\qquad
\mathfrak s(\alpha)=\frac12\tr h\Bigl(\frac{I+iM_\alpha}2\Bigr)-\frac12\ln2 .
\end{equation}

\emph{Step 6: the entropies on $\mathsf F$.} Let $\tilde\gamma(x)=-i\epsilon_\Pi\Pi\gamma(x)$ be the twisted system. By
\eqref{eq:twist} and \eqref{eq:gauss} it has the same Gaussian states as $\gamma$, so $\Omega$ is the vector of
Lemma~\ref{lem:gaussian}\textup{(v)} for $\tilde\gamma$ and $J$ as well.

Since $\Pi\gamma(x)\Omega=-\epsilon_\Pi\gamma(x)\Omega$,
we have $\tilde\gamma(x)\Omega=i\gamma(x)\Omega$ for all $x$, and \eqref{eq:annihilate} for $\tilde\gamma$ gives
\[
\gamma(\xi_\alpha)\Omega=-i\,\tilde\gamma(\xi_\alpha)\Omega=\tilde\gamma(J\xi_\alpha)\Omega=\tilde\gamma(\zeta_\alpha)\Omega .
\]

By \eqref{eq:rotated-uv}, up to phases $u_\alpha$ and $v_\alpha$ are the vectors \eqref{eq:J0} formed with the system
$\tilde\gamma$ and the unit vectors $\zeta_\alpha$ and $-\zeta_\alpha$. For the unit vector $\zeta_\alpha$ the vector
$J\zeta_\alpha=-\xi_\alpha$ takes the place of $\zeta$ in \eqref{eq:J0}, and the map defined there is
\[
J+\xi_\alpha\zeta_\alpha^{\top}-\zeta_\alpha\xi_\alpha^{\top}=J-\zeta\xi^{\top}+\xi\zeta^{\top},
\]
by Step~4. This is again the map $J_0$ of Step~2, and it is the same for $-\zeta_\alpha$.

By \eqref{eq:last-block} the last $n$ qubits carry $\mathcal F$ for $\tilde\gamma$. The
entropies of the marginals on $\mathsf F$ are then expressed in terms of $M_{\mathcal F}(\zeta_\alpha)$ by
Lemma~\ref{lem:row-entropy}.

By \eqref{eq:xi-zeta},
\[
P_{\mathcal F}\,\zeta_\alpha=\bigl(0,\ \cos2\alpha\,\widehat Z\psi_0-\sin2\alpha\,\widehat K\psi_0,\ 0\bigr)=(0,w_{-\alpha},0),
\]
and $P_{\mathcal F}J_0(0,x,0)=(0,P_\perp\widehat Zx,0)$ for $x\perp \psi_0$. As in Step~5, the isometry $(s,(0,x,0))\mapsto x-s\,\psi_0$
carries $M_{\mathcal F}(\zeta_\alpha)$ to $M_{-\alpha}$. Hence
\begin{equation}\label{eq:s-minus-alpha}
S\bigl(\rho^{u_\alpha}_{\mathsf F}\bigr)=S\bigl(\rho^{v_\alpha}_{\mathsf F}\bigr)=\mathfrak s(-\alpha).
\end{equation}

\emph{Step 7: the derivative of $\mathfrak s$.} The matrix $\widehat Z$ is skew-symmetric, so $\psi_0^{\top}\widehat Z\psi_0=0$
and $\psi_0^{\top}\widehat Z=-(\widehat Z\psi_0)^{\top}$. Expanding $P_\perp=I-\psi_0\psi_0^{\top}$ therefore gives
\[
P_\perp\widehat ZP_\perp=\widehat Z-\widehat Z\psi_0\psi_0^{\top}+\psi_0(\widehat Z\psi_0)^{\top}.
\]
Since $w_0=\widehat Z\psi_0$, the definition \eqref{eq:M-alpha} gives $M_0=\widehat Z$, and
$\norm{M_0}=\norm{\widehat Z}=\norm Z<1$. So $\norm{M_\alpha}<1$ for $\alpha$ near $0$.

The function
$r\mapsto h\bigl(\tfrac{1+r}2\bigr)$ is continuously differentiable on $(-1,1)$, with
\[
\frac{d}{dr}\,h\Bigl(\frac{1+r}2\Bigr)=\frac12\ln\frac{1-r}{1+r}=-\atanh r .
\]

By Lemma~\ref{lem:trace-path}, for a continuously differentiable family $X(\alpha)$ of Hermitian matrices of norm less than one,
\[
\frac{d}{d\alpha}\tr h\Bigl(\frac{I+X(\alpha)}2\Bigr)=-\tr\bigl[\atanh\bigl(X(\alpha)\bigr)\,X'(\alpha)\bigr].
\]
We apply this to $X(\alpha)=iM_\alpha$ at $\alpha=0$.

The derivative of $w_\alpha$ at $0$ is $2\widehat K\psi_0$. The odd powers of
$i\widehat Z$ are $(i\widehat Z)^{2l+1}=i\,\widehat{Z^{2l+1}}$, so $\atanh(i\widehat Z)=i\,\widehat{\atanh Z}$. Therefore
\[
\mathfrak s'(0)=-\frac i2\tr\Bigl[i\,\widehat{\atanh Z}\cdot2\bigl(\widehat K\psi_0\psi_0^{\top}-\psi_0(\widehat K\psi_0)^{\top}\bigr)\Bigr]
=2\,\ip{\psi_0}{\widehat{\atanh Z}\,\widehat K\,\psi_0},
\]
where the last step uses that $\widehat{\atanh Z}$ is skew-symmetric.

By \eqref{eq:hat} the matrix
$\widehat{\atanh Z}\,\widehat K$ is block diagonal with blocks $-(\atanh Z)K$, $-(\atanh Z)K$, $0$. Since $Z$, $K$ and $\psi$ are real
and $Z$, $K$ are symmetric, $\ip\psi{(\atanh Z)K\psi}=\ip\psi{K(\atanh Z)\psi}$, and we obtain
\begin{equation}\label{eq:s-prime}
\mathfrak s'(0)=-2\ip\psi{(\atanh Z)K\psi}=-\ip\psi{\{\atanh Z,K\}\psi}.
\end{equation}

\emph{Step 8: the real part of $\Lambda(u,v)$.} Apply Lemma~\ref{lem:rotation} to
$\Phi=(\ket0\otimes u+\ket1\otimes v)/\sqrt2$. Here $p_0=p_1=\tfrac12$, and the vectors \eqref{eq:rotated-pair} are
$u_\alpha/\sqrt2$ and $v_\alpha/\sqrt2$, of squared norm $\tfrac12$ for every $\alpha$.

A density matrix $\rho$ satisfies
$S(\tfrac12\rho)=\tfrac12S(\rho)+\tfrac12\ln2$. So \eqref{eq:three-entropies} gives $S(\mathsf X_\alpha)=\ln2$
and, for $\mathsf D\in\{\mathsf E,\mathsf F\}$,
\[
I(\mathsf X_\alpha;\mathsf D)=S(\mathsf D)-\tfrac12S\bigl(\rho^{u_\alpha}_{\mathsf D}\bigr)-\tfrac12S\bigl(\rho^{v_\alpha}_{\mathsf D}\bigr),
\]
with $S(\mathsf D)$ independent of $\alpha$. By \eqref{eq:s-alpha} and \eqref{eq:s-minus-alpha} the right side is
$S(\mathsf E)-\mathfrak s(\alpha)$ for $\mathsf D=\mathsf E$ and $S(\mathsf F)-\mathfrak s(-\alpha)$ for $\mathsf D=\mathsf F$.

Now \eqref{eq:rotation-one} at $\alpha=0$ reads
\[
\re\ip u{L_{\mathsf E}v}=-\mathfrak s'(0),\qquad\re\ip u{L_{\mathsf F}v}=\mathfrak s'(0).
\]
With \eqref{eq:Lambda-intro} and \eqref{eq:s-prime},
\[
\re\Lambda(u,v)=-\mathfrak s'(0)=\ip\psi{\{\atanh Z,K\}\psi}.
\]

\emph{Step 9: $\Lambda(u,v)$ is real.} Since $\Pi\Omega=\epsilon_\Pi\Omega$ and $\Pi$ anticommutes with $\gamma(\xi)$, we have
$\Pi u=\epsilon_\Pi(\Omega-\gamma(\xi)\Omega)/\sqrt2$, that is, $v=i\epsilon_\Pi\Pi u$.

The parity $\Pi$ is the tensor product of the
parities of the three registers. Hence $\rho^v_{\mathsf D}=\Pi_{\mathsf D}\,\rho^u_{\mathsf D}\,\Pi_{\mathsf D}$ for the parity
$\Pi_{\mathsf D}=\sigma_z^{\otimes n}$ of the register $\mathsf D\in\{\mathsf E,\mathsf F\}$, and
\[
L_{\mathsf D}=\ln\rho^u_{\mathsf D}-\Pi_{\mathsf D}\bigl(\ln\rho^u_{\mathsf D}\bigr)\Pi_{\mathsf D}
\]
changes sign under conjugation by $\Pi_{\mathsf D}$. So $L_{\mathsf D}$, acting on the three registers, anticommutes with $\Pi$,
the matrix $L_{\mathsf D}\Pi$ is anti-Hermitian, and $\ip u{L_{\mathsf D}\Pi u}$ is purely imaginary. Therefore
$\ip u{L_{\mathsf D}v}=i\epsilon_\Pi\ip u{L_{\mathsf D}\Pi u}$ is real for both registers, and Step~8 gives \eqref{eq:realization}.

\emph{Step 10: the marginals are positive definite.} By Step~3 the vectors $u$ and $v$ are $\Omega_\xi$ and $i\,\Omega_{-\xi}$,
and by Step~6 at $\alpha=0$ they are, up to phases, the vectors \eqref{eq:J0} formed with the system $\tilde\gamma$ and the unit
vectors $\zeta$ and $-\zeta$. By Lemma~\ref{lem:row-entropy}, applied to the unit vectors $\pm\xi$ for $\gamma$ and to
$\pm\zeta$ for $\tilde\gamma$, the marginals on $\mathsf E$
and on $\mathsf F$ are positive definite if the maps $M_{\mathcal E}(\pm\xi)$ and $M_{\mathcal F}(\pm\zeta)$ have norm less
than one.

By Steps~5 and~6 at $\alpha=0$, isometries carry $M_{\mathcal E}(\xi)$ and $M_{\mathcal F}(\zeta)$ to $M_0$, and
$M_0=\widehat Z$ by Step~7, with $\norm{\widehat Z}=\norm Z<1$. The vectors $\xi$ and $-\xi$ lead in \eqref{eq:J0} to the same
map $J_0$, so by \eqref{eq:M-W} the map $M_{\mathcal E}(-\xi)$ is the conjugate of $M_{\mathcal E}(\xi)$ by the orthogonal map
$(s,x)\mapsto(-s,x)$, and likewise for $M_{\mathcal F}(-\zeta)$ and $M_{\mathcal F}(\zeta)$. All four maps therefore have the
norm $\norm Z$, and the four marginals are positive definite.\qed

\subsection{Sharpness for vectors}\label{sec:sharp-vectors}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:log}(b)}]
By Corollary~\ref{cor:upper}, $\abs{\Lambda(u,v)}\le C$ for all unit vectors.

Let $C'<C$. By Theorem~\ref{thm:operator} there are
real symmetric matrices $Z$ and $K$ of some size $n$ with $-I\le Z\pm K\le I$, $\norm Z<1$ and $\norm{\{\atanh Z,K\}}>C'$.

The
matrix $\{\atanh Z,K\}$ is real and symmetric, so there is a real unit vector $\psi$ with
$\abs{\ip\psi{\{\atanh Z,K\}\psi}}>C'$. Replacing $K$ by $-K$ preserves the two hypotheses and changes the sign of this number,
so we may assume $\ip\psi{\{\atanh Z,K\}\psi}>C'$. By Proposition~\ref{prop:realization} there are orthogonal unit vectors $u$ and $v$
with $\Lambda(u,v)>C'$, for registers $\mathsf E$ and $\mathsf F$ of $n$ qubits each and $\mathsf T$ of $2n+1$ qubits.
\end{proof}

The proof of Theorem~\ref{thm:speed} uses part~\textup{(b)} of Theorem~\ref{thm:log} in the form of Corollary~\ref{cor:speed-sharp}, for the derivative
of Lemma~\ref{lem:rotation}.

\begin{corollary}\label{cor:speed-sharp}
Let $p_0,p_1>0$ with $p_0+p_1=1$. The supremum of
\[
\Bigl|\frac{d}{d\alpha}I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)\Big|_{\alpha=0}\Bigr|
\]
over the unit vectors $\Phi=\sqrt{p_0}\,\ket0\otimes u+\sqrt{p_1}\,\ket1\otimes v$ with orthogonal unit vectors $u,v$ of
$\mathsf E\otimes\mathsf F\otimes\mathsf T$, and over all finite dimensions of the three spaces, equals $4C\sqrt{p_0p_1}$.
\end{corollary}

\begin{proof}
By \eqref{eq:rotation} of Lemma~\ref{lem:rotation} the derivative is $-4\sqrt{p_0p_1}\,\re\Lambda(u,v)$. Its absolute value is at most $4C\sqrt{p_0p_1}$ by
Corollary~\ref{cor:upper}. By Theorem~\ref{thm:log}(b) there are orthogonal unit vectors $u$ and $v$ for which $\Lambda(u,v)$
is real and as close to $C$ as we wish.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:speed}}]
\emph{Step 1: reduction to the angle zero.} By Section~\ref{sec:rotating} the given state is the marginal on
$\mathsf Q\mathsf T\mathsf E$ of a unit vector $\Phi$ of $\mathsf Q\otimes\mathsf E\otimes\mathsf F\otimes\mathsf T$, for a
suitable space $\mathsf F$, and the information $I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)$ depends only on this marginal. Fix an angle $\alpha_0$, let $\ket{0'},\ket{1'}$ be the basis \eqref{eq:basis}
at the angle $\alpha_0$, and write $\Phi=\ket{0'}\otimes U'+\ket{1'}\otimes V'$. The basis \eqref{eq:basis} at an angle $\alpha$
is the rotation of $\ket{0'},\ket{1'}$ by the angle $\alpha-\alpha_0$. So $I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)$ is the
information for the basis $\ket{0'},\ket{1'}$ at the angle $\alpha-\alpha_0$, and its derivative at $\alpha_0$ is the derivative
at the angle $0$ for that basis.

\emph{Step 2: the derivative.} Let $p_0=\norm{U'}^2$ and $p_1=\norm{V'}^2$ be the outcome probabilities at the angle $\alpha_0$. If $p_0p_1=0$, the information
vanishes for all angles, by Remark~\ref{rem:product}. It is then continuously differentiable with derivative
zero, and \eqref{eq:speed} holds at every angle. Otherwise, by Lemma~\ref{lem:rotation} applied to the basis $\ket{0'},\ket{1'}$, the information is continuously differentiable on the whole line.

With $u'=U'/\sqrt{p_0}$ and $v'=V'/\sqrt{p_1}$,
\[
\frac{d}{d\alpha}\,I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)\Big|_{\alpha=\alpha_0}
\by{\eqref{eq:rotation}}{=}-4\sqrt{p_0p_1}\,\re\Lambda(u',v') .
\]

\emph{Step 3: the bound.} By Theorem~\ref{thm:log}(c), which is proved in Section~\ref{sec:overlap}, and by the formula for
the determinant in Lemma~\ref{lem:rotation},
\[
4\sqrt{p_0p_1}\,\abs{\Lambda(u',v')}\le4C\sqrt{p_0p_1\bigl(1-\abs{\ip{u'}{v'}}^2\bigr)}=4C\sqrt{\det\rho_{\mathsf Q}} .
\]
This is \eqref{eq:speed} at the angle $\alpha_0$, and $\alpha_0$ was arbitrary.

\emph{Step 4: the supremum.} Let $\lambda_0,\lambda_1\ge0$ with $\lambda_0+\lambda_1=1$ be a prescribed spectrum of
$\rho_{\mathsf Q}$; by Step~3 the left side of \eqref{eq:speed} is at most $4C\sqrt{\lambda_0\lambda_1}$ for every state with this
spectrum and every basis. If
$\lambda_0\lambda_1=0$, both sides of \eqref{eq:speed} vanish. Otherwise the vectors $\Phi$ of Corollary~\ref{cor:speed-sharp}
with $p_0=\lambda_0$ and $p_1=\lambda_1$ have $\rho_{\mathsf Q}=\lambda_0\ket0\bra0+\lambda_1\ket1\bra1$, because $u$ and $v$ are
orthogonal. By that corollary the supremum over these vectors of the absolute value of the derivative at $\alpha=0$ is
$4C\sqrt{\lambda_0\lambda_1}=4C\sqrt{\det\rho_{\mathsf Q}}$, which is therefore the supremum over all states with this spectrum
and over the bases.
\end{proof}

\begin{remark}\label{rem:fidelity}
A continuity bound of Tan and Tan also limits the derivative in Theorem~\ref{thm:speed}, with a larger constant.

The fidelity
of two states $\rho$ and $\sigma$ of one register is $\norm{\sqrt\rho\sqrt\sigma}_1$, where $\norm{X}_1=\tr\sqrt{X^*X}$, and
their angular distance is the arccosine of the fidelity.

Let $\rho$ and $\sigma$ be states of a classical bit $\mathsf X$ and a
register $\mathsf D$. Tan and Tan proved that the values of $S(\mathsf X\mathsf D)-S(\mathsf D)$ in the two states differ by at
most $2\ln(1+\sqrt2)$ times the angular distance of $\rho$ and $\sigma$~\cite[Theorem~1]{TT26}.

Let $\Phi$ be a unit vector of $\mathsf Q\otimes\mathsf E\otimes\mathsf F\otimes\mathsf T$, with the vectors $U_\alpha$ and
$V_\alpha$ of \eqref{eq:rotated-pair}. Let $\mathsf D$ be $\mathsf E$ or the pair $\mathsf T\mathsf E$, and let
$\beta=\alpha+\delta$ with $\abs\delta\le\pi/2$. The state of $\mathsf X_\alpha\mathsf D$ is block diagonal with the blocks
$\rho^{U_\alpha}_{\mathsf D}$ and $\rho^{V_\alpha}_{\mathsf D}$, and likewise for $\beta$, so the fidelity of the two states is
\[
\Bigl\lVert\sqrt{\rho^{U_\alpha}_{\mathsf D}}\sqrt{\rho^{U_\beta}_{\mathsf D}}\Bigr\rVert_1
+\Bigl\lVert\sqrt{\rho^{V_\alpha}_{\mathsf D}}\sqrt{\rho^{V_\beta}_{\mathsf D}}\Bigr\rVert_1
\ge\abs{\ip{U_\alpha}{U_\beta}}+\abs{\ip{V_\alpha}{V_\beta}} .
\]

For the inequality let $Y$ and $Y'$ be the matrices of coefficients of two vectors $y$ and $y'$, with rows indexed by a basis of
$\mathsf D$. The polar decompositions $Y=\sqrt{YY^*}\,W$ and $Y'=\sqrt{Y'Y'^*}\,W'$, with contractions $W$ and $W'$, give
\[
\ip y{y'}=\tr(Y^*Y')=\tr\Bigl(\sqrt{\rho^{y}_{\mathsf D}}\sqrt{\rho^{y'}_{\mathsf D}}\;W'W^*\Bigr),
\]
and the absolute value of the trace of a matrix times a contraction is at most the trace norm of the matrix.

By \eqref{eq:rotated-pair}, $U_\beta=\cos\delta\,U_\alpha+\sin\delta\,V_\alpha$ and
$V_\beta=-\sin\delta\,U_\alpha+\cos\delta\,V_\alpha$. Since $\norm{U_\alpha}^2+\norm{V_\alpha}^2=1$,
\[
\ip{U_\alpha}{U_\beta}+\ip{V_\alpha}{V_\beta}=\cos\delta+2i\sin\delta\,\im\ip{U_\alpha}{V_\alpha},
\]
a number of modulus at least $\cos\delta$. The fidelity is therefore at least $\cos\delta$, and the angular distance of the two
states is at most $\abs\delta$.

By the definition of the conditional mutual information,
\[
I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)=S(\mathsf X_\alpha\mathsf E)-S(\mathsf E)-S(\mathsf X_\alpha\mathsf T\mathsf E)
+S(\mathsf T\mathsf E) .
\]
The bound of Tan and Tan, used for $\mathsf D=\mathsf E$ and for $\mathsf D=\mathsf T\mathsf E$, therefore gives
\[
\bigl|I(\mathsf X_\beta;\mathsf T\mid\mathsf E)-I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)\bigr|\le4\ln(1+\sqrt2)\,\abs\delta .
\]
Hence the derivative of $I(\mathsf X_\alpha;\mathsf T\mid\mathsf E)$ is at most $4\ln(1+\sqrt2)\approx3.53$ in absolute value,
and by Theorem~\ref{thm:speed} it is at most $2C\approx1.41$.
\end{remark}

\section{From rates to capacity}\label{sec:capacity}

Protocols, interaction times, errors, achievable rates and the capacity $\mathcal C^{\mathrm E}_\to(H)$ are those of
Definitions~\ref{def:protocol} and~\ref{def:capacity}.

In this section an \emph{ensemble} consists of states $\rho_j$ of a space $\mathsf B$, indexed by a finite set of labels $j$, with
probabilities $\pi_j>0$.

For an ensemble we write
\[
\bar\rho=\sum_j\pi_j\rho_j,\qquad\bar S=\sum_j\pi_jS(\rho_j),\qquad\chi=S(\bar\rho)-\bar S .
\]
The number $\chi$ is the Holevo quantity $\chi(\{\pi_j,\rho_j\})$. Since $\bar\rho\ge\pi_j\rho_j$, the support of every $\rho_j$ is
contained in the support of $\bar\rho$.

\subsection{The converse}\label{sec:converse}

For states $\rho$ and $\rho'$ of one space, with the support of $\rho$ contained in the support of $\rho'$, the relative entropy is
$D(\rho\|\rho')=\tr\rho\,(\ln\rho-\ln\rho')$.

For an ensemble, $\tr\bar\rho\ln\bar\rho=\sum_j\pi_j\tr\rho_j\ln\bar\rho$ gives
\begin{equation}\label{eq:chi-D}
\sum_j\pi_jD(\rho_j\|\bar\rho)=\sum_j\pi_j\tr\rho_j\ln\rho_j-\tr\bar\rho\ln\bar\rho=\chi .
\end{equation}

Kosaki found a variational expression for the relative entropy of two states of an operator algebra~\cite{Kos86}. Part~(i) of
Lemma~\ref{lem:relent} is a form of Kosaki's expression for matrices, with a direct proof, and part~(ii) is a consequence of part~(i) for
a measurement. The bound of Holevo in Lemma~\ref{lem:holevo}, on which the converse rests, follows from part~(ii) and
\eqref{eq:chi-D}.

\begin{lemma}\label{lem:relent}
Let $\rho$ and $\rho'$ be states of one space, with the support of $\rho$ contained in the support of $\rho'$. For $\theta\ge0$ and an
operator $V$ on that space put
\[
f_\theta(V)=2\re\tr\rho V-\tr\rho'VV^*-\theta\,\tr\rho V^*V .
\]
\begin{enumerate}
\item[\textup{(i)}] The relative entropy is
\begin{equation}\label{eq:relent}
D(\rho\|\rho')=\int_0^\infty\Bigl[\sup_Vf_\theta(V)-\frac1{1+\theta}\Bigr]\,d\theta .
\end{equation}
\item[\textup{(ii)}] Let $(E_w)$ be mutually orthogonal projections with sum $I$, and let the vectors $\ket w$, with the same
index set, form an orthonormal basis of a space $\mathsf G$. For a state $\sigma$ of the space of $\rho$ and $\rho'$ write
\[
\sigma^E=\sum_w(\tr\sigma E_w)\,\ket w\bra w .
\]
Then the support of $\rho^E$ is contained in the support of $\rho'^E$, and $D(\rho^E\|\rho'^E)\le D(\rho\|\rho')$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: the supremum.} Let $x$ run over an orthonormal basis of eigenvectors of $\rho'$, with eigenvalues $\lambda'_x$, and $y$ over
an orthonormal basis of eigenvectors of $\rho$, with eigenvalues $\lambda_y$. Write $V_{xy}=\ip x{Vy}$. Then
\[
f_\theta(V)=\sum_{x,y}\Bigl[2\re\bigl(\lambda_y\,\ip yx\,V_{xy}\bigr)-(\lambda'_x+\theta \lambda_y)\abs{V_{xy}}^2\Bigr].
\]

The numbers $V_{xy}$ are independent complex variables. A term with $\lambda_y=0$ is at most $0$. A term with $\lambda_y>0$ and $\lambda'_x=0$ has
$\ip yx=0$ by the assumption on the supports, and is at most $0$. A term with $\lambda_y>0$ and $\lambda'_x>0$ has the maximum
$\lambda_y^2\abs{\ip xy}^2/(\lambda'_x+\theta \lambda_y)$. Hence
\begin{equation}\label{eq:sup-f}
\sup_Vf_\theta(V)=\sum_{x,y}\frac{\lambda_y^2\,\abs{\ip xy}^2}{\lambda'_x+\theta \lambda_y},
\end{equation}
the sum over the pairs with $\lambda_y>0$ and $\lambda'_x>0$.

\emph{Step 2: the integral.} A vector $y$ with $\lambda_y>0$ lies in the support of $\rho'$, so the numbers $\abs{\ip xy}^2$ over the $x$
with $\lambda'_x>0$ sum to $1$. The weights $\lambda_y\abs{\ip xy}^2$ of the pairs in \eqref{eq:sup-f} therefore sum to $1$, and
\[
\sup_Vf_\theta(V)-\frac1{1+\theta}=\sum_{x,y}\lambda_y\abs{\ip xy}^2\Bigl[\frac{\lambda_y}{\lambda'_x+\theta \lambda_y}-\frac1{1+\theta}\Bigr].
\]
Each bracket is integrable over $(0,\infty)$, with the integral
$\bigl[\ln\tfrac{\lambda'_x+\theta \lambda_y}{1+\theta}\bigr]_0^\infty=\ln \lambda_y-\ln \lambda'_x$, and
\[
\sum_{x,y}\lambda_y\abs{\ip xy}^2\,(\ln \lambda_y-\ln \lambda'_x)=\tr\rho\ln\rho-\tr\rho\ln\rho' .
\]
This proves \textup{(i)}.

\emph{Step 3: measured states.} If $\tr\rho'E_w=0$, then the projection $E_w$ vanishes on the support of $\rho'$, which contains the
support of $\rho$, and $\tr\rho E_w=0$. This is the statement on the supports.

For $V=\sum_w\beta_wE_w$ with complex numbers $\beta_w$,
\[
f_\theta(V)=\sum_w\Bigl[2\re(\beta_w)\,\tr\rho E_w-\bigl(\tr\rho'E_w+\theta\,\tr\rho E_w\bigr)\abs{\beta_w}^2\Bigr],
\]
and the supremum over the numbers $\beta_w$ is
\[
\sum_w\frac{(\tr\rho E_w)^2}{\tr\rho'E_w+\theta\,\tr\rho E_w},
\]
the sum over the outcomes with $\tr\rho E_w>0$. By \eqref{eq:sup-f} this number is the supremum of the functional formed with the
diagonal states $\rho^E$ and $\rho'^E$, whose common eigenvectors are the vectors $\ket w$. For every $\theta$ the integrand of
\eqref{eq:relent} for the pair $\rho^E$, $\rho'^E$ is therefore at most the integrand for the pair $\rho$, $\rho'$, where the
supremum is over all $V$. Hence $D(\rho^E\|\rho'^E)\le D(\rho\|\rho')$.
\end{proof}

Lemma~\ref{lem:holevo} is the inequality of Holevo's theorem on the information that a measurement extracts from an
ensemble~\cite[the theorem of Section~3 in the Russian original]{Hol73}. We derive it from Lemma~\ref{lem:relent}.

\begin{lemma}\label{lem:holevo}
Let $\rho_j$ and $\pi_j$ form an ensemble, and let $(E_w)$ be finitely many positive semidefinite operators on $\mathsf B$ with
$\sum_wE_w=I$. Let the label $j$ have the law $\pi$ and, given $j$, let the outcome $w$ have the probabilities $\tr\rho_jE_w$. Then
the mutual information of $j$ and $w$ is at most $\chi$.
\end{lemma}

\begin{proof}
\emph{Step 1: projections suffice.} Let $\mathsf G$ be a space with an orthonormal basis $\ket w$ indexed by the outcomes, and let
$Wy=\sum_w\sqrt{E_w}\,y\otimes\ket w$ for $y\in\mathsf B$. Then $W^*W=\sum_wE_w=I$, so $W$ is an isometry from $\mathsf B$ to
$\mathsf B\otimes\mathsf G$.

The states $W\rho_jW^*$ have the same Holevo quantity as the states $\rho_j$, because an isometry
preserves the nonzero eigenvalues of every $\rho_j$ and of their mean. The projections $I\otimes\ket w\bra w$ have the
probabilities $\tr\bigl(W\rho_jW^*(I\otimes\ket w\bra w)\bigr)=\tr\rho_jE_w$. We may therefore assume that the $E_w$ are mutually
orthogonal projections.

\emph{Step 2: the measured ensemble.} In the notation of Lemma~\ref{lem:relent}(ii) the states $\rho_j^E$ have the mean
$\bar\rho^E$, and the state $\sum_j\pi_j\,\ket j\bra j\otimes\rho_j^E$ of two classical registers is the joint law of $j$ and $w$.
The mutual information of $j$ and $w$ is therefore the Holevo quantity of the states $\rho_j^E$ with the probabilities $\pi_j$.

By
\eqref{eq:chi-D} for the two ensembles and Lemma~\ref{lem:relent}(ii),
\[
\chi\bigl(\{\pi_j,\rho_j^E\}\bigr)=\sum_j\pi_jD\bigl(\rho_j^E\big\|\bar\rho^E\bigr)\le\sum_j\pi_jD(\rho_j\|\bar\rho)=\chi .\qedhere
\]
\end{proof}

Lemma~\ref{lem:chi-time} is a bound for the Holevo quantity of Bob's states in terms of the interaction time, and involves only the
data
\textup{(a)}, \textup{(b)} and \textup{(c)} of Definition~\ref{def:protocol}.

\begin{lemma}\label{lem:chi-time}
Let $H$ be an operator of one of the two forms in \eqref{eq:rH}, with strength $\omega$. Consider data \textup{(a)}, \textup{(b)} and
\textup{(c)} of a protocol for $H$ with $N$ messages and interaction time $T$. Then there are a space $\mathsf G$ of finite
dimension and states $\widetilde\varrho_1,\dots,\widetilde\varrho_N$ of $\mathsf B\otimes\mathsf G$ with the following two
properties.
\begin{enumerate}
\item[\textup{(i)}] The marginal of $\widetilde\varrho_m$ on $\mathsf B$ is the state of $\mathsf B$ after the last operations
of the protocol on the message $m$.
\item[\textup{(ii)}] The Holevo quantity of the states $\widetilde\varrho_m$ with equal probabilities is at most $2C\omega\,T$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: Bob keeps his environments.} By Stinespring's dilation theorem the channel $\mathcal B_q$ of Bob is the marginal on
$\mathsf B$ of the map $X\mapsto W_qXW_q^*$, for an isometry $W_q$ from $\mathsf B$ to $\mathsf B\otimes\mathsf G_q$ and a space
$\mathsf G_q$ of finite dimension.

Consider the procedure in which Bob applies $W_q$ in place of $\mathcal B_q$ and keeps
$\mathsf G_q$. After round $q$ Bob holds $\widetilde{\mathsf B}=\mathsf B\otimes\mathsf G_0\otimes\dots\otimes\mathsf G_q$.

The interaction and all later operations act on $\mathsf A\otimes\mathsf B$. At every stage the marginal on
$\mathsf A\otimes\mathsf B$ of the state of the new procedure is therefore the state of the protocol.

Let
$\mathsf G=\mathsf G_0\otimes\dots\otimes\mathsf G_\ell$, and let $\widetilde\varrho_m$ be the state of
$\mathsf B\otimes\mathsf G$ at the end of the new procedure on the message $m$. These states have property~\textup{(i)}.

\emph{Step 2: the Holevo quantity along the procedure.} Let the message be uniformly distributed and recorded in a classical
register $\mathsf M$. At every stage the state of $\mathsf M\otimes\mathsf A\otimes\widetilde{\mathsf B}$ is
$\frac1N\sum_m\ket m\bra m\otimes\varrho_m$ with states $\varrho_m$ of $\mathsf A\otimes\widetilde{\mathsf B}$, and
$I(\mathsf M;\widetilde{\mathsf B})$ is the Holevo quantity of the marginals of the states $\varrho_m$ on $\widetilde{\mathsf B}$
with equal probabilities.

After the first operations $\mathcal A_{m,0}$ and $W_0$ the marginal on $\widetilde{\mathsf B}$ is $W_0\,\rho_{\mathsf B}W_0^*$, where
$\rho_{\mathsf B}$ is the marginal of $\rho_0$ on $\mathsf B$, because the channel $\mathcal A_{m,0}$ preserves the trace on Alice's
side. This marginal is the same for all $m$, so $I(\mathsf M;\widetilde{\mathsf B})=0$.

The operations $\mathcal A_{m,q}$ and $W_q$ after a round leave $I(\mathsf M;\widetilde{\mathsf B})$ unchanged. Alice's channel does
not change Bob's marginal, and the isometry $W_q$, which is the same for all $m$, preserves the entropy of each of his states and
of their mean.

During round $q$ the state of $\mathsf M\otimes\mathsf A\otimes\widetilde{\mathsf B}$ evolves under $e^{-itH}$ for $0\le t\le t_q$,
with $H$ acting on the factors $\mathsf A_1$ of $\mathsf A$ and $\mathsf B_1$ of $\widetilde{\mathsf B}$. By
Corollary~\ref{cor:rate}, with $\mathsf M$ as the register $\mathsf R$ and $\widetilde{\mathsf B}$ as the register of Bob, the
function $t\mapsto I(\mathsf M;\widetilde{\mathsf B})_t$ is continuously differentiable with a derivative of absolute value at most
$2C\omega$. This function increases by at most $2C\omega\,t_q$ in round $q$.

At the end of the procedure, therefore,
\[
I(\mathsf M;\widetilde{\mathsf B})\le2C\omega\,(t_1+\dots+t_\ell)=2C\omega\,T .
\]
At the end $\widetilde{\mathsf B}=\mathsf B\otimes\mathsf G$, and the marginal of $\varrho_m$ on it is $\widetilde\varrho_m$. This
is property~\textup{(ii)}.
\end{proof}

\begin{proposition}\label{prop:converse}
Let $H$ be an operator of one of the two forms in \eqref{eq:rH}, with strength $\omega$. Every protocol for $H$ with $N$ messages, interaction
time $T$ and average
error $\bar\varepsilon$ satisfies
\begin{equation}\label{eq:converse}
(1-\bar\varepsilon)\ln N\le2C\omega\,T+\ln2 .
\end{equation}
Consequently $\mathcal C^{\mathrm E}_\to(H)\le2C\omega$, and the same bound holds for the capacity defined with the average error in place of the
maximal error.
\end{proposition}

\begin{proof}
\emph{Step 1: the outcome.} Let the message $m$ be uniformly distributed, and let $\widehat m$ be the outcome of Bob's
measurement. Let $\mathsf G$ and $\widetilde\varrho_1,\dots,\widetilde\varrho_N$ be the space and the states of
Lemma~\ref{lem:chi-time}. By part~\textup{(i)} of that lemma, the operators $E_1\otimes I,\dots,E_N\otimes I$ on
$\mathsf B\otimes\mathsf G$ have in the state $\widetilde\varrho_m$ the outcome probabilities of the protocol on the message $m$.
By Lemma~\ref{lem:holevo}, applied to the states $\widetilde\varrho_m$ with the probabilities $1/N$ and to these operators, the
mutual information of $m$ and $\widehat m$ is at most the Holevo quantity of these states, which is at most
$2C\omega\,T$ by Lemma~\ref{lem:chi-time}\textup{(ii)}.

\emph{Step 2: Fano's inequality.} For random variables with finitely many values we write $S(\,\cdot\,)$ for the Shannon entropy
and $S(\,\cdot\mid\cdot\,)$ for the conditional entropy.

Let $\zeta$ be the indicator of the event $\widehat m\ne m$, which has
probability $\bar\varepsilon$. Given $\widehat m$ and $\zeta=0$ the message is determined, and given $\widehat m$ and $\zeta=1$ it
has at most $N$ values. Therefore
\[
S(m\mid\widehat m)\le S(\zeta\mid\widehat m)+S(m\mid\widehat m,\zeta)\le\ln2+\bar\varepsilon\ln N ,
\]
and the mutual information of $m$ and $\widehat m$ is $\ln N-S(m\mid\widehat m)\ge(1-\bar\varepsilon)\ln N-\ln2$. With Step~1 this
is \eqref{eq:converse}.

\emph{Step 3: the capacity.} For protocols with $T_\nu\to\infty$ and average errors $\bar\varepsilon_\nu\to0$, inequality
\eqref{eq:converse} gives
\[
\frac{\ln N_\nu}{T_\nu}\le\frac{2C\omega+(\ln2)/T_\nu}{1-\bar\varepsilon_\nu}\longrightarrow 2C\omega.
\]
The average error is at most the maximal error, so every achievable rate is at most $2C\omega$.
\end{proof}

Inequality \eqref{eq:converse} holds for every shared state $\rho_0$ and for registers of every finite dimension. The inequality is a weak
converse: for protocols whose average errors stay below a fixed $\bar\varepsilon<1$, it bounds the rates by
$2C\omega/(1-\bar\varepsilon)$ in the limit $T_\nu\to\infty$.

\subsection{Typical projections}\label{sec:typical}

Fix an ensemble. For a string $\mathbf j=(j_1,\dots,j_n)$ of labels let $\rho_{\mathbf j}=\rho_{j_1}\otimes\dots\otimes\rho_{j_n}$, a
state of $\mathsf B^{\otimes n}$, and let $n_j(\mathbf j)$ be the number of entries of $\mathbf j$ equal to $j$. For $\vartheta>0$
the string $\mathbf j$ is \emph{$\vartheta$-typical} if $\abs{n_j(\mathbf j)-n\pi_j}\le n\vartheta$ for every label $j$.

Fix $\delta>0$. Let $P_n$ be the spectral projection of $\bar\rho^{\otimes n}$ for its eigenvalues in the interval
$[e^{-n(S(\bar\rho)+\delta)},e^{-n(S(\bar\rho)-\delta)}]$, and let $P_{\mathbf j}$ be the spectral projection of $\rho_{\mathbf j}$
for its eigenvalues in $[e^{-n(\bar S+\delta)},e^{-n(\bar S-\delta)}]$.

Holevo's proof of the coding theorem for a channel with classical input and quantum output rests on projections of this
kind~\cite[equations~(6) and~(8) of the arXiv
version]{Hol98}. Holevo takes the first, the projection on the typical subspace, from Jozsa and Schumacher and from Hausladen, Jozsa,
Schumacher, Westmoreland and Wootters, and introduces the second for mixed states.

The direct half of Theorem~\ref{thm:capacity} uses the two projections twice. In Lemma~\ref{lem:code}, the coding theorem
for a channel with classical input and quantum output, the projections form the tests of the decoder. In the proof of
Proposition~\ref{prop:coding} the projections cut the input states down to
vectors that Alice prepares by the measurement of Section~\ref{sec:filter}.

\begin{lemma}\label{lem:typical}
There is a number $\vartheta_0>0$, depending on the ensemble and on $\delta$, such that for every $\vartheta\in(0,\vartheta_0]$
there is a constant $\gamma$ with the following properties for all $n\ge1$.
\begin{enumerate}
\item[\textup{(i)}] A random string with independent entries of law $\pi$ is $\vartheta$-typical with probability at least
$1-\gamma/n$.
\item[\textup{(ii)}] For every string $\mathbf j$,
\begin{align*}
\operatorname{rank}P_n&\le e^{n(S(\bar\rho)+\delta)},&P_n\,\bar\rho^{\otimes n}P_n&\le e^{-n(S(\bar\rho)-\delta)}P_n,\\
\operatorname{rank}P_{\mathbf j}&\le e^{n(\bar S+\delta)},&P_{\mathbf j}\,\rho_{\mathbf j}\,P_{\mathbf j}&\le e^{-n(\bar S-\delta)}P_{\mathbf j}.
\end{align*}
\item[\textup{(iii)}] For every $\vartheta$-typical string $\mathbf j$, $\tr\rho_{\mathbf j}P_n\ge1-\gamma/n$ and
$\tr\rho_{\mathbf j}P_{\mathbf j}\ge1-\gamma/n$.
\item[\textup{(iv)}] For every $\vartheta$-typical string $\mathbf j$ and every unit vector $x$ of a space
$\mathsf A'\otimes\mathsf B^{\otimes n}$ whose marginal on $\mathsf B^{\otimes n}$ is $\rho_{\mathbf j}$,
\[
\norm{(I\otimes P_nP_{\mathbf j})x-x}\le2\sqrt{\gamma/n},\qquad\norm{(I\otimes P_{\mathbf j}P_n)x-x}\le2\sqrt{\gamma/n}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: property \textup{(ii)}.} The eigenvalues of $\bar\rho^{\otimes n}$ on the range of $P_n$ are at least
$e^{-n(S(\bar\rho)+\delta)}$ and at most $e^{-n(S(\bar\rho)-\delta)}$, and all eigenvalues of $\bar\rho^{\otimes n}$ sum to $1$. This
gives the first two statements, and the other two follow in the same way.

\emph{Step 2: two families of random variables.} The two families describe the measurement of one state $\rho_j$, in a basis
of its own eigenvectors and in a basis of eigenvectors of $\bar\rho$; Step~3 applies them to the $n$ factors of
$\rho_{\mathbf j}$.

Fix a label $j$. Let $\xi_j$ be the random variable $-\ln\lambda$, where $\lambda$ is an
eigenvalue of $\rho_j$ drawn with probability equal to itself, counted with multiplicity. The variable $\xi_j$ is bounded, and its mean is
$S(\rho_j)$.

Next let $y$ run over an orthonormal basis of eigenvectors of $\bar\rho$, with eigenvalues $\bar\lambda_y$, and let $\bar\xi_j$
be the random variable $-\ln \bar\lambda_y$, where $y$ is drawn with probability $\ip y{\rho_jy}$. The support of $\rho_j$ is contained in
that of $\bar\rho$, so the vectors with $\bar\lambda_y=0$ have probability $0$ and $\bar\xi_j$ is bounded. Its mean is
$-\tr\rho_j\ln\bar\rho\ge0$, and
\begin{equation}\label{eq:mean-y}
\sum_j\pi_j\bigl(-\tr\rho_j\ln\bar\rho\bigr)=-\tr\bar\rho\ln\bar\rho=S(\bar\rho).
\end{equation}

Let $\varsigma^2$ be the largest of the variances of the variables $\xi_j$ and $\bar\xi_j$, and let $\vartheta_0>0$ satisfy
\[
\vartheta_0\sum_jS(\rho_j)\le\frac\delta2,\qquad\vartheta_0\sum_j\bigl(-\tr\rho_j\ln\bar\rho\bigr)\le\frac\delta2 .
\]
For a $\vartheta$-typical string with $\vartheta\le\vartheta_0$, this choice keeps the means of the sums in Step~3 within
$n\delta/2$ of $n\bar S$ and of $nS(\bar\rho)$.

\emph{Step 3: property \textup{(iii)}.} Let $\mathbf j$ be $\vartheta$-typical with $\vartheta\le\vartheta_0$. A product of
eigenvectors of the factors $\rho_{j_1},\dots,\rho_{j_n}$ is an eigenvector of $\rho_{\mathbf j}$, and its eigenvalue is the product
of the eigenvalues. The measurement of $\rho_{\mathbf j}$ in such a product basis yields independent outcomes, and the eigenvalue
of the outcome is $e^{-\xi_{\mathbf j}}$, where $\xi_{\mathbf j}$ is a sum of independent copies of $\xi_{j_1},\dots,\xi_{j_n}$.

The mean of $\xi_{\mathbf j}$ is $\sum_jn_j(\mathbf j)S(\rho_j)$, which differs from $n\bar S$ by at most
$n\vartheta\sum_jS(\rho_j)\le n\delta/2$. The range of $P_{\mathbf j}$ is spanned by the product eigenvectors with
$\abs{\xi_{\mathbf j}-n\bar S}\le n\delta$. By Chebyshev's inequality,
\[
1-\tr\rho_{\mathbf j}P_{\mathbf j}=\Pr\bigl(\abs{\xi_{\mathbf j}-n\bar S}>n\delta\bigr)
\le\Pr\Bigl(\abs{\xi_{\mathbf j}-\mathbb E\,\xi_{\mathbf j}}>\frac{n\delta}2\Bigr)\le\frac{4\varsigma^2}{n\delta^2}.
\]

The measurement of $\rho_{\mathbf j}$ in the product basis formed from the eigenvectors $y$ of $\bar\rho$ also yields independent
outcomes, and the eigenvalue of $\bar\rho^{\otimes n}$ at the outcome is $e^{-\bar\xi_{\mathbf j}}$, where $\bar\xi_{\mathbf j}$ is
a sum of independent copies of $\bar\xi_{j_1},\dots,\bar\xi_{j_n}$. Its mean
$\sum_jn_j(\mathbf j)\,(-\tr\rho_j\ln\bar\rho)$ differs from $nS(\bar\rho)$ by at most $n\delta/2$, by \eqref{eq:mean-y} and the
choice of $\vartheta_0$. The same estimate gives $1-\tr\rho_{\mathbf j}P_n\le4\varsigma^2/(n\delta^2)$.

\emph{Step 4: property \textup{(i)}.} For a random string, $n_j(\mathbf j)$ is a sum of $n$ independent indicators with mean
$\pi_j$. The variance of an indicator is at most $\tfrac14$, so by Chebyshev's inequality
$\Pr(\abs{n_j(\mathbf j)-n\pi_j}>n\vartheta)\le1/(4n\vartheta^2)$ for every label. Summed over the labels, these bounds show
that the string fails to be $\vartheta$-typical with probability at most the number of labels divided by $4n\vartheta^2$.

With
the two bounds of Step~3, properties (i) and (iii) hold with
\[
\gamma=\max\Bigl\{\frac{4\varsigma^2}{\delta^2},\ \frac{\text{number of labels}}{4\vartheta^2}\Bigr\}.
\]

\emph{Step 5: property \textup{(iv)}.} For a projection $P$ on $\mathsf B^{\otimes n}$,
\[
\norm{(I\otimes P)x-x}^2=\ip x{(I\otimes(I-P))x}=1-\tr\rho_{\mathbf j}P .
\]
Hence, by (iii),
\[
\norm{(I\otimes P_nP_{\mathbf j})x-x}\le\norm{(I\otimes P_n)\bigl((I\otimes P_{\mathbf j})x-x\bigr)}+\norm{(I\otimes P_n)x-x}
\le2\sqrt{\gamma/n},
\]
and the same argument applies to the other order.
\end{proof}

\subsection{Preparation of states by local filters}\label{sec:filter}

For $d\ge1$ let $\Phi_d=d^{-1/2}\sum_yy\otimes y$, the sum over the vectors $y$ of the standard basis of $\Cx^d$. It is a unit
vector of $\Cx^d\otimes\Cx^d$. For $d$ a power of two it is, in a suitable labelling of the basis, the tensor product of $\log_2d$
maximally entangled pairs of qubits.

A contraction applied by Alice to her half of $\Phi_d$ is one outcome of a measurement
of hers, and the contraction that turns $\Phi_d$ into a multiple of a prescribed vector is given in Lemma~\ref{lem:filter}.

\begin{lemma}\label{lem:filter}
Let $x$ be a vector of $\mathsf A'\otimes\Cx^d$ and $R>0$, and suppose that the marginal of $\ket x\bra x$ on $\Cx^d$ is at most
$(R/d)\,I$. Then there is a linear map $F\colon\Cx^d\to\mathsf A'$ with $\norm F\le1$ and
\[
(F\otimes I)\,\Phi_d=R^{-1/2}\,x .
\]
\end{lemma}

\begin{proof}
Let $y$ and $y'$ run over the standard basis of $\Cx^d$. Write $x=\sum_yx_y\otimes y$ with vectors $x_y$ of $\mathsf A'$, and let
$M\colon\Cx^d\to\mathsf A'$ be the linear map with $My=x_y$ for every basis vector. Then $x=\sqrt d\,(M\otimes I)\Phi_d$.

The
marginal $X$ of $\ket x\bra x$ on $\Cx^d$ has the entries
\[
\ip y{Xy'}=\ip{x_{y'}}{x_y}=\ip{y'}{M^*My} .
\]
It is the transpose of the matrix of $M^*M$, and a matrix and its transpose have the same eigenvalues. Hence $\norm M^2$ is the
largest eigenvalue of $X$, which is at most $R/d$.

The map $F=\sqrt{d/R}\,M$ has norm at most $1$, and
$(F\otimes I)\Phi_d=R^{-1/2}x$.
\end{proof}

For a map $F\colon\Cx^d\to\mathsf A'$ with $\norm F\le1$, the two operators $F$ and $(I-F^*F)^{1/2}$ are the Kraus operators
of a measurement with two outcomes, which we call \emph{success} and \emph{failure}; the system after the measurement is
$\mathsf A'$ after a success and $\Cx^d$ after a failure.

Let $F$ be the map of Lemma~\ref{lem:filter} for a vector $x\ne0$.
When Alice applies this measurement to her half of $\Phi_d$, it succeeds with probability
$\norm{(F\otimes I)\Phi_d}^2=\norm x^2/R$, and after a success Alice and Bob hold the unit vector $x/\norm x$. Applied to many
copies of $\Phi_d$, the measurement succeeds on at least one of them except with a probability that decreases geometrically in
the number of copies, and Bob has to learn the number of a successful copy.

Bennett, DiVincenzo, Shor, Smolin, Terhal and Wootters introduced this way of preparing a state in Bob's laboratory, by measurements
on many maximally entangled pairs and the announcement of the position of a success~\cite{BDSSTW01}. They also treated,
by a measurement of the kind above, states that are entangled between the two parties, and showed that the Holevo quantity of
Bob's states is a lower bound for the classical communication of a remote preparation. Berry and Sanders~\cite{BS03b} and Bennett, Hayden, Leung, Shor and
Winter~\cite[Section~V]{BHLSW05} proved that this bound is attained asymptotically. Lemma~\ref{lem:filter} and the proof of
Proposition~\ref{prop:coding} contain a version with explicit estimates.

\subsection{Decoding}\label{sec:decoding}

For a positive semidefinite operator $\Theta$ we write
$\Theta^{-1/2}$ for the inverse of $\Theta^{1/2}$ on the support of $\Theta$, extended by zero on the kernel. The decoding
operators in the proof of Lemma~\ref{lem:code} have the form $\Theta^{-1/2}\Theta_1\Theta^{-1/2}$, and we bound the errors of these
operators by the inequality of Lemma~\ref{lem:HN}. Hayashi and Nagaoka proved this inequality with a positive parameter, which we set equal
to one~\cite[Lemma~2 of the arXiv version]{HN03}.

\begin{lemma}\label{lem:HN}
Let $\Theta_1$ and $\Theta_2$ be positive semidefinite operators with $\Theta_1\le I$, and let $\Theta=\Theta_1+\Theta_2$. Then
\[
I-\Theta^{-1/2}\,\Theta_1\,\Theta^{-1/2}\le2(I-\Theta_1)+4\,\Theta_2 .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: reduction to an invertible $\Theta$.} The operators $\Theta_1$ and $\Theta_2$ vanish on the kernel of $\Theta$, so all operators in the statement commute with the
projection on this kernel. On the kernel the left side is $I$ and the right side is $2I$.

It remains to consider the support of
$\Theta$, and we may assume that $\Theta$ is invertible. Then the left side is $\Theta^{-1/2}\Theta_2\Theta^{-1/2}$.

\emph{Step 2: the estimate.} Let $Y=\Theta^{-1/2}-I$. For Hermitian $Y$ and $\Theta_2\ge0$,
\[
(I+Y)\Theta_2(I+Y)=2\Theta_2+2Y\Theta_2Y-(I-Y)\Theta_2(I-Y)\le2\Theta_2+2Y\Theta_2Y .
\]
Since $\Theta_2\le\Theta$,
\[
Y\Theta_2Y\le Y\Theta Y=(I-\Theta^{1/2})^2=I-2\Theta^{1/2}+\Theta .
\]

The square root is operator monotone: for a number $\lambda\ge0$,
\[
\sqrt\lambda=\frac1\pi\int_0^\infty\Bigl(1-\frac{\theta}{\lambda+\theta}\Bigr)\frac{d\theta}{\sqrt\theta},
\]
and $X\le X'$ implies $(X+\theta)^{-1}\ge(X'+\theta)^{-1}$ for positive semidefinite $X,X'$ and $\theta>0$. Hence
$\Theta^{1/2}\ge\Theta_1^{1/2}\ge\Theta_1$, the last inequality because the eigenvalues of $\Theta_1$ lie in $[0,1]$. Therefore
$Y\Theta_2Y\le I-2\Theta_1+\Theta_1+\Theta_2$, and
\[
\Theta^{-1/2}\Theta_2\Theta^{-1/2}\le2\Theta_2+2(I-\Theta_1+\Theta_2)=2(I-\Theta_1)+4\Theta_2 .\qedhere
\]
\end{proof}

Lemma~\ref{lem:code} is the coding theorem of Holevo and of Schumacher and Westmoreland for a channel with classical input and
quantum output~\cite{Hol98,SW97}, in the form that the proof of Proposition~\ref{prop:coding} needs: all code words are typical,
and the error bound holds for every code word.

\begin{lemma}\label{lem:code}
Fix an ensemble and $\delta$ with $0<3\delta<\chi$, and let $\vartheta$ and $\gamma$ be as in Lemma~\textup{\ref{lem:typical}}. Put
\[
\gamma_n=\frac{2\gamma}n+8\sqrt{\frac\gamma n}+4e^{-n\delta}.
\]
For every $n$ with $\gamma_n\le\tfrac14$ there are a number $N_1\ge\tfrac14e^{n(\chi-3\delta)}$, $\vartheta$-typical strings
$\mathbf j(1),\dots,\mathbf j(N_1)$ of length $n$, and positive semidefinite operators $E_1,\dots,E_{N_1}$ on
$\mathsf B^{\otimes n}$ with $\sum_wE_w\le I$ such that
\[
\tr\rho_{\mathbf j(w)}E_w\ge1-\sqrt{\gamma_n}\qquad\text{for every }w .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: tests.} For a $\vartheta$-typical string $\mathbf j$ let $\Theta_{\mathbf j}=P_nP_{\mathbf j}P_n$, and for every other
string let $\Theta_{\mathbf j}=0$. Then $0\le\Theta_{\mathbf j}\le I$.

For a typical string and a unit vector $x$ with marginal
$\rho_{\mathbf j}$ on $\mathsf B^{\otimes n}$,
\begin{equation}\label{eq:own-test}
\tr\rho_{\mathbf j}\Theta_{\mathbf j}=\norm{(I\otimes P_{\mathbf j}P_n)x}^2\ge1-4\sqrt{\gamma/n}
\end{equation}
by Lemma~\ref{lem:typical}(iv), because a vector at distance at most $2\sqrt{\gamma/n}$ from a unit vector has squared norm at
least $1-4\sqrt{\gamma/n}$. For every string, by Lemma~\ref{lem:typical}(ii),
\begin{equation}\label{eq:other-test}
\tr\bar\rho^{\otimes n}\Theta_{\mathbf j}=\tr\bigl(P_n\bar\rho^{\otimes n}P_n\,P_{\mathbf j}\bigr)
\le e^{-n(S(\bar\rho)-\delta)}\operatorname{rank}P_{\mathbf j}\le e^{-n(\chi-2\delta)}.
\end{equation}

\emph{Step 2: a random code.} Let $N'=\lfloor e^{n(\chi-3\delta)}\rfloor$, and let $\mathbf j(1),\dots,\mathbf j(N')$ be independent
random strings with independent entries of law $\pi$. Put $\Theta=\sum_w\Theta_{\mathbf j(w)}$ and
$E_w=\Theta^{-1/2}\Theta_{\mathbf j(w)}\Theta^{-1/2}$. Then $\sum_wE_w$ is the projection on the support of $\Theta$.

By
Lemma~\ref{lem:HN} with $\Theta_1=\Theta_{\mathbf j(w)}$,
\[
1-\tr\rho_{\mathbf j(w)}E_w\le2\bigl(1-\tr\rho_{\mathbf j(w)}\Theta_{\mathbf j(w)}\bigr)
+4\sum_{w'\ne w}\tr\rho_{\mathbf j(w)}\Theta_{\mathbf j(w')}.
\]

We take the mean over the code. By \eqref{eq:own-test} and Lemma~\ref{lem:typical}(i), the mean of
$1-\tr\rho_{\mathbf j(w)}\Theta_{\mathbf j(w)}$ is at most $\gamma/n+4\sqrt{\gamma/n}$. For $w'\ne w$ the strings are independent
and the mean of $\rho_{\mathbf j(w)}$ is $\bar\rho^{\otimes n}$, so the mean of $\tr\rho_{\mathbf j(w)}\Theta_{\mathbf j(w')}$ is
at most $e^{-n(\chi-2\delta)}$ by \eqref{eq:other-test}. Hence
\[
\mathbb E\,\frac1{N'}\sum_w\bigl(1-\tr\rho_{\mathbf j(w)}E_w\bigr)\le\frac{2\gamma}n+8\sqrt{\frac\gamma n}+4N'e^{-n(\chi-2\delta)}
\le\gamma_n .
\]

\emph{Step 3: selection.} Fix a code whose average error $\frac1{N'}\sum_w(1-\tr\rho_{\mathbf j(w)}E_w)$ is at most $\gamma_n$.
Fewer than $\sqrt{\gamma_n}\,N'\le N'/2$ of its words have an error above $\sqrt{\gamma_n}$. We keep the other words with their
operators $E_w$ and number them anew. Their number is at least $N'/2\ge\tfrac14e^{n(\chi-3\delta)}$. A word that is not typical
has $\Theta_{\mathbf j(w)}=0$ and error $1$, so all words kept are typical.
\end{proof}

\subsection{The coding proposition}\label{sec:coding}

A \emph{one-bit protocol} for $H$ is a protocol with $N=2$ messages, both of whose errors are zero, and with a shared state
$\rho_0$ that is a product state of $\mathsf A$ and $\mathsf B$.

The protocol of Proposition~\ref{prop:coding} sends $k$ code words of length $n$, one after the other; the $n$ rounds in which one code
word is sent form a \emph{block}.

Alice prepares the input state of a block by the measurements of Section~\ref{sec:filter} on
a \emph{batch} of copies of $\Phi_d$, and Bob has to learn the number of a copy on which she succeeded. The code word of each
block carries this number for the next block. For the first block the number is sent by uses of a one-bit protocol, one for
each binary digit, because the protocols of Definition~\ref{def:protocol} have no channel besides the interaction.

\begin{proposition}\label{prop:coding}
Let $H$ be a Hermitian operator on $\mathsf A_1\otimes\mathsf B_1$ that has a one-bit protocol, with interaction time
$t_{\mathrm{bit}}$. Let $\tau>0$, and let $\Psi_j$ be finitely many unit vectors of $\mathsf A\otimes\mathsf B$, with
$\mathsf A=\mathsf A_1\otimes\mathsf A_2$ and $\mathsf B=\mathsf B_1\otimes\mathsf B_2$, and with probabilities $\pi_j>0$. Let
$\chi_{\mathrm{in}}$ be the Holevo quantity of the marginals on $\mathsf B$ of the vectors $\Psi_j$, and $\chi_{\mathrm{out}}$ that
of the vectors $e^{-i\tau H}\Psi_j$, with the probabilities $\pi_j$. Suppose that $\chi_{\mathrm{out}}>\chi_{\mathrm{in}}$.
\begin{enumerate}
\item[\textup{(i)}] Let $k\ge1$ be an integer and $0<8\delta<\chi_{\mathrm{out}}-\chi_{\mathrm{in}}$. For every large $n$ there is
a protocol for $H$ with at least $e^{kn(\chi_{\mathrm{out}}-\chi_{\mathrm{in}}-7\delta)}$ messages and interaction time at most
\[
kn\tau+t_{\mathrm{bit}}\Bigl(\frac{n(\chi_{\mathrm{in}}+3\delta)}{\ln2}+3\Bigr),
\]
whose shared state consists of maximally entangled pairs of qubits. The maximal errors of these protocols tend to zero as
$n\to\infty$.
\item[\textup{(ii)}] The capacity satisfies
\[
\mathcal C^{\mathrm E}_\to(H)\ge\frac{\chi_{\mathrm{out}}-\chi_{\mathrm{in}}}{\tau},
\]
and rates arbitrarily close to the right side are achieved by protocols whose shared state consists of maximally entangled
pairs of qubits.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: parameters.} Let $\rho_j$ be the marginal of $\Psi_j$ on $\mathsf B$ and $\rho^{\mathrm{out}}_j$ the marginal of
$e^{-i\tau H}\Psi_j$. For the ensemble of the states $\rho_j$ we use the notation of this section, so that
$\chi_{\mathrm{in}}=S(\bar\rho)-\bar S$. Let $\delta$ and $k$ be as in \textup{(i)}; the integer $k$ is the number of blocks.

Lemma~\ref{lem:typical} applies to the states $\rho_j$ and to the states $\rho^{\mathrm{out}}_j$;
we fix $\vartheta$ below both numbers $\vartheta_0$ and let $\gamma$ be the larger of the two constants. The properties of
Lemma~\ref{lem:typical} remain true when the constant is increased, so they hold for both ensembles with this $\gamma$, and
Lemma~\ref{lem:code} applies with these $\vartheta$ and $\gamma$ to the ensemble of the states $\rho^{\mathrm{out}}_j$ (Step~3). Whether a string is
$\vartheta$-typical depends on the probabilities $\pi_j$ alone, so the typical strings of the two ensembles are the same.

For a block length $n$ let $d$ be the smallest power of two with $d\ge\max\{1,\operatorname{rank}P_n\}$, and let $\iota$ be an
isometry from the range of $P_n$ into $\Cx^d$; it places the range of $P_n$ in Bob's half of a copy of $\Phi_d$. By
Lemma~\ref{lem:typical}(ii), $d\le2e^{n(S(\bar\rho)+\delta)}$.

Let
\[
R=2e^{n(\chi_{\mathrm{in}}+2\delta)},\qquad N_2=\bigl\lceil e^{n(\chi_{\mathrm{in}}+3\delta)}\bigr\rceil .
\]
In Step~2 the number $R$ is the constant of Lemma~\ref{lem:filter}, so that one measurement succeeds with a probability close
to $1/R$, and $N_2$ is the number of copies of $\Phi_d$ in a batch.

\emph{Step 2: preparation of one block.} For a string $\mathbf j$ let $\Psi_{\mathbf j}=\Psi_{j_1}\otimes\dots\otimes\Psi_{j_n}$,
regarded as a unit vector of $\mathsf A^{\otimes n}\otimes\mathsf B^{\otimes n}$; its marginal on $\mathsf B^{\otimes n}$ is
$\rho_{\mathbf j}$. Let $n>4\gamma$. For a $\vartheta$-typical string put
\[
x_{\mathbf j}=(I\otimes P_nP_{\mathbf j})\,\Psi_{\mathbf j},\qquad\widehat x_{\mathbf j}=x_{\mathbf j}/\norm{x_{\mathbf j}} .
\]
By Lemma~\ref{lem:typical}(iv), $\norm{x_{\mathbf j}-\Psi_{\mathbf j}}\le2\sqrt{\gamma/n}$, hence
$\norm{x_{\mathbf j}}\ge1-2\sqrt{\gamma/n}>0$ and
\begin{equation}\label{eq:close}
\norm{\widehat x_{\mathbf j}-\Psi_{\mathbf j}}\le\bigl|1-\norm{x_{\mathbf j}}\bigr|+\norm{x_{\mathbf j}-\Psi_{\mathbf j}}\le4\sqrt{\gamma/n}.
\end{equation}

The marginal of $x_{\mathbf j}$ on $\mathsf B^{\otimes n}$ is
\[
P_nP_{\mathbf j}\,\rho_{\mathbf j}\,P_{\mathbf j}P_n\le e^{-n(\bar S-\delta)}P_nP_{\mathbf j}P_n\le e^{-n(\bar S-\delta)}P_n
\]
by Lemma~\ref{lem:typical}(ii). The vector $(I\otimes\iota)x_{\mathbf j}$ of $\mathsf A^{\otimes n}\otimes\Cx^d$ therefore has a
marginal on $\Cx^d$ of at most $e^{-n(\bar S-\delta)}I$, and
\[
d\,e^{-n(\bar S-\delta)}\le2e^{n(S(\bar\rho)+\delta)-n(\bar S-\delta)}=R .
\]
By Lemma~\ref{lem:filter} there is a map $F_{\mathbf j}\colon\Cx^d\to\mathsf A^{\otimes n}$ with $\norm{F_{\mathbf j}}\le1$ and
$(F_{\mathbf j}\otimes I)\Phi_d=R^{-1/2}(I\otimes\iota)x_{\mathbf j}$.

Suppose that Alice and Bob share $N_2$ copies of $\Phi_d$ and that Alice applies the measurement with the Kraus operators
$F_{\mathbf j}$ and $(I-F_{\mathbf j}^*F_{\mathbf j})^{1/2}$ to her half of every copy. Each measurement succeeds with probability
$\norm{x_{\mathbf j}}^2/R$, independently of the others, and all of them fail with probability at most
\begin{equation}\label{eq:all-fail}
\Bigl(1-\frac{\norm{x_{\mathbf j}}^2}{R}\Bigr)^{N_2}\le\exp\Bigl(-\frac{N_2\norm{x_{\mathbf j}}^2}{R}\Bigr)
\le\exp\Bigl(-\tfrac12\bigl(1-2\sqrt{\gamma/n}\bigr)^2e^{n\delta}\Bigr).
\end{equation}

After a success on a copy, Alice holds $\mathsf A^{\otimes n}$, Bob holds his half $\Cx^d$ of that copy, and their state is the
unit vector $(I\otimes\iota)\widehat x_{\mathbf j}$.

Let $\mathcal D$ be the channel from $\Cx^d$ to $\mathsf B^{\otimes n}$,
\[
\mathcal D(X)=\iota^*X\iota+\tr\bigl((I-\iota\iota^*)X\bigr)\,\ket{y_0}\bra{y_0} ,
\]
with a fixed unit vector $y_0$ of $\mathsf B^{\otimes n}$. Both terms are completely positive, the second because
$I-\iota\iota^*$ is a projection, and their sum preserves the trace because $\tr\iota^*X\iota=\tr\iota\iota^*X$. The channel is
the same for all strings, and applied by Bob it turns $(I\otimes\iota)\widehat x_{\mathbf j}$ into $\widehat x_{\mathbf j}$,
because $\iota^*\iota$ is the identity of the range of $P_n$ and $(I-\iota\iota^*)\iota=0$.

We call the number of the first successful copy, or $0$ if
all measurements fail, the \emph{index}; it has $N_2+1$ possible values.

\emph{Step 3: the code.} Let $n$ be so large that $\gamma_n\le\tfrac14$ in Lemma~\ref{lem:code}, applied to the ensemble of the
states $\rho^{\mathrm{out}}_j$, whose Holevo quantity $\chi_{\mathrm{out}}$ exceeds $3\delta$. By that lemma there are
$N_1\ge\tfrac14e^{n(\chi_{\mathrm{out}}-3\delta)}$ typical strings $\mathbf j(w)$ and operators $E_w$ with
$\tr\rho^{\mathrm{out}}_{\mathbf j(w)}E_w\ge1-\sqrt{\gamma_n}$.

Let $N_0=\lfloor N_1/(N_2+1)\rfloor$. Since
$N_2+1\le3e^{n(\chi_{\mathrm{in}}+3\delta)}$,
\begin{equation}\label{eq:N0}
N_0\ge\tfrac1{12}e^{n(\chi_{\mathrm{out}}-\chi_{\mathrm{in}}-6\delta)}-1\ge e^{n(\chi_{\mathrm{out}}-\chi_{\mathrm{in}}-7\delta)}
\end{equation}
for all large $n$.

We fix an injective map $(z,h)\mapsto w(z,h)$ from $\{1,\dots,N_0\}\times\{0,\dots,N_2\}$ to $\{1,\dots,N_1\}$.
The code word $\mathbf j(w(z,h))$ carries the data value $z$ and the index $h$.

\emph{Step 4: the protocol.} The messages are the tuples $m=(m_1,\dots,m_k)$ with $m_s\in\{1,\dots,N_0\}$, so $N=N_0^k$.

The shared
state consists of $k$ batches of $N_2$ copies of $\Phi_d$, one batch for each block, and of a product state of all other systems.

The registers of the
protocol are larger than the spaces $\mathsf A$ and $\mathsf B$ of the statement. Besides one pair of systems on which $H$ acts,
Alice's register contains her halves of the copies, a system $\mathsf A^{\otimes n}$ for each copy, classical records and her
systems for the one-bit protocol. Bob's register contains his halves of the copies, a system $\mathsf B^{\otimes n}$ for each
batch, classical records and his systems for the one-bit protocol.

Before any interaction, Alice works through the batches in the order $k,k-1,\dots,1$. Put $h_{k+1}=0$. For batch $s$ she forms the string
\[
\mathbf j^{(s)}=\mathbf j\bigl(w(m_s,h_{s+1})\bigr),
\]
applies the measurements of Step~2 for this string to the copies of batch
$s$, and lets $h_s$ be the resulting index.
If some index is $0$, she replaces $h_1$ by $0$. The string of batch $s$ depends on
the index of batch $s+1$, which is why she proceeds in this order. Bob does nothing at this stage.

Alice then sends $h_1$ to Bob by $\lceil\log_2(N_2+1)\rceil$ uses of the one-bit protocol, one for each binary digit of $h_1$.
Each use runs the one-bit protocol on systems of its own, which the parties first prepare locally in the shared state of the one-bit protocol, a product
state. Alice's
channels in that run are those of the one-bit protocol for the value of the digit, which she holds in a classical record. Both
errors of the one-bit protocol are zero, so Bob learns every digit with certainty, whatever the distribution of $h_1$.

If $h_1=0$, both parties know that the
preparation has failed. They let the remaining rounds act on systems in a fixed state, and Bob's outcome is arbitrary.

Otherwise the parties treat the batches $s=1,\dots,k$ in turn. Bob has a value for $h_s$: the number received from Alice for
$s=1$, and the number decoded in batch $s-1$ for $s\ge2$. He takes his half of the copy with this number in batch $s$ and
applies $\mathcal D$.

Alice takes her system $\mathsf A^{\otimes n}$ of copy $h_s$, and Bob his system $\mathsf B^{\otimes n}$ of batch $s$, which holds
the output of $\mathcal D$. In $n$ rounds of duration $\tau$ each, the $n$ pairs of factors $\mathsf A_1$ and $\mathsf B_1$ of these
two systems are moved to the places where $H$ acts, one pair per round, by local permutations.

Then Bob measures $\mathsf B^{\otimes n}$ with the operators $E_w$ and the additional outcome
$I-\sum_wE_w$. If the outcome is $w(z,h)$ for some pair $(z,h)$, with $h\ge1$ in case $s<k$, he records $\widehat m_s=z$ and
uses $h$ as his value for $h_{s+1}$. For any
other outcome his final outcome is arbitrary, and in the remaining rounds he places systems in a fixed state at his end. After
batch $k$ his outcome is $(\widehat m_1,\dots,\widehat m_k)$.

The interaction time is
\begin{equation}\label{eq:time}
T=k\,n\,\tau+t_{\mathrm{bit}}\bigl\lceil\log_2(N_2+1)\bigr\rceil ,
\end{equation}
the same for all messages and all outcomes.

\emph{Step 5: the state after the preparation.} Fix a message and a tuple $(h_1,\dots,h_k)$ of nonzero indices. Given the message,
the tuple determines the strings $\mathbf j^{(s)}=\mathbf j(w(m_s,h_{s+1}))$. The event that the indices are $(h_1,\dots,h_k)$ is
the event that, for every $s$, the measurements for the string $\mathbf j^{(s)}$ fail on the copies $1,\dots,h_s-1$ of batch $s$ and
succeed on copy $h_s$; the outcomes on the later copies of the batch are free.

Consider one pattern of outcomes of all $kN_2$ measurements that belongs to this event. The measurements act on different
copies, so the vector of all copies after this pattern is a tensor product over the copies. Its factor at copy $h_s$ of batch
$s$ is $(F_{\mathbf j^{(s)}}\otimes I)\Phi_d=R^{-1/2}(I\otimes\iota)x_{\mathbf j^{(s)}}$, the same for all patterns of the event.
Conditionally on the event, therefore, the $k$ copies with the numbers $h_s$ are in the pure product state with the factors
$(I\otimes\iota)\widehat x_{\mathbf j^{(s)}}$, and this state is in a tensor product with the state of all other copies.

\emph{Step 6: the error.} Fix a message and nonzero indices as in Step~5, and a batch $s$. Suppose that Bob applies $\mathcal D$ to
his half of copy $h_s$ of batch $s$. By Steps~2 and~5, Alice's system $\mathsf A^{\otimes n}$ of this copy and Bob's system $\mathsf B^{\otimes n}$ of
batch $s$, which holds the output of $\mathcal D$, are then in the state $\widehat x_{\mathbf j^{(s)}}$. The $n$ rounds apply the unitary $(e^{-i\tau H})^{\otimes n}$ to it. By
\eqref{eq:close} the result is within $4\sqrt{\gamma/n}$ in norm of $(e^{-i\tau H})^{\otimes n}\Psi_{\mathbf j^{(s)}}$, whose
marginal on $\mathsf B^{\otimes n}$ is $\rho^{\mathrm{out}}_{\mathbf j^{(s)}}$.

For unit vectors $x,y$ and an operator $E$ with
$0\le E\le I$,
\[
\bigl|\ip x{Ex}-\ip y{Ey}\bigr|=\bigl|\ip{x-y}{Ex}+\ip y{E(x-y)}\bigr|\le2\norm{x-y}.
\]

The string $\mathbf j^{(s)}$ is the code word with the number $w(m_s,h_{s+1})$. By Step~3, therefore, Bob's measurement gives the
outcome $w(m_s,h_{s+1})$ with probability at least
\begin{equation}\label{eq:batch-bound}
1-\sqrt{\gamma_n}-8\sqrt{\gamma/n}.
\end{equation}

In the protocol, Bob knows $h_1$, because the one-bit protocol has no error. Suppose that his outcomes in the batches
$1,\dots,s-1$ are $w(m_1,h_2),\dots,w(m_{s-1},h_s)$. Then his value for $h_s$ is the index of batch $s$, and he applies
$\mathcal D$ to his half of copy $h_s$.
By Step~5 the systems of this copy are in a product state with all systems that were
measured before, so the earlier outcomes do not change the state of this copy. The lower bound \eqref{eq:batch-bound}
therefore holds for the conditional probability of the outcome $w(m_s,h_{s+1})$ in batch $s$. Given the message and the indices, all $k$ outcomes therefore have
these values with probability at least $1-k(\sqrt{\gamma_n}+8\sqrt{\gamma/n})$, and then $\widehat m=m$.

By \eqref{eq:all-fail} the probability that some index is $0$ is at most $k\exp(-\tfrac12(1-2\sqrt{\gamma/n})^2e^{n\delta})$. For
every message the error of the protocol is at most the sum of these two bounds, which tends to zero as $n\to\infty$ for fixed
$k$.

\emph{Step 7: messages and time.} By \eqref{eq:N0} the number of messages is
$N=N_0^k\ge e^{kn(\chi_{\mathrm{out}}-\chi_{\mathrm{in}}-7\delta)}$. Since $N_2+1\le3e^{n(\chi_{\mathrm{in}}+3\delta)}$ and
$\log_23<2$, the interaction time \eqref{eq:time} satisfies
\[
T\le kn\tau+t_{\mathrm{bit}}\Bigl(\frac{n(\chi_{\mathrm{in}}+3\delta)}{\ln2}+3\Bigr).
\]

\emph{Step 8: the shared state.} The protocol uses $kN_2$ copies of $\Phi_d$ with $d$ a power of two, that is $kN_2\log_2d$
maximally entangled pairs of qubits. All other systems may start in an arbitrary product state, because the parties prepare the
states that they need, including the product states of the one-bit protocol, by local channels. The shared state therefore
consists of maximally entangled pairs of qubits in the sense of Section~\ref{sec:protocols}. This proves \textup{(i)}.

\emph{Step 9: the capacity.} For fixed $k$ and $\delta$ and $n\to\infty$ the protocols of \textup{(i)} have interaction times
$T\ge kn\tau\to\infty$, maximal errors tending to zero, and
\[
\liminf_{n\to\infty}\frac{\ln N}{T}\ge
\frac{k\,(\chi_{\mathrm{out}}-\chi_{\mathrm{in}}-7\delta)}{k\tau+t_{\mathrm{bit}}(\chi_{\mathrm{in}}+3\delta)/\ln2}.
\]
The right side is an achievable rate. Its supremum over $k$ and $\delta$ is $(\chi_{\mathrm{out}}-\chi_{\mathrm{in}})/\tau$, which
proves \textup{(ii)}.
\end{proof}

Only the first index is sent outside the code words, whatever the number of blocks. Its cost is the second term of
\eqref{eq:time}, which the factor $k$ in the first term makes negligible.

\subsection{One bit}\label{sec:bit}

\begin{lemma}\label{lem:bit}
Each operator of the two forms in \eqref{eq:rH} with strength $\omega>0$ has a one-bit protocol.
\end{lemma}

\begin{proof}
\emph{Products.} Let $H=A_0\otimes B_0$ with $\omega>0$, so that $\Delta A_0>0$ and $\Delta B_0>0$. Let $x_+$ and $x_-$ be unit
eigenvectors of $A_0$ for its largest and smallest eigenvalues $\lambda_+$ and $\lambda_-$, and let $y_+$ and $y_-$ be unit
eigenvectors of $B_0$ for its largest and smallest eigenvalues.
Alice prepares $x_+$ for the first message and $x_-$ for the
second, and Bob prepares $y=(y_++y_-)/\sqrt2$. Since $e^{-itH}(x_\pm\otimes y)=x_\pm\otimes e^{-it\lambda_\pm B_0}y$, after the time
$t$ Bob's system is in the pure state $e^{-it\lambda_\pm B_0}y$.

The inner product of the two states is
\[
\bigl\langle e^{-it\lambda_+B_0}y,\ e^{-it\lambda_-B_0}y\bigr\rangle=\ip y{e^{it\Delta A_0\,B_0}y}
=\tfrac12\Bigl(\ip{y_+}{e^{it\Delta A_0\,B_0}y_+}+\ip{y_-}{e^{it\Delta A_0\,B_0}y_-}\Bigr).
\]
The two terms on the right are numbers of modulus one with the quotient $e^{it\Delta A_0\Delta B_0}$. Their sum vanishes for
$t=\pi/(\Delta A_0\,\Delta B_0)=\pi/(4\omega)$. For this time the two states of Bob are orthogonal, and he distinguishes them by a
measurement without error.

\emph{Two terms.} Let $H=\omega_x\,\sigma_x\otimes\sigma_x+\omega_y\,\sigma_y\otimes\sigma_y$. If $\omega_x=0$, then $H$ is a
product with $\omega=\abs{\omega_y}>0$.

Let $\omega_x\ne0$. The operators $\sigma_x\otimes\sigma_x$ and $\sigma_y\otimes\sigma_y$
commute, and conjugation by $\sigma_x\otimes I$ fixes the first and changes the sign of the second. Therefore
\[
(\sigma_x\otimes I)\,e^{-itH}\,(\sigma_x\otimes I)\,e^{-itH}=e^{-2it\,\omega_x\,\sigma_x\otimes\sigma_x}.
\]
Two rounds of duration $t$, each followed by the unitary $\sigma_x$ on Alice's qubit, thus act as the product operator
$\omega_x\,\sigma_x\otimes\sigma_x$ for the time $2t$, and the first case applies with $2t=\pi/(4\abs{\omega_x})$.
\end{proof}

\subsection{The capacity}\label{sec:proof-capacity}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:capacity}}]
Let $H$ be an operator of one of the two forms in \eqref{eq:capacity}. With the strength $\omega$ of \eqref{eq:rH}, the claim is $\mathcal C^{\mathrm E}_\to(H)=2C\omega$.

\emph{Step 1: the upper bound.} By Proposition~\ref{prop:converse}, $\mathcal C^{\mathrm E}_\to(H)\le2C\omega$ for every shared state and also for the average error. Rates
are nonnegative, and the rate $0$ is achievable by protocols with one message, so this settles the case $\omega=0$.

\emph{Step 2: the lower bound.} Let $\omega>0$ and $0\le r'<2C\omega$. By Corollary~\ref{cor:holevo-rate} there is a finite ensemble of unit vectors of Alice and Bob whose
Holevo quantity $\chi(t)$ on Bob's side after the evolution $e^{-itH}$ has a derivative larger than $r'$ at $t=0$. Hence
$\chi(\tau)-\chi(0)>r'\tau$ for some $\tau>0$.

By Lemma~\ref{lem:bit} and Proposition~\ref{prop:coding}(ii),
\[
\mathcal C^{\mathrm E}_\to(H)\ge\frac{\chi(\tau)-\chi(0)}{\tau}>r',
\]
with protocols whose shared states consist of maximally entangled pairs of
qubits.

Since $r'<2C\omega$ was arbitrary, $\mathcal C^{\mathrm E}_\to(H)=2C\omega$. The average error of a protocol is at most its
maximal error, so these protocols also serve for the average error, for which Step~1 gives the same upper bound. The value
$2C\omega$ therefore stays the same for the average error and for shared
states restricted to maximally entangled pairs of qubits.

\emph{Step 3: the other direction.} The exchange of the two tensor factors turns $A_0\otimes B_0$ into $B_0\otimes A_0$ and leaves the second operator of
\eqref{eq:capacity} unchanged. In both cases $\omega$ keeps its value, so the capacity from Bob to Alice equals $2C\omega$ as well.

\emph{Step 4: the Ising interaction.} For $H=\sigma_z\otimes\sigma_z$ both spectral diameters are $2$, and $\omega=1$, so the
capacity is $2C$ nats, which is $2C/\ln2$ bits. By Lemma~\ref{lem:enclosure},
\[
2.03169194872<\frac{2C}{\ln2}<2.03169194873 .\qedhere
\]
\end{proof}

\begin{remark}\label{rem:limit}
As recalled in the Introduction, Bennett, Harrow, Leung and Smolin express the capacity of a Hamiltonian $H$ through the
capacities of the gates $e^{-itH}$, divided by $t$, in the limit $t\to0$, and by their Theorem~2 the entanglement-assisted
capacity of a gate in one direction is a supremum of increases of the Holevo quantity~\cite{BHLS03}.

Let $H$ be one of the operators of Theorem~\ref{thm:capacity}, with the strength $\omega$ of \eqref{eq:rH}. For the gate
$e^{-itH}$ the supremum is at most $2C\omega\,t$, by Corollary~\ref{cor:rate} integrated over the time $t$. By
Corollary~\ref{cor:holevo-rate} it is at least $r't$ for every $r'<2C\omega$ and all small $t>0$. The limit therefore exists and
equals $2C\omega$, the value of $\mathcal C^{\mathrm E}_\to(H)$ in Theorem~\ref{thm:capacity}.
\end{remark}

\begin{remark}\label{rem:supremum}
For the operators $H$ of Theorem~\ref{thm:capacity}, with the strength $\omega$ of \eqref{eq:rH}, the capacity
$2C\omega$ is a supremum of rates, and it is itself an achievable rate. To see this, take sequences of protocols for rates
$r_\nu$ that increase to $2C\omega$, and choose from the $\nu$th sequence one protocol with interaction time at least $\nu$, maximal
error at most $1/\nu$ and $(\ln N)/T\ge r_\nu-1/\nu$. The chosen protocols achieve the rate $2C\omega$. For $\omega>0$ such
sequences come from Proposition~\ref{prop:coding}, whose protocols approach the rate $2C\omega$ as
the duration $\tau$ tends to zero and the ensembles approach the supremum in Corollary~\ref{cor:holevo-rate}.
\end{remark}

\section{An interpolation bound}\label{sec:strip}

Let
\begin{equation}\label{eq:K0}
\widetilde C=\frac{\pi}{2+\pi/\sqrt2}=0.7441990316\ldots .
\end{equation}

\begin{proposition}\label{prop:strip}
For all unit vectors $u$ and $v$ of $\mathsf E\otimes\mathsf F\otimes\mathsf T$, in all finite dimensions,
\begin{equation}\label{eq:strip}
\abs{\Lambda(u,v)}\le \widetilde C\,(1-c^2).
\end{equation}
\end{proposition}

The constant $\widetilde C$ exceeds $C$ by about $5.7$ percent. The right side of \eqref{eq:strip} is at most $C\sqrt{1-c^2}$, the bound \eqref{eq:log-overlap} of Theorem~\ref{thm:log}(c),
exactly when
$\sqrt{1-c^2}\le C/\widetilde C=0.9461\ldots$, that is, for overlaps $c\ge0.3237\ldots$. Section~\ref{sec:overlap} treats the smaller overlaps.

Consider the strip
\[
\Sigma_1=\{\zeta\in\Cx:\abs{\re\zeta}<1\}.
\]
The map
\begin{equation}\label{eq:strip-disc}
\zeta\longmapsto\tan(\pi\zeta/4)
\end{equation}
sends $\Sigma_1$ conformally onto the unit disc. It is the conformal map of Section~\ref{sec:herglotz}, applied to the point
$\pi\zeta/2$, whose real part lies between $-\pi/2$ and $\pi/2$. The map is continuous on $\overline{\Sigma_1}$, so
$\abs{\tan(\pi\zeta/4)}\le1$ there.

The logarithms $L_{\mathsf D}$ enter as derivatives at $\zeta=0$ of analytic families of matrices that are bounded on the two
edges (Lemma~\ref{lem:one-strip}). Rochberg and Weiss bounded commutators with operators that arise as such derivatives;
multiplication by the logarithm of a ratio of two weights is such an operator (see the account of Cwikel, Milman and
Rochberg~\cite[Section~2]{CMR14}).

Lemma~\ref{lem:three-lines} is a combination of the three lines theorem of Hadamard and the lemma of Schwarz and Pick.

\begin{lemma}\label{lem:three-lines}
Let $f$ be a bounded continuous function on $\overline{\Sigma_1}$ that is holomorphic in $\Sigma_1$, with $\abs{f(\zeta)}\le1$ for
$\re\zeta=\pm1$. Then $\abs f\le1$ on $\Sigma_1$, and
\begin{equation}\label{eq:schwarz-pick}
\abs{f'(0)}\le\frac\pi4\,\bigl(1-\abs{f(0)}^2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: $\abs f\le1$.} Let $\varepsilon>0$ and $f_\varepsilon(\zeta)=f(\zeta)\,e^{\varepsilon\zeta^2}$. On $\overline{\Sigma_1}$,
\[
\bigl|e^{\varepsilon\zeta^2}\bigr|=e^{\varepsilon(\re\zeta)^2-\varepsilon(\im\zeta)^2}\le e^{\varepsilon-\varepsilon(\im\zeta)^2}.
\]
Hence $\abs{f_\varepsilon}\le e^\varepsilon$ on the two edges, and there is $\tau_0$ with $\abs{f_\varepsilon(\zeta)}\le e^\varepsilon$
for $\abs{\im\zeta}\ge\tau_0$, because $f$ is bounded.

By the maximum principle on the rectangle
$\overline{\Sigma_1}\cap\{\abs{\im\zeta}\le\tau_0\}$ we get $\abs{f_\varepsilon}\le e^\varepsilon$ on $\overline{\Sigma_1}$. For fixed
$\zeta$ this reads $\abs{f(\zeta)}\le e^{\varepsilon}\,\abs{e^{-\varepsilon\zeta^2}}$, and $\varepsilon\to0$ gives
$\abs{f(\zeta)}\le1$.

\emph{Step 2: the derivative.} The map \eqref{eq:strip-disc} vanishes at $0$ and has the derivative $\pi/4$ there. Since it
sends $\Sigma_1$ conformally onto the unit disc, there is a holomorphic function $f_0$
on the unit disc with $f_0(\tan(\pi\zeta/4))=f(\zeta)$, so that $\abs{f_0}\le1$ by Step~1 and
\[
f(0)=f_0(0),\qquad f'(0)=\frac\pi4\,f_0'(0).
\]

If $\abs{f_0(0)}=1$, then $f_0$ is constant by the maximum principle, and both sides of \eqref{eq:schwarz-pick} vanish.
Otherwise $\abs{f_0}<1$ in the disc, and the function
\[
\frac{f_0-f_0(0)}{1-\overline{f_0(0)}\,f_0}
\]
maps the disc to itself and vanishes at $0$. Its derivative at $0$ is $f_0'(0)/(1-\abs{f_0(0)}^2)$, which has modulus at most
one by the Schwarz lemma. This is \eqref{eq:schwarz-pick}.
\end{proof}

For a positive definite matrix $\rho$ and a complex number $\zeta$ we write $\rho^\zeta=e^{\zeta\ln\rho}$. The norm
$\norm{\cdot}_2$ is the Hilbert--Schmidt norm.

\begin{lemma}\label{lem:one-strip}
Let $\rho$ and $\rho'$ be positive definite matrices of the same size with trace one. There is a bounded continuous
matrix-valued function $X$ on $\overline{\Sigma_1}$, holomorphic in $\Sigma_1$, with
\begin{equation}\label{eq:one-strip}
\begin{gathered}
X(0)=I,\qquad X'(0)=\frac{\pi}{8\widetilde C}\,\bigl(\ln\rho-\ln\rho'\bigr),\\
\bigl\lVert\sqrt\rho\,X(-1+i\tau)\bigr\rVert_2\le1,\qquad\bigl\lVert X(1+i\tau)\sqrt{\rho'}\,\bigr\rVert_2\le1
\qquad\text{for all real }\tau .
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
If $\rho=\rho'$, the constant function $X=I$ has these properties, because $\norm{\sqrt\rho}_2^2=\tr\rho=1$.

Let $\rho\ne\rho'$.
Let $\mathfrak S$ be the space of all matrices of the size of $\rho$, with the inner product $\ip W{W'}=\tr W^*W'$.

\emph{Step 1: a problem in the unit ball of $\mathfrak S$.} For a function $X$ put
\begin{equation}\label{eq:Y-from-X}
Y(\zeta)=\rho^{(1-\zeta)/4}\,X(\zeta)\,\rho'^{\,(1+\zeta)/4}.
\end{equation}
At $\zeta=-1+i\tau$ this is $\rho^{-i\tau/4}\,\bigl[\sqrt\rho\,X(\zeta)\bigr]\,\rho'^{\,i\tau/4}$, and at $\zeta=1+i\tau$ it is
$\rho^{-i\tau/4}\,\bigl[X(\zeta)\sqrt{\rho'}\,\bigr]\,\rho'^{\,i\tau/4}$. The outer factors are unitary, so the two norms in
\eqref{eq:one-strip} are $\norm{Y(-1+i\tau)}_2$ and $\norm{Y(1+i\tau)}_2$.

If $X(0)=I$, then $Y(0)=\rho^{1/4}\rho'^{\,1/4}$ and
\[
Y'(0)=\rho^{1/4}\Bigl[X'(0)-\tfrac14\bigl(\ln\rho-\ln\rho'\bigr)\Bigr]\rho'^{\,1/4}.
\]
By \eqref{eq:K0}, $\pi/(8\widetilde C)=\tfrac14+\pi/(8\sqrt2)$. The conditions on $X(0)$ and $X'(0)$ in \eqref{eq:one-strip}
therefore read $Y(0)=Y_0$ and $Y'(0)=Y_1$, where
\begin{equation}\label{eq:Y01}
Y_0=\rho^{1/4}\rho'^{\,1/4},\qquad Y_1=\frac{\pi}{8\sqrt2}\;\rho^{1/4}\bigl(\ln\rho-\ln\rho'\bigr)\rho'^{\,1/4}.
\end{equation}

Suppose that $Y$ is a continuous function on $\overline{\Sigma_1}$ with values in the closed unit ball of $\mathfrak S$,
holomorphic in $\Sigma_1$, with $Y(0)=Y_0$ and $Y'(0)=Y_1$. Then $X(\zeta)=\rho^{-(1-\zeta)/4}\,Y(\zeta)\,\rho'^{\,-(1+\zeta)/4}$
satisfies \eqref{eq:Y-from-X}, and by the computation above it satisfies \eqref{eq:one-strip}. The function $X$ is bounded on
$\overline{\Sigma_1}$, because the real parts of the two exponents lie in $[-\tfrac12,0]$ there. This reduces the lemma to the existence of such a function $Y$.

\emph{Step 2: a map of the ball to itself.} The function $Y$ of Step~3 is the composition of a function that vanishes at
$\zeta=0$ with a map $\varphi$ of the closed unit ball of $\mathfrak S$ to itself that takes $0$ to $Y_0$.

Put $q=\norm{Y_0}_2^2=\tr\bigl(\sqrt\rho\sqrt{\rho'}\bigr)$. Then $q>0$, and
$q\le\norm{\sqrt\rho}_2\norm{\sqrt{\rho'}}_2=1$ by the Cauchy--Schwarz inequality, with equality only if $\sqrt\rho$ and
$\sqrt{\rho'}$ are proportional. Two proportional positive matrices of trace one are equal, so $0<q<1$.

For $W\in\mathfrak S$ let
\[
W_\parallel=\frac{\ip{Y_0}{W}}{q}\,Y_0,\qquad W_\perp=W-W_\parallel
\]
be its components along $Y_0$ and orthogonal to $Y_0$, and for $\norm W_2\le1$ put
\begin{equation}\label{eq:ball-map}
\varphi(W)=\frac{Y_0-W_\parallel-\sqrt{1-q}\;W_\perp}{1-\ip{Y_0}{W}}.
\end{equation}
The denominator does not vanish, since $\abs{\ip{Y_0}W}\le\sqrt q<1$.

The numerator is the sum of
$\bigl(1-\ip{Y_0}W/q\bigr)Y_0$ and of a matrix orthogonal to $Y_0$, and $\norm{W_\perp}_2^2=\norm W_2^2-\abs{\ip{Y_0}W}^2/q$.
Therefore
\begin{align*}
\bigl\lVert Y_0-W_\parallel-\sqrt{1-q}\,W_\perp\bigr\rVert_2^2
&=q\,\Bigl|1-\frac{\ip{Y_0}W}{q}\Bigr|^2+(1-q)\Bigl(\norm W_2^2-\frac{\abs{\ip{Y_0}W}^2}{q}\Bigr)\\
&=q-2\re\ip{Y_0}W+\abs{\ip{Y_0}W}^2+(1-q)\norm W_2^2\\
&=\bigl|1-\ip{Y_0}W\bigr|^2-(1-q)\bigl(1-\norm W_2^2\bigr),
\end{align*}
and so
\begin{equation}\label{eq:ball-identity}
1-\norm{\varphi(W)}_2^2=\frac{(1-q)\,\bigl(1-\norm W_2^2\bigr)}{\abs{1-\ip{Y_0}W}^2}\ge0 .
\end{equation}
The map $\varphi$ sends the closed unit ball of $\mathfrak S$ to itself, and $\varphi(0)=Y_0$.

\emph{Step 3: the function $Y$.} Put
\begin{equation}\label{eq:Y2}
Y_2=\frac4\pi\Bigl(\frac{(Y_1)_\parallel}{1-q}+\frac{(Y_1)_\perp}{\sqrt{1-q}}\Bigr),\qquad
Y(\zeta)=\varphi\bigl(-\tan(\pi\zeta/4)\,Y_2\bigr).
\end{equation}
The matrix $Y_2$ is the one for which $Y'(0)=Y_1$, as the end of this step shows, and $\norm{Y_2}_2\le1$ by Step~4.

The map
\eqref{eq:strip-disc} satisfies $\abs{\tan(\pi\zeta/4)}\le1$ on
$\overline{\Sigma_1}$, so the argument of $\varphi$ lies
in the closed unit ball, and $\norm{Y(\zeta)}_2\le1$ by \eqref{eq:ball-identity}.

The inner product is linear in its second
argument, so $W\mapsto\ip{Y_0}W$ and $W\mapsto W_\parallel$ are complex linear. Hence $Y$ is continuous on $\overline{\Sigma_1}$ and
holomorphic in $\Sigma_1$, and $Y(0)=\varphi(0)=Y_0$.

For the derivative, expand \eqref{eq:ball-map} to first order in $W$ and use
$\ip{Y_0}W\,Y_0=q\,W_\parallel$:
\begin{align*}
\varphi(W)&=Y_0+\ip{Y_0}W\,Y_0-W_\parallel-\sqrt{1-q}\,W_\perp+O\bigl(\norm W_2^2\bigr)\\
&=Y_0-(1-q)\,W_\parallel-\sqrt{1-q}\,W_\perp+O\bigl(\norm W_2^2\bigr).
\end{align*}
With $W=-\tan(\pi\zeta/4)\,Y_2=-\tfrac\pi4\zeta\,Y_2+O(\zeta^3)$ this gives
\[
Y'(0)=\frac\pi4\Bigl((1-q)\,(Y_2)_\parallel+\sqrt{1-q}\,(Y_2)_\perp\Bigr)\by{\eqref{eq:Y2}}{=}(Y_1)_\parallel+(Y_1)_\perp=Y_1 .
\]

\emph{Step 4: $\norm{Y_2}_2\le1$.} Since $\norm{(Y_1)_\parallel}_2^2=\abs{\ip{Y_0}{Y_1}}^2/q$ and
$\norm{(Y_1)_\perp}_2^2=\norm{Y_1}_2^2-\abs{\ip{Y_0}{Y_1}}^2/q$,
\[
\frac{\pi^2}{16}\,(1-q)\,\norm{Y_2}_2^2=\frac{\abs{\ip{Y_0}{Y_1}}^2}{q\,(1-q)}+\norm{Y_1}_2^2-\frac{\abs{\ip{Y_0}{Y_1}}^2}{q}
=\norm{Y_1}_2^2+\frac{\abs{\ip{Y_0}{Y_1}}^2}{1-q}.
\]
The bound $\norm{Y_2}_2\le1$ is therefore equivalent to
\begin{equation}\label{eq:S3}
\norm{Y_1}_2^2+\frac{\abs{\ip{Y_0}{Y_1}}^2}{1-q}\le\frac{\pi^2}{16}\,(1-q).
\end{equation}

Let $(e_j)$ be an orthonormal eigenbasis of $\rho$ with eigenvalues $\lambda_j$, and $(e'_l)$ an orthonormal eigenbasis of $\rho'$
with eigenvalues $\lambda'_l$. Put
\[
x_{jl}=\tfrac12\ln\frac{\lambda_j}{\lambda'_l},\qquad w_{jl}=\sqrt{\lambda_j\lambda'_l}\;\abs{\ip{e_j}{e'_l}}^2 .
\]
By \eqref{eq:Y01},
\[
\ip{e_j}{Y_0e'_l}=(\lambda_j\lambda'_l)^{1/4}\ip{e_j}{e'_l},\qquad
\ip{e_j}{Y_1e'_l}=\frac{\pi}{4\sqrt2}\;x_{jl}\,\ip{e_j}{Y_0e'_l}.
\]

The inner product of $\mathfrak S$ is $\ip W{W'}=\sum_{j,l}\overline{\ip{e_j}{We'_l}}\,\ip{e_j}{W'e'_l}$, because both bases are
orthonormal. Hence
\begin{equation}\label{eq:S-sums}
q=\sum_{j,l}w_{jl},\qquad\norm{Y_1}_2^2=\frac{\pi^2}{32}\sum_{j,l}w_{jl}x_{jl}^2,\qquad
\ip{Y_0}{Y_1}=\frac{\pi}{4\sqrt2}\sum_{j,l}w_{jl}x_{jl},
\end{equation}
and \eqref{eq:S3} is equivalent to
\begin{equation}\label{eq:S3-sums}
\sum_{j,l}w_{jl}x_{jl}^2+\frac1{1-q}\Bigl(\sum_{j,l}w_{jl}x_{jl}\Bigr)^2\le2\,(1-q).
\end{equation}

\emph{Step 5: proof of \eqref{eq:S3-sums}.} The definitions of $x_{jl}$ and $w_{jl}$ give
\[
w_{jl}\cosh x_{jl}=\tfrac12(\lambda_j+\lambda'_l)\,\abs{\ip{e_j}{e'_l}}^2,\qquad
w_{jl}\sinh x_{jl}=\tfrac12(\lambda_j-\lambda'_l)\,\abs{\ip{e_j}{e'_l}}^2 .
\]
We have $\sum_l\abs{\ip{e_j}{e'_l}}^2=1$ for every $j$ and $\sum_j\abs{\ip{e_j}{e'_l}}^2=1$ for every $l$, and $\tr\rho=\tr\rho'=1$. Hence
\begin{equation}\label{eq:S-moments}
\sum_{j,l}w_{jl}\cosh x_{jl}=1,\qquad\sum_{j,l}w_{jl}\sinh x_{jl}=0 .
\end{equation}

Write $h_{jl}=\cosh x_{jl}-1\ge0$. By \eqref{eq:S-sums} and \eqref{eq:S-moments},
\[
1-q=\sum_{j,l}w_{jl}h_{jl},\qquad\sum_{j,l}w_{jl}x_{jl}=-\sum_{j,l}w_{jl}\bigl(\sinh x_{jl}-x_{jl}\bigr).
\]
In the last sum only the pairs with $x_{jl}\ne0$ contribute, and $h_{jl}>0$ for these pairs.

The Cauchy--Schwarz inequality gives
\[
\Bigl(\sum_{j,l}w_{jl}x_{jl}\Bigr)^2\le\Bigl(\sum_{j,l}w_{jl}h_{jl}\Bigr)
\sum_{x_{jl}\ne0}w_{jl}\,\frac{(\sinh x_{jl}-x_{jl})^2}{h_{jl}} .
\]
The left side of \eqref{eq:S3-sums} is therefore at most
\[
\sum_{x_{jl}\ne0}w_{jl}\Bigl(x_{jl}^2+\frac{(\sinh x_{jl}-x_{jl})^2}{h_{jl}}\Bigr),
\]
and \eqref{eq:S3-sums} follows from the inequality
\begin{equation}\label{eq:S4}
x^2+\frac{(\sinh x-x)^2}{\cosh x-1}\le2\,(\cosh x-1)\qquad(x\ne0),
\end{equation}
summed with the weights $w_{jl}$.

\emph{Step 6: proof of \eqref{eq:S4}.} After multiplication by $\cosh x-1$ the inequality says that the function
\[
2(\cosh x-1)^2-x^2(\cosh x-1)-(\sinh x-x)^2
\]
is nonnegative. We expand the squares and use the identities
\[
\cosh^2x-\sinh^2x=1,\qquad\cosh^2x=\tfrac12(\cosh2x+1).
\]
The function equals
\begin{align*}
&\cosh^2x-4\cosh x+3-x^2\cosh x+2x\sinh x\\
&\qquad=\tfrac12\cosh2x+\tfrac72-4\cosh x-x^2\cosh x+2x\sinh x .
\end{align*}
Its power series contains even powers only, and its constant term is $\tfrac12+\tfrac72-4=0$.

For $n\ge1$ the four functions
$\tfrac12\cosh2x$, $-4\cosh x$, $-x^2\cosh x$ and $2x\sinh x$ contribute $2^{2n-1}$, $-4$, $-2n(2n-1)$ and $4n$ to the coefficient
of $x^{2n}/(2n)!$, so this coefficient is
\[
2^{2n-1}-4-4n^2+6n .
\]
It is $0$ for $n=1$ and for $n=2$, and $10$ for $n=3$. Its increment from $n$ to $n+1$ is $3\cdot2^{2n-1}-8n+2$, which equals
$10$ at $n=2$ and increases with $n$, because its own increment $9\cdot2^{2n-1}-8$ is positive. All coefficients with $n\ge3$
are therefore positive, and the function is positive for
$x\ne0$.
\end{proof}

The map \eqref{eq:ball-map} is an automorphism of the unit ball of $\mathfrak S$ that exchanges $0$ and $Y_0$, and
\eqref{eq:ball-identity} is the standard identity for it~\cite[Theorem~2.2.2]{Rud80}.

The factor $2$ on the right of
\eqref{eq:S4} is the smallest possible, because both sides are $x^2+O(x^4)$ as $x\to0$. In the passage from \eqref{eq:S3} to
\eqref{eq:S3-sums} the factor $\pi^2/16$ of \eqref{eq:S3} is divided by $4$, because $x_{jl}$ is half a difference of
logarithms, and by the square of the factor $\pi/(8\sqrt2)$ of \eqref{eq:Y01}; the result is the same factor $2$. The factor
$\pi/(8\sqrt2)$ is therefore the largest that the proof of Lemma~\ref{lem:one-strip} admits, and it determines $\widetilde C$
through $\pi/(8\widetilde C)=\tfrac14+\pi/(8\sqrt2)$.

\begin{proof}[Proof of Proposition~\textup{\ref{prop:strip}}]
\emph{Step 1: positive definite marginals.} Suppose that the four marginals of $u$ and $v$ on $\mathsf E$ and on $\mathsf F$ are
positive definite. Let $X_{\mathsf E}$ be the function of Lemma~\ref{lem:one-strip} for $\rho=\rho^u_{\mathsf E}$ and
$\rho'=\rho^v_{\mathsf E}$, and $X_{\mathsf F}$ the function for $\rho=\rho^u_{\mathsf F}$ and $\rho'=\rho^v_{\mathsf F}$. The
operators $X_{\mathsf E}(\zeta)$ act on $\mathsf E$ and the operators $X_{\mathsf F}(\zeta)$ on $\mathsf F$, so they commute.

Put
\[
f(\zeta)=\bigl\langle u,\;X_{\mathsf E}(\zeta)\,X_{\mathsf F}(-\zeta)\,v\bigr\rangle .
\]
This function is bounded and continuous on $\overline{\Sigma_1}$ and holomorphic in $\Sigma_1$.

For an operator $G$ on
$\mathsf D\in\{\mathsf E,\mathsf F\}$,
\[
\norm{Gv}^2=\tr\bigl(G\rho^v_{\mathsf D}G^*\bigr)=\bigl\lVert G\sqrt{\rho^v_{\mathsf D}}\,\bigr\rVert_2^2,\qquad
\norm{G^*u}^2=\tr\bigl(G^*\rho^u_{\mathsf D}G\bigr)=\bigl\lVert\sqrt{\rho^u_{\mathsf D}}\,G\bigr\rVert_2^2 .
\]

Let $\zeta=1+i\tau$. By the Cauchy--Schwarz inequality and \eqref{eq:one-strip},
\[
\abs{f(\zeta)}=\bigl|\ip{X_{\mathsf F}(-\zeta)^*u}{X_{\mathsf E}(\zeta)v}\bigr|
\le\bigl\lVert\sqrt{\rho^u_{\mathsf F}}\,X_{\mathsf F}(-1-i\tau)\bigr\rVert_2\;
\bigl\lVert X_{\mathsf E}(1+i\tau)\sqrt{\rho^v_{\mathsf E}}\,\bigr\rVert_2\le1 .
\]
Let $\zeta=-1+i\tau$. In the same way
\[
\abs{f(\zeta)}=\bigl|\ip{X_{\mathsf E}(\zeta)^*u}{X_{\mathsf F}(-\zeta)v}\bigr|
\le\bigl\lVert\sqrt{\rho^u_{\mathsf E}}\,X_{\mathsf E}(-1+i\tau)\bigr\rVert_2\;
\bigl\lVert X_{\mathsf F}(1-i\tau)\sqrt{\rho^v_{\mathsf F}}\,\bigr\rVert_2\le1 .
\]

Lemma~\ref{lem:three-lines} applies to $f$. By \eqref{eq:one-strip} and \eqref{eq:Lambda-intro},
\[
f(0)=\ip uv,\qquad f'(0)=\bigl\langle u,\bigl(X_{\mathsf E}'(0)-X_{\mathsf F}'(0)\bigr)v\bigr\rangle
=\frac{\pi}{8\widetilde C}\,\ip{u}{(L_{\mathsf E}-L_{\mathsf F})\,v}=\frac{\pi}{4\widetilde C}\,\Lambda(u,v),
\]
and \eqref{eq:schwarz-pick} reads $\tfrac{\pi}{4\widetilde C}\abs{\Lambda(u,v)}\le\tfrac\pi4(1-c^2)$. This is \eqref{eq:strip}.

\emph{Step 2: arbitrary unit vectors.} Let $u_\delta$ and $v_\delta$ be the vectors of Lemma~\ref{lem:faithful}. Their
marginals on $\mathsf E$ and on $\mathsf F$ are positive definite, and their overlap is $(1-\delta)c$. By
Step~1,
\[
\abs{\Lambda(u_\delta,v_\delta)}\le \widetilde C\,\bigl(1-(1-\delta)^2c^2\bigr).
\]
By the same lemma $\Lambda(u_\delta,v_\delta)\to\Lambda(u,v)$ as $\delta\to0$, which gives \eqref{eq:strip} for $u$ and $v$.
\end{proof}

\section{The dependence on the overlap}\label{sec:overlap}

\begin{proposition}\label{prop:overlap}
For all unit vectors $u$ and $v$ of $\mathsf E\otimes\mathsf F\otimes\mathsf T$, in all finite dimensions,
\begin{equation}\label{eq:overlap}
c^2\le1.93\,\Bigl(1-\frac{\abs{\Lambda(u,v)}}{C}\Bigr).
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:log}(c)}]
Suppose first that $\sqrt{1-c^2}\ge0.93$. Then
\[
c^2=\bigl(1-\sqrt{1-c^2}\bigr)\bigl(1+\sqrt{1-c^2}\bigr)\ge1.93\,\bigl(1-\sqrt{1-c^2}\bigr),
\]
and \eqref{eq:overlap} gives $1-\sqrt{1-c^2}\le1-\abs{\Lambda(u,v)}/C$. This is \eqref{eq:log-overlap}.

Suppose now that $\sqrt{1-c^2}<0.93$. By Proposition~\ref{prop:strip},
\[
\abs{\Lambda(u,v)}\le \widetilde C\,(1-c^2)\le0.93\,\widetilde C\sqrt{1-c^2},
\]
and $0.93\,\widetilde C<0.93\cdot0.7442<0.6922<C$ by \eqref{eq:K0} and \eqref{eq:enclosure}. The two inequalities together give
\eqref{eq:log-overlap}.
\end{proof}

The proof above works when the number $0.93$ that separates its two cases is replaced by any number of the interval $[0.853,C/\widetilde C]$,
where $C/\widetilde C=0.9461\ldots$, and $1.93$ by one plus that number. The proof of Proposition~\ref{prop:overlap} below works with
$1.853$ in place of $1.93$, by the bound stated after Lemma~\ref{lem:energy-compact}. The number $1.93$ is a round value between $1.853$ and $1+C/\widetilde C$.

The proof of Proposition~\ref{prop:overlap} returns to the operators $Z$ and $K$ of
Proposition~\ref{prop:reduction} and to the measure $\mu$ of Proposition~\ref{prop:law}, and it uses two further properties of
the operators and four further properties of the measure.

The positive operators of Lemma~\ref{lem:four-positive} are combined
in one positive semidefinite form $\mathcal M$, defined in \eqref{eq:form}, and a pair of vectors at which $\mathcal M$ is
evaluated is called a test vector.

The argument of Proposition~\ref{prop:criterion} is the inequality $\mathcal M(\mathfrak g,\mathfrak g)\ge0$ for one
test vector $\mathfrak g$. Two further test vectors $\mathfrak h$ and $\mathfrak j$ satisfy
$\re\mathcal M(\mathfrak g,\mathfrak h)=-\re\ip uv$ and $\re\mathcal M(\mathfrak g,\mathfrak j)=-\im\ip uv$
(Lemma~\ref{lem:gram}), and the Cauchy--Schwarz inequality for $\mathcal M$, with the bound of Proposition~\ref{prop:energy},
turns these identities into \eqref{eq:overlap}.

\subsection{Two properties of the operators}\label{sec:operators-more}

The first property holds for all Hermitian operators $Z$ and $K$ that satisfy the first two relations of \eqref{eq:reduction}.
The proof of Lemma~\ref{lem:gram} uses the consequence \eqref{eq:sech-young} of this property for the last entry of the list in that lemma, the only entry that is an inequality.

\begin{lemma}\label{lem:sech}
Let $Z$ and $K$ be Hermitian operators on a finite-dimensional Hilbert space with $-I\le Z\pm K\le I$ and $\norm Z<1$, and let
$\Theta=\atanh Z$. Then
\begin{equation}\label{eq:sech}
-\sech\Theta\le K\le\sech\Theta .
\end{equation}
Consequently, for all vectors $y$, $y'$ and every number $r>0$,
\begin{equation}\label{eq:sech-young}
2\,\abs{\ip{y}{Ky'}}\le r\,\ip{y}{\sech(\Theta)\,y}+\frac1r\,\ip{y'}{\sech(\Theta)\,y'} .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: four inequalities.} The hypothesis says $-(I-Z)\le K\le I-Z$ and $-(I+Z)\le K\le I+Z$. Put
$\check K=(\cosh\Theta)^{1/2}K(\cosh\Theta)^{1/2}$. Since $Z=\tanh\Theta$, we have $(\cosh\Theta)(I\mp Z)=e^{\mp\Theta}$, and
conjugation by $(\cosh\Theta)^{1/2}$ gives
\[
-e^{-\Theta}\le\check K\le e^{-\Theta},\qquad -e^{\Theta}\le\check K\le e^{\Theta}.
\]

\emph{Step 2: two contractions.} Conjugation of the first pair by $e^{\Theta/2}$ and of the second pair by $e^{-\Theta/2}$ shows
that the Hermitian operators
\[
\check K_+=e^{\Theta/2}\,\check K\,e^{\Theta/2},\qquad\check K_-=e^{-\Theta/2}\,\check K\,e^{-\Theta/2}
\]
satisfy $-I\le\check K_\pm\le I$. Hence $\norm{\check K_+}\le1$ and $\norm{\check K_-}\le1$.

\emph{Step 3: $\norm{\check K}\le1$.} The product
\[
\check K_+\check K_-=e^{\Theta/2}\,\check K^2\,e^{-\Theta/2}
\]
is similar to $\check K^2$, so the two operators have the same eigenvalues. The largest eigenvalue of $\check K^2$ is
$\norm{\check K}^2$, because $\check K$ is Hermitian, and every eigenvalue of $\check K_+\check K_-$ has modulus at most
$\norm{\check K_+}\norm{\check K_-}\le1$. Therefore $\norm{\check K}\le1$, that is, $-I\le\check K\le I$. Conjugation by
$(\cosh\Theta)^{-1/2}$ gives \eqref{eq:sech}.

\emph{Step 4: proof of \eqref{eq:sech-young}.} By \eqref{eq:sech}, for all vectors $y$ and $y'$,
\begin{align*}
4\re\ip{y}{Ky'}&=\ip{y+y'}{K(y+y')}-\ip{y-y'}{K(y-y')}\\
&\le\ip{y+y'}{\sech(\Theta)\,(y+y')}+\ip{y-y'}{\sech(\Theta)\,(y-y')},
\end{align*}
and the right side equals $2\ip{y}{\sech(\Theta)\,y}+2\ip{y'}{\sech(\Theta)\,y'}$. Multiply $y$ by a number of modulus one so that
$\ip y{Ky'}$ becomes $\abs{\ip y{Ky'}}$. The right side does not change, and
\[
2\,\abs{\ip{y}{Ky'}}\le\ip{y}{\sech(\Theta)\,y}+\ip{y'}{\sech(\Theta)\,y'} .
\]
The replacement of $y$ by $\sqrt r\,y$ and of $y'$ by $y'/\sqrt r$ leaves the left side unchanged and gives \eqref{eq:sech-young}.
\end{proof}

The second property concerns the particular operators of Section~\ref{sec:contractions}. Let $u$ and $v$ have positive
definite marginals, let $\mathcal V=\mathcal V_{\mathsf E}\oplus\mathcal V_{\mathsf F}$, $Z$, $K$ and
$\psi=\psi_{\mathsf E}\oplus\psi_{\mathsf F}$ be as in Proposition~\ref{prop:reduction}, and put $\Theta=\atanh Z$.

For
$y=y_{\mathsf E}\oplus y_{\mathsf F}$ in $\mathcal V$ put
\[
\tilde y=iy_{\mathsf E}\oplus(-iy_{\mathsf F}).
\]
The vector $\tilde\psi$ enters the third test vector, in \eqref{eq:test-vectors}.

\begin{lemma}\label{lem:tilde}
\textup{(i)} The map $y\mapsto\tilde y$ is unitary and commutes with every function of $\Theta$. For every $y\in\mathcal V$ the
number $\ip y{\tilde y}$ is purely imaginary.

\textup{(ii)} We have $\ip{\psi}{K\tilde\psi}=\im\ip uv$.
\end{lemma}

\begin{proof}
\emph{Step 1: proof of \textup{(i)}.} The map multiplies the two summands of $\mathcal V$ by numbers of modulus one, so it is
unitary.

The operator $Z$ maps each summand into itself. Every function of $\Theta=\atanh Z$ is a polynomial in $Z$, because
$\mathcal V$ is finite dimensional, so it maps each summand into itself and commutes with the map. Finally
$\ip y{\tilde y}=i\norm{y_{\mathsf E}}^2-i\norm{y_{\mathsf F}}^2$.

\emph{Step 2: proof of \textup{(ii)}.} The operator $K$ maps each summand into the other, so
$\ip{\psi_{\mathsf E}}{K\psi_{\mathsf E}}=\ip{\psi_{\mathsf F}}{K\psi_{\mathsf F}}=0$. With
$\tilde\psi=i\psi_{\mathsf E}\oplus(-i\psi_{\mathsf F})$ and \eqref{eq:reduction-blocks},
\[
\ip{\psi}{K\tilde\psi}=-i\,\ip{\psi_{\mathsf E}}{K\psi_{\mathsf F}}+i\,\overline{\ip{\psi_{\mathsf E}}{K\psi_{\mathsf F}}}
=\tfrac12\bigl(-i\ip uv+i\,\overline{\ip uv}\bigr)=\im\ip uv .
\qedhere
\]
\end{proof}

\subsection{Four properties of the extremal law}\label{sec:law-properties}

From here to the end of Section~\ref{sec:computations} the letter $\mu$ denotes the probability measure on $[-1,1]$ of
Lemma~\ref{lem:herglotz}, the extremal law of Section~\ref{sec:law}. It satisfies \eqref{eq:herglotz}, which determines it, and
\eqref{eq:law}.

Proposition~\ref{prop:fine} is proved in Section~\ref{sec:fine}. By its parts \textup{(i)} and \textup{(ii)}, every integral against $\mu$ reduces to one value and one integral over $(0,1)$, in \eqref{eq:mu-split}. The inequality of part \textup{(iii)} enters only the proof of
Lemma~\ref{lem:P-monotone}, and part \textup{(iv)} is a second identity for $\mu$, beside \eqref{eq:law}, from which the second
test vector is built.

\begin{proposition}\label{prop:fine}
\textup{(i)} The measure $\mu$ has an atom at the point $1$, and its mass $m=\mu(\{1\})$ satisfies $0.813<m<0.814$.

\textup{(ii)} The rest of $\mu$ is carried by the open interval $(-1,0)$:
\[
\mu\bigl((0,1)\bigr)=0,\qquad\mu(\{0\})=0,\qquad\mu(\{-1\})=0 .
\]

\textup{(iii)} Let $\mu_-$ be the image of the restriction of $\mu$ to $(-1,0)$ under the map $x\mapsto-x$, a measure of mass
$1-m$ on $(0,1)$. Then
\begin{equation}\label{eq:inverse-moment}
\int\frac{d\mu_-(X)}{X}\le m .
\end{equation}

\textup{(iv)} There is a continuous function $\gamma$ on $(0,1)$ with
\begin{equation}\label{eq:gamma-bounds}
0.81\le\gamma(X)\le1.01\qquad\text{and}\qquad X\,\bigl(\gamma(X)-0.81\bigr)\le0.013\qquad(0<X<1),
\end{equation}
such that for every real $s\ne0$
\begin{equation}\label{eq:second-identity}
\int\frac{(1+X)\,\bigl(1-\gamma(X)\bigr)}{1-\tanh^2s\,(1-X^2)}\,d\mu_-(X)
=\frac{C}{s\tanh s}\Bigl(\int\frac{d\mu(x)}{1-\tanh^2s\,(1-x^2)}-1\Bigr).
\end{equation}
\end{proposition}

By \textup{(i)} and \textup{(ii)}, every bounded Borel function $f$ on $[-1,1]$ satisfies
\begin{equation}\label{eq:mu-split}
\int f\,d\mu=m\,f(1)+\int f(-X)\,d\mu_-(X).
\end{equation}

The letter $X$ always denotes a point of $(0,1)$ and the variable of integration against $\mu_-$.

\subsection{Scalar quantities}\label{sec:scalars}

The test vectors of Section~\ref{sec:test-vectors} are assembled from functions on $[-1,1]$ that depend on a real number $s$,
which takes the eigenvalues of $\atanh Z$ as its values there.

Let $s$ be a real number. Put
\begin{equation}\label{eq:zrho}
z=\tanh s,\qquad\varrho=\cosh s,\qquad\hat s=\frac sC,\qquad R(x)=\frac{1}{1-z^2(1-x^2)}=\frac{\varrho^2}{1+x^2\sinh^2s}
\end{equation}
for $-1\le x\le1$. Then $1\le R\le\varrho^2$, $R(\pm1)=1$, $R(-x)=R(x)$, and
\begin{equation}\label{eq:R-id}
R-1=z^2(1-x^2)\,R,\qquad z^2x^2R=1-\frac{R}{\varrho^2}.
\end{equation}

All the quantities introduced below depend on $s$. We show the dependence only where two values of $s$ occur together, by a
subscript or an argument.

The two basic integrals are
\begin{equation}\label{eq:P01}
P_0=\int R\,d\mu,\qquad P_1=\int xR\,d\mu .
\end{equation}

By \eqref{eq:zrho}, the transform \eqref{eq:W} of $\mu$ at $\sinh s$ is
\begin{equation}\label{eq:W-P}
W(\sinh s)=\int\frac{1-ix\sinh s}{1+x^2\sinh^2s}\,d\mu(x)=\frac{P_0}{\varrho^2}-\frac{iz}{\varrho}\,P_1 .
\end{equation}
The number $\frac sC\,W(\sinh s)+i\sech s$ therefore has real part $\hat sP_0/\varrho^2$ and imaginary part
$(1-\hat szP_1)/\varrho$, and \eqref{eq:law} reads
\[
\frac{\hat s^2P_0^2}{\varrho^4}+\frac{(1-\hat szP_1)^2}{\varrho^2}=\frac{P_0}{\varrho^2}.
\]

The function $V$ of \eqref{eq:ell} is a factor of the vector $\hat g_s$ of \eqref{eq:gh}, and $\sqrt C\,\hat g_s$ is the
minimizer of Lemma~\ref{lem:cost}\textup{(ii)}, as shown after Lemma~\ref{lem:gh}.

Put
\begin{equation}\label{eq:ell}
\ell=\frac{1-\hat szP_1}{P_0},\qquad V(x)=(\ell+\hat szx)\,R(x),\qquad V(1)=\ell+\hat sz .
\end{equation}
Since $1-\hat szP_1=\ell P_0$, multiplication of the displayed form of \eqref{eq:law} by $\varrho^2/P_0$ gives
\begin{equation}\label{eq:O3}
P_0\Bigl(\ell^2+\frac{\hat s^2}{\varrho^2}\Bigr)=1,
\end{equation}
and the definition of $\ell$ gives
\begin{equation}\label{eq:V-int}
\int V\,d\mu=\ell P_0+\hat szP_1=1 .
\end{equation}

The number $\iota$ of \eqref{eq:iota-def} is the right side of \eqref{eq:second-identity}, extended to $s=0$. Put
\begin{equation}\label{eq:iota-def}
\iota=C\,\frac{\tanh s}{s}\int(1-x^2)\,R\,d\mu,
\end{equation}
with the value $1$ for $\tanh s/s$ at $s=0$.

By \eqref{eq:R-id}, $P_0-1=z^2\int(1-x^2)R\,d\mu$, and so
\begin{equation}\label{eq:iota2}
\hat sz\,\iota=P_0-1 .
\end{equation}
Since $\hat sz=s\tanh s/C$ and $\int R\,d\mu=P_0$, the right side of \eqref{eq:second-identity} is $(P_0-1)/(\hat sz)$, which is
$\iota$ for $s\ne0$.

With the measure $\mu_-$ of Proposition~\ref{prop:fine} put
\begin{equation}\label{eq:U01}
U_0=\int R\,d\mu_-=P_0-m,\qquad U_1=\int XR\,d\mu_-=m-P_1 .
\end{equation}
The two evaluations follow from \eqref{eq:mu-split}.

Since $U_0+U_1=P_0-P_1$, the identity \eqref{eq:second-identity} is
equivalent to
\begin{equation}\label{eq:O4}
\int(1+X)\,\gamma(X)\,R(X)\,d\mu_-(X)=P_0-P_1-\iota .
\end{equation}
Both sides of \eqref{eq:O4} are continuous functions of $s$, by dominated convergence, so \eqref{eq:O4} also holds at $s=0$.

The proof of Lemma~\ref{lem:energy-tail} uses the bounds for $P_1$ of Lemma~\ref{lem:P-monotone}, and the enclosures of
Section~\ref{sec:computations} rest on its monotonicity statements.

\begin{lemma}\label{lem:P-monotone}
For $s\ge0$ the function $P_0$ is nondecreasing, the function $P_1$ is nonincreasing, and $0\le P_1\le m$.
\end{lemma}

\begin{proof}
For fixed $x$ the number $R(x)$ is a nondecreasing function of $z^2$. Hence $P_0$ and $U_1$ are nondecreasing in $s\ge0$,
and $P_1=m-U_1$ is nonincreasing.

The integrand of $U_1$ is positive, so $U_1\ge0$ and $P_1\le m$. For $0<X<1$ we have $X^2R(X)\le1$, because this is the inequality
$z^2(1-X^2)\le1-X^2$. Hence $XR(X)\le1/X$, and \eqref{eq:inverse-moment} gives $U_1\le m$, that is, $P_1\ge0$.
\end{proof}

The second test vector of Section~\ref{sec:test-vectors} is formed with a bounded function $\Omega$ on the set
$\{1\}\cup(-1,0)$, which carries $\mu$ by \eqref{eq:mu-split}. The function is built from the function $\gamma$ of
Proposition~\ref{prop:fine}\textup{(iv)}, so that \eqref{eq:O4} evaluates the integrals of Lemma~\ref{lem:Omega}. Put
\begin{equation}\label{eq:Omega}
\Omega(1)=1-\frac1m\int\gamma(X)\,V(-X)\,d\mu_-(X),\qquad\Omega(-X)=1+V(1)\,\gamma(X)\quad(0<X<1).
\end{equation}

\begin{lemma}\label{lem:Omega}
\textup{(i)} For real $s$ and $s'$,
\begin{equation}\label{eq:Omega-a}
\begin{aligned}
\int V_s\,\Omega_{s'}\,d\mu&=1+F(s,s'),\\
F(s,s')&=V_{s'}(1)\int\gamma\,V_s(-X)\,d\mu_--V_s(1)\int\gamma\,V_{s'}(-X)\,d\mu_- .
\end{aligned}
\end{equation}
In particular $F(s',s)=-F(s,s')$ and $\int V\,\Omega\,d\mu=1$.

\textup{(ii)} For every real $s$,
\begin{equation}\label{eq:Omega-b}
\int(\hat s-zxV)\,\Omega\,d\mu=z .
\end{equation}

\textup{(iii)} The number
\begin{equation}\label{eq:ell-prime}
\ell'=z\ell-\frac{\hat s}{\varrho^2}
\end{equation}
satisfies
\begin{equation}\label{eq:Omega-c}
\ell'P_0+z\int xR\,\Omega\,d\mu=0,\qquad\ell'^2P_0\le1 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: proof of \textup{(i)}.} By \eqref{eq:mu-split} and \eqref{eq:Omega},
\begin{align*}
\int V_s\,\Omega_{s'}\,d\mu&=m\,V_s(1)\,\Omega_{s'}(1)+\int V_s(-X)\bigl(1+V_{s'}(1)\gamma(X)\bigr)d\mu_-\\
&=m\,V_s(1)+\int V_s(-X)\,d\mu_-+F(s,s').
\end{align*}
The first two terms add up to $\int V_s\,d\mu=1$, by \eqref{eq:mu-split} and \eqref{eq:V-int}.

\emph{Step 2: the left side of \eqref{eq:Omega-b} with $\Omega$ replaced by $1$.} By \eqref{eq:ell} and \eqref{eq:R-id},
\[
\int(\hat s-zxV)\,d\mu=\hat s-z\ell P_1-\hat s\int z^2x^2R\,d\mu=\hat s-z\ell P_1-\hat s\Bigl(1-\frac{P_0}{\varrho^2}\Bigr)
=\frac{\hat sP_0}{\varrho^2}-z\ell P_1 .
\]

Let $s\ne0$. Multiplying \eqref{eq:O3} by $P_0$ gives $\hat s^2P_0^2/\varrho^2=P_0-(1-\hat szP_1)^2$. Dividing by $\hat sz$ and
using \eqref{eq:iota2},
\[
\frac{\hat sP_0^2}{z\varrho^2}=\frac{P_0-1}{\hat sz}+2P_1-\hat szP_1^2=\iota+2P_1-\hat szP_1^2 .
\]
Since $\ell P_0P_1=(1-\hat szP_1)P_1$, we obtain
\begin{equation}\label{eq:Omega-b1}
\frac{P_0}{z}\int(\hat s-zxV)\,d\mu=\iota+2P_1-\hat szP_1^2-P_1+\hat szP_1^2=\iota+P_1 .
\end{equation}

\emph{Step 3: the effect of $\Omega-1$.} By \eqref{eq:mu-split} and \eqref{eq:Omega},
\begin{align*}
\int(\hat s-zxV)(\Omega-1)\,d\mu&=m\,(\hat s-zV(1))(\Omega(1)-1)+\int\bigl(\hat s+zXV(-X)\bigr)V(1)\,\gamma\,d\mu_-\\
&=\int\gamma\,\Bigl[\hat s\bigl(V(1)-V(-X)\bigr)+z(1+X)\,V(1)V(-X)\Bigr]d\mu_- .
\end{align*}
We claim that the bracket equals $z(1+X)R(X)/P_0$.

Write $R=R(X)$, so that
\[
\frac1R=\frac1{\varrho^2}+z^2X^2,\qquad V(-X)=(\ell-\hat szX)\,R .
\]
Then
\begin{align*}
\frac{\hat s\,(V(1)-V(-X))}{R}&=\hat s\,(\ell+\hat sz)\bigl(\varrho^{-2}+z^2X^2\bigr)-\hat s\,(\ell-\hat szX)\\
&=-\hat s\ell z^2(1-X^2)+\hat s^2z\bigl(\varrho^{-2}+z^2X^2+X\bigr),\\
\frac{z(1+X)\,V(1)V(-X)}{R}&=z(1+X)\bigl(\ell^2+\hat sz\ell(1-X)-\hat s^2z^2X\bigr).
\end{align*}

In the sum of the two expressions the terms with $\hat s\ell$ cancel, because $(1+X)(1-X)=1-X^2$. The terms with
$\hat s^2$ add up to
\[
\hat s^2z\,\bigl(\varrho^{-2}+X-z^2X\bigr)=\hat s^2z\,(1+X)\,\varrho^{-2},
\]
because $1-z^2=\varrho^{-2}$. The sum is therefore $z(1+X)(\ell^2+\hat s^2\varrho^{-2})$, which equals $z(1+X)/P_0$ by
\eqref{eq:O3}. This proves the claim, and with \eqref{eq:O4},
\begin{equation}\label{eq:Omega-b2}
\int(\hat s-zxV)(\Omega-1)\,d\mu=\frac z{P_0}\int(1+X)\,\gamma\,R\,d\mu_-=\frac z{P_0}\,\bigl(P_0-P_1-\iota\bigr).
\end{equation}

\emph{Step 4: proof of \textup{(ii)}.} For $s\ne0$, add \eqref{eq:Omega-b2} to \eqref{eq:Omega-b1} multiplied by $z/P_0$. The
result is $z$. For $s=0$ both sides of \eqref{eq:Omega-b} vanish, since $z=\hat s=0$.

\emph{Step 5: proof of \textup{(iii)}.} By \eqref{eq:mu-split}, \eqref{eq:Omega} and \eqref{eq:U01},
\begin{align*}
\int xR\,\Omega\,d\mu&=m\,\Omega(1)-\int XR\,\bigl(1+V(1)\gamma\bigr)d\mu_-
=m-U_1-\int\gamma\,\bigl(V(-X)+V(1)XR\bigr)d\mu_-\\
&=P_1-\int\gamma R\,\bigl((\ell-\hat szX)+(\ell+\hat sz)X\bigr)d\mu_-=P_1-\ell\int(1+X)\,\gamma\,R\,d\mu_-\\
&\by{\eqref{eq:O4}}{=}P_1-\ell\,(P_0-P_1-\iota).
\end{align*}
Hence
\[
\ell'P_0+z\int xR\,\Omega\,d\mu=-\frac{\hat sP_0}{\varrho^2}+zP_1(1+\ell)+z\ell\,\iota .
\]
Multiply the right side by $\hat s$ and use $\hat szP_1=1-\ell P_0$ and \eqref{eq:iota2}:
\[
-\frac{\hat s^2P_0}{\varrho^2}+(1-\ell P_0)(1+\ell)+\ell\,(P_0-1)=1-P_0\Bigl(\ell^2+\frac{\hat s^2}{\varrho^2}\Bigr)\by{\eqref{eq:O3}}{=}0 .
\]
This proves the first part of \eqref{eq:Omega-c} for $s\ne0$. For $s=0$ both terms vanish.

For the second part, the
Cauchy--Schwarz inequality gives
\[
\ell'^2=\Bigl(z\cdot\ell-\frac1\varrho\cdot\frac{\hat s}{\varrho}\Bigr)^2\le\Bigl(z^2+\frac1{\varrho^2}\Bigr)
\Bigl(\ell^2+\frac{\hat s^2}{\varrho^2}\Bigr)=\frac1{P_0},
\]
because $z^2+\varrho^{-2}=1$.
\end{proof}

The last scalar function is
\begin{equation}\label{eq:Y}
Y(x)=R(x)\,\bigl(\ell'+zx\,\Omega(x)\bigr),\qquad\text{with}\qquad\int Y\,d\mu=0
\end{equation}
by \eqref{eq:Omega-c}. The function $Y$ is to the vector $h_s$ of \eqref{eq:gh} what $V$ is to $\hat g_s$.

\subsection{Three test vectors}\label{sec:test-vectors}

Let $\mathcal K$, $e=\mathbf 1$, $A$ and $B$ be the model of Lemma~\ref{lem:model} for the measure $\mu$. Its vectors are
functions of a point $x$ of $[-1,1]$ and a sign $\epsilon$, the operator $A$ multiplies by $\epsilon\sqrt{1-x^2}$, and
$(Bf)(x,\epsilon)=-x\,f(x,-\epsilon)$.

A bounded function of $x$ alone is a vector of $\mathcal K$. If $f_1$ and $f_2$ are
such functions, then
\begin{equation}\label{eq:model-x}
\ip{f_1}{f_2}=\int f_1f_2\,d\mu,\qquad\ip{f_1}{Af_2}=0,\qquad(Bf_2)(x,\epsilon)=-x\,f_2(x),
\end{equation}
where the middle formula holds because the sign $\epsilon$ has mean zero.

For real $s$ define two vectors of $\mathcal K$ by
\begin{equation}\label{eq:gh}
\hat g_s(x,\epsilon)=V(x)\bigl(1-\epsilon z\sqrt{1-x^2}\bigr),\qquad h_s(x,\epsilon)=Y(x)\bigl(1-\epsilon z\sqrt{1-x^2}\bigr).
\end{equation}
Both have the form $g(x,\epsilon)=f(x)(1-\epsilon z\sqrt{1-x^2})$ with a bounded function $f$ of $x$ alone. For such a vector
and for a bounded function $f_2$ of $x$ alone, averaging over $\epsilon$ gives
\begin{equation}\label{eq:model-g}
\ip g{f_2}=\int ff_2\,d\mu,\qquad\ip{Bg}{f_2}=\ip g{Bf_2}=-\int xff_2\,d\mu .
\end{equation}

\begin{lemma}\label{lem:gh}
For every real $s$,
\begin{align}
(I+zA)\,\hat g_s&=\ell\,e-\hat sz\,Be,&\ip e{\hat g_s}&=1,\label{eq:g-eq}\\
(I+zA)\,h_s&=\ell'\,e-z\,B\Omega,&\ip e{h_s}&=0,\label{eq:h-eq}
\end{align}
and
\begin{align}
\ip{\hat g_s}{(I+zA)\hat g_s}+2\hat sz\,\ip{\hat g_s}{Be}+\hat s^2&=1,\label{eq:g-cost}\\
\ip{h_s}{(I+zA)h_s}+2z\,\ip{h_s}{B\Omega}+\ip{\Omega}{(I+zA)\Omega}&=\ell'^2P_0+\frac1{\varrho^2}\int R\,\Omega^2\,d\mu .\label{eq:h-cost}
\end{align}
\end{lemma}

\begin{proof}
\emph{Step 1: the two equations.} Let $g(x,\epsilon)=f(x)(1-\epsilon z\sqrt{1-x^2})$ with a bounded function $f$ of $x$ alone, the form to which \eqref{eq:model-g} applies. Since
$\epsilon^2=1$,
\[
\bigl((I+zA)g\bigr)(x,\epsilon)=\bigl(1+\epsilon z\sqrt{1-x^2}\bigr)\bigl(1-\epsilon z\sqrt{1-x^2}\bigr)f(x)=\frac{f(x)}{R(x)},
\]
and $\ip eg=\int f\,d\mu$ by \eqref{eq:model-g}.

With $f=V$ we get $(I+zA)\hat g_s=\ell+\hat szx=\ell e-\hat szBe$ by \eqref{eq:ell} and \eqref{eq:model-x}, and
$\ip e{\hat g_s}=1$ by \eqref{eq:V-int}. With $f=Y$ we get $(I+zA)h_s=\ell'+zx\Omega=\ell'e-zB\Omega$ and $\ip e{h_s}=0$ by
\eqref{eq:Y}.

\emph{Step 2: proof of \eqref{eq:g-cost}.} By \eqref{eq:g-eq} the left side equals
\[
\ell\,\ip{\hat g_s}{e}-\hat sz\,\ip{\hat g_s}{Be}+2\hat sz\,\ip{\hat g_s}{Be}+\hat s^2=\ell+\hat sz\,\ip{\hat g_s}{Be}+\hat s^2 .
\]

By \eqref{eq:model-g}, \eqref{eq:ell} and \eqref{eq:R-id},
\[
\hat sz\,\ip{\hat g_s}{Be}=-\hat sz\int xV\,d\mu=-\hat sz\ell P_1-\hat s^2\int z^2x^2R\,d\mu
=-\hat sz\ell P_1-\hat s^2\Bigl(1-\frac{P_0}{\varrho^2}\Bigr).
\]
The left side of \eqref{eq:g-cost} is therefore $\ell(1-\hat szP_1)+\hat s^2P_0/\varrho^2=P_0(\ell^2+\hat s^2/\varrho^2)$, which
is $1$ by \eqref{eq:O3}.

\emph{Step 3: proof of \eqref{eq:h-cost}.} By \eqref{eq:h-eq}, $\ip{h_s}{(I+zA)h_s}=-z\ip{h_s}{B\Omega}$, and by
\eqref{eq:model-x}, $\ip{\Omega}{(I+zA)\Omega}=\int\Omega^2\,d\mu$. The left side of \eqref{eq:h-cost} is therefore
$z\ip{h_s}{B\Omega}+\int\Omega^2\,d\mu$.

By \eqref{eq:model-g}, \eqref{eq:Y} and \eqref{eq:R-id},
\begin{align*}
z\,\ip{h_s}{B\Omega}=-z\int xY\,\Omega\,d\mu&=-z\ell'\int xR\,\Omega\,d\mu-\int z^2x^2R\,\Omega^2\,d\mu\\
&\by{\eqref{eq:Omega-c}}{=}\ell'^2P_0-\int\Omega^2\,d\mu+\frac1{\varrho^2}\int R\,\Omega^2\,d\mu .\qedhere
\end{align*}
\end{proof}

Equation~\eqref{eq:g-cost} says that $\sqrt C\,\hat g_s$ is a vector of cost $C$ in the sense of \eqref{eq:cost}, for
$d=\sqrt C$. The first equation of \eqref{eq:g-eq} is the condition for a stationary point of this cost on the hyperplane
$\ip ge=\sqrt C$, and the cost is strictly convex, so $\sqrt C\,\hat g_s$ is the minimizer of Lemma~\ref{lem:cost}\textup{(ii)}.

From here on $u$ and $v$ have positive definite marginals, and $\mathcal V$, $\Theta$, $Z$, $K$, $\psi$ are as in
Proposition~\ref{prop:reduction} and Lemma~\ref{lem:tilde}.

Let $s_1,\dots,s_n$ be the distinct eigenvalues of $\Theta$. Every $y\in\mathcal V$ is a sum
$y=\sum_ky_k$ of vectors with $\Theta y_k=s_ky_k$, and vectors $y_k$, $y_p'$ with $k\ne p$ are orthogonal.

By
Lemma~\ref{lem:tilde}(i) the components of $\tilde\psi$ are the vectors $\tilde\psi_k$, formed from the components $\psi_k$
of $\psi$. We write
\[
z_k=\tanh s_k,\qquad\hat s_k=\frac{s_k}C .
\]

Let $\mathcal K_{\Cx}$ be the complexification of $\mathcal K$. For pairs $\mathfrak x=(\mathfrak x',\mathfrak x'')$ and
$\mathfrak y=(\mathfrak y',\mathfrak y'')$ of elements of $\mathcal V\otimes\mathcal K_{\Cx}$ put
\begin{equation}\label{eq:form}
\begin{aligned}
\mathcal M(\mathfrak x,\mathfrak y)={}&\ip{\mathfrak x'}{(I\otimes I+Z\otimes A)\,\mathfrak y'}
+\ip{\mathfrak x''}{(I\otimes I+Z\otimes A)\,\mathfrak y''}\\
&+\ip{\mathfrak x'}{(Z\otimes B-K\otimes I)\,\mathfrak y''}+\ip{\mathfrak x''}{(Z\otimes B-K\otimes I)\,\mathfrak y'} .
\end{aligned}
\end{equation}

In the components $(\mathfrak x'\pm\mathfrak x'')/\sqrt2$ the number $\mathcal M(\mathfrak x,\mathfrak x)$ is the sum of the
quadratic forms of two of the positive operators of Lemma~\ref{lem:four-positive}, and this gives the positivity stated in
Lemma~\ref{lem:form}\textup{(i)}.

\begin{lemma}\label{lem:form}
\textup{(i)} The form $\mathcal M$ is Hermitian and $\mathcal M(\mathfrak x,\mathfrak x)\ge0$ for every pair $\mathfrak x$.
Consequently
\begin{equation}\label{eq:form-cs}
\bigl(\re\mathcal M(\mathfrak x,\mathfrak y)\bigr)^2\le\mathcal M(\mathfrak x,\mathfrak x)\,\mathcal M(\mathfrak y,\mathfrak y).
\end{equation}

\textup{(ii)} Let $y=\sum_ky_k$ and $y'=\sum_ky_k'$ be vectors of $\mathcal V$ with their components, and let $f_k$, $g_k$, $f_k'$,
$g_k'$ be real vectors of $\mathcal K$. For
\[
\mathfrak x=\Bigl(\sum_ky_k\otimes f_k,\ \sum_ky_k\otimes g_k\Bigr),\qquad
\mathfrak y=\Bigl(\sum_ky_k'\otimes f_k',\ \sum_ky_k'\otimes g_k'\Bigr)
\]
we have
\begin{equation}\label{eq:form-expanded}
\begin{aligned}
\mathcal M(\mathfrak x,\mathfrak y)={}&\sum_k\ip{y_k}{y_k'}\Bigl(\ip{f_k}{(I+z_kA)f_k'}+\ip{g_k}{(I+z_kA)g_k'}
+z_k\ip{f_k}{Bg_k'}+z_k\ip{g_k}{Bf_k'}\Bigr)\\
&-\sum_{k,p}\ip{y_k}{Ky_p'}\,\bigl(\ip{f_k}{g_p'}+\ip{g_k}{f_p'}\bigr).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: proof of \textup{(i)}.} The operators in \eqref{eq:form} are Hermitian, so
$\mathcal M(\mathfrak y,\mathfrak x)=\overline{\mathcal M(\mathfrak x,\mathfrak y)}$.

Put
$\mathfrak x_\pm=(\mathfrak x'\pm\mathfrak x'')/\sqrt2$, and let $J_\pm=A\pm B$ be the operators of Lemma~\ref{lem:cost}, which are
self-adjoint with $J_\pm^2=I$ by part~\textup{(i)} of that lemma, on $\mathcal K$ and hence on $\mathcal K_{\Cx}$. Expanding the right side of the next identity gives
\[
\mathcal M(\mathfrak x,\mathfrak x)=\ip{\mathfrak x_+}{(I\otimes I+Z\otimes J_+-K\otimes I)\,\mathfrak x_+}
+\ip{\mathfrak x_-}{(I\otimes I+Z\otimes J_-+K\otimes I)\,\mathfrak x_-} .
\]
Both terms are nonnegative by Lemma~\ref{lem:four-positive}, applied to $J=J_+$ with the sign $-$ and to $J=J_-$ with
the sign $+$.

The inequality \eqref{eq:form-cs} is the Cauchy--Schwarz inequality for the
nonnegative symmetric real bilinear form $\re\mathcal M$.

\emph{Step 2: proof of \textup{(ii)}.} Since $Zy_p'=z_py_p'$ and $\ip{y_k}{y_p'}=0$ for $k\ne p$, we have for real vectors
$f$, $f'$ of $\mathcal K$ and every bounded operator $A'$ on $\mathcal K$
\[
\ip{y_k\otimes f}{(Z\otimes A')(y_p'\otimes f')}=z_k\,\ip{y_k}{y_k'}\,\ip{f}{A'f'}\ \text{ if }k=p,
\]
and the value $0$ if $k\ne p$. The same holds with $I$ in place of $Z$ and $1$ in place of $z_k$. Finally
$\ip{y_k\otimes f}{(K\otimes I)(y_p'\otimes f')}=\ip{y_k}{Ky_p'}\ip f{f'}$. Inserting these values in \eqref{eq:form} gives
\eqref{eq:form-expanded}.
\end{proof}

The three test vectors are the pairs
\begin{equation}\label{eq:test-vectors}
\mathfrak g=\Bigl(\sum_k\psi_k\otimes\hat g_{s_k},\ \sum_k\hat s_k\,\psi_k\otimes e\Bigr),\qquad
\mathfrak h=\Bigl(\sum_k\psi_k\otimes h_{s_k},\ \sum_k\psi_k\otimes\Omega_{s_k}\Bigr),\qquad
\mathfrak j=\bigl(0,\ \tilde\psi\otimes e\bigr).
\end{equation}

We call $\mathcal M(\mathfrak h,\mathfrak h)$ the energy of $\mathfrak h$. By Lemma~\ref{lem:gram} it is at most an average of the
values $\mathcal E(s_k)$ of a function $\mathcal E$ on the real line, the energy function.

The part $\mathcal E_0$ of $\mathcal E$ comes from the
first sum of \eqref{eq:form-expanded}, and the rest from the second sum, bounded by \eqref{eq:sech-young} with $r=\tfrac53$ and
$r=25$. With the number $\Omega_*$ and the function $\tilde\gamma$ on $(0,1)$ given by
\[
\Omega_*=1+0.81\,V(1),\qquad\tilde\gamma=\gamma-0.81,
\]
put
\begin{align}
\mathcal E_0(s)&=\ell'^2P_0+\frac1{\varrho^2}\int R\,\Omega^2\,d\mu,\label{eq:E0}\\
\mathcal E(s)&=\mathcal E_0(s)+\frac1\varrho\Bigl[\frac53\,m^2\,Y(1)^2+\frac35\,(\Omega(1)-\Omega_*)^2\notag\\
&\qquad+25\Bigl(\int Y(-X)\,\tilde\gamma(X)\,d\mu_-(X)\Bigr)^2+\frac{V(1)^2}{25}\Bigr].\label{eq:E}
\end{align}

\begin{lemma}\label{lem:gram}
The test vectors \eqref{eq:test-vectors} satisfy
\begin{align}
\mathcal M(\mathfrak g,\mathfrak g)&=1-\frac{\re\Lambda(u,v)}{C},&\mathcal M(\mathfrak j,\mathfrak j)&=1,\label{eq:gram-1}\\
\re\mathcal M(\mathfrak g,\mathfrak h)&=-\re\ip uv,&\re\mathcal M(\mathfrak g,\mathfrak j)&=-\im\ip uv,\label{eq:gram-2}\\
\re\mathcal M(\mathfrak h,\mathfrak j)&=0,&\mathcal M(\mathfrak h,\mathfrak h)&\le\sum_k\norm{\psi_k}^2\,\mathcal E(s_k).\label{eq:gram-3}
\end{align}
\end{lemma}

\begin{proof}
We apply \eqref{eq:form-expanded} six times. In each case the first sum is called the diagonal part and the second sum the
part with $K$.

\emph{Step 1: $\mathcal M(\mathfrak g,\mathfrak g)$.} Here $y=y'=\psi$, $f_k=f_k'=\hat g_{s_k}$ and $g_k=g_k'=\hat s_ke$. The bracket
of the diagonal part is the left side of \eqref{eq:g-cost} at $s=s_k$, because $\ip e{(I+z_kA)e}=1$. By \eqref{eq:g-cost} the bracket equals $1$, and the
diagonal part is $\sum_k\norm{\psi_k}^2=1$.

In the part with $K$, \eqref{eq:g-eq} gives
$\ip{f_k}{g_p'}+\ip{g_k}{f_p'}=\hat s_p+\hat s_k$, and
\[
\sum_{k,p}(\hat s_k+\hat s_p)\,\ip{\psi_k}{K\psi_p}=\frac1C\bigl(\ip{\Theta\psi}{K\psi}+\ip{\psi}{K\Theta\psi}\bigr)
=\frac1C\,\ip{\psi}{\{\atanh Z,K\}\psi}\by{\eqref{eq:reduction}}{=}\frac{\re\Lambda(u,v)}{C}.
\]
The part with $K$ is minus this number.

\emph{Step 2: $\mathcal M(\mathfrak j,\mathfrak j)$.} Here $y=y'=\tilde\psi$, $f_k=f_k'=0$ and $g_k=g_k'=e$. The diagonal part is
$\sum_k\norm{\tilde\psi_k}^2=\norm{\tilde\psi}^2=1$, and the part with $K$ vanishes.

\emph{Step 3: $\re\mathcal M(\mathfrak g,\mathfrak h)$.} Here $y=y'=\psi$, $f_k=\hat g_{s_k}$, $g_k=\hat s_ke$, $f_k'=h_{s_k}$ and
$g_k'=\Omega_{s_k}$. Drop the index $k$ in the bracket of the diagonal part. Since $A$ and $B$ are self-adjoint, the bracket
is
\[
\ip{(I+zA)\hat g_s+\hat szBe}{h_s}+\ip{zB\hat g_s+\hat s\,(I+zA)e}{\Omega}=\ell\,\ip e{h_s}+\int(\hat s-zxV)\,\Omega\,d\mu=z,
\]
by \eqref{eq:g-eq}, \eqref{eq:h-eq} and \eqref{eq:Omega-b}. The second inner product was evaluated with
\[
\ip{B\hat g_s}{\Omega}=-\int xV\,\Omega\,d\mu,\qquad\ip{(I+zA)e}{\Omega}=\int\Omega\,d\mu,
\]
which come from \eqref{eq:model-g} and \eqref{eq:model-x}. The diagonal part is therefore
$\sum_k\norm{\psi_k}^2z_k=\ip\psi{Z\psi}$, which vanishes by \eqref{eq:reduction}.

In the part with $K$ we have $\ip{g_k}{f_p'}=\hat s_k\ip e{h_{s_p}}=0$. By \eqref{eq:model-g} and \eqref{eq:Omega-a},
\[
\ip{f_k}{g_p'}=\ip{\hat g_{s_k}}{\Omega_{s_p}}=\int V_{s_k}\Omega_{s_p}\,d\mu=1+F(s_k,s_p).
\]
Hence
\[
\mathcal M(\mathfrak g,\mathfrak h)=-\ip\psi{K\psi}-\sum_{k,p}F(s_k,s_p)\,\ip{\psi_k}{K\psi_p}.
\]

The numbers $F(s_k,s_p)$ are real and change sign when $k$ and $p$ are exchanged, while
$\ip{\psi_p}{K\psi_k}=\overline{\ip{\psi_k}{K\psi_p}}$. The last sum is therefore equal to minus its complex conjugate, so it is
purely imaginary. With \eqref{eq:reduction} we get $\re\mathcal M(\mathfrak g,\mathfrak h)=-\ip\psi{K\psi}=-\re\ip uv$.

\emph{Step 4: $\re\mathcal M(\mathfrak g,\mathfrak j)$ and $\re\mathcal M(\mathfrak h,\mathfrak j)$.} Take $y=\psi$ and
$y'=\tilde\psi$, with $f_k'=0$ and $g_k'=e$. The brackets of the diagonal part are real numbers, and
$\ip{\psi_k}{\tilde\psi_k}$ is purely imaginary by Lemma~\ref{lem:tilde}(i). The diagonal part is therefore purely imaginary
in both cases.

The part with $K$ is $-\sum_{k,p}\ip{\psi_k}{K\tilde\psi_p}\ip{f_k}{e}$. For $\mathfrak g$ we have
$\ip{f_k}e=\ip{\hat g_{s_k}}e=1$, and the part with $K$ is $-\ip\psi{K\tilde\psi}=-\im\ip uv$ by Lemma~\ref{lem:tilde}(ii). For
$\mathfrak h$ we have $\ip{f_k}e=\ip{h_{s_k}}e=0$.

\emph{Step 5: the diagonal part of $\mathcal M(\mathfrak h,\mathfrak h)$.} Here $y=y'=\psi$, $f_k=f_k'=h_{s_k}$ and
$g_k=g_k'=\Omega_{s_k}$. The bracket of the diagonal part is the left side of \eqref{eq:h-cost} at $s=s_k$, which equals
$\mathcal E_0(s_k)$.

\emph{Step 6: the part with $K$ of $\mathcal M(\mathfrak h,\mathfrak h)$.} This part equals
$-2\re\sum_{k,p}\ip{\psi_k}{K\psi_p}\ip{h_{s_k}}{\Omega_{s_p}}$, because the two terms of the last bracket in
\eqref{eq:form-expanded} give complex conjugate sums.

For real $s$ and $s'$ we have
$\Omega_{s'}(-X)=\Omega_*(s')+V_{s'}(1)\tilde\gamma(X)$, and $\int Y_s(-X)\,d\mu_-=-mY_s(1)$ by \eqref{eq:Y} and
\eqref{eq:mu-split}. Therefore
\[
\ip{h_s}{\Omega_{s'}}\by{\eqref{eq:model-g}}{=}\int Y_s\,\Omega_{s'}\,d\mu=\lambda_1(s)\lambda_2(s')+\lambda_3(s)\lambda_4(s'),
\]
with the four real functions
\begin{align*}
\lambda_1(s)&=m\,Y_s(1),&\lambda_2(s)&=\Omega_s(1)-\Omega_*(s),\\
\lambda_3(s)&=\int Y_s(-X)\,\tilde\gamma(X)\,d\mu_-(X),&\lambda_4(s)&=V_s(1).
\end{align*}

Since $\sum_{k,p}\lambda_j(s_k)\lambda_l(s_p)\ip{\psi_k}{K\psi_p}=\ip{\lambda_j(\Theta)\psi}{K\lambda_l(\Theta)\psi}$, the part with $K$ is
\[
-2\re\Bigl(\ip{\lambda_1(\Theta)\psi}{K\lambda_2(\Theta)\psi}+\ip{\lambda_3(\Theta)\psi}{K\lambda_4(\Theta)\psi}\Bigr).
\]
Apply \eqref{eq:sech-young} with $r=\tfrac53$ to the first term and with $r=25$ to the second, and use
$\ip{\lambda_j(\Theta)\psi}{\sech(\Theta)\lambda_j(\Theta)\psi}=\sum_k\norm{\psi_k}^2\lambda_j(s_k)^2/\cosh s_k$. The part with $K$ is at most
\[
\sum_k\frac{\norm{\psi_k}^2}{\cosh s_k}\Bigl(\frac53\,\lambda_1(s_k)^2+\frac35\,\lambda_2(s_k)^2+25\,\lambda_3(s_k)^2+\frac{\lambda_4(s_k)^2}{25}\Bigr).
\]
With Step~5 and \eqref{eq:E} this is the last inequality of \eqref{eq:gram-3}.
\end{proof}

\subsection{The energy bound}\label{sec:energy}

\begin{proposition}\label{prop:energy}
For every real $s$ we have $\mathcal E(s)<1.93$.
\end{proposition}

The numbers $z^2$, $\hat sz$ and $\varrho$ do not change when $s$ is replaced by $-s$, and $P_0$, $P_1$, $\ell$, $V$ and
$\Omega$ are formed from them, so they do not change either. By \eqref{eq:ell-prime} and \eqref{eq:Y}, each term of $\ell'$
and of $Y$ is such a quantity times $z$ or times $\hat s$, so $\ell'$ and $Y$ change sign. Every term of \eqref{eq:E0} and
\eqref{eq:E} is even in the pair $(\ell',Y)$. Hence $\mathcal E(-s)=\mathcal E(s)$, and we may assume $s\ge0$.

For $s\ge0$ we have $z\ge0$ and $\hat s\ge0$. Since $\hat sz\ge0$ and $P_0=\int R\,d\mu\ge1$ because $R\ge1$,
\begin{equation}\label{eq:V1-positive}
V(1)=\ell+\hat sz=\frac{1+\hat sz\,(P_0-P_1)}{P_0}>0,\qquad P_0-P_1=\int(1-x)R\,d\mu\ge0 .
\end{equation}

Beyond the bounds \eqref{eq:gamma-bounds}, the function $\gamma$ enters the estimate of $\mathcal E(s)$ through the two integrals
\begin{equation}\label{eq:Gamma}
\Gamma=\int(1+X)\,R\,\tilde\gamma\,d\mu_-=0.19\,(P_0-P_1)-\iota,\qquad\Gamma_1=\int XR\,\tilde\gamma\,d\mu_- .
\end{equation}
The evaluation of $\Gamma$ follows from \eqref{eq:O4} and $U_0+U_1=P_0-P_1$.

By \eqref{eq:gamma-bounds} we have
$0\le\tilde\gamma\le0.20$ and $X\tilde\gamma\le0.013$, and $X\le(1+X)/2$. Therefore
\begin{equation}\label{eq:Gamma1}
0\le\Gamma_1\le\min\bigl\{\tfrac12\Gamma,\ 0.20\,U_1,\ 0.013\,U_0\bigr\}.
\end{equation}

The number $\Gamma$ is known from $P_0$, $P_1$ and $\iota$, and $\Gamma_1$ is known only through \eqref{eq:Gamma1}. In
\eqref{eq:relaxed} a real number $q$ takes the place of $\Gamma_1$. Put
\begin{equation}\label{eq:relaxed}
\begin{aligned}
\Omega_\circ&=1-\frac{\ell\,(0.81\,U_0+\Gamma)-0.81\,\hat sz\,U_1}{m},\qquad\overline\Omega(q)=\Omega_\circ+\frac{V(1)q}{m},\\
\overline{\mathcal E}(s,q)&=\ell'^2P_0+\frac1{\varrho^2}\Bigl[m\,\overline\Omega(q)^2+U_0\,\Omega_*^2+\bigl(2\,\Omega_*V(1)+0.20\,V(1)^2\bigr)\Gamma\Bigr]\\
&\quad+\frac1\varrho\Bigl[\frac53\,m^2\,\bigl(\ell'+z\,\overline\Omega(q)\bigr)^2+\frac35\,\bigl(\overline\Omega(q)-\Omega_*\bigr)^2+\frac{V(1)^2}{25}\\
&\qquad\qquad+25\,\bigl(\abs{\ell'}\,\Gamma+\max\{0,\,z(1+1.01\,V(1))-\abs{\ell'}\}\,q\bigr)^2\Bigr].
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:relaxed}
For every $s\ge0$ we have $\mathcal E(s)\le\overline{\mathcal E}(s,\Gamma_1)$.
\end{lemma}

\begin{proof}
\emph{Step 1: the value $\Omega(1)$.} We have $\int R\,\tilde\gamma\,d\mu_-=\Gamma-\Gamma_1$. With $\gamma=0.81+\tilde\gamma$ and
\eqref{eq:U01},
\[
\int\gamma R\,d\mu_-=0.81\,U_0+\Gamma-\Gamma_1,\qquad\int\gamma XR\,d\mu_-=0.81\,U_1+\Gamma_1 .
\]
Since $V(-X)=(\ell-\hat szX)R$ and $V(1)=\ell+\hat sz$,
\[
\int\gamma\,V(-X)\,d\mu_-=\ell\,(0.81\,U_0+\Gamma)-0.81\,\hat sz\,U_1-V(1)\Gamma_1,
\]
and \eqref{eq:Omega} gives $\Omega(1)=\Omega_\circ+V(1)\Gamma_1/m=\overline\Omega(\Gamma_1)$. Also $Y(1)=\ell'+z\Omega(1)$,
because $R(1)=1$.

\emph{Step 2: the integral of $R\,\Omega^2$.} By \eqref{eq:mu-split} and $\Omega(-X)=\Omega_*+V(1)\tilde\gamma$,
\[
\int R\,\Omega^2\,d\mu=m\,\Omega(1)^2+\Omega_*^2\,U_0+2\,\Omega_*V(1)\int R\,\tilde\gamma\,d\mu_-+V(1)^2\int R\,\tilde\gamma^2\,d\mu_- .
\]
Here $V(1)>0$ by \eqref{eq:V1-positive}, so $\Omega_*V(1)>0$. Moreover $\int R\tilde\gamma\,d\mu_-=\Gamma-\Gamma_1\le\Gamma$ by
\eqref{eq:Gamma1}, and $\int R\tilde\gamma^2\,d\mu_-\le0.20\int R\tilde\gamma\,d\mu_-\le0.20\,\Gamma$ because
$0\le\tilde\gamma\le0.20$. Hence
\[
\int R\,\Omega^2\,d\mu\le m\,\Omega(1)^2+U_0\,\Omega_*^2+\bigl(2\,\Omega_*V(1)+0.20\,V(1)^2\bigr)\Gamma .
\]

\emph{Step 3: the integral of $Y\tilde\gamma$.} By \eqref{eq:Y}, \eqref{eq:gamma-bounds} and $V(1)>0$,
\[
Y(-X)=R\,\bigl(\ell'-zX\,\Omega(-X)\bigr),\qquad0\le\Omega(-X)=1+V(1)\gamma\le1+1.01\,V(1) .
\]
Therefore
\begin{align*}
\Bigl|\int Y(-X)\,\tilde\gamma\,d\mu_-\Bigr|&\le\abs{\ell'}\,(\Gamma-\Gamma_1)+z\,(1+1.01\,V(1))\,\Gamma_1\\
&\le\abs{\ell'}\,\Gamma+\max\{0,\,z(1+1.01\,V(1))-\abs{\ell'}\}\,\Gamma_1 .
\end{align*}

\emph{Step 4: conclusion.} Insert Steps~1 to~3 in \eqref{eq:E0} and \eqref{eq:E}. Step~1 gives the terms with $Y(1)$ and with
$\Omega(1)-\Omega_*$ exactly, Step~2 bounds the integral in \eqref{eq:E0}, and Step~3 bounds the square of the integral in
\eqref{eq:E}. The result is $\mathcal E(s)\le\overline{\mathcal E}(s,\Gamma_1)$.
\end{proof}

\begin{lemma}\label{lem:energy-compact}
There is a number $s_*$ with $11\le s_*\le11.001$ such that $P_0(s_*)<100$ and
\[
\overline{\mathcal E}(s,q)<1.93\qquad\text{for all }0\le s\le s_*\text{ and all }0\le q\le\min\bigl\{\tfrac12\Gamma,\ 0.20\,U_1,\ 0.013\,U_0\bigr\}.
\]
\end{lemma}

Lemma~\ref{lem:energy-compact} is proved in Section~\ref{sec:computations}, where $s_*$ is the last node of the computation.
The largest value of the bound that the computation encounters is below $1.853$.

For $s\ge11$ the factors $1/\varrho^2$ and
$1/\varrho$ in \eqref{eq:E0} and \eqref{eq:E} are at most $4e^{-22}$ and $2e^{-11}$, and bounds for the other quantities by
powers of $\hat s$ suffice.

\begin{lemma}\label{lem:energy-tail}
For every $s\ge11$ we have $P_0<\hat s^2$ and $\mathcal E(s)<1.2$.
\end{lemma}

\begin{proof}
Let $s\ge11$. Then $\hat s\ge11/0.7042>15.6$ by \eqref{eq:enclosure}, and $1/\varrho\le2e^{-s}$.

\emph{Step 1: $P_0<\hat s^2$.} Multiplying \eqref{eq:O3} by $P_0$ and using \eqref{eq:ell} gives
\[
(1-\hat szP_1)^2=P_0\Bigl(1-\frac{\hat s^2P_0}{\varrho^2}\Bigr).
\]

Suppose that $P_0=\hat s^2$ at some point $s\ge11$. The function $s^4e^{-2s}$ decreases for $s\ge2$, so
\[
\frac{\hat s^4}{\varrho^2}\le\frac{4s^4e^{-2s}}{C^4}\le\frac{4\cdot11^4e^{-22}}{0.7041^4}<10^{-4},
\]
and the right side of the displayed identity is at least $0.99\,\hat s^2$. By Lemma~\ref{lem:P-monotone} and
Proposition~\ref{prop:fine}(i), $0\le\hat szP_1\le0.814\,\hat s$. Since $0.814\,\hat s>2$, this gives
$\abs{1-\hat szP_1}<0.814\,\hat s$, and the left side is less than $0.67\,\hat s^2$. This contradiction shows that the
continuous function $P_0-\hat s^2$ has no zero on $[11,\infty)$.

The point $s_*\ge11$ of Lemma~\ref{lem:energy-compact} has $P_0(s_*)<100<15.6^2$, so the function is negative
there. Hence it is negative on $[11,\infty)$.

\emph{Step 2: bounds for the ingredients.} By \eqref{eq:V1-positive} and $0\le P_1\le P_0$, $P_0\ge1$, $z\le1$,
\[
0<V(1)\le1+\hat s\le1.1\,\hat s .
\]

By \eqref{eq:O3}, $\abs\ell\,P_0\le\sqrt{P_0}<\hat s$, and by \eqref{eq:Omega-c}, $\abs{\ell'}\le1$ and
$\abs{\ell'}\,P_0\le\sqrt{P_0}<\hat s$. We have $U_0\le P_0$ and $U_1\le m$.

With $0\le\gamma\le1.01$ from \eqref{eq:gamma-bounds} and
$1/m<1/0.813<1.2301$,
\[
\abs{\Omega(1)}\le1+\frac{1.01}{m}\bigl(\abs\ell\,U_0+\hat sz\,U_1\bigr)\le1+1.01\,\hat s\Bigl(\frac1m+1\Bigr)\le1+2.2525\,\hat s\le2.4\,\hat s,
\]
and for $0<X<1$
\[
0\le\Omega(-X)=1+V(1)\gamma(X)\le2.01+1.01\,\hat s\le1.2\,\hat s .
\]
Consequently
\[
\abs{Y(1)}\le\abs{\ell'}+\abs{\Omega(1)}\le2.5\,\hat s,\qquad
\abs{\Omega(1)-\Omega_*}\le2.4\,\hat s+1+0.81\cdot1.1\,\hat s\le3.6\,\hat s .
\]

Since $\abs{Y(-X)}\le R\,(\abs{\ell'}+1.2\,\hat s\,X)$ and $0\le\tilde\gamma\le0.20$,
\[
\Bigl|\int Y(-X)\,\tilde\gamma\,d\mu_-\Bigr|\le0.20\,\bigl(\abs{\ell'}\,U_0+1.2\,\hat s\,U_1\bigr)\le0.20\,(1+1.2\cdot0.814)\,\hat s
\le0.40\,\hat s .
\]

\emph{Step 3: the energy.} By Step~2, $\abs\Omega\le2.4\,\hat s$ on $\{1\}\cup(-1,0)$, so \eqref{eq:E0}, \eqref{eq:Omega-c}
and Step~1 give
\[
\mathcal E_0(s)\le1+\frac{P_0\,(2.4\,\hat s)^2}{\varrho^2}\le1+\frac{5.76\,\hat s^4}{\varrho^2}.
\]
The bracket in \eqref{eq:E} is at most
\[
\hat s^2\Bigl(\frac53\cdot0.814^2\cdot2.5^2+\frac35\cdot3.6^2+25\cdot0.40^2+\frac{1.1^2}{25}\Bigr)\le18.8\,\hat s^2 .
\]

The function $s^2e^{-s}$ decreases for $s\ge2$, so $\hat s^2/\varrho\le2\cdot11^2e^{-11}/0.7041^2<0.0082$. Therefore
\[
\mathcal E(s)\le1+5.76\cdot0.0082^2+18.8\cdot0.0082<1.2 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:energy}}]
Since $\mathcal E(-s)=\mathcal E(s)$, as shown before \eqref{eq:V1-positive}, it suffices to treat $s\ge0$.

If $s\le s_*$, then $\mathcal E(s)\le\overline{\mathcal E}(s,\Gamma_1)<1.93$ by Lemma~\ref{lem:relaxed}, the bounds
\eqref{eq:Gamma1} and Lemma~\ref{lem:energy-compact}. If $s>s_*$, then $s\ge11$, and Lemma~\ref{lem:energy-tail} applies.
\end{proof}

\subsection{The three vectors combined}\label{sec:overlap-proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:overlap}}]
\emph{Step 1: positive definite marginals.} Let $u$ and $v$ have positive definite marginals on $\mathsf E$ and
$\mathsf F$. Choose a real number $\tau_0$ such that $e^{i\tau_0}\Lambda(u,v)$ is nonnegative, and put $v'=e^{i\tau_0}v$.
The
vector $v'$ has the marginals of $v$, so $\Lambda(u,v')=\abs{\Lambda(u,v)}$ and $\abs{\ip u{v'}}=c$. Choose a real number
$\tau_1$ with $\ip u{v'}=c\,(\cos\tau_1+i\sin\tau_1)$.

Form the operators, the vector $\psi$ and the test vectors \eqref{eq:test-vectors} for the pair $u$, $v'$, and put
\[
\mathfrak k=\cos\tau_1\,\mathfrak h+\sin\tau_1\,\mathfrak j .
\]
By \eqref{eq:gram-2},
\[
\re\mathcal M(\mathfrak g,\mathfrak k)=-\cos\tau_1\,\re\ip u{v'}-\sin\tau_1\,\im\ip u{v'}=-c .
\]

By \eqref{eq:gram-1}, \eqref{eq:gram-3}, Proposition~\ref{prop:energy} and $\sum_k\norm{\psi_k}^2=1$,
\[
\mathcal M(\mathfrak k,\mathfrak k)=\cos^2\tau_1\,\mathcal M(\mathfrak h,\mathfrak h)+\sin^2\tau_1
+2\cos\tau_1\sin\tau_1\,\re\mathcal M(\mathfrak h,\mathfrak j)\le1.93\cos^2\tau_1+\sin^2\tau_1\le1.93 .
\]
Since $\mathcal M(\mathfrak g,\mathfrak g)\ge0$ by Lemma~\ref{lem:form}\textup{(i)}, the bound for
$\mathcal M(\mathfrak k,\mathfrak k)$ may be inserted in \eqref{eq:form-cs}, and \eqref{eq:gram-1} gives
\[
c^2=\bigl(\re\mathcal M(\mathfrak g,\mathfrak k)\bigr)^2\le\mathcal M(\mathfrak g,\mathfrak g)\,\mathcal M(\mathfrak k,\mathfrak k)
\le1.93\,\Bigl(1-\frac{\Lambda(u,v')}{C}\Bigr)=1.93\,\Bigl(1-\frac{\abs{\Lambda(u,v)}}{C}\Bigr).
\]

\emph{Step 2: arbitrary unit vectors.} Let $u_\delta$ and $v_\delta$ be the vectors of Lemma~\ref{lem:faithful}. Their marginals
on $\mathsf E$ and on $\mathsf F$ are positive definite, their overlap is $(1-\delta)c$, and $\Lambda(u_\delta,v_\delta)\to\Lambda(u,v)$ as $\delta\to0$.

By
Step~1,
\[
(1-\delta)^2c^2\le1.93\,\Bigl(1-\frac{\abs{\Lambda(u_\delta,v_\delta)}}{C}\Bigr),
\]
and $\delta\to0$ gives \eqref{eq:overlap}.
\end{proof}

\begin{remark}\label{rem:strict}
Slightly more than \eqref{eq:log-overlap} follows from Propositions~\ref{prop:overlap} and~\ref{prop:strip} together.

For all unit
vectors $u$ and $v$,
\[
\abs{\Lambda(u,v)}\le\min\Bigl\{C\Bigl(1-\frac{c^2}{1.93}\Bigr),\ \widetilde C\,(1-c^2)\Bigr\},
\]
and for $0<c<1$ the right side is smaller than $C\sqrt{1-c^2}$. To see this, let $x=\sqrt{1-c^2}$. If $x>0.93$, then
$c^2=(1-x)(1+x)>1.93\,(1-x)$, so the first term of the minimum is smaller than $Cx$. If $x\le0.93$, the second term is
$\widetilde C\,x^2\le0.93\,\widetilde C\,x<Cx$, because $0.93\,\widetilde C<0.93\cdot0.7442<0.6922<C$ by \eqref{eq:K0} and
\eqref{eq:enclosure}.
\end{remark}

\section{Fine properties of the extremal law}\label{sec:fine}

Throughout this section the letters $z$, $M$, $D$, $\phi$, $G$ and $\mathcal L$ denote the functions of Section~\ref{sec:law}. In
particular $z=\sin w$ and $M=\cos w$, as in \eqref{eq:zMD}. The measures $\Pi_1$, $\Pi_2$ and the functions $\lambda$, $\nu$ are
those of \eqref{eq:lambda-nu} and \eqref{eq:Pi}.

\subsection{A differential equation}\label{sec:ode}

The function $\phi$ of \eqref{eq:phi} satisfies a differential equation of the first order with elementary coefficients. The
equation gives the derivative of the function $\theta$ of Lemma~\ref{lem:left} in closed form, in \eqref{eq:theta-prime}, and the
behaviour of $\phi$ high in the strip, in \eqref{eq:phi-high}. The equation holds in a strip that contains the line
$\re w=-\pi/2$ in its interior.

Let $\Sigma'=\{w:-\pi<\re w<0\}$. For $w\in\Sigma'$ we have $\re z=\sin(\re w)\cosh(\im w)<0$. Hence $b^2+z^2$ avoids
$(-\infty,b^2]$, and the principal root $D=\sqrt{b^2+z^2}$ is holomorphic in $\Sigma'$ with $\re D>0$.

For $\lambda\ge1$ and
$\nu\ge b$ we get $\re(\lambda-z)>1$ and $\re(D+\nu)>b$. Formula \eqref{eq:phi} therefore defines a holomorphic function
$\phi$ on $\Sigma'$. It continues the function $\phi$ of Section~\ref{sec:G} across the line $\re w=-\pi/2$.

The equation contains one further constant,
\begin{equation}\label{eq:k}
k=b^2\int\frac{d\Pi_1}{\lambda^2}+b\int\frac{d\Pi_2}{b+\nu}.
\end{equation}

\begin{lemma}\label{lem:ode}
For every $w\in\Sigma'$ with $w\ne-\pi/2$,
\begin{equation}\label{eq:ode}
D(w)\,\phi'(w)=-k-\frac2C\Bigl(\frac\pi2+w\Bigr)\tan w .
\end{equation}
At $w=-\pi/2$ the identity holds with the value $-1$ for $(\pi/2+w)\tan w$.
\end{lemma}

\begin{proof}
\emph{Step 1: the two measures in the variables $\lambda$ and $\nu$.} Put
\[
f_1(\lambda)=(\lambda^2-1)(\lambda^2+b^2),\qquad f_2(\nu)=(\nu^2-b^2)(a^2-\nu^2),\qquad
\mathfrak a(\lambda)=\frac2\pi\arsinh\frac{a}{\sqrt{\lambda^2-1}} .
\]
We claim that the substitutions $\lambda=\lambda(\vartheta)$ and $\nu=\nu(\vartheta)$ of \eqref{eq:lambda-nu} turn the
measures \eqref{eq:Pi} into
\begin{equation}\label{eq:Pi-lambda}
d\Pi_1=\frac{\mathfrak a(\lambda)\,d\lambda}{\sqrt{f_1(\lambda)}}\quad\text{on }(1,\infty),\qquad
d\Pi_2=\frac{2\,d\nu}{\sqrt{f_2(\nu)}}\quad\text{on }(b,a).
\end{equation}

For the first, \eqref{eq:lambda-nu} gives
\[
\sin^2\vartheta=\frac{\lambda^2-1}{\lambda^2+b^2},\qquad\cos^2\vartheta=\frac{a^2}{\lambda^2+b^2},\qquad
1+b^2\sin^2\vartheta=\frac{a^2\lambda^2}{\lambda^2+b^2}.
\]
Differentiating the first relation, and using $\sinh(\ln\cot(\vartheta/2))=\tfrac12(\cot(\vartheta/2)-\tan(\vartheta/2))=\cot\vartheta$,
we get
\[
d\vartheta=\frac{a\lambda\,d\lambda}{(\lambda^2+b^2)\sqrt{\lambda^2-1}},\qquad
\ln\cot\frac\vartheta2=\arsinh(\cot\vartheta)=\arsinh\frac{a}{\sqrt{\lambda^2-1}}.
\]

For the second, $\sin^2\vartheta=\nu^2-b^2$ and $\cos^2\vartheta=a^2-\nu^2$, and
$\nu\,d\nu=\sin\vartheta\cos\vartheta\,d\vartheta$. This proves \eqref{eq:Pi-lambda}.

Since $a^2-1=b^2$, differentiation of $\mathfrak a$ gives
\begin{equation}\label{eq:a-prime}
\mathfrak a'(\lambda)\sqrt{f_1(\lambda)}=-\frac{2a}{\pi}\,\frac{\lambda}{\sqrt{\lambda^2-1}}.
\end{equation}

\emph{Step 2: two polynomial identities.} For $\lambda>1$, $b<\nu<a$ and $w\in\Sigma'$,
\begin{equation}\label{eq:quartic}
\begin{aligned}
\tfrac12\bigl(f_1'(\lambda)+f_1'(z)\bigr)(\lambda-z)-\bigl(f_1(\lambda)-f_1(z)\bigr)&=(\lambda+z)(\lambda-z)^3,\\
\tfrac12\bigl(f_2'(\nu)-f_2'(D)\bigr)(\nu+D)-\bigl(f_2(\nu)-f_2(D)\bigr)&=-(\nu-D)(\nu+D)^3 .
\end{aligned}
\end{equation}
Here $f_1(\lambda)=\lambda^4+(b^2-1)\lambda^2-b^2$ and $f_2(\nu)=-\nu^4+(a^2+b^2)\nu^2-a^2b^2$ are polynomials. The terms of degree two contribute nothing to
the left sides, and the terms of degree four contribute
\begin{align*}
2(\lambda^3+z^3)(\lambda-z)-(\lambda^4-z^4)&=(\lambda-z)(\lambda+z)\bigl(2(\lambda^2-\lambda z+z^2)-(\lambda^2+z^2)\bigr)\\
&=(\lambda+z)(\lambda-z)^3,\\
-2(\nu^3-D^3)(\nu+D)+(\nu^4-D^4)&=(\nu+D)(\nu-D)\bigl(-2(\nu^2+\nu D+D^2)+(\nu^2+D^2)\bigr)\\
&=-(\nu-D)(\nu+D)^3 .
\end{align*}

\emph{Step 3: two derivative identities.} We have $z'=M$, $M'=-z$ and $DD'=zM$.

With $M^2=1-z^2$ and $D^2=b^2+z^2$ we get
$M^2D^2=-f_1(z)$ and $z(M^2-D^2)=-\tfrac12f_1'(z)$. Hence
\[
D\,\partial_w\frac{MD}{\lambda-z}=\frac{z(M^2-D^2)}{\lambda-z}+\frac{M^2D^2}{(\lambda-z)^2}
=-\frac{f_1'(z)}{2(\lambda-z)}-\frac{f_1(z)}{(\lambda-z)^2}.
\]

With $z^2=D^2-b^2$ and $M^2=a^2-D^2$ we get $z^2M^2=f_2(D)$ and $D(M^2-z^2)=\tfrac12f_2'(D)$. Hence
\[
D\,\partial_w\frac{Mz}{D+\nu}=\frac{D(M^2-z^2)}{D+\nu}-\frac{z^2M^2}{(D+\nu)^2}=\frac{f_2'(D)}{2(\nu+D)}-\frac{f_2(D)}{(\nu+D)^2}.
\]

On the other hand
\[
\sqrt{f_1(\lambda)}\,\partial_\lambda\frac{\sqrt{f_1(\lambda)}}{\lambda-z}=\frac{f_1'(\lambda)}{2(\lambda-z)}-\frac{f_1(\lambda)}{(\lambda-z)^2},
\qquad
\sqrt{f_2(\nu)}\,\partial_\nu\frac{\sqrt{f_2(\nu)}}{\nu+D}=\frac{f_2'(\nu)}{2(\nu+D)}-\frac{f_2(\nu)}{(\nu+D)^2}.
\]
Comparing these expressions by means of \eqref{eq:quartic}, we obtain
\begin{align}
D\,\partial_w\frac{MD}{\lambda-z}&=z^2-\lambda^2+\sqrt{f_1(\lambda)}\,\partial_\lambda\frac{\sqrt{f_1(\lambda)}}{\lambda-z},\label{eq:der-1}\\
D\,\partial_w\frac{Mz}{D+\nu}&=\nu^2-D^2+\sqrt{f_2(\nu)}\,\partial_\nu\frac{\sqrt{f_2(\nu)}}{\nu+D}.\label{eq:der-2}
\end{align}

\emph{Step 4: an integral.} For $w\in\Sigma'$ with $w\ne-\pi/2$,
\begin{equation}\label{eq:cosh-integral}
\int_1^\infty\frac{d\lambda}{(\lambda-\sin w)\sqrt{\lambda^2-1}}=\frac{\pi/2+w}{\cos w}.
\end{equation}
Both sides are holomorphic in $w$, so it suffices to take $w$ real.

Write $\vartheta_0=\pi/2+w$, so that
$\sin w=-\cos\vartheta_0$ and $\cos w=\sin\vartheta_0$, with $0<\abs{\vartheta_0}<\pi/2$. The substitution $\lambda=\cosh x$
followed by $x_1=\tanh(x/2)$ gives
\[
\int_0^\infty\frac{dx}{\cosh x+\cos\vartheta_0}=\int_0^1\frac{dx_1}{\cos^2(\vartheta_0/2)+x_1^2\sin^2(\vartheta_0/2)}
=\frac{\vartheta_0/2}{\sin(\vartheta_0/2)\cos(\vartheta_0/2)}=\frac{\vartheta_0}{\sin\vartheta_0}.
\]

\emph{Step 5: the first integral of \eqref{eq:phi}.} The derivative $\partial_w(MD/(\lambda-z))$ is bounded in $\lambda\ge1$,
locally uniformly in $w$, so we may differentiate under the integral. By \eqref{eq:der-1} and \eqref{eq:Pi-lambda},
\[
D\,\partial_w\int\frac{MD}{\lambda-z}\,d\Pi_1=\lim_{\lambda_0\to\infty}\int_1^{\lambda_0}
\Bigl(\frac{(z^2-\lambda^2)\,\mathfrak a(\lambda)}{\sqrt{f_1(\lambda)}}
+\mathfrak a(\lambda)\,\partial_\lambda\frac{\sqrt{f_1(\lambda)}}{\lambda-z}\Bigr)d\lambda .
\]

We integrate the second term by parts. The product $\mathfrak a(\lambda)\sqrt{f_1(\lambda)}$ tends to $0$ as $\lambda\to1$,
because $\mathfrak a$ grows logarithmically there. With \eqref{eq:a-prime} and $\lambda/(\lambda-z)=1+z/(\lambda-z)$,
\[
\int_1^{\lambda_0}\mathfrak a(\lambda)\,\partial_\lambda\frac{\sqrt{f_1(\lambda)}}{\lambda-z}\,d\lambda
=\frac{\mathfrak a(\lambda_0)\sqrt{f_1(\lambda_0)}}{\lambda_0-z}
+\frac{2a}{\pi}\int_1^{\lambda_0}\frac{d\lambda}{\sqrt{\lambda^2-1}}
+\frac{2a}{\pi}\,z\int_1^{\lambda_0}\frac{d\lambda}{(\lambda-z)\sqrt{\lambda^2-1}} .
\]
The integral over $(1,\lambda_0)$ in the first display is therefore
\[
z^2\,\Pi_1(\{\lambda<\lambda_0\})+q(\lambda_0)+\frac{\mathfrak a(\lambda_0)\sqrt{f_1(\lambda_0)}}{\lambda_0-z}
+\frac{2a}{\pi}\,z\int_1^{\lambda_0}\frac{d\lambda}{(\lambda-z)\sqrt{\lambda^2-1}},
\]
where
\[
q(\lambda_0)=\frac{2a}{\pi}\int_1^{\lambda_0}\frac{d\lambda}{\sqrt{\lambda^2-1}}-\int_{\{\lambda<\lambda_0\}}\lambda^2\,d\Pi_1
\]
does not depend on $w$.

As $\lambda_0\to\infty$ we have $\mathfrak a(\lambda_0)\sqrt{f_1(\lambda_0)}/(\lambda_0-z)\to2a/\pi$,
since $\mathfrak a(\lambda_0)\lambda_0\to2a/\pi$ and $\sqrt{f_1(\lambda_0)}/\lambda_0^2\to1$. The last integral converges to the left side of
\eqref{eq:cosh-integral}. The whole expression converges, hence $q(\lambda_0)$ converges to a number $q_\infty$ that does
not depend on $w$. Since $2a/\pi=2/C$ and $z/\cos w=\tan w$,
\begin{equation}\label{eq:first-part}
D\,\partial_w\int\frac{MD}{\lambda-z}\,d\Pi_1=z^2\norm{\Pi_1}+q_\infty+\frac{2a}{\pi}+\frac2C\Bigl(\frac\pi2+w\Bigr)\tan w .
\end{equation}

\emph{Step 6: the second integral of \eqref{eq:phi}.} By \eqref{eq:der-2} and \eqref{eq:Pi-lambda},
\begin{equation}\label{eq:second-part}
D\,\partial_w\int\frac{Mz}{D+\nu}\,d\Pi_2=\int(\nu^2-D^2)\,d\Pi_2+2\Bigl[\frac{\sqrt{f_2(\nu)}}{\nu+D}\Bigr]_{\nu=b}^{\nu=a}
=\int\nu^2\,d\Pi_2-D^2\norm{\Pi_2},
\end{equation}
because $f_2$ vanishes at $b$ and at $a$.

Two steps of this computation need justification. On a compact subset of $\Sigma'$ the continuous function
$D$ has no zero and $\re(D+\nu)>b$, so the $w$-derivative of $Mz/(D+\nu)$ is bounded there, uniformly in $\nu\in[b,a]$, and
the finite measure $\Pi_2$ may be differentiated under the integral sign.

The function $\nu\mapsto\sqrt{f_2(\nu)}/(\nu+D)$ is
continuous on $[b,a]$, and its derivative is integrable, with singularities of the order $(\nu-b)^{-1/2}$ and $(a-\nu)^{-1/2}$
at the two ends, so the integral of the derivative is the difference of the boundary values.

\emph{Step 7: conclusion.} By \eqref{eq:phi}, $-\phi$ is the sum of the two integrals differentiated in
\eqref{eq:first-part} and \eqref{eq:second-part}. The two measures have the same mass by \eqref{eq:root}, and $D^2-z^2=b^2$. Hence
\[
D\,\phi'(w)+\frac2C\Bigl(\frac\pi2+w\Bigr)\tan w=b^2\norm{\Pi_1}-q_\infty-\frac{2a}\pi-\int\nu^2\,d\Pi_2
\]
is constant on $\Sigma'\setminus\{-\pi/2\}$.

To find the constant let $w\to0$ in $\Sigma'$. Then $z\to0$, $M\to1$, $D\to b$,
$\tan w\to0$, and
\[
\partial_w\frac{MD}{\lambda-z}=\frac{z(M^2-D^2)}{D(\lambda-z)}+\frac{M^2D}{(\lambda-z)^2}\to\frac b{\lambda^2},\qquad
\partial_w\frac{Mz}{D+\nu}=\frac{M^2-z^2}{D+\nu}-\frac{z^2M^2}{D(D+\nu)^2}\to\frac1{b+\nu},
\]
boundedly in $\lambda$ and $\nu$. Therefore $D\phi'(w)\to-b^2\int\lambda^{-2}\,d\Pi_1-b\int(b+\nu)^{-1}\,d\Pi_2=-k$, and the
constant is $-k$.

At $w=-\pi/2$ both sides of \eqref{eq:ode} are continuous, and $(\pi/2+w)\tan w\to-1$.
\end{proof}

The value of $k$ is computed in Section~\ref{sec:computations}: by Lemma~\ref{lem:k-enclosure},
\begin{equation}\label{eq:k-enclosure}
8.063133051924<k<8.063133051926 .
\end{equation}

\subsection{The left edge}\label{sec:left-fine}

For real $y$ put $w=-\pi/2+iy$, $\varsigma=\sinh y$ and $\varrho=\cosh y$. The function $D$ of Section~\ref{sec:ode} has the
value $D=\sqrt{b^2+\varrho^2}=\sqrt{a^2+\varsigma^2}$ at this point.

Let
\begin{equation}\label{eq:theta-all}
\theta(y)=i\,\phi(-\pi/2+iy).
\end{equation}
For $y>0$ this is the number $\theta$ of Lemma~\ref{lem:left}.

For every real $y$ we have $z=-\varrho$ and
$M=i\varsigma$ at $w=-\pi/2+iy$, so \eqref{eq:phi} gives the right side of \eqref{eq:theta} for $\theta(y)$, for $y\le0$ as
well. The factor $\varsigma$ is odd in $y$, and $\varrho$ and $D$ are even. Hence $\theta$ is a real odd function of $y$, and
it is real analytic because $\phi$ is holomorphic in $\Sigma'$. By Lemma~\ref{lem:left} and the oddness,
$\abs{\theta(y)}<\pi$.

Two more real analytic odd functions carry the values of $G$ and of $\mathcal L$ on the line $\re w=-\pi/2$, by
\eqref{eq:G-edge} and \eqref{eq:L-edge} below. The two functions are
\begin{equation}\label{eq:delta-Upsilon}
\delta(y)=D\tan\frac{\theta(y)}2-\varsigma,\qquad\Upsilon(y)=\frac{2y}{C}-\delta(y).
\end{equation}

\begin{lemma}\label{lem:edge}
\textup{(i)} We have $\theta(0)=0$, $\theta(y)\to\pi/2$ as $y\to+\infty$, and
\begin{equation}\label{eq:theta-prime}
\theta'(y)=\frac{k-(2/C)\,y\coth y}{\sqrt{a^2+\sinh^2y}}\qquad(y\ne0),\qquad\theta'(0)=\frac{k-2/C}{a}.
\end{equation}

\textup{(ii)} The function $\mathcal L$ extends holomorphically to a neighbourhood of the line $\re w=-\pi/2$, and
\begin{equation}\label{eq:L-edge}
\mathcal L(-\pi/2+iy)=i\,\Upsilon(y)\qquad\text{for every real }y .
\end{equation}

\textup{(iii)} We have $\Upsilon'(y)>0$ for every real $y$, and
\begin{equation}\label{eq:Upsilon-zero}
\Upsilon'(0)=1+\frac3C-\frac k2 .
\end{equation}
In particular $\Upsilon(y)>0$ for $y>0$.

\textup{(iv)} On the closed strip $\overline\Sigma$ the function $\mathcal L$ vanishes only at the point $-\pi/2$.
\end{lemma}

By \eqref{eq:G} and \eqref{eq:L}, for $w\in\Sigma_-$,
\begin{equation}\label{eq:L-left}
\mathcal L(w)=\cos w+a+D\tanh\frac{\phi(w)}2+\frac{2w}{C}.
\end{equation}

\begin{proof}
\emph{Step 1: proof of \textup{(i)}.} We have $\theta(0)=i\phi(-\pi/2)=0$ by Lemma~\ref{lem:phi}, and $\theta\to\pi/2$ by
Lemma~\ref{lem:asymp}.

At $w=-\pi/2+iy$ with $y\ne0$ we have $\pi/2+w=iy$ and $\tan w=i\coth y$, so \eqref{eq:ode} reads
$D\phi'(w)=-k+(2/C)\,y\coth y$. Since $\theta'(y)=i\cdot i\,\phi'(w)=-\phi'(w)$, this is the first part of
\eqref{eq:theta-prime}. The value at $y=0$ follows by continuity, because $y\coth y\to1$.

\emph{Step 2: proof of \textup{(ii)}.} The right side of \eqref{eq:L-left} is holomorphic at every point of $\Sigma'$ at which $\phi$ is not an odd multiple of $i\pi$. On the line
$\re w=-\pi/2$ we have $\phi=-i\theta$ with $\abs\theta<\pi$. The right side of \eqref{eq:L-left} is therefore holomorphic in a
neighbourhood of this line, and it gives the extension.

At $w=-\pi/2+iy$ we have $\cos w=i\varsigma$,
$\tanh(\phi/2)=-i\tan(\theta/2)$ and $2w/C=-a+2iy/C$, because $\pi/C=a$. Hence
\[
\mathcal L(-\pi/2+iy)=i\varsigma+a-iD\tan\frac\theta2-a+\frac{2iy}{C}=i\Bigl(\frac{2y}C-\delta(y)\Bigr).
\]

\emph{Step 3: $\Upsilon'>0$.} Fix a real $y_0$ and put $w_0=-\pi/2+iy_0$. The function $\mathcal L$ is not constant near $w_0$: its real
part vanishes at $w_0$ and is positive at the points of $\Sigma$ near $w_0$. So near
$w_0$
\[
\mathcal L(w)-\mathcal L(w_0)=\beta\,(w-w_0)^n\bigl(1+o(1)\bigr)
\]
with an integer $n\ge1$ and a complex number $\beta\ne0$. The number $\mathcal L(w_0)=i\Upsilon(y_0)$ is purely imaginary.

For
$w=w_0+re^{i\sigma}$ with $\abs\sigma<\pi/2$ and small $r>0$ the point $w$ lies in $\Sigma$, where $\re\mathcal L>0$ by
Lemma~\ref{lem:L}. Hence
\[
0<\re\mathcal L(w)=\abs{\beta}\,r^n\bigl(\cos(n\sigma+\arg \beta)+o(1)\bigr)\qquad(r\to0),
\]
and $\cos(n\sigma+\arg \beta)\ge0$ for all $\abs\sigma<\pi/2$.

The numbers $n\sigma+\arg \beta$ fill an open interval of length
$n\pi$, and the cosine is nonnegative on an open interval only if the interval has length at most $\pi$. Hence $n=1$, and
the interval is $(-\pi/2,\pi/2)$ modulo $2\pi$, that is, $\beta>0$. Thus $\mathcal L'(w_0)=\beta>0$. Differentiating
\eqref{eq:L-edge} along the line gives $\mathcal L'(w_0)=\Upsilon'(y_0)$.

\emph{Step 4: the value $\Upsilon'(0)$.} From \eqref{eq:delta-Upsilon},
\[
\delta'(y)=D'(y)\tan\frac\theta2+\frac D2\Bigl(1+\tan^2\frac\theta2\Bigr)\theta'(y)-\cosh y .
\]
At $y=0$ we have $\theta=0$, $D=a$ and $\theta'(0)=(k-2/C)/a$. Hence $\delta'(0)=\tfrac12(k-2/C)-1$ and
$\Upsilon'(0)=2/C-\delta'(0)=1+3/C-k/2$.

Finally $\Upsilon(0)=0$ because $\Upsilon$ is odd, and $\Upsilon$ is increasing by Step~3, so $\Upsilon(y)>0$ for $y>0$.

\emph{Step 5: proof of \textup{(iv)}.} By Lemma~\ref{lem:L}, $\re\mathcal L>0$ in $\Sigma$ and on the line $\re w=\pi/2$. On
the line $\re w=-\pi/2$ we have $\mathcal L=i\Upsilon(y)$ by \textup{(ii)}, and $\Upsilon(y)$ vanishes only for $y=0$ by
\textup{(iii)}.
\end{proof}

\subsection{The atom and the support}\label{sec:atom}

The bounds of Proposition~\ref{prop:fine}\textup{(i)} come from a closed form of the mass $m=\mu(\{1\})$ of the atom,
\begin{equation}\label{eq:m}
m=\frac{1}{1+3/C-k/2}=\frac1{\Upsilon'(0)},
\end{equation}
in which the two fractions agree by \eqref{eq:Upsilon-zero}.

\begin{proof}[Proof of Proposition~\textup{\ref{prop:fine}(i)}]
\emph{Step 1: the mass of the atom.} Let $n\ge1$ be an integer. At the point $w=-\pi/2+1/n$ we have $\sin w=-\cos(1/n)$
and $\cos w=\sin(1/n)$, and \eqref{eq:herglotz} gives
\[
\frac{1}{n\,\mathcal L(-\pi/2+1/n)}=\int\frac{1}{2n}\,\frac{\sin(1/n)}{1-x\cos(1/n)}\,d\mu(x) .
\]
The integrand is positive and increasing in $x$ on $[-1,1]$, and at $x=1$ it equals $\tfrac1{2n}\cot\tfrac1{2n}\le1$. As
$n\to\infty$ it tends to $1$ at $x=1$ and to $0$ at every $x<1$. By dominated convergence the left side tends to
$\mu(\{1\})$.

By Lemma~\ref{lem:edge}, $\mathcal L$ is holomorphic near $-\pi/2$ with $\mathcal L(-\pi/2)=0$ and
$\mathcal L'(-\pi/2)=\Upsilon'(0)>0$. Hence $n\,\mathcal L(-\pi/2+1/n)\to\Upsilon'(0)$, and $\mu(\{1\})=1/\Upsilon'(0)$. This is
\eqref{eq:m}.

\emph{Step 2: the numerical value.} By \eqref{eq:enclosure} and \eqref{eq:k-enclosure}, $4.26051<3/C<4.26058$ and
$4.03155<k/2<4.0316$. Therefore
\[
1.22891<1+\frac3C-\frac k2<1.22903,\qquad0.813<\frac1{1.22903}<m<\frac1{1.22891}<0.814 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of $\mu\bigl((0,1)\bigr)=\mu(\{-1\})=0$ in Proposition~\textup{\ref{prop:fine}(ii)}]
We use the measures $\varpi_j$ and $\varpi_\infty$ of Lemma~\ref{lem:herglotz}, with the points $\zeta=e^{i\tau}$ of the
unit circle in place of the angles $\tau$ of that lemma, and the function $F_0(\zeta)=2/\mathcal L(w)$ of $\zeta=\tan(w/2)$. Then
$d\varpi_j=\re F_0((1-1/j)\zeta)\,\abs{d\zeta}/(2\pi)$ by \eqref{eq:varpi}, a subsequence of $(\varpi_j)$ converges weakly to
$\varpi_\infty$, and $\mu$ is the image of $\varpi_\infty$ under $\zeta\mapsto-\re\zeta$.

\emph{Step 1: boundary values of $F_0$.} Since $\tan(w/2)=-i\,(e^{iw}-1)/(e^{iw}+1)$, the map $w\mapsto\tan(w/2)$ is composed of
the map $w\mapsto e^{iw}$, a homeomorphism of the closed strip $\overline\Sigma$ onto the closed right half plane with the origin
removed, and of a fractional linear map, which carries that set onto the closed unit disc with the points $i$ and $-i$ removed,
the images of $0$ and of $\infty$. The map $w\mapsto\tan(w/2)$ is therefore a homeomorphism of $\overline\Sigma$ onto the closed
unit disc with the points $\pm i$ removed.

For real $y$,
\[
\tan\Bigl(\mp\frac\pi4+\frac{iy}2\Bigr)=\frac{\mp1+i\sinh y}{\cosh y}.
\]
The line $\re w=-\pi/2$ therefore corresponds to the open left half of the unit circle, the line $\re w=\pi/2$ to the
open right half, and the points $-\pi/2$ and $\pi/2$ to $-1$ and $1$.

By Lemma~\ref{lem:L} the function $\mathcal L$ is continuous on $\overline\Sigma$ and has positive real part in $\Sigma$ and
on the line $\re w=\pi/2$. On the line $\re w=-\pi/2$ it equals
$i\Upsilon(y)$, which vanishes only for $y=0$, by Lemma~\ref{lem:edge}. Hence $F_0$ extends continuously to the closed unit
disc with the three points $-1$, $i$, $-i$ removed, and $\re F_0=0$ on the open left half of the circle with the point
$-1$ removed.

\emph{Step 2: the measure on arcs.} Let $g$ be a continuous function on the unit circle whose support is contained in a
closed arc $\mathcal I$ that contains none of the points $-1$, $i$, $-i$. The function $F_0$ is uniformly continuous on the compact
set $\{r\zeta:\zeta\in\mathcal I,\ \tfrac12\le r\le1\}$. Hence $F_0((1-1/j)\zeta)\to F_0(\zeta)$ uniformly on $\mathcal I$, and
\[
\int g\,d\varpi_\infty=\lim_{j\to\infty}\int g\,d\varpi_j=\int g(\zeta)\,\re F_0(\zeta)\,\frac{\abs{d\zeta}}{2\pi},
\]
where the limit is taken along the subsequence.

\emph{Step 3: conclusion.} If $\mathcal I$ lies in the left half of the circle, the last integral vanishes. Hence $\varpi_\infty$
gives no mass to the set of all $\zeta$ on the circle with $-1<\re\zeta<0$, and $\mu((0,1))=0$.

If $\mathcal I$ lies in the open right half
of the circle, the display shows that $\varpi_\infty$ has a continuous density there with respect to arc length. In
particular $\varpi_\infty(\{1\})=0$, that is, $\mu(\{-1\})=0$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:fine}(iii)} and of $\mu(\{0\})=0$]
Let $y>0$, with $\varsigma=\sinh y$ and $\varrho=\cosh y$ as in Section~\ref{sec:left-fine}, and let $w$ tend to $-\pi/2+iy$
within $\Sigma$. Then $\sin w\to-\varrho$ and $\cos w\to i\varsigma$.

By the
parts already proved, $\mu$ is carried by $[-1,0]\cup\{1\}$. For $x\in[-1,0]$ the number $1+x\sin w$ tends to
$1+\abs x\varrho\ge1$, uniformly in $x$, and for $x=1$ it tends to $1-\varrho<0$. We may therefore pass to the limit in
\eqref{eq:herglotz}. With \eqref{eq:L-edge} and $\mu(\{1\})=m$ this gives
\[
\frac{2}{i\,\Upsilon(y)}=i\varsigma\,\Bigl(\frac{m}{1-\varrho}+\int_{[-1,0]}\frac{d\mu(x)}{1+\abs x\varrho}\Bigr).
\]

Since $\Upsilon(y)>0$, we obtain
\[
\int_{[-1,0]}\frac{\varrho\,d\mu(x)}{1+\abs x\varrho}=\frac{m\varrho}{\varrho-1}-\frac{2\varrho}{\varsigma\,\Upsilon(y)}<\frac{m\varrho}{\varrho-1}.
\]
As $y\to\infty$ the integrand increases to $1/\abs x$, with the value $+\infty$ at $x=0$. By monotone convergence
$\int_{[-1,0]}\abs x^{-1}d\mu\le m$. Hence $\mu(\{0\})=0$, and \eqref{eq:inverse-moment} holds.
\end{proof}

\subsection{High in the strip}\label{sec:high}

The proof of Lemma~\ref{lem:banks}\textup{(iii)} uses the size of $\mathcal L$ far from the real axis, in both halves of the
strip, which the differential equation~\eqref{eq:ode} gives.

From here to the end of Section~\ref{sec:fine} the letter $s$ denotes a complex
number with $\abs{\im s}\le\pi/2$, and $w=is$. Then
\[
\cos w=\cosh s,\qquad\sin w=i\sinh s,\qquad\tan w=i\tanh s .
\]
For real $s$ this is the parametrization used in Lemma~\ref{lem:herglotz}\textup{(iii)} and in
Section~\ref{sec:overlap}.

Let $\mathcal Q=\{s:\re s\ge0,\ 0\le\im s\le\pi/2\}$. For $s\in\mathcal Q$ the point $w=is$ lies in the
closure of $\Sigma_-^+$.

\begin{lemma}\label{lem:high}
As $\re s\to+\infty$ in $\mathcal Q$,
\begin{align}
\phi(is)&=-\frac{i\pi}2+2e^{-s}\Bigl(\frac2C\,(s+1)-k-ia\Bigr)+O\bigl(\abs s\,e^{-3\re s}\bigr),\label{eq:phi-high}\\
\mathcal L(is)&=i\Bigl(k-\frac2C\Bigr)+O\bigl(\abs s^2e^{-\re s}\bigr),\qquad
\mathcal L(-is)=-i\Bigl(k-\frac2C\Bigr)+O\bigl(\abs s^2e^{-\re s}\bigr).\label{eq:L-high}
\end{align}
The bounds are uniform in $\im s$.
\end{lemma}

\begin{proof}
All $O$-terms refer to $\re s\to+\infty$ in $\mathcal Q$ and are uniform in $\im s$.

\emph{Step 1: the root.} By \eqref{eq:D-large} of Lemma~\ref{lem:asymp}, for $\abs{\sinh s}>b$,
\[
D(is)=-i\,E(s),\qquad E(s)=\sinh s\,\sqrt{1-b^2/\sinh^2s},
\]
with the principal root. Since $\abs{\sinh s}\ge\sinh(\re s)$, we have
\[
E(s)=\tfrac12e^{s}\bigl(1+O(e^{-2\re s})\bigr),\qquad E(s)-\sinh s=O(e^{-\re s}),\qquad\tanh s=1+O(e^{-2\re s}).
\]

\emph{Step 2: the derivative along horizontal lines.} Let $0<\im s<\pi/2$, so that $w=is\in\Sigma_-$. By \eqref{eq:ode},
\[
\frac{d}{ds}\,\phi(is)=i\,\phi'(is)=\frac{i\,\bigl(-k-\frac2C(\frac\pi2+is)\,i\tanh s\bigr)}{-iE(s)}
=\frac{k+\bigl(ia-\frac2C\,s\bigr)\tanh s}{E(s)},
\]
where we used $\pi/C=a$. By Step~1 this is
\[
\frac{d}{ds}\,\phi(is)=2e^{-s}\Bigl(k+ia-\frac2C\,s\Bigr)+O\bigl(\abs s\,e^{-3\re s}\bigr).
\]

\emph{Step 3: integration.} By Lemma~\ref{lem:asymp}, $\phi(i(s+x))\to-i\pi/2$ as $x\to+\infty$. Hence, for
$0<\im s<\pi/2$,
\begin{align*}
\phi(is)&=-\frac{i\pi}2-\int_0^\infty\frac{d}{dx}\,\phi\bigl(i(s+x)\bigr)\,dx\\
&=-\frac{i\pi}2-2e^{-s}\int_0^\infty e^{-x}\Bigl(k+ia-\frac2C\,(s+x)\Bigr)dx+O\bigl(\abs s\,e^{-3\re s}\bigr),
\end{align*}
and $\int_0^\infty e^{-x}(s+x)\,dx=s+1$. This is \eqref{eq:phi-high} for $0<\im s<\pi/2$. Both sides are continuous on
$\mathcal Q$ for large $\re s$, by Lemma~\ref{lem:phi}, so \eqref{eq:phi-high} holds on $\mathcal Q$.

\emph{Step 4: the value $\mathcal L(is)$.} Put $\phi_1=\phi(is)+i\pi/2$, so that $\phi_1=O(\abs s\,e^{-\re s})$ by
\eqref{eq:phi-high}. Put $\phi_2=\tanh(\phi_1/2)$. Since $\tanh(i\pi/4)=i$, the addition theorem of the hyperbolic tangent
gives
\[
\tanh\frac{\phi(is)}2=\tanh\Bigl(\frac{\phi_1}2-\frac{i\pi}4\Bigr)=\frac{\phi_2-i}{1-i\phi_2}
=\frac{2\phi_2-i(1-\phi_2^2)}{1+\phi_2^2}=\tanh\phi_1-i\sech\phi_1 .
\]

Formula \eqref{eq:L-left} holds on the closure of $\Sigma_-$ wherever
its right side is finite, by continuity. With $D=-iE$ it gives
\[
\mathcal L(is)=a+\frac{2is}C+\bigl(\cosh s-E\sech\phi_1\bigr)-iE\tanh\phi_1 .
\]

By Step~1,
\[
\cosh s-E\sech\phi_1=e^{-s}+(\sinh s-E)+E\,(1-\sech\phi_1)=O\bigl(\abs s^2e^{-\re s}\bigr),
\]
and by \eqref{eq:phi-high},
\[
E\tanh\phi_1=E\,\phi_1+O\bigl(e^{\re s}\abs{\phi_1}^3\bigr)=\frac2C\,(s+1)-k-ia+O\bigl(\abs s^3e^{-2\re s}\bigr).
\]
Therefore
\[
\mathcal L(is)=a+\frac{2is}C-\frac{2i}C\,(s+1)+ik-a+O\bigl(\abs s^2e^{-\re s}\bigr)=i\Bigl(k-\frac2C\Bigr)+O\bigl(\abs s^2e^{-\re s}\bigr).
\]

\emph{Step 5: the value $\mathcal L(-is)$.} By \eqref{eq:L} and \eqref{eq:G-ext},
\[
\cosh s\;G(is)=\mathcal L(is)-\cosh s-\frac{2is}C,\qquad\mathcal L(-is)=\cosh s+\frac{\cosh s}{G(is)}-\frac{2is}{C}.
\]
By Step~4 the number $\mathcal L(is)-2is/C$ is $O(\abs s)$, so its quotient by $\cosh s$ is $O(\abs s\,e^{-\re s})$. The first
formula and the geometric series in this quotient give
\[
\frac{\cosh s}{G(is)}=\frac{\cosh^2s}{\mathcal L(is)-\frac{2is}C-\cosh s}
=-\cosh s-\Bigl(\mathcal L(is)-\frac{2is}C\Bigr)+O\bigl(\abs s^2e^{-\re s}\bigr),
\]
and $\mathcal L(-is)=-\mathcal L(is)+O(\abs s^2e^{-\re s})$. With Step~4 this is the second formula of \eqref{eq:L-high}.
\end{proof}

By \eqref{eq:enclosure} and \eqref{eq:k-enclosure},
\begin{equation}\label{eq:k-minus}
2.8403<\frac2C<2.8404,\qquad5.2227<k-\frac2C<5.2229 .
\end{equation}
In particular the limits in \eqref{eq:L-high} are different from $0$.

\subsection{The function \texorpdfstring{$\gamma$}{gamma}}\label{sec:gamma}

The function $\gamma$ of Proposition~\ref{prop:fine}\textup{(iv)} is built from the functions $\delta$ and $\Upsilon$ of
\eqref{eq:delta-Upsilon}. For $y>0$ we have $\Upsilon(y)>0$ by Lemma~\ref{lem:edge}, and
\begin{equation}\label{eq:G-edge}
G(-\pi/2+iy)=-\frac{\varsigma+\delta+ia}{\varsigma},\qquad a^2+\delta^2+2\varsigma\delta=\varsigma^2\bigl(\abs{G(-\pi/2+iy)}^2-1\bigr)>0
\end{equation}
by \eqref{eq:G-left}, \eqref{eq:delta-Upsilon} and Lemma~\ref{lem:left}.

The function $y\mapsto1/\cosh y$ is a decreasing
bijection of $(0,\infty)$ onto $(0,1)$. We define a continuous function $\gamma$ on $(0,1)$ by
\begin{equation}\label{eq:gamma}
\gamma\Bigl(\frac1\varrho\Bigr)=1-\frac{2}{\varrho+1}+\frac{2\varsigma}{\varrho+1}\cdot
\frac{a^2+\delta^2-\varsigma\Upsilon}{\Upsilon\,(a^2+\delta^2+2\varsigma\delta)}\qquad(y>0),
\end{equation}
where $\varsigma=\sinh y$, $\varrho=\cosh y$, $\delta=\delta(y)$ and $\Upsilon=\Upsilon(y)$. The denominators are positive by
\eqref{eq:G-edge} and $\Upsilon>0$. The formula is chosen so that the second identity of \eqref{eq:bank-im} in
Lemma~\ref{lem:banks} holds.

\begin{lemma}\label{lem:edge-tail}
Let $y\ge8$ and $\delta_0(y)=\frac2C\,(y+1)-k$. Then
\begin{equation}\label{eq:edge-tail}
\delta_0(y)\le\delta(y)\le\delta_0(y)+\tfrac12,\qquad\delta(y)>17.4,\qquad4.7<\Upsilon(y)<5.3,
\end{equation}
and $0.94\le\gamma(1/\cosh y)\le1.004$.
\end{lemma}

\begin{proof}
\emph{Step 1: an integral for $\theta-\pi/2$.} Put $\theta_1(y)=\theta(y)-\pi/2$. By Lemma~\ref{lem:edge}(i),
\[
\theta_1(y)=\int_y^\infty\frac{(2/C)\,y'\coth y'-k}{D(y')}\,dy',\qquad D(y')=\sqrt{a^2+\sinh^2y'} .
\]
For $y'\ge8$ the numerator is at least $16/C-k>14$ by \eqref{eq:k-minus} and \eqref{eq:k-enclosure}, so $\theta_1(y)>0$.

\emph{Step 2: a lower bound.} We have $D(y')^2=a^2-\tfrac12+\tfrac12\cosh2y'$ and $a^2>\tfrac12$. For $y'\ge y$,
$\cosh2y'\le e^{2(y'-y)}\cosh2y$. Hence $D(y')\le e^{y'-y}D(y)$.

With $\coth y'\ge1$,
\[
\theta_1(y)\ge\frac{1}{D(y)}\int_y^\infty\Bigl(\frac2C\,y'-k\Bigr)e^{-(y'-y)}\,dy'=\frac{\delta_0(y)}{D(y)} .
\]

\emph{Step 3: an upper bound.} We have $D(y')^2\ge\tfrac14e^{2y'}$, and $\coth y'=1+2/(e^{2y'}-1)\le1+3e^{-2y'}$. Hence
\begin{align*}
\theta_1(y)&\le\int_y^\infty2e^{-y'}\Bigl(\frac2C\,y'-k+\frac6C\,y'e^{-2y'}\Bigr)dy'
=2e^{-y}\delta_0(y)+\frac4C\Bigl(y+\frac13\Bigr)e^{-3y}\\
&\le2e^{-y}\bigl(\delta_0(y)+3(y+1)e^{-2y}\bigr).
\end{align*}

By \eqref{eq:k-minus}, $\delta_0(y)=\frac2Cy-(k-\frac2C)\le3y-5$, and $3(y+1)e^{-2y}<5$. Therefore
\begin{equation}\label{eq:theta1}
\theta_1(y)\le6y\,e^{-y}\le48\,e^{-8}<0.0162 .
\end{equation}

\emph{Step 4: the tangent.} The function $x\mapsto\tan(\pi/4+x/2)$ has the derivative $1/(1-\sin x)$, which lies between
$1$ and $1/(1-\theta_1)$ for $0\le x\le\theta_1$. Hence
\[
\theta_1\le\tan\frac\theta2-1\le\frac{\theta_1}{1-\theta_1}.
\]

\emph{Step 5: the bounds for $\delta$.} By \eqref{eq:delta-Upsilon}, $\delta=(D-\varsigma)+D\,(\tan(\theta/2)-1)$. Since
$D>\varsigma$, Steps~2 and~4 give $\delta\ge D\theta_1\ge\delta_0$.

For the upper bound we use
\[
D-\varsigma\le\frac{a^2}{2\varsigma},\qquad2e^{-y}D\le2e^{-y}\Bigl(\varsigma+\frac{a^2}{2\varsigma}\Bigr)
=1+e^{-2y}\Bigl(\frac{2a^2}{1-e^{-2y}}-1\Bigr)\le1+40\,e^{-2y},
\]
because $2a^2<39.82$. With Step~3 this gives $D\theta_1\le(1+40e^{-2y})(\delta_0+3(y+1)e^{-2y})$.

By Step~4,
\begin{align*}
\delta-\delta_0&\le\frac{a^2}{2\varsigma}+\frac{D\theta_1-\delta_0+\delta_0\theta_1}{1-\theta_1}\\
&\le\frac{a^2}{2\varsigma}+\frac{3y\,\bigl(40e^{-2y}+6ye^{-y}\bigr)+3(y+1)e^{-2y}\bigl(1+40e^{-2y}\bigr)}{1-6ye^{-y}},
\end{align*}
where we used $\delta_0\le3y$ and \eqref{eq:theta1}.

The functions $ye^{-y}$, $y^2e^{-y}$, $ye^{-2y}$ and $(y+1)e^{-2y}$ decrease on $[8,\infty)$, and $\varsigma$ increases.
Both terms on the right therefore decrease in $y\ge8$. At $y=8$ the first
term is below $0.0067$, the numerator of the fraction is below $0.3866$ and its denominator exceeds $0.9838$. Hence
$\delta-\delta_0<0.4$.

\emph{Step 6: the remaining bounds.} By \eqref{eq:k-minus}, $\delta\ge\delta_0(8)=\frac{16}C-(k-\frac2C)>22.72-5.23>17.4$.
Further $\Upsilon=\frac{2y}C-\delta$ lies between $k-\frac2C-\tfrac12$ and $k-\frac2C$, hence in $(4.7,5.3)$.

In \eqref{eq:gamma} the last quotient is at least $-\varsigma\Upsilon/(\Upsilon\cdot2\varsigma\delta)=-1/(2\delta)$, and
$\varsigma<\varrho+1$. Hence
\[
\gamma\Bigl(\frac1\varrho\Bigr)\ge1-\frac{2}{\varrho+1}-\frac1\delta\ge1-\frac{2}{1491}-\frac1{17.4}>0.94 .
\]
The last quotient is at most $(a^2+\delta^2)/(2\varsigma\delta\Upsilon)$. With $\delta<2y/C<2.841\,y$, which holds because
$\Upsilon>0$, and with $a^2/\delta<19.91/17.4<1.15$,
\[
\gamma\Bigl(\frac1\varrho\Bigr)\le1+\frac{\delta+a^2/\delta}{(\varrho+1)\Upsilon}\le1+\frac{2.841\,y+1.15}{4.7\,\sinh y}
\le1+\frac{23.88}{4.7\cdot1490}<1.004,
\]
because $y/\sinh y$ and $1/\sinh y$ decrease and $\sinh8>1490$.
\end{proof}

\begin{lemma}\label{lem:gamma-bounds}
The function $\gamma$ satisfies \eqref{eq:gamma-bounds}.
\end{lemma}

\begin{proof}
Let $X=1/\cosh y$ with $y>0$. If $y\ge8$, then $0.94\le\gamma(X)\le1.004$ by Lemma~\ref{lem:edge-tail}, and
$X(\gamma(X)-0.81)\le0.2/\cosh8<0.013$. If $0<y\le8$, the three inequalities of \eqref{eq:gamma-bounds} are the statement
of Lemma~\ref{lem:edge-check} in Section~\ref{sec:computations}.
\end{proof}

\subsection{Continuation to a cut plane}\label{sec:cut}

The right side of \eqref{eq:second-identity} and the integral $P_0$ of \eqref{eq:P01} are the values at $\xi=\tanh^2s$ of two
functions that are holomorphic outside the half-line $[1,\infty)$. By Lemma~\ref{lem:banks} and Lemma~\ref{lem:cauchy}, the first function and $P_0-m$ are
Cauchy integrals over this half-line of the imaginary parts of their boundary values, and by \eqref{eq:bank-im} the function $\gamma$
of \eqref{eq:gamma} expresses the quotient of the two imaginary parts.

For $\xi\in\Cx\setminus[1,\infty)$ put
\begin{equation}\label{eq:P-xi}
P_0(\xi)=\int\frac{d\mu(x)}{1-\xi\,(1-x^2)},\qquad\iota(\xi)=C\,\frac{P_0(\xi)-1}{\sqrt\xi\,\atanh\sqrt\xi} .
\end{equation}

The function $P_0$ is holomorphic in $\Cx\setminus[1,\infty)$, because $\xi(1-x^2)\ne1$ there. The function
$\sqrt\xi\,\atanh\sqrt\xi=\sum_{n\ge0}\xi^{n+1}/(2n+1)$ continues holomorphically to $\Cx\setminus[1,\infty)$, where its
only zero is the simple zero at $\xi=0$, since $\atanh$ is injective on $\Cx\setminus((-\infty,-1]\cup[1,\infty))$. As
$P_0(0)=1$, the function $\iota$ is holomorphic in $\Cx\setminus[1,\infty)$. Both functions are real on $(-\infty,1)$, so
$P_0(\bar\xi)=\overline{P_0(\xi)}$ and $\iota(\bar\xi)=\overline{\iota(\xi)}$.

For real $s$ the numbers $P_0$ and $\iota$ of Section~\ref{sec:scalars} are $P_0(\tanh^2s)$ and $\iota(\tanh^2s)$, by
\eqref{eq:P01}, \eqref{eq:iota-def} and \eqref{eq:iota2}. The right side of \eqref{eq:second-identity} is $\iota(\tanh^2s)$.

\begin{lemma}\label{lem:continuation}
For every $s$ with $\abs{\im s}<\pi/2$,
\begin{equation}\label{eq:P-L}
P_0(\tanh^2s)=\cosh s\,\Bigl(\frac1{\mathcal L(is)}+\frac1{\mathcal L(-is)}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
The left side is defined, because $\tanh^2s$ lies outside $[1,\infty)$: a value $\tanh^2s\ge1$ makes $\tanh s$ real of
modulus at least one, so that $e^{2s}=(1+\tanh s)/(1-\tanh s)$ is a negative number, zero or infinite, which $\abs{\im s}<\pi/2$ excludes.

Let $w=is\in\Sigma$. Adding \eqref{eq:herglotz} at $w$ and at $-w$ gives
\[
\frac1{\mathcal L(w)}+\frac1{\mathcal L(-w)}=\cos w\int\frac{d\mu(x)}{1-x^2\sin^2w},\qquad
\frac{1-x^2\sin^2w}{\cos^2w}=1+(1-x^2)\tan^2w .
\]
Since $\tan^2w=-\tanh^2s$, multiplication by $\cos w=\cosh s$ gives \eqref{eq:P-L}.
\end{proof}

By Lemma~\ref{lem:continuation}, the value $P_0(\xi)$ at a point $\xi$ of the upper half plane is given by the
function $\mathcal L$, once a number $s$ with $\abs{\im s}<\pi/2$ and $\tanh^2s=\xi$ is chosen.

Let $\mathbb H=\{\xi:\im\xi>0\}$, and let
$\overline{\mathbb H}$ be its closure in $\Cx$. For $\xi\in\overline{\mathbb H}$ with
$\xi\ne1$ let $\sqrt\xi$ be the square root in the closed first quadrant and put
\begin{equation}\label{eq:s-xi}
s(\xi)=\frac12\log\frac{1+\sqrt\xi}{1-\sqrt\xi}.
\end{equation}

The real and the imaginary part of $\sqrt\xi$ are nonnegative. Hence the quotient has modulus at least $1$, because
$\abs{1+\sqrt\xi}^2-\abs{1-\sqrt\xi}^2=4\re\sqrt\xi$, and its imaginary part $2\im\sqrt\xi/\abs{1-\sqrt\xi}^2$ is nonnegative. We
take the branch of $\log$ with imaginary part in $[0,\pi]$, so that $\re s(\xi)\ge0$ and $0\le\im s(\xi)\le\pi/2$.

The function $s(\xi)$ is continuous on $\overline{\mathbb H}\setminus\{1\}$ with values in $\mathcal Q$, and
$\tanh s(\xi)=\sqrt\xi$. It maps $\mathbb H$ into the interior of $\mathcal Q$, and
\begin{equation}\label{eq:s-xi-limits}
s(\coth^2y)=y+\frac{i\pi}2\quad(y>0),\qquad\re s(\xi)\to+\infty\quad(\xi\to1),\qquad s(\xi)\to\frac{i\pi}2\quad(\xi\to\infty).
\end{equation}
For $\xi\in\mathbb H$ the number $s(\xi)$ is the principal value of $\atanh\sqrt\xi$.

With $\varsigma$, $\delta$ and $\Upsilon$ taken at a number $y>0$ as in \eqref{eq:gamma}, the boundary values of $P_0$ in
Lemma~\ref{lem:banks} are written with the number
\begin{equation}\label{eq:N}
\mathcal N(y)=(\Upsilon+\delta+ia)(a-i\delta)-i\varsigma\Upsilon .
\end{equation}

\begin{lemma}\label{lem:banks}
\textup{(i)} The restrictions of $P_0$ and $\iota$ to $\mathbb H$ extend continuously to
$\overline{\mathbb H}\setminus\{1\}$. For $y>0$ their values at the point $\coth^2y$ are
\begin{equation}\label{eq:bank-values}
P_0^+=\frac{\varsigma}{\Upsilon}+\frac{i\varsigma\,(\varsigma+\delta+ia)}{\mathcal N},\qquad
\iota^+=C\tanh y\,\frac{P_0^+-1}{y+i\pi/2},
\end{equation}
and
\begin{equation}\label{eq:bank-im}
\im P_0^+=\frac{a\,\varsigma\,(a^2+\delta^2+2\varsigma\delta)}{\abs{\mathcal N}^2}>0,\qquad
\im\iota^+=\Bigl(1+\frac1\varrho\Bigr)\Bigl(1-\gamma\Bigl(\frac1\varrho\Bigr)\Bigr)\im P_0^+ .
\end{equation}

\textup{(ii)} As $\xi\to\infty$ in $\Cx\setminus[1,\infty)$ we have $P_0(\xi)\to m$ and $\iota(\xi)\to0$.

\textup{(iii)} As $\xi\to1$ in $\Cx\setminus[1,\infty)$ we have $\abs{\xi-1}\,\abs{P_0(\xi)}\to0$ and
$\abs{\xi-1}\,\abs{\iota(\xi)}\to0$.
\end{lemma}

\begin{proof}
\emph{Step 1: a continuous function on $\mathcal Q$.} By Lemma~\ref{lem:L} and Lemma~\ref{lem:edge}\textup{(iv)} the function
$\mathcal L$ is continuous on $\overline\Sigma$ and vanishes only at $-\pi/2$. For $s\in\mathcal Q$ the points $is$ and $-is$ lie in $\overline\Sigma$, and $is=-\pi/2$
only for $s=i\pi/2$. Hence
\[
g_0(s)=\cosh s\,\Bigl(\frac1{\mathcal L(is)}+\frac1{\mathcal L(-is)}\Bigr)
\]
is continuous on $\mathcal Q\setminus\{i\pi/2\}$.

By Lemma~\ref{lem:continuation}, for $\xi\in\mathbb H$ and $s=s(\xi)$,
\[
P_0(\xi)=g_0(s),\qquad\iota(\xi)=C\,\frac{g_0(s)-1}{s\tanh s}.
\]
The quotient in \eqref{eq:s-xi} is never $-1$, so $s(\xi)\ne i\pi/2$, and the first right side is a continuous function of
$\xi$ on $\overline{\mathbb H}\setminus\{1\}$. So is the second away from
$\xi=0$, and $\iota$ is holomorphic at $0$. This gives the continuous extensions. The extension of $\iota$ at $\coth^2y$ is
the second formula of \eqref{eq:bank-values}, because $\tanh(y+i\pi/2)=\coth y$.

\emph{Step 2: the value $P_0^+$.} Let $s=y+i\pi/2$, so that $is=-\pi/2+iy$ and $\cosh s=i\varsigma$. By \eqref{eq:L-edge},
$\mathcal L(is)=i\Upsilon$.

By \eqref{eq:G-ext} and \eqref{eq:G-edge}, $G(\pi/2-iy)=-\varsigma/(\varsigma+\delta+ia)$. With
$\cos(\pi/2-iy)=i\varsigma$, $\pi/C=a$ and $2y/C=\Upsilon+\delta$, \eqref{eq:L} gives
\[
\mathcal L(-is)=\frac{i\varsigma\,(\delta+ia)}{\varsigma+\delta+ia}+a-i(\Upsilon+\delta)
=\frac{i\varsigma\,(\delta+ia)+(a-i\Upsilon-i\delta)(\varsigma+\delta+ia)}{\varsigma+\delta+ia}.
\]
The numerator is
\[
a(\Upsilon+2\delta)+i\,\bigl(a^2-\delta^2-\Upsilon\delta-\Upsilon\varsigma\bigr)=(\Upsilon+\delta+ia)(a-i\delta)-i\varsigma\Upsilon=\mathcal N .
\]
Hence $g_0(s)=i\varsigma/(i\Upsilon)+i\varsigma(\varsigma+\delta+ia)/\mathcal N$, which is the first formula of
\eqref{eq:bank-values}. The number $\mathcal N$ is different from $0$ because $\mathcal L(-is)\ne0$.

\emph{Step 3: the imaginary part of $P_0^+$.} We have $\im P_0^+=\varsigma\,\re\bigl((\varsigma+\delta+ia)\overline{\mathcal N}\bigr)/\abs{\mathcal N}^2$, and
\[
\re\bigl((\varsigma+\delta+ia)\overline{\mathcal N}\bigr)=a\,(\varsigma+\delta)(\Upsilon+2\delta)+a\,\bigl(a^2-\delta^2-\Upsilon\delta-\Upsilon\varsigma\bigr)
=a\,\bigl(a^2+\delta^2+2\varsigma\delta\bigr).
\]
This is positive by \eqref{eq:G-edge}.

\emph{Step 4: the imaginary part of $\iota^+$.} By \eqref{eq:bank-values} and \eqref{eq:N},
\[
P_0^+-1=\frac{(\varsigma-\Upsilon)\,\mathcal N+i\varsigma\Upsilon\,(\varsigma+\delta+ia)}{\Upsilon\,\mathcal N}
=\frac{(\Upsilon+\delta+ia)\,\mathcal N_1}{\Upsilon\,\mathcal N},\qquad\mathcal N_1=(\varsigma-\Upsilon)(a-i\delta)+i\varsigma\Upsilon .
\]
Since $y+i\pi/2=\tfrac C2(\Upsilon+\delta+ia)$, we get $\iota^+=2\tanh y\;\mathcal N_1/(\Upsilon\mathcal N)$.

Next,
\[
\mathcal N_1\,\overline{\mathcal N}=(\varsigma-\Upsilon)(a^2+\delta^2)(\Upsilon+\delta-ia)
+i\varsigma\Upsilon\bigl[(\varsigma-\Upsilon)(a-i\delta)+(\Upsilon+\delta-ia)(a+i\delta)\bigr]-\varsigma^2\Upsilon^2 ,
\]
and the real part of the square bracket is $a(\varsigma+2\delta)$. Hence
\[
\im\bigl(\mathcal N_1\,\overline{\mathcal N}\bigr)=a\,\bigl[\Upsilon\,(a^2+\delta^2+2\varsigma\delta)-\varsigma\,(a^2+\delta^2-\varsigma\Upsilon)\bigr].
\]

Dividing $\im\iota^+=2\tanh y\,\im(\mathcal N_1\overline{\mathcal N})/(\Upsilon\abs{\mathcal N}^2)$ by $\im P_0^+$ gives
\[
\frac{\im\iota^+}{\im P_0^+}=\frac2\varrho\Bigl(1-\frac{\varsigma\,(a^2+\delta^2-\varsigma\Upsilon)}{\Upsilon\,(a^2+\delta^2+2\varsigma\delta)}\Bigr)
=\frac{\varrho+1}{\varrho}\Bigl(1-\gamma\Bigl(\frac1\varrho\Bigr)\Bigr),
\]
by the definition \eqref{eq:gamma}.

\emph{Step 5: proof of \textup{(ii)}.} By the symmetry $P_0(\bar\xi)=\overline{P_0(\xi)}$, $\iota(\bar\xi)=\overline{\iota(\xi)}$
it suffices to let $\xi\to\infty$ in $\overline{\mathbb H}$. Then
$s=s(\xi)\to i\pi/2$ by \eqref{eq:s-xi-limits}, and $w=is\to-\pi/2$ in $\overline\Sigma$.

By Lemma~\ref{lem:edge} and \eqref{eq:m},
$\mathcal L$ is holomorphic near $-\pi/2$ with a simple zero there and $\mathcal L'(-\pi/2)=1/m$, while
$\cos w$ has a simple zero with derivative $1$. Hence $\cosh s/\mathcal L(is)\to m$. Also
$\mathcal L(-is)\to\mathcal L(\pi/2)=a$ by Lemma~\ref{lem:L}, so $\cosh s/\mathcal L(-is)\to0$. Thus $P_0(\xi)=g_0(s)\to m$.

Finally
$\abs{\tanh s}=\abs\xi^{1/2}\to\infty$ and $s\to i\pi/2$, so $\iota(\xi)=C(g_0(s)-1)/(s\tanh s)\to0$.

\emph{Step 6: proof of \textup{(iii)}.} Again let $\xi\to1$ in $\overline{\mathbb H}$, so that $\re s\to+\infty$ for
$s=s(\xi)$. By \eqref{eq:L-high} of Lemma~\ref{lem:high} and by \eqref{eq:k-minus},
\[
g_0(s)=\cosh s\;\frac{\mathcal L(is)+\mathcal L(-is)}{\mathcal L(is)\,\mathcal L(-is)}=O\bigl(\abs s^2\bigr),\qquad
\frac{g_0(s)-1}{s\tanh s}=O\bigl(\abs s\bigr).
\]
Since $1-\xi=1-\tanh^2s=1/\cosh^2s$ and $\abs{\cosh s}\ge\sinh(\re s)$, we have $\abs{\xi-1}\le1/\sinh^2(\re s)$, and the
products $\abs{\xi-1}\,\abs{P_0(\xi)}$ and $\abs{\xi-1}\,\abs{\iota(\xi)}$ tend to $0$.
\end{proof}

\subsection{A Cauchy integral over the cut}\label{sec:cauchy}

By Lemma~\ref{lem:banks}, the functions $P_0-m$ and $\iota$ satisfy the hypotheses of Lemma~\ref{lem:cauchy}.

\begin{lemma}\label{lem:cauchy}
Let $h$ be holomorphic in $\Cx\setminus[1,\infty)$ with $h(\bar\xi)=\overline{h(\xi)}$. Suppose that the restriction of $h$
to $\mathbb H$ extends continuously to $\overline{\mathbb H}\setminus\{1\}$, and write $h^+(\tau)$ for the extended value at a
point $\tau>1$. Suppose further that $h(\xi)\to0$ as $\xi\to\infty$ and $\abs{\xi-1}\,\abs{h(\xi)}\to0$ as $\xi\to1$. Then for
every $\xi_0\in\Cx\setminus[1,\infty)$,
\begin{equation}\label{eq:cauchy}
h(\xi_0)=\lim_{r\to0,\ r'\to\infty}\ \frac1\pi\int_{1+r}^{r'}\frac{\im h^+(\tau)}{\tau-\xi_0}\,d\tau .
\end{equation}
\end{lemma}

\begin{proof}
Let $0<r<\abs{\xi_0-1}$ and $r'>\abs{\xi_0}+1$, and let $0<\varepsilon<r$ be smaller than the distance from $\xi_0$ to
$[1,\infty)$. Let $U_\varepsilon$ be the set of all $\xi$ with $\abs\xi<r'$ and $\abs{\xi-1}>r$ that do not lie in the strip
$\{\re\xi\ge1,\ \abs{\im\xi}\le\varepsilon\}$. The boundary of $U_\varepsilon$ consists of an arc of the circle $\abs\xi=r'$, an arc of the circle
$\abs{\xi-1}=r$, and two segments on the lines $\im\xi=\pm\varepsilon$.

Cauchy's formula for $h$ on $U_\varepsilon$ reads
\[
h(\xi_0)=\frac1{2\pi i}\int_{\partial U_\varepsilon}\frac{h(\xi)}{\xi-\xi_0}\,d\xi .
\]

Let $\varepsilon\to0$. On compact subsets of $\overline{\mathbb H}\setminus\{1\}$ the extended function is uniformly
continuous, so the integral over the upper segment tends to $\int_{1+r}^{r'}h^+(\tau)\,d\tau/(\tau-\xi_0)$. By the symmetry
of $h$ the integral over the lower segment, which is traversed in the opposite direction, tends to
$-\int_{1+r}^{r'}\overline{h^+(\tau)}\,d\tau/(\tau-\xi_0)$. The two together give $2i\int_{1+r}^{r'}\im h^+(\tau)\,d\tau/(\tau-\xi_0)$.

The function $h$ is bounded on each of the two circles without its point on the cut, by the continuity of the extension and
the symmetry of $h$. The integral over the arc of
$\abs{\xi-1}=r$ is at most $2\pi r\sup\abs h/(\abs{\xi_0-1}-r)$ in modulus, and the integral over the arc of
$\abs\xi=r'$ is at most $2\pi r'\sup\abs h/(r'-\abs{\xi_0})$, with the suprema over the respective circles. Both bounds tend
to $0$ as $r\to0$ and $r'\to\infty$, by the two hypotheses on $h$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:fine}(iv)}]
The function $\gamma$ is defined in \eqref{eq:gamma}, and it satisfies \eqref{eq:gamma-bounds} by
Lemma~\ref{lem:gamma-bounds}. It remains to prove \eqref{eq:second-identity}.

For $\tau>1$ let $y>0$ be the number with
$\coth^2y=\tau$, and write $P_0^+(\tau)$ and $\iota^+(\tau)$ for the values \eqref{eq:bank-values}. Then
\begin{equation}\label{eq:X-tau}
\frac1{\cosh y}=\sqrt{1-\frac1\tau}=:X(\tau),\qquad\tau=\frac{1}{1-X(\tau)^2}.
\end{equation}

\emph{Step 1: the Cauchy integral of $P_0-m$.} By Lemma~\ref{lem:banks} the function $P_0-m$ satisfies the hypotheses of
Lemma~\ref{lem:cauchy}. At $\xi_0=0$ the integrand of \eqref{eq:cauchy} is positive by \eqref{eq:bank-im}, so the limit
is an integral over $(1,\infty)$, and
\[
\frac1\pi\int_1^\infty\im P_0^+(\tau)\,\frac{d\tau}{\tau}=P_0(0)-m=1-m .
\]
Hence $d\mu^+(\tau)=\pi^{-1}\im P_0^+(\tau)\,d\tau/\tau$ is a positive measure on $(1,\infty)$ of mass $1-m$.

For fixed
$\xi\in\Cx\setminus[1,\infty)$ the function $\tau/(\tau-\xi)$ is bounded on $(1,\infty)$, so the integral in \eqref{eq:cauchy}
converges absolutely, and \eqref{eq:cauchy} becomes
\[
P_0(\xi)-m=\int\frac{\tau\,d\mu^+(\tau)}{\tau-\xi}=\int\frac{d\mu^+(\tau)}{1-\xi/\tau}\qquad(\xi\in\Cx\setminus[1,\infty)).
\]

\emph{Step 2: the measure $\mu_-$.} By Proposition~\ref{prop:fine}(i) and~(ii) and by \eqref{eq:mu-split},
\[
P_0(\xi)-m=\int\frac{d\mu_-(X)}{1-\xi\,(1-X^2)} .
\]

Let $\tilde\mu$ be the image of $\mu_-$ under $X\mapsto1/(1-X^2)$, a measure on $(1,\infty)$ of mass $1-m$. The two
expressions for $P_0(\xi)-m$ are power series in $\xi$ for $\abs\xi<1$, and comparing coefficients gives
\[
\int\tau^{-n}\,d\tilde\mu(\tau)=\int\tau^{-n}\,d\mu^+(\tau)\qquad(n=0,1,2,\dots).
\]

The images of $\tilde\mu$ and $\mu^+$ under $\tau\mapsto1/\tau$ are finite measures on $[0,1]$ with the same moments. By
the Weierstrass approximation theorem they coincide, and so $\tilde\mu=\mu^+$. With \eqref{eq:X-tau}, every bounded
Borel function $g$ on $(0,1)$ satisfies
\begin{equation}\label{eq:density}
\int g\,d\mu_-=\frac1\pi\int_1^\infty g\bigl(X(\tau)\bigr)\,\im P_0^+(\tau)\,\frac{d\tau}{\tau}.
\end{equation}

\emph{Step 3: the Cauchy integral of $\iota$.} By Lemma~\ref{lem:banks} the function $\iota$ satisfies the hypotheses of
Lemma~\ref{lem:cauchy}, and by \eqref{eq:bank-im} and \eqref{eq:X-tau},
\[
\im\iota^+(\tau)=\bigl(1+X(\tau)\bigr)\bigl(1-\gamma(X(\tau))\bigr)\,\im P_0^+(\tau).
\]
The factor in front of $\im P_0^+$ is bounded by \eqref{eq:gamma-bounds}, so the integral in \eqref{eq:cauchy} converges
absolutely.

For $\xi\in\Cx\setminus[1,\infty)$ we obtain
\[
\iota(\xi)=\frac1\pi\int_1^\infty\frac{\bigl(1+X(\tau)\bigr)\bigl(1-\gamma(X(\tau))\bigr)}{1-\xi/\tau}\,\im P_0^+(\tau)\,\frac{d\tau}{\tau}
\by{\eqref{eq:density}}{=}\int\frac{(1+X)\bigl(1-\gamma(X)\bigr)}{1-\xi\,(1-X^2)}\,d\mu_-(X).
\]
For $\xi=\tanh^2s$ with real $s\ne0$ this is \eqref{eq:second-identity}.
\end{proof}

\section{Computations}\label{sec:computations}

Three statements used in Sections~\ref{sec:overlap} and~\ref{sec:fine} rest on computations: the enclosure \eqref{eq:k-enclosure} of
the constant $k$, the bounds for $\gamma$ on a compact part of the left edge (Lemma~\ref{lem:edge-check}), and the bound for
the energy on a compact interval (Lemma~\ref{lem:energy-compact}). Each computation evaluates explicit expressions in exact
integer and rational arithmetic, and every rounding and truncation error is bounded in the direction of the inequality that is
being proved.

\subsection{Arithmetic}\label{sec:arithmetic}

Two formats are used. The first is the format of the proof of Lemma~\ref{lem:enclosure}: positive rational numbers are rounded to
multiples of $10^{-44}$, upward or downward according to the direction of the bound.

The second format is interval arithmetic on the grid $2^{-92}\mathbb Z$. An interval has two endpoints in the grid, and every
operation returns an interval that contains all values of the exact operation on its arguments.
Sums and differences are
exact. The endpoints of products, quotients and squares are rounded outward, and a square root is enclosed by integer square
roots.

A real number is \emph{enclosed} when an interval of this kind that contains it has been computed, and a function is
enclosed on a set when one interval contains all its values there.

\begin{lemma}\label{lem:elementary}
\textup{(i)} For real $x$ with $\abs x\le1$,
\[
\Bigl|e^x-\sum_{n=0}^{30}\frac{x^n}{n!}\Bigr|\le\frac{3}{31!}<2^{-92}.
\]

\textup{(ii)} For real $x$ with $\abs x\le4$,
\[
\Bigl|\sin x-\sum_{j=0}^{22}\frac{(-1)^jx^{2j+1}}{(2j+1)!}\Bigr|\le\frac{4^{47}}{47!}<2^{-92},\qquad
\Bigl|\cos x-\sum_{j=0}^{23}\frac{(-1)^jx^{2j}}{(2j)!}\Bigr|\le\frac{4^{48}}{48!}<2^{-92}.
\]
\end{lemma}

\begin{proof}
Both parts are the Lagrange form of the Taylor remainder, with $e<3$ in \textup{(i)}. The two polynomials in \textup{(ii)}
are the Taylor polynomials of the sine of degree $46$ and of the cosine of degree $47$, in which the terms of degree $46$
and of degree $47$ vanish.

The three numerical
inequalities follow from $31!>8\cdot10^{33}$, $47!>2.5\cdot10^{59}$, $4^{47}=2^{94}<2\cdot10^{28}$ and $2^{-92}>2\cdot10^{-28}$.
\end{proof}

The exponential function is enclosed on $[-16,16]$ by Lemma~\ref{lem:elementary}(i) and $e^x=(e^{x/16})^{16}$. The
hyperbolic sine and cosine are enclosed by $\tfrac12(e^x\mp e^{-x})$, with $e^{-x}$ enclosed by the reciprocal of the
enclosure of $e^x$.

At the points of $[-4,4]$ where the enclosure of the cosine does not contain $0$, the tangent is enclosed as the quotient of
the enclosures of Lemma~\ref{lem:elementary}(ii). The number $\pi$ is enclosed by the interval from
$3.14159265358979323846$ to $3.14159265358979323847$, which contains the two bounds of Lemma~\ref{lem:pi-J0}(i) with
$70$ and with $71$ terms.

Integrals are enclosed by Simpson's rule. If a function $f$ has a continuous fourth derivative on an interval $[x',x'']$, then
\begin{equation}\label{eq:simpson}
\Bigl|\int_{x'}^{x''}f(x)\,dx-\frac{x''-x'}6\Bigl(f(x')+4f\Bigl(\frac{x'+x''}2\Bigr)+f(x'')\Bigr)\Bigr|
\le\frac{(x''-x')^5}{2880}\,\max_{[x',x'']}\abs{f''''} .
\end{equation}

The fourth derivative is bounded by Cauchy's estimate. A function that is holomorphic on a closed disc and has modulus at most
a given number there has, at the centre, a fourth derivative of modulus at most $24$ times this number divided by the fourth
power of the radius.

The moduli of hyperbolic functions at complex points are computed from the identities
\begin{equation}\label{eq:hyp-mod}
\abs{\sinh(\tau_1+i\tau_2)}^2=\sinh^2\tau_1+\sin^2\tau_2,\qquad\abs{\cosh(\tau_1+i\tau_2)}^2=\sinh^2\tau_1+\cos^2\tau_2
\end{equation}
for real $\tau_1$ and $\tau_2$.

\subsection{The constants}\label{sec:k-computed}

\begin{lemma}\label{lem:k-series}
With the numbers $\beta_n$ and $J_n$ of Section~\textup{\ref{sec:rational}},
\begin{equation}\label{eq:k-series}
k=\frac{b^2}{a^3}\Bigl(\frac2\pi\sum_{n\ge0}(2n+1)\,\beta_n\,\Bigl(\frac{b^2}{a^2}\Bigr)^{n}J_{n+1}
+\pi\sum_{n\ge0}(2n+1)\,\beta_n\,\beta_{n+1}\,a^{-2n}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Differentiating $(1-x)^{-1/2}=\sum_n\beta_nx^n$ gives $(1-x)^{-3/2}=\sum_{n\ge0}(2n+1)\beta_nx^n$ for $\abs x<1$, because
$2(n+1)\beta_{n+1}=(2n+1)\beta_n$.

\emph{Step 1: the first term of \eqref{eq:k}.} By \eqref{eq:lambda-nu} and \eqref{eq:Pi},
\[
b^2\int\frac{d\Pi_1}{\lambda^2}=\frac{2b^2}\pi\int_0^{\pi/2}\frac{\cos^2\vartheta\,\ln\cot(\vartheta/2)}{(1+b^2\sin^2\vartheta)^{3/2}}\,d\vartheta,
\qquad1+b^2\sin^2\vartheta=a^2\Bigl(1-\frac{b^2}{a^2}\cos^2\vartheta\Bigr).
\]
Expanding the power $-3/2$ and integrating term by term, which is justified by positivity, gives the first sum of
\eqref{eq:k-series}.

\emph{Step 2: the second term.} Since $\nu^2-b^2=\sin^2\vartheta$, we have $1/(\nu(b+\nu))=(1-b/\nu)/\sin^2\vartheta$.

We
integrate by parts with $-\cot\vartheta$ as a primitive of $1/\sin^2\vartheta$ and with the derivative
$b\sin\vartheta\cos\vartheta/\nu^3$ of $1-b/\nu$ with respect to $\vartheta$. The boundary terms vanish, because
$\cot\vartheta\,(1-b/\nu)=\cos\vartheta\sin\vartheta/(\nu(\nu+b))$ is $0$ at $\vartheta=0$ and at $\vartheta=\pi/2$. Hence
\[
b\int\frac{d\Pi_2}{b+\nu}=2b\int_0^{\pi/2}\frac{1-b/\nu}{\sin^2\vartheta}\,d\vartheta=2b^2\int_0^{\pi/2}\frac{\cos^2\vartheta}{\nu^3}\,d\vartheta,
\qquad\nu^2=a^2\bigl(1-a^{-2}\cos^2\vartheta\bigr).
\]
Expanding and using $\int_0^{\pi/2}\cos^{2n+2}\vartheta\,d\vartheta=\pi\beta_{n+1}/2$ gives the second sum.
\end{proof}

The number $s_0=\arcosh a$ satisfies $\sinh s_0=b$, so that $is_0$ is the zero of $D$ on the positive imaginary axis
(Lemma~\ref{lem:phi}). The computations of Section~\ref{sec:axis-computed} start from this point.

\begin{lemma}\label{lem:k-enclosure}
The number $k$ satisfies \eqref{eq:k-enclosure}. The numbers $m$ of \eqref{eq:m} and $s_0=\arcosh a$ satisfy
\begin{equation}\label{eq:m-s0}
0.8136658904<m<0.8136658905,\qquad2.1758660725989<s_0<2.1758660725990 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the number $k$.} All terms of \eqref{eq:k-series} are positive. The first sum increases with $b^2/a^2=1-a^{-2}$
and the second with $a^{-2}$.

By Lemma~\ref{lem:series}, $\beta_n\le1$ and $J_n\le J_0<2$, and for $0<x<1$
\[
\sum_{n\ge940}(2n+1)\,x^n=x^{940}\Bigl(\frac{1881}{1-x}+\frac{2x}{(1-x)^2}\Bigr).
\]
The first $940$ terms of the two sums are evaluated in the first format of Section~\ref{sec:arithmetic}, from the recurrence
\eqref{eq:recurrence} and the enclosures of $J_0$ and $\pi$ of Lemma~\ref{lem:pi-J0}.

For the lower bound the terms are rounded downward and the tails are omitted. The number $a$ is replaced by the lower end of
\eqref{eq:enclosure} in $1-a^{-2}$ and by the upper end in $a^{-2}$, and the factor $b^2/a^3=(a^2-1)/a^3$ is replaced by its
lower bound from \eqref{eq:enclosure}.
For the upper bound all choices are reversed and the two tails are added, the first
with the factor $2$ that bounds $J_{n+1}$. The results are $k>8.06313305192476$ and $k<8.06313305192503$, which
gives \eqref{eq:k-enclosure}.

\emph{Step 2: the numbers $m$ and $s_0$.} The enclosure of $m$ follows from \eqref{eq:m}, \eqref{eq:enclosure} and
\eqref{eq:k-enclosure} in interval arithmetic. The enclosures of $\cosh$ at the two bounds for $s_0$ in \eqref{eq:m-s0} lie
below the lower end and above the upper end of the enclosure \eqref{eq:enclosure} of $a$, respectively.
\end{proof}

\subsection{The left edge}\label{sec:left-computed}

We use the notation of Section~\ref{sec:left-fine}. For real $y$ we have $\varsigma=\sinh y$, $\varrho=\cosh y$ and
$D=\sqrt{a^2+\varsigma^2}$, and $\theta$, $\delta$, $\Upsilon$ are the functions \eqref{eq:theta-all} and
\eqref{eq:delta-Upsilon}.

\begin{lemma}\label{lem:theta-derivative}
The fourth derivative of the function $\theta'$ of \eqref{eq:theta-prime} has modulus at most $420$ on the interval $[0,8]$.
\end{lemma}

\begin{proof}
Let $y$ be a complex number at distance at most $1$ from the interval $[0,8]$. We bound the function
$(k-\frac2C\,y\coth y)/\sqrt{a^2+\sinh^2y}$ at $y$. Its restriction to the interval is $\theta'$.

\emph{Step 1: the denominator.} With $a=\cosh s_0$ we have $a^2+\sinh^2y=\cosh(s_0+y)\cosh(s_0-y)$. By \eqref{eq:hyp-mod},
\[
\abs{\cosh(\tau_1+i\tau_2)}^2=\cosh^2\tau_1-\sin^2\tau_2\ge\cosh^2\tau_1\cos^2\tau_2 .
\]
Since $\abs{\im y}\le1$, this gives
\[
\abs{a^2+\sinh^2y}\ge\cosh(s_0+\re y)\cosh(s_0-\re y)\cos^21=\bigl(a^2+\sinh^2(\re y)\bigr)\cos^21\ge a^2\cos^21 .
\]

The function $a^2+\sinh^2y$ has no zero in the region considered, which is convex. The square root that is positive on the
interval is therefore holomorphic there, with modulus at least $a\cos1>2.41$.

\emph{Step 2: the numerator.} The function $y\coth y$ is holomorphic for $\abs{\im y}<\pi$, with the value $1$ at $y=0$. If
$\abs{\re y}\ge1$, then \eqref{eq:hyp-mod} gives $\abs{\coth y}\le\coth\abs{\re y}\le\coth1<1.32$. With
$\abs y\le\sqrt{82}<9.06$ we get $\abs{y\coth y}<12$.

If $\abs{\re y}<1$, then
\[
\abs{\sinh y}^2=\sinh^2(\re y)+\sin^2(\im y)\ge\abs y^2\sin^21,\qquad\abs{\cosh y}\le\cosh1,
\]
so that $\abs{y\coth y}\le\cosh1/\sin1<2$.

By \eqref{eq:k-enclosure} and \eqref{eq:k-minus} the numerator is at most
$8.07+2.841\cdot12<42.17$ in modulus.

\emph{Step 3: conclusion.} The function is holomorphic and at most $42.17/2.41<17.5$ in modulus on the closed disc of
radius $1$ about every point of $[0,8]$. Cauchy's estimate gives the bound $24\cdot17.5=420$.
\end{proof}

\begin{lemma}\label{lem:edge-check}
For $0<y\le8$,
\[
0.81\le\gamma\Bigl(\frac1{\cosh y}\Bigr)\le1.01\qquad\text{and}\qquad\frac{\gamma(1/\cosh y)-0.81}{\cosh y}\le0.013 .
\]
\end{lemma}

\begin{proof}
The interval $[0,8]$ is divided into $8192$ panels $[y_{j-1},y_j]$ with $y_j=j/1024$. All quantities are enclosed in the
interval arithmetic of Section~\ref{sec:arithmetic}, with the enclosures \eqref{eq:enclosure} and \eqref{eq:k-enclosure}
for $a$, $C$ and $k$.

\emph{Step 1: the function $\theta$ at the nodes.} We have $\theta(0)=0$. The number $\theta(y_j)-\theta(y_{j-1})$ is
enclosed by Simpson's rule \eqref{eq:simpson} for $\theta'$, given by \eqref{eq:theta-prime}. The bound for the remainder
uses the constant $1200$ in the place of $\max\abs{f''''}$ in \eqref{eq:simpson}, which is admissible because
the bound of Lemma~\ref{lem:theta-derivative} is the smaller number $420$.

\emph{Step 2: panels in $[1,8]$.} On a panel the increasing functions $\sinh y$ and $\cosh y$ are enclosed by their
values at the endpoints. This encloses $D$ and, through \eqref{eq:theta-prime}, the function $\theta'$ on the panel.

By
the mean value theorem, $\theta$ is enclosed on the panel by the sum of the enclosure of $\theta(y_{j-1})$ and the product of
$[0,\frac1{1024}]$ with the enclosure of $\theta'$.

For large $y$ the two terms of $\delta$ in \eqref{eq:delta-Upsilon} are both close to $\tfrac12e^y$, and their difference is
enclosed in another form. Put $\theta_1=\theta-\pi/2$.
Then $\tan(\theta/2)=(1+\tan(\theta_1/2))/(1-\tan(\theta_1/2))$, and \eqref{eq:delta-Upsilon} becomes
\[
\delta=\frac{a^2}{D+\varsigma}+\frac{2D\tan(\theta_1/2)}{1-\tan(\theta_1/2)},\qquad\Upsilon=\frac{2y}C-\delta .
\]
These formulas enclose $\delta$ and $\Upsilon$ on the panel, and \eqref{eq:gamma} encloses $\gamma(1/\cosh y)$.

\emph{Step 3: panels in $[0,1]$.} Here $\delta$ and $\Upsilon$ vanish at $y=0$, and we work with the quotients
$\tilde\delta=\delta/\varsigma$ and $\widetilde\Upsilon=\Upsilon/\varsigma$.

For $0\le y\le1$ the function $y\coth y$ increases
from $1$ to $\coth1<1.32$. The numerator of \eqref{eq:theta-prime} is therefore positive and decreasing, and $\theta'$ is
positive and decreasing. Consequently $\theta$ is increasing and concave on $[0,1]$ with $\theta(0)=0$, the quotient
$\theta(y)/y$ is decreasing, and $\theta\le\theta'(0)<1.18$ by \eqref{eq:theta-prime} and \eqref{eq:k-minus}.

The quotient $\sinh y/y=\sum_{n\ge0}y^{2n}/(2n+1)!$ is increasing in $y\ge0$.

For $0<x<\pi/2$,
\[
\frac{d}{dx}\,\frac{\tan x}{x}=\frac{x-\sin x\cos x}{x^2\cos^2x}>0,
\]
because $\sin x\cos x=\tfrac12\sin2x<x$. The number $\theta(y)/2$ increases with $y$ and stays below $0.59<\pi/2$, so the
quotient $\tan(\theta/2)/(\theta/2)$ is increasing in $y$ as well.

On a panel each of the three quotients is therefore enclosed by its values at the two endpoints, with the limits
$\theta'(0)=(k-2/C)/a$, $1$ and $1$ at $y=0$. In terms of them,
\[
\tilde\delta=\frac{D}{2}\cdot\frac{\theta}{y}\cdot\frac{\tan(\theta/2)}{\theta/2}\cdot\frac{y}{\sinh y}-1,\qquad
\widetilde\Upsilon=\frac2C\cdot\frac{y}{\sinh y}-\tilde\delta,
\]
and \eqref{eq:gamma} reads
\[
\gamma\Bigl(\frac1\varrho\Bigr)=1-\frac{2}{\varrho+1}+\frac{2}{\varrho+1}\cdot
\frac{a^2+\varsigma^2\tilde\delta^2-\varsigma^2\,\widetilde\Upsilon}
{\widetilde\Upsilon\,\bigl(a^2+\varsigma^2\tilde\delta^2+2\varsigma^2\tilde\delta\bigr)} .
\]

\emph{Step 4: the result.} On every panel the enclosures of the two factors of the denominator in \eqref{eq:gamma}, or in
the last display, are positive. The enclosures of $\gamma(1/\cosh y)$ are contained in $[0.8135,0.9453]$, and the enclosures of
$(\gamma(1/\cosh y)-0.81)/\cosh y$ lie below $0.0121$.
\end{proof}

\subsection{The imaginary axis}\label{sec:axis-computed}

The proof of Lemma~\ref{lem:energy-compact} needs enclosures of $P_0$ and $P_1$ on the interval $[0,s_*]$, and they come from
the values of $G$ on the imaginary axis. For real $s$ we use the quantities $z=\tanh s$, $\varrho=\cosh s$, $\hat s=s/C$ and $P_0$, $P_1$, $\ell$, $\iota$ of
Section~\ref{sec:scalars}.

Let $s>0$. By Lemma~\ref{lem:axis}(iv), $\abs{G(is)}=1$ and $\im G(is)<0$, so that
\begin{equation}\label{eq:frak-t}
\mathfrak t(s)=i\,\frac{G(is)-1}{G(is)+1}
\end{equation}
is a positive real number: for $G(is)=e^{-i\tau}$ with $0<\tau<\pi$ it equals $\tan(\tau/2)$.

\begin{lemma}\label{lem:axis-values}
For every real $s>0$,
\begin{equation}\label{eq:axis-values}
\ell=1-\frac{\hat s\,\mathfrak t(s)}{\varrho},\qquad P_0=\frac{1}{\ell^2+\hat s^2/\varrho^2},\qquad
P_1=\frac{1-\ell P_0}{\hat sz}.
\end{equation}
\end{lemma}

\begin{proof}
The second formula is \eqref{eq:O3}, and the third is the definition \eqref{eq:ell} of $\ell$.

For the first, write
$\mathfrak t=\mathfrak t(s)$ and $W=W(\sinh s)$. By \eqref{eq:frak-t}, $1+G(is)=2/(1+i\mathfrak t)$. By
\eqref{eq:G-W}, $1+G(is)=2/(\varrho^2W)-2i\hat s/\varrho$. Hence
\[
\frac{1}{\varrho^2\,W}=\frac{1}{1+i\mathfrak t}+\frac{i\hat s}{\varrho}=\frac{\ell_0+i\hat s/\varrho}{1+i\mathfrak t},\qquad
\ell_0=1-\frac{\hat s\,\mathfrak t}{\varrho}.
\]
Taking reciprocals and using $\ell_0+\hat s\,\mathfrak t/\varrho=1$,
\[
\varrho^2\,W=\frac{(1+i\mathfrak t)(\ell_0-i\hat s/\varrho)}{\ell_0^2+\hat s^2/\varrho^2}
=\frac{1+i\,(\mathfrak t\ell_0-\hat s/\varrho)}{\ell_0^2+\hat s^2/\varrho^2}.
\]

By \eqref{eq:W-P}, $\varrho^2W=P_0-i\varrho z\,P_1$. Comparing real parts gives $P_0=1/(\ell_0^2+\hat s^2/\varrho^2)$. Comparing
imaginary parts gives $\varrho z\,P_1=P_0\,(\hat s/\varrho-\mathfrak t\ell_0)$, and therefore
\[
\hat sz\,P_1=P_0\Bigl(\frac{\hat s^2}{\varrho^2}-(1-\ell_0)\,\ell_0\Bigr)=1-\ell_0P_0 .
\]
By \eqref{eq:ell} the left side is $1-\ell P_0$. Hence $\ell=\ell_0$.
\end{proof}

The number $\mathfrak t(s)$ is computed from an integral of the derivative of $\phi$ along the axis. Recall $s_0=\arcosh a$, so
that $\sinh s_0=b$. The derivative has a singularity of the order $\abs{s-s_0}^{-1/2}$ at $s_0$, where $D(is_0)=0$, and the
substitution $s=s_0\pm x^2$ removes it.

For $x\ge0$ put
\begin{equation}\label{eq:h-Xi}
h_\pm(x)=\Bigl(\frac{\sinh x^2}{x^2}\,\sinh(2s_0\pm x^2)\Bigr)^{1/2},\qquad
\Xi_\pm(x)=\int_0^x\frac{2\,\bigl(k-\frac2C\,s\tanh s\bigr)}{h_\pm(x')}\,dx' ,
\end{equation}
where $s=s_0\pm x'^2$ under the integral sign. For the lower sign we require $x\le\sqrt{s_0}$. The quotient $\sinh x^2/x^2$ has
the value $1$ at $x=0$.

\begin{lemma}\label{lem:axis-Xi}
\textup{(i)} Let $0<x\le\sqrt{s_0}$ and $s=s_0-x^2$. Then $\Xi_-(x)=\pi+\im\phi(is)$, $0<\Xi_-(x)\le\pi$, and for $s>0$
\begin{equation}\label{eq:t-below}
\mathfrak t(s)=\frac{x\,h_-(x)}{a+\cosh s}\,\cot\frac{\Xi_-(x)}{2}.
\end{equation}

\textup{(ii)} Let $x>0$ and $s=s_0+x^2$. Then $\Xi_+(x)=\re\phi(is)>0$ and
\begin{equation}\label{eq:t-above}
\mathfrak t(s)=\frac{x\,h_+(x)}{a+\cosh s}\,\coth\frac{\Xi_+(x)}{2}.
\end{equation}

\textup{(iii)} At $s=s_0$ we have $\mathfrak t(s_0)=\sinh(2s_0)/\bigl(2a\,(k-\frac2C\,s_0\tanh s_0)\bigr)$.
\end{lemma}

\begin{proof}
\emph{Step 1: the derivative of $\phi$ along the axis.} Let $s>0$ with $s\ne s_0$. By \eqref{eq:D-axis},
$D(is)=\sqrt{a^2-\cosh^2s}$ for $s<s_0$ and $D(is)=-i\sqrt{\cosh^2s-a^2}$ for $s>s_0$. At $w=is$ we have $\tan w=i\tanh s$
and $\pi/C=a$, so the right side of \eqref{eq:ode} is
\[
-k-\frac2C\Bigl(\frac\pi2+is\Bigr)\,i\tanh s=-\Bigl(k-\frac2C\,s\tanh s\Bigr)-ia\tanh s .
\]

The functions $\phi$ and $D$ are continuous on $\overline{\Sigma_-}$, and \eqref{eq:ode} holds in $\Sigma_-$. Let
$[s',s'']$ be an interval in $(0,\infty)$ that does not contain $s_0$, and write $\mathcal R(w)$ for the right side of
\eqref{eq:ode}. For $0<\varepsilon<\pi/2$ the segment from $-\varepsilon+is'$ to $-\varepsilon+is''$ lies in $\Sigma_-$, and
\[
\phi(-\varepsilon+is'')-\phi(-\varepsilon+is')=\int_{s'}^{s''}\frac{i\,\mathcal R(-\varepsilon+is)}{D(-\varepsilon+is)}\,ds .
\]

On the compact rectangle of the points $-\varepsilon+is$ with $0\le\varepsilon\le1$ and $s'\le s\le s''$ the functions $\phi$,
$\mathcal R$ and $D$ are continuous, and $D$ has no zero there, because its only zeros in $\overline{\Sigma_-}$ are the points
$\pm i\arsinh b=\pm is_0$ by Lemma~\ref{lem:phi}. The integrand therefore converges uniformly as $\varepsilon\to0$, and the identity holds for
$\varepsilon=0$. Hence $s\mapsto\phi(is)$
is continuously differentiable on $(0,s_0)$ and on $(s_0,\infty)$, with
\[
\frac{d}{ds}\,\phi(is)=\frac{a\tanh s-i\,\bigl(k-\frac2C\,s\tanh s\bigr)}{D(is)} .
\]
Consequently
\begin{equation}\label{eq:axis-derivatives}
\frac{d}{ds}\,\im\phi(is)=-\frac{k-\frac2C\,s\tanh s}{\sqrt{a^2-\cosh^2s}}\quad(s<s_0),\qquad
\frac{d}{ds}\,\re\phi(is)=\frac{k-\frac2C\,s\tanh s}{\sqrt{\cosh^2s-a^2}}\quad(s>s_0).
\end{equation}

\emph{Step 2: the integrals.} Since $a=\cosh s_0$,
\[
\abs{a^2-\cosh^2s}=\sinh(s_0+s)\,\sinh\abs{s_0-s}=x^2\,h_\pm(x)^2\qquad\text{for }s=s_0\pm x^2 .
\]

With $ds=\pm2x\,dx$, \eqref{eq:axis-derivatives} shows that the functions $x\mapsto\pi+\im\phi(i(s_0-x^2))$ and
$x\mapsto\re\phi(i(s_0+x^2))$ have the derivatives $\Xi_-'(x)$ and $\Xi_+'(x)$ for $x>0$. Both functions are continuous at
$x=0$, where they vanish because $\phi(is_0)=-i\pi$ by Lemma~\ref{lem:axis}(iii). This proves the two formulas for
$\Xi_\pm$.

The bounds $0<\Xi_-\le\pi$ and $\Xi_+>0$ are Lemma~\ref{lem:axis}(i) and~(ii), together with $\im\phi(0)=0$.

\emph{Step 3: proof of \eqref{eq:t-below}.} Let $0<s<s_0$. By Lemma~\ref{lem:axis}\textup{(vi)},
$G(is)=\xi/\bar\xi$ with $\xi=\cosh\bigl(\tfrac12(\arcosh(a/\cosh s)+i\im\phi(is))\bigr)$. Hence
\begin{align*}
\mathfrak t(s)=i\,\frac{\xi-\bar\xi}{\xi+\bar\xi}=-\frac{\im\xi}{\re\xi}
&=-\tanh\Bigl(\tfrac12\arcosh\frac{a}{\cosh s}\Bigr)\tan\frac{\im\phi(is)}2\\
&=\tanh\Bigl(\tfrac12\arcosh\frac{a}{\cosh s}\Bigr)\cot\frac{\Xi_-(x)}2 .
\end{align*}

The identity $\tanh(\tau/2)=\sinh\tau/(1+\cosh\tau)$ at $\tau=\arcosh(a/\cosh s)$ gives
\[
\tanh\Bigl(\tfrac12\arcosh\frac{a}{\cosh s}\Bigr)=\frac{\sqrt{a^2-\cosh^2s}}{a+\cosh s},
\]
and the numerator is $x\,h_-(x)$ by Step~2.

\emph{Step 4: proof of \eqref{eq:t-above}.} Let $s>s_0$. By Lemma~\ref{lem:axis}\textup{(vi)}, $G(is)=-\xi/\bar\xi$ with
$\xi=\cosh\bigl(\tfrac12\re\phi(is)+\tfrac i2(\pi-\arccos(a/\cosh s))\bigr)$. Hence
\begin{align*}
\mathfrak t(s)=i\,\frac{-\xi-\bar\xi}{-\xi+\bar\xi}=\frac{\re\xi}{\im\xi}
&=\coth\frac{\Xi_+(x)}2\,\cot\Bigl(\frac\pi2-\tfrac12\arccos\frac{a}{\cosh s}\Bigr)\\
&=\coth\frac{\Xi_+(x)}2\,\tan\Bigl(\tfrac12\arccos\frac{a}{\cosh s}\Bigr).
\end{align*}

The identity $\tan(\tau/2)=\sin\tau/(1+\cos\tau)$ at $\tau=\arccos(a/\cosh s)$ gives
\[
\tan\Bigl(\tfrac12\arccos\frac{a}{\cosh s}\Bigr)=\frac{\sqrt{\cosh^2s-a^2}}{a+\cosh s},
\]
and the numerator is $x\,h_+(x)$ by Step~2.

\emph{Step 5: proof of \textup{(iii)}.} The function $G$ is continuous at $is_0$ along the axis by
Lemma~\ref{lem:axis}(iii), and $G(is_0)\ne-1$ by Lemma~\ref{lem:axis}(iv). Hence $\mathfrak t$ is continuous at $s_0$. In
\eqref{eq:t-below} let $x\to0$. Then $x\cot(\Xi_-(x)/2)\to2/\Xi_-'(0)$, where
$\Xi_-'(0)=2\,(k-\frac2C\,s_0\tanh s_0)/h_-(0)$ and $h_-(0)^2=\sinh2s_0$. The number $k-\frac2C\,s_0\tanh s_0$ is positive, because
$\frac2C\,s_0<6.19$ by \eqref{eq:k-minus} and \eqref{eq:m-s0}.
\end{proof}

\begin{lemma}\label{lem:axis-derivative}
The integrand of $\Xi_-$ in \eqref{eq:h-Xi} has a fourth derivative of modulus at most $100\cdot24\cdot8^4$ on $[0,1.5]$, and
the integrand of $\Xi_+$ has a fourth derivative of modulus at most $100\cdot24\cdot8^4$ on $[0,3]$.
\end{lemma}

\begin{proof}
Let $x$ be a complex number at distance at most $\tfrac18$ from the interval $[0,1.5]$ for the lower sign, and from the
interval $[0,3]$ for the upper sign. Then $\abs{\im x^2}\le2\cdot3.125\cdot0.125<0.79$ and $\abs{x}^2<9.77$.

\emph{Step 1: the denominator.} We have $\sinh x^2/x^2=\int_0^1\cosh(\sigma x^2)\,d\sigma$, and the real part of
$\cosh(\sigma x^2)$ is at least $\cos0.79>0.69$ for $0\le\sigma\le1$. The real part of $2s_0+x^2$ is at least $2s_0-\tfrac1{64}$, and for the lower sign
the real part of $2s_0-x^2$ is at least $2s_0-1.625^2$. Both numbers exceed $1.7$ by \eqref{eq:m-s0}. With
\eqref{eq:hyp-mod} we get $\abs{h_\pm(x)}^2\ge0.69\,\sinh1.7>1.82$. The product under the root has no zero in the region, which
is convex, and the root that is positive on the real interval is holomorphic there.

\emph{Step 2: the numerator.} With $s=s_0\pm x^2$ we have $\abs s<2.18+9.77<12$ and $\abs{\im s}<0.79<\pi/2$. By
\eqref{eq:hyp-mod},
\[
\abs{\tanh(\tau_1+i\tau_2)}^2=\frac{\sinh^2\tau_1+\sin^2\tau_2}{\sinh^2\tau_1+\cos^2\tau_2}\le\max\{1,\tan^2\tau_2\}
\qquad(\abs{\tau_2}<\pi/2),
\]
and $\tan0.79<1.1$.

By \eqref{eq:k-enclosure} and \eqref{eq:k-minus} the modulus of the numerator is at most
\[
2\,(8.07+2.841\cdot12\cdot1.1)<91.2 .
\]

\emph{Step 3: conclusion.} The integrand is holomorphic and at most $91.2/\sqrt{1.82}<100$ in modulus on the closed disc
of radius $\tfrac18$ about every point of the interval. Cauchy's estimate gives the bound $24\cdot100\cdot8^4$.
\end{proof}

The formulas \eqref{eq:axis-values} and \eqref{eq:iota2} give $P_1$ and $\iota$ as quotients by $\hat sz$, which vanishes at
$s=0$. Near $s=0$ the functions $P_0$, $P_1$ and $\iota$ are bounded in another way, by Lemma~\ref{lem:last-panel}.

\begin{lemma}\label{lem:last-panel}
Let $s_{\min}>0$ and $0\le s\le s_{\min}$. Then
\begin{gather*}
1\le P_0(s)\le P_0(s_{\min}),\qquad P_1(s_{\min})\le P_1(s)\le P_1(s_{\min})+(1-m)\sinh^2s_{\min},\\
\iota(s)\ge\frac{C\,(P_0(s_{\min})-1)}{\cosh s\,\sinh^2s_{\min}}.
\end{gather*}
\end{lemma}

\begin{proof}
The bounds for $P_0$ and the lower bound for $P_1$ hold by Lemma~\ref{lem:P-monotone} and $P_0(0)=1$.

Write $R_s$ for the
function $R$ of \eqref{eq:zrho}. By Lemma~\ref{lem:P-monotone}, \eqref{eq:U01} and $1\le R_{s_{\min}}\le\cosh^2s_{\min}$,
\[
P_1(s)-P_1(s_{\min})\le P_1(0)-P_1(s_{\min})=\int X\,(R_{s_{\min}}-1)\,d\mu_-\le(1-m)\,(\cosh^2s_{\min}-1).
\]

By \eqref{eq:R-id}, $P_0(s_{\min})-1=\tanh^2s_{\min}\int(1-x^2)R_{s_{\min}}\,d\mu\le\sinh^2s_{\min}\int(1-x^2)\,d\mu$. By \eqref{eq:iota-def},
$R_s\ge1$ and $\tanh s/s\ge1/\cosh s$,
\[
\iota(s)\ge\frac{C}{\cosh s}\int(1-x^2)\,d\mu\ge\frac{C\,(P_0(s_{\min})-1)}{\cosh s\,\sinh^2s_{\min}}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:energy-compact}}]
All quantities are enclosed in the interval arithmetic of Section~\ref{sec:arithmetic}, with the enclosures
\eqref{eq:enclosure}, \eqref{eq:k-enclosure} and \eqref{eq:m-s0} for $a$, $C$, $k$ and $s_0$. The number $m$ is enclosed by
the interval that \eqref{eq:m} gives from the enclosures of $C$ and $k$. This interval is contained in the one of
\eqref{eq:m-s0}.

\emph{Step 1: the nodes.} Let $x_j=j/1024$. Below $s_0$ the nodes are $s_0-x_j^2$ for $0\le j\le1496$, and the last of them
is a number $s_{\min}$ with $0.0415<s_{\min}<0.0416$. Above $s_0$ the nodes are $s_0+x_j^2$ for $0\le j\le3042$, and the last of them
is a number $s_*$ with $11.0009<s_*<11.001$.

The numbers $\Xi_\pm(x_j)-\Xi_\pm(x_{j-1})$ are enclosed by Simpson's rule
\eqref{eq:simpson} with the remainder bound of Lemma~\ref{lem:axis-derivative}.

\emph{Step 2: the values at the nodes.} At each node, $\mathfrak t(s)$ is enclosed by Lemma~\ref{lem:axis-Xi}, and
$\ell$, $P_0$ and $P_1$ by Lemma~\ref{lem:axis-values}. At the last node above $s_0$ this gives
$24.86<P_0(s_*)<24.88$.

\emph{Step 3: the panels.} Consider the interval between two consecutive nodes. By Lemma~\ref{lem:P-monotone} the
functions $P_0$ and $P_1$ are monotone, so on the interval they are enclosed by the hulls of their enclosures at the two
nodes. On the remaining interval $[0,s_{\min}]$ they are enclosed by Lemma~\ref{lem:last-panel}.

\emph{Step 4: the energy.} On each of these intervals the numbers $z$, $\varrho$, $\hat s$, $U_0$, $U_1$, $\ell$, $\ell'$,
$V(1)$ and $\Omega_*$ are enclosed from the enclosures of $s$, $P_0$ and $P_1$ by their definitions in
Section~\ref{sec:overlap}. The enclosure of $\varrho=\cosh s$ is intersected with $[1,\infty)$, and that of $z=\tanh s$ with
$[0,1]$.

Between two nodes the number $\iota$ is enclosed by \eqref{eq:iota2}, and on $[0,s_{\min}]$ it is
bounded from below by Lemma~\ref{lem:last-panel}. With \eqref{eq:Gamma} this gives a number $\Gamma^{\uparrow}$ such that
$0\le\Gamma\le\Gamma^{\uparrow}$ on the interval.

The expression \eqref{eq:relaxed} is evaluated in interval arithmetic with $\Gamma$ replaced by $[0,\Gamma^{\uparrow}]$ and
$q$ replaced by the interval from $0$ to the minimum of $\tfrac12\Gamma^{\uparrow}$ and the upper ends of the enclosures of
$0.20\,U_1$ and $0.013\,U_0$. The enclosure of $\ell'^2P_0$ is intersected with $(-\infty,1]$, which \eqref{eq:Omega-c}
permits. The upper end of the value of \eqref{eq:relaxed} so obtained is an upper bound for $\overline{\mathcal E}(s,q)$ at all points $s$ of the interval and
all $q$ admitted in Lemma~\ref{lem:energy-compact}.

\emph{Step 5: the result.} The largest upper bound obtained on the $1497$ intervals below $s_0$ is less than $1.8523$,
and the largest on the $3042$ intervals above $s_0$ is less than $1.7965$.
\end{proof}

The program mentioned at the end of Section~\ref{sec:rational} also carries out the computations of the present section, in
the order of the proofs above. It checks every inequality and every number that the proofs of
Lemmas~\ref{lem:k-enclosure}, \ref{lem:edge-check} and~\ref{lem:energy-compact} take from a computation, and it runs in a
few seconds.

\section*{Data availability}

The archive that accompanies this paper contains two programs in Python, their outputs, and a readme with the commands and a
table that says which routine checks which statement of the paper.

The command \texttt{python3 certificates.py} carries out the computations of Sections~\ref{sec:rational}
and~\ref{sec:computations} in the integer and rational arithmetic of the standard library, and it ends with the line
\texttt{all checks passed}.

The program \texttt{controls.py} submits false statements to the routines of the first program, for example the enclosure of $a$ moved by its
own width, and reports for each whether it is rejected. It also evaluates the two series in the proof of
Lemma~\ref{lem:enclosure}\ and the series for $k$ in the proof of Lemma~\ref{lem:k-enclosure}\ again with weaker
input and checks that each bound becomes weaker.

The SHA-256 checksums of the two programs are the following.
\begin{center}\footnotesize\ttfamily
\begin{tabular}{@{}l@{\quad}l@{}}
certificates.py&ee2d6759e9a0a86984ba3adf7370028576e0bf5a3b5284e9213df0cfaf038efb\\
controls.py&f38df35e4dcf23b18b59bb0c2bee958dd9f8d67e4c5a22d3931b3a44be4e8133
\end{tabular}
\end{center}

\end{document}